\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[margin=26mm,headsep=6mm,headheight=15pt]{geometry}
\usepackage{booktabs,mathtools}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Markoff unicity on curves},pdfauthor={Junmin Yan},bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\FF}{\mathbb F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\U}{\mathcal U}
\newcommand{\Sol}{\mathcal S}
\newcommand{\X}{\mathcal X}
\newcommand{\T}{\mathcal T}
\newcommand{\ii}{\mathrm i}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\charac}{char}

\DeclareMathOperator{\Spec}{Spec}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\DeclareMathOperator{\divi}{div}
\DeclareMathOperator{\Gal}{Gal}
\newcommand{\C}{\mathbb C}
\newcommand{\cR}{\mathcal R}
\newcommand{\1}{\mathbf 1}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Supp}{Supp}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\cX}{\mathcal X}
\newcommand{\cH}{\mathcal H}
\newcommand{\bk}{\overline K}
\newcommand{\sqr}[1]{K_0(\sqrt{#1})}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\AAo}{\mathcal A}
\newcommand{\BB}{\mathcal B}\newcommand{\TT}{\mathcal T}
\newcommand{\ee}{\varepsilon}
\newcommand{\CV}{\operatorname{CV}}
\newcommand{\dv}{\operatorname{div}}
\newcommand{\red}[1]{\overline{#1}}
\newcommand{\dif}{\mathcal D}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\title{Markoff unicity on curves}
\author{Junmin Yan}
\address{School of Mathematics and Statistics, Wuhan University, Wuhan 430072, China}
\email{glorysensitives@gmail.com}
\date{}
\begin{abstract}
On a smooth pointed curve we study $x^2+y^2+f^2=Afxy$ with prescribed $A,f$ and with the pole orders of $x,y$ strictly smaller than that of $f$. We give two formulas for the number of strict solution classes. One counts bounded relations in the Picard group of a quadratic order. The other counts rational intermediate curves with specified polynomial maps. In characteristic zero the sharp maximum for a constant coefficient is the number of distinct prime divisors of the largest pole order. In the same characteristic a nonconstant coefficient allows at most two classes. Equality is characterized by a pointed cover of a hyperelliptic curve and a principal divisor on the source. The distinction comes from the order of a point difference on a polynomial fibre product. In genus $g\ge2$ we count the pointed curves attaining the maximum pole order $12g-8$ for $f$ in the two-class case with nonconstant coefficient. In odd positive characteristic every positive count occurs. We also study finite covers, fields of definition and simultaneous solubility. Conversely, in characteristic zero the unicity locus in a space of functions determines the pointed curve. For a curve of positive genus $g$, the uniform bound $4g+2$ is sharp for the normalized equation. For a coefficient of positive pole order $a$, the bound $\max\{3a,a+4g+4\}$ recovers the pointed curve and the coefficient up to scale.
\end{abstract}
\maketitle
\section{Introduction}\label{c-sec:intro}

Prescribing the largest entry in a Markoff triple leads to two questions on a pointed curve. How many pairs complete this entry, and how much of the curve can be recovered from the entries that have a unique completion up to symmetry? The classical question for positive integers concerns the largest coordinate of $x^2+y^2+z^2=3xyz$ \cite{Baragar}. Here a single pole makes the Vieta descent possible. It also allows distinct polynomial presentations to coexist, since the functions in two presentations may generate a field of positive genus.

Concei\c{c}\~ao, Kelly and VanFossen \cite{CKV} studied Markoff triples over polynomial rings. Yan \cite{Yan} proved strict polynomial unicity in characteristic zero. For the relations with words and traces see Reutenauer \cite{Reut}, and for Chebyshev expansions in generalized Markoff trees see McGinn \cite{McGinn}. We take the two polynomial families in \cite{Yan} as our starting point. Our questions concern the change from the affine line to the complement of a point on an arbitrary smooth projective curve.

Let $B$ be a smooth projective connected curve over an algebraically closed field $k$, let $J\in B(k)$, and write
\[
 R=k[B\setminus\{J\}],\qquad K=k(B),\qquad h(w)=-\ord_J(w),\quad h(0)=-\infty .
\]
Fix $0\ne A\in R$ and $f\in R\setminus k$. We count pairs in $R^2$ satisfying
\begin{equation}\label{c-eq:main}
 x^2+y^2+f^2=Afxy,\qquad \max\{h(x),h(y)\}<h(f).
\end{equation}
Two such \emph{strict} pairs are equivalent under interchange and simultaneous negation. Denote the number of classes by $N_B(A,f)$. The marked point is understood. We put
\[
 F=Af,\quad a=h(A),\quad H=h(f),\quad d=h(F)=a+H .
\]
Unless otherwise stated, the characteristic is zero. We keep the functions fixed when passing to a cover $\pi:C\to B$ with $\pi^*J=bO$, where $b=\deg\pi$. We call such a morphism a pointed cover and suppress pullbacks in the notation. Write $g_B$ for the genus of $B$.
Which geometric data determine $N_B(A,f)$? The answer depends on whether the prescribed function varies. The Weierstrass semigroup at $J$ decides whether \emph{some} $f$ of a given height is soluble. For a fixed $f$ one must test particular rational intermediate fields of $K/k(F)$, including the map from their rational curve to the target line. Even all the divisors of $A$ and $f$ together can miss a change of count. In Section~\ref{c-sec:examples} the same genus-three curve, point, coefficient and pole orders give counts $0,1,2$. Multiplying $f$ by a constant changes the count from two to one.

There is a second answer in terms of a finite set in a lattice. Put
\[
 \cR_F=R[t]/(t^2-Ft+1),\quad
 \delta_P=[(P,t-\ii)]-[(P,t+\ii)]\in\Pic(\cR_F),\quad \ii^2=-1 ,
\]
where $P$ runs over the distinct zeros of $F$ and denotes its maximal ideal in $R$. In every characteristic different from two we prove
\begin{equation}\label{c-eq:count}
 N_B(A,f)=\frac12\left(\#\left\{j\in\Z^{\Supp((F)_0)}:
 \sum_P j_P\delta_P=0,\quad |j_P|\le\ord_P f\right\}-1\right)-\1_{a=0}.
\end{equation}
The order can be singular. Its own Picard group is essential in this formula. Here $\Supp((F)_0)$ denotes the set of distinct zeros, and $\1$ is the indicator function. Formula~\eqref{c-eq:count} separates the information about $F$ from the restrictions imposed by the divisor of $A$.

\subsection*{The prescribed function and the curve}
The formula already distinguishes two questions about geometry. The Weierstrass semigroup determines whether some function of prescribed pole order occurs in a strict triple for fixed $A$ (Corollary~\ref{c-cor:semi}). For a particular $f$, Corollary~\ref{c-cor:geom} tests the rational intermediate fields of $k(B)/k(F)$ and the induced maps to the line. On the genus-three curve
\[
 Y^2=t(t^6+1),\qquad A=t,\qquad f=\lambda t^2(t^6+c),
\]
with the point at infinity marked and $\lambda c\ne0$, we obtain
\[
 N_B(A,f)=\1_{c=1}+\1_{\lambda^2c^3=1}.
\]
For $c=1$ multiplication of $f$ by a scalar alone can destroy one class. This is the first member of Theorem~\ref{c-th:family}.

Here are the main geometric conclusions in characteristic zero. Write $G$ for the genus when the pointed curve is allowed to vary.
\begin{enumerate}
\item For $a=0$ the largest count at pole order $d$ is $\omega(d)$, the number of distinct prime divisors of $d$ (Theorem~\ref{g-sharp}). The least genera for two, three and four classes are $1,15,192$. Three classes occur in genus $15$ and fail to occur in genus $16$. The exact tests with genus and pole order prescribed are Theorems~\ref{g-spectrum} and~\ref{g-jointthm}. The main input for the genus calculation is the separation of finite critical values in Theorem~\ref{g-separate}.
\item For $a>0$ there are at most two classes. If there are two, one is quadratic and the other has odd outer degree. Theorem~\ref{th:infinite} excludes all other pairs by proving that a point difference has infinite order. The equality criterion in Theorem~\ref{th:two} yields both a covering description and a restriction on the divisor of the coefficient. On a general curve of genus $G\ge2$ there is at most one class for every choice of the marked point, $A$ and $f$.
\item The failure of unicity with $a>0$ defines a closed locus in pointed moduli. For $G\ge5$ its unique largest component is birational to a projective space times a Kummer surface (Theorem~\ref{th:top}). At the maximum $h(f)=12G-8$ only finitely many pointed curves occur. We give their exact Catalan count and a refinement by odd degree and coefficient height (Theorem~\ref{th:extcount} and Corollary~\ref{cor:maxf}).
\end{enumerate}

Several classical constructions enter these results. The role of a single pole in polynomial decomposition is related to Ritt's theorem and common composites \cite{Ritt,Eng,BWZ}. For the ramification of fibre products see Ding and Zieve \cite{DZ}. Rubinstein-Salzedo \cite{RS} constructs covers of elliptic curves with a single totally ramified branch point. Our count imposes a condition on a second fibre and identifies the pointed sources after the covering map is forgotten. For one of these families Theorem~\ref{th:cyclo} classifies the admissible coefficients over $\Q(i)$ in terms of real cyclotomic fields. The permutation counts are related to the tree enumeration of Goulden and Jackson \cite{GJ}. We distinguish units of a quadratic order from those of its normalization in Section~\ref{g-units}. For related Pell equations and torsion questions see \cite{BCZ,Zannier}.

\subsection*{Covers, fields and reconstruction}
Theorem~\ref{c-th:list} classifies the extensions producing new classes, and Theorem~\ref{c-th:second} prescribes their simultaneous occurrence. On a pointed double cover, changes of the count recover the odd Weierstrass gaps at the ramification point. Over a nonclosed field the separate issue of finding representatives leads to the least field of simultaneous solubility in Theorem~\ref{d-th:main}. Over a ring of integers, additional solutions after reduction occur in the torsion part of a finite algebra (Theorem~\ref{d-th:integral}). Over finite fields the characteristic-zero bound for $a>0$ fails without any uniform replacement as the curve varies (Theorem~\ref{th:positive}). At ratios $H/a<9$ with $a>0$ the occurrence of two classes is nevertheless governed by one elliptic curve in all odd characteristics (Theorem~\ref{th:shortheight}).

For the converse problem retain only the ambient affine space of functions with a pole bound and the subset with exactly one class. For the normalized equation the sharp uniform bound is $4G+2$, and affine injections satisfying a one-sided solubility condition recover pointed covers (Theorems~\ref{u-th:main} and~\ref{u-th:sharp}). For a nonconstant coefficient of pole order $a$ on a curve of positive genus, the bound
\[
 H\ge\max\{3a,a+4G+4\}
\]
recovers the pointed curve and the coefficient up to a scalar (Theorem~\ref{th:inverseA}). The term $3a$ is needed for arbitrarily large $a$. Below this bound the ambiguity in a range of heights is measured by a torsion condition in the Jacobian together with an identity of divisors (Theorem~\ref{th:ambiguity}).

For fixed odd $q$, Theorem~\ref{th:law} gives an Euler product for the limiting distribution of the genus deficit in minimum-height examples. It compares uniform sampling of equations with uniform sampling of pointed curves. Corollary~\ref{cor:rare} exhibits a failure of convergence at $\sqrt q$ for the probability generating functions, caused by genus-one examples in Frobenius powers.

The proofs of the counting formula, the absolute bound for $a>0$, and the reconstruction results have different dependencies. The first uses only a norm equation and descent. For the absolute bound only the separation results for the first family are needed. The proof of Theorem~\ref{th:inverseA} uses the polynomial presentations and finiteness of the exceptional functions on a fixed curve. The examples below its bound already follow from degrees two and three.

\clearpage
\begingroup
\makeatletter
\def\l@part{\@tocline{-1}{5pt plus1pt}{0pt}{}{\bfseries}}
\makeatother
\fontsize{10}{10.95}\selectfont
\tableofcontents
\endgroup

\clearpage
\part{Counting strict classes}

\section{A count in the Picard group of a quadratic order}\label{c-sec:pic}

In this section $\operatorname{char} k\ne2$. Write $U=Ax$, $V=Ay$. The normalized equation is
\begin{equation}\label{c-eq:normal}
 U^2+V^2+F^2=FUV,\qquad U,V\in AR,\qquad h(U),h(V)<d .
\end{equation}
If the largest height in a triple satisfying the identity is attained only once, the other two entries have positive heights whose sum is the largest height. Indeed the leading term of the largest square must cancel the leading term of the product. Replacing the largest entry $W$ by $LM-W$, where $L,M$ are the other entries, lowers the maximum by the identity
\[
 W(LM-W)=L^2+M^2 .
\]

\begin{lemma}\label{c-lem:unit}
The order $\cR_F$ is a domain. Its units are $k^\times t^{\Z}$, and its norm-one units are $\{\pm t^m:m\in\Z\}$.
\end{lemma}
\begin{proof}
A root in $K$ and its inverse would be integral over the normal ring $R$, hence units of $R$. Since a principal divisor supported at $J$ is zero, $R^\times=k^\times$. This would make $F$ constant. The two points of the normalization over $J$ are distinct, with orders of $t$ equal to $-d,d$, by the equation for $t$ in the completed field. Write $\iota(t)=t^{-1}$ for the involution.

A unit $w=c+et$ of the order has constant norm, so its orders at the two points are opposite. If $e\ne0$, the difference $w-w^\iota=e(t-t^{-1})$ has pole order $d+h(e)$ at both points. The absolute value of either order of $w$ is therefore at least $d$. The homomorphism from the unit group to $\Z$ given by one order has kernel $k^\times$, and its image contains $d$ and no smaller positive integer. This proves both assertions.
\end{proof}

\begin{theorem}\label{c-th:pic}
Formula~\eqref{c-eq:count} holds. More precisely let $e_P=\ord_P F$, let $\mathbf e=(e_P)_P$, and put
\[
 \Lambda_F=\ker\left(\Z^{\Supp((F)_0)}\longrightarrow\Pic(\cR_F),
           \quad j\longmapsto\sum_P j_P\delta_P\right).
\]
Take the nonzero vectors in $\Lambda_F$ with $|j_P|\le e_P$, omit $\pm\mathbf e$, and identify $j$ with $-j$. For each remaining pair put
\begin{equation}\label{c-eq:Dj}
 D_j=\sum_P(e_P-|j_P|)P .
\end{equation}
The classes for $A,f$ correspond bijectively to the pairs for which $(A)_0\le D_j$.
\end{theorem}
\begin{proof}
Write $\mathfrak p_P^\pm=(P,t\mp\ii)$. These are smooth points since the polynomial in $t$ has distinct roots modulo $P$. Each is an invertible ideal. Every element $w=V-tU$ of norm $-F^2$ is a unit away from these points, even at singular points. The orders in each pair sum to $2e_P$. Consequently its ideal has the form
\[
 I_j=\prod_P(\mathfrak p_P^+)^{e_P+j_P}(\mathfrak p_P^-)^{e_P-j_P},
 \qquad |j_P|\le e_P .
\]
As $I_0=(F)$, this ideal is principal exactly for $j\in\Lambda_F$. A generator then has norm a constant times $F^2$, by $I_j I_j^\iota=(F^2)$ and $R^\times=k^\times$. It can be scaled to norm $-F^2$. The resulting generators differ by norm-one units.

In the completion at $P$ the two coordinates of $w$ are obtained from $(V,U)$ by a matrix whose determinant is a unit, since the two roots differ by a unit. Thus
\begin{equation}\label{c-eq:min}
 \min\{\ord_P U,\ord_P V\}=e_P-|j_P|.
\end{equation}
In particular $A$ divides both precisely when $|j_P|\le\ord_P f$ for every $P$. No point outside $(F)_0$ imposes a condition.

It remains to impose strictness. Multiplication by $t$ sends $V-tU$ to $U-t(FU-V)$, and $-tw^\iota=U-tV$. By Lemma~\ref{c-lem:unit}, adjoining conjugation to the norm-one units thus gives the operations of joint negation, interchange and the two Vieta involutions fixing $F$. They preserve divisibility by $A$. Conjugation sends $j$ to $-j$.

Consider the graph of pairs modulo joint negation and interchange, with the two involutions as edges. Use height $\max\{h(U),h(V),d\}$. Above $d$ a tie for the maximum would force $F$ constant by comparison of pole orders. There is a unique decreasing edge and the other move increases height. At height $d$, both moves out of a strict pair increase height. The non-strict pairs there, up to the equivalences, are
\[
 (0,\ii F),\qquad (2,F+2\ii),\qquad (2,F-2\ii).
\]
Indeed the third entry in a tie is constant, say $c$. Factoring $V^2-cVF+F^2=-c^2$ gives two constant units if $c\ne0,\pm2$, which is impossible. The first pair gives the zero vector. The last two give $\pm\mathbf e$, as one of the two coordinates of $w$ is a unit at every zero of $F$ on the same sheet. They are joined by one move and occur only for $a=0$. The first pair is fixed modulo signs by the move at height $d$.

Distinct components at height $d$ cannot be joined through higher vertices, since a simple path doing so would have two decreasing edges at a maximum. This proves the bijection. The nonzero integer vectors occur in opposite pairs, giving~\eqref{c-eq:count}.
\end{proof}

\begin{corollary}\label{c-cor:hist}
Fix $F$ and let $A$ run through its divisors in $R$ modulo constants with $h(A)<d$. For each effective $D\le (F)_0$ put $c(D)=\#\{\{\pm j\}:D\le D_j\}$, using Theorem~\ref{c-th:pic}. Then
\begin{equation}\label{c-eq:hist}
 \sum_{A\bmod k^\times} z^{h(A)}w^{N_B(A,F/A)}
 =
 \sum_{\substack{0\le D\le(F)_0,\ \deg D<d\\
                 [D-(\deg D)J]=0\ \text{in }\Jac(B)}}
             z^{\deg D}w^{c(D)} .
\end{equation}
\end{corollary}
\begin{proof}
The condition in the Jacobian is necessary and sufficient for $D=(A)_0$ with only pole $J$, and determines $A$ up to a constant. The assertion now follows from~\eqref{c-eq:min}.
\end{proof}

In particular the two groups in this count have different roles. The affine order determines the vectors and the divisors $D_j$. The Jacobian of the original curve determines which subdivisors can occur as the zeros of a coefficient.

\subsection{Counting classes over the ground field}\label{c-sub:ground}
Let $B,J,A,f$ descend to a perfect field $k_0$ with algebraic closure $k$ and $J$ rational over $k_0$. Assume $\operatorname{char}k_0\ne2$. A rational class here means a class with a representative defined over $k_0$. This is stronger than invariance of the unordered class.

\begin{proposition}\label{c-prop:ground}
If $\ii\notin k_0$ there are no rational classes. Otherwise let $\Gamma=\Gal(k/k_0)$ act on $\Lambda_F$ by permutation of the zeros. There is a homomorphism
\[
 \chi:\Lambda_F^\Gamma\longrightarrow k_0^\times/k_0^{\times2}
\]
such that the rational count is given by~\eqref{c-eq:count} with the relation condition replaced by $j\in\ker\chi$. To compute $\chi(j)$ take a generator over $k_0$ of the fractional ideal
\[
 J_j=\prod_P(\mathfrak p_P^+/\mathfrak p_P^-)^{j_P}
\]
and take its norm modulo squares.
\end{proposition}
\begin{proof}
The descent to the two initial triples in Proposition~\ref{c-prop:tree} uses only the Vieta moves and permutations before normalizing the signs. A ratio or a signed difference at the last triple supplies a square root of $-1$ over the constant field. This part of the argument holds also in odd characteristic.

Suppose $\ii\in k_0$ and $j$ is invariant. The fractional ideal is invariant and principal over $k$. For a generator $z$ the quotients $\gamma(z)/z$ are units of the geometric order. Their exponents of $t$ give a continuous homomorphism from $\Gamma$ to $\Z$, by Lemma~\ref{c-lem:unit}. It vanishes since the image is finite. The remaining constant cocycle is a coboundary by Hilbert's Theorem~90. After scaling, $z$ is defined over $k_0$. The identity $J_jJ_j^\iota=(1)$ implies $\Nm(z)\in k_0^\times$, and replacing $z$ by another ground-field generator changes this norm by a square. Multiplication of generators proves the homomorphism assertion.

For $j$ in the box, $Fz$ generates $I_j$. It can be scaled over $k_0$ to have norm $-F^2$ precisely when $\chi(j)=1$, since $-1$ is a square. Conversely a rational norm solution has individually invariant vector and trivial obstruction. All moves reducing such a solution are rational, and the exceptional vectors of Theorem~\ref{c-th:pic} have rational representatives whenever they enter the box. This proves the count.
\end{proof}

In characteristic zero the outer degree fixes a geometric class under Galois by Proposition~\ref{c-prop:coprime}, but a conjugation can still exchange two representatives. The vector and the norm character in Proposition~\ref{c-prop:ground} record these two tests without first computing a representative.

\section{Polynomial presentations and intermediate curves}\label{c-sec:descent}

We use characteristic zero unless stated otherwise. The construction and Proposition~\ref{c-prop:tree} also hold in every odd characteristic. Use an indeterminate $X$ and begin with either of the triples
\[
 (L,M,W)=(X,\ii X,0),\qquad (L,M,W)=(X,X+2\ii,2).
\]
Give $L,M$ the indices $(1,0),(0,1)$, respectively. Form $T=LM-W$ with index the sum of those of $L,M$. Continue with either $(L,T,M)$ or $(T,M,L)$, retaining the indices. The resulting polynomials are denoted by $Z_{p,q}$ and $P_{p,q}$, respectively, at index $(p,q)$. We call $\sigma Z_{p,q},\sigma P_{p,q}$, with $\sigma=\pm1$, the signed polynomials. We take $p\ge q>0$ and $(p,q)=1$.

\begin{proposition}\label{c-prop:tree}
Every class on $B$ has a presentation
\begin{equation}\label{c-eq:present}
 F=\sigma T(u),\qquad (U,V)\sim(L(u),\sigma M(u)),\qquad u\in R\setminus k ,
\end{equation}
where $T=LM-W$ is one of the two polynomials just constructed. The condition for such a presentation to give a class is $u\in AR$ in the $Z$ family and $a=0$ in the $P$ family. In these two cases $D_j=(u)_0$ and $D_j=0$, respectively. Moreover
\[
 \deg T=p+q=n,\qquad h(u)=d/n=\gcd(h(U),h(V)).
\]
The field over $k$ generated by the three normalized entries is $k(u)$.
\end{proposition}
\begin{proof}
Apply the decreasing move of Section~\ref{c-sec:pic} to the largest of all three entries until a tie occurs. The maximum remains positive. The argument with a constant entry in Theorem~\ref{c-th:pic} gives one of the two initial triples evaluated at a nonconstant function, up to permutations and changes of two signs. To increase height at the first step one must replace the constant. Subsequently one retains the maximum and one of the other two entries. This gives the recursion, since sign changes of two entries commute with each replacement. Interchanging the seeds is accounted for by $X\mapsto\ii X$ or $X\mapsto-X-2\ii$, respectively, and two sign changes. Hence $p\ge q$ suffices.

The two indices have determinant one at each step. Subtraction in the Euclidean algorithm gives every positive coprime index once in each tree before imposing the symmetry. Degrees are sums of index coordinates, since after the first step the discarded degree is the absolute difference of the two current degrees. The two parent degrees have gcd one by the determinant identity. This proves the height assertions and strictness. Each move preserves both the field and the ideal generated by the three entries. Initially the ideal is $(u)$ or the unit ideal, respectively. Equation~\eqref{c-eq:min} and $e_P\ge e_P-|j_P|$ now identify $D_j$.
\end{proof}

\begin{lemma}[One-place common left factor]\label{g-left}
Suppose \(A(u)=B(v)=F\) for nonconstant polynomials \(A,B\) of degrees \(n,m\) and \(u,v\in R\). Write \(g=\gcd(n,m)\). Then
\[
 \begin{gathered}
 k[u]\cap k[v]=k[J],\quad J=E(u)=H(v),\quad h(J)=d/g,\\
 A=S\circ E,\quad B=S\circ H,\quad \deg S=g.
 \end{gathered}
\]
The proof works whenever \(g\) is invertible, the leading roots can be chosen over the constant field, and \(O\) is a rational smooth point which is the sole allowed pole on a proper normal geometrically integral curve.
\end{lemma}
\begin{proof}
Fix a uniformizer \(z\) at \(O\). Since \(g\mid d\), choose a Laurent root \(F^{1/g}\) in \(k((z))\). After fixing the principal coefficient it is unique by recursive coefficient comparison. In the separate outer variable \(s\), expand \(A(s)^{1/g},B(s)^{1/g}\) at infinity with leading coefficients chosen so that substitution of \(u,v\) gives this same root. Indeed divide its leading coefficient by the appropriate power of the leading coefficient of \(u\) or \(v\). The identities of the \(g\)-th powers and uniqueness give compatibility.

Take the polynomial parts \(E,H\) in \(s\). The negative powers converge after substitution and vanish at \(O\). Thus \(E(u)-H(v)\) is globally regular and zero at \(O\), hence zero. Their common value satisfies
\[
 h(J)=d/g=\lcm(d/n,d/m).
\]
Every nonconstant member of the intersection has height divisible by this integer. Subtracting a constant multiple of a power of \(J\) cancels its highest pole, so induction gives the claimed intersection. Write \(F=S(J)\), compare heights and use injectivity of each substitution. No global choice of a polynomial part of a Laurent series on \(C\) has been made.
\end{proof}

\begin{example}[Two punctures]
In \(k[t,t^{-1}]\) set \(u=(t+t^{-1})/2\) and \(v=(t-t^{-1})/2\). Then \(u^2=v^2+1\). The two quadratics \(s^2,s^2+1\) cannot have a common quadratic left factor, since their unique finite critical values differ and affine changes on the right preserve them. Cancellation at a single place no longer suffices.
\end{example}

\subsection{Notation for the normalized equation}
For the normalized equation in Parts 1 and 2, \(k\) is algebraically closed of characteristic zero, \(i^2=-1\), \(C/k\) is a smooth projective connected curve of genus \(G\), and \(O\in C(k)\). Put
\[
 R=\Gamma(C\setminus\{O\},\OO_C),\qquad
 h(u)=-\ord_O(u),\qquad h(0)=-\infty.
\]
Fix \(F\in R\setminus k\) with \(h(F)=d\). A \emph{strict pair} satisfies
\begin{equation}\label{g-mark}
 U^2+V^2+F^2=UVF,\qquad U,V\in R,\qquad \max(h(U),h(V))<d .
\end{equation}
Write \(N=N_{C,O}(F)\) for the number of classes modulo interchange and joint negation. Primitivity means \((U,V,F)=R\). For \(x^2+y^2+f^2=Afxy\), \(A\in R\setminus\{0\}\), \(f\in R\setminus k\), set \((U,V,F)=(Ax,Ay,Af)\). This preserves strictness and reflects equivalence. Reverse scaling requires \(U,V\in AR\).
For pairwise coprime integers \(n_j\ge2\), \(1\le j\le r\), put
\begin{equation}\label{g-Lformula}
 D=\prod_j n_j,\quad L(\mathbf n)=(r-1)D-\sum_j D/n_j,\qquad
 g(\mathbf n)=(1+L(\mathbf n))/2 .
\end{equation}
Let \(\ell_j\) be the \(j\)-th prime and \(G_r=g(\ell_1,\ldots,\ell_r)\) for \(r\ge2\). 
In Proposition~\ref{c-prop:tree} we write $R_1$ for the second parent $M$, and use $s$ as the polynomial variable. The two initial triples are $(s,is,0)$ and $(s,s+2i,2)$. We use the full trees when discussing the recursion, and $p\ge q$ when listing the classes.
\section{Rigidity and the sharp bound}\label{g-rigid}
We include the algebraic part of the argument in \cite[Proposition 3, Lemmas 5--6 and Proposition 7]{Yan} to specify exactly what survives the change of base. All absolute value arguments in this section may be made over \(\mathbb C\) by embedding the field generated by the finitely many constants involved. Write \(M_T=T/\lc(T)\), let \(A_j\) denote its coefficient in degree \(n-j\), and let \(C_T=A_2-(n-1)A_1^2/(2n)\) be the second coefficient after centering. Put \(\pi=1+i\). Use the polynomials
\[
 D_j(z+z^{-1})=z^j+z^{-j},\qquad
 S_j(z+z^{-1})=(z^j-z^{-j})/(z-z^{-1}).
\]
Both sequences satisfy \(X_{j+1}=sX_j-X_{j-1}\), with initial pairs \(2,s\) and \(0,1\). Hence \(D_aD_b=D_{a+b}+D_{|a-b|}\), \(D'_j=jS_j\) and \(sS_j=D_j+2S_{j-1}\) for \(j\ge1\).

\begin{lemma}[Tree coefficients]\label{g-coef}
For \(p\ge q>0,\ (p,q)=1,\ n=p+q\) the entries are
\[
\begin{array}{c|cccc}
 &\lc(T)&A_1&A_2&C_T\\ \hline
 Z_{p,q}&i^q&0&-(p-q)&-(p-q)\\
 P_{p,q}&1&2iq&-(p-q)-2q^2&-(p^2+q^2)/n .
\end{array}
\]
The monic normalization in the first tree has integral coefficients and parity \(n\). In the second tree \(i^{-n}P_{p,q}(ix)\in\ZZ[x]\). Both reduce to \(D_n\) modulo \(\pi\). In the second tree one has the stronger Laurent polynomial congruence
\begin{equation}\label{g-mod4}
 P_{p,q}(s)\equiv D_n(s)+2iqD_n(s)/s\pmod{4\ZZ[i][s,s^{-1}]}.
\end{equation}
The parity and reduction assertions include the degree-one parents.
\end{lemma}
\begin{proof}
The leading coefficients multiply. In the first tree treat the initial zero separately and divide each nonzero entry by \(i\) to the power of its second index. After the initial step the discarded index has second coordinate congruent to that of the new index modulo two, so the discarded term enters with a real sign. The parity assertion follows from \(|a-b|\equiv a+b\bmod 2\). In the second tree apply the same argument with degree in place of second coordinate after \(s=ix\), starting at \(x,x+2,2\).

For \(q=1\), use \(T_{p+1,1}=sT_{p,1}-T_{p-1,1}\) from the degree-one right seed and the initial quadratics. Thus \(A_1\) stays fixed and \(A_2\) decreases by one. For \(q>1\) both parents have degree at least two, since a retained endpoint would force \(q=1\) or \(p=1\). The discarded term lies at least four degrees below the product. Both \(A_1\) and \(A_2-A_1^2/2\) therefore add, giving the table by induction. Reduction of the seeds gives \(D_1,D_1,D_0\) modulo \(\pi\). Apply the Dickson product identity. For \eqref{g-mod4} both linear seeds satisfy the formula, and the initial correction to \(D_0=2\) is zero modulo four. In the product the linear corrections add and their product vanishes modulo four. The discarded correction cancels the term with \(D_{|a-b|}/s\) because the second indices agree modulo two.
\end{proof}

\begin{lemma}[Affine and compositional rigidity]\label{g-outer}
Two presentations \eqref{c-eq:present} with equal outer degree give equivalent pairs. Two signed tree polynomials of distinct degrees \(n>m\ge2\) have no common left factor of degree \(\gcd(n,m)>1\). In a proper decomposition of a tree polynomial the polynomial belongs to the \(Z\) family and the right factor has degree two.
\end{lemma}
\begin{proof}
By Lemma~\ref{g-left}, equal degrees give an identity \(\sigma T(s)=\tau Q(\alpha s+\beta)\) with the second parameter \(\alpha u+\beta\). Thus \(\alpha^n\) is a fourth root of unity and \(C_T=C_Q/\alpha^2\). For \(n>2\), the two lists \(n-2q,\ n-2q+2q^2/n\) are strictly decreasing for \(q\le n/2\) and disjoint, because \(n\nmid 2q^2\). This forces \(T=Q\) and \(\alpha^2=1\). Translation alone gives \(\beta=0\) and equal signs. Reflection in the first tree gives \(\beta=0,\ \tau=(-1)^n\sigma\), hence joint sign equivalence by parent parities. In the second tree reflection requires \(\beta=-4iq/n\), integral over \(\ZZ[i]\) by evaluation at zero. Thus \(n\mid4\). For \(n=4\) the centered polynomial is \(s^4-5s^2/2-is+13/16\), excluding reflection. For \(n=2\) use the distinct critical values \(0\) and \(-\sigma\) of the signed quadratics. The first permits replacement of \(u\) by \(\pm u\), or by \(\pm iu\) when the sign changes, yielding interchange up to joint sign. In the second the sign is fixed and \(u+i\) changes at most by sign, giving the same equivalence.

For a proper decomposition write \(M_T=H(B)\) with both factors monic, \(B(0)=0\), \(l=\deg H>1,\ b=\deg B>1\). The coefficients of \(B\) below the leading term down to degree one are determined successively over \(\QQ(i)\) by the first \(b-1\) coefficients of \(M_T\), with multiplier \(l\) at each step. Since \(B\mid M_T-M_T(0)\), integrality of its roots gives \(B\in\ZZ[i][s]\). Monic subtraction gives the same for \(H\).

In the second tree \(l b_1=2iq\), where \(b_j=[s^{b-j}]B\), so \(l=2\), \(q\) odd, \(b_1=iq\). In the first tree \(b_1=0\). If \(b>2\), \(lb_2=-(p-q)\) forces \(l=2\) since \(\gcd(n,p-q)\mid 2\), and \(b_2=-(b-q)\) with \(q\) odd. In both cases write \(H=B_0^2+\lambda B_0+c\) in the variable \(B_0\). Modulo \(\pi\), \(M_T\) becomes \(D_b^2\). If \(\lambda\equiv0\), \(B-D_b\) is constant after reduction, contradicting \(b_1\) in the second tree or \(b_2\) in the first since the corresponding Dickson coefficients are \(0,-b\). Otherwise \(B'\equiv0\), impossible in the second tree by its consecutive leading powers. In the first tree this forces \(b\) even. Since \(M_T\) is even, factoring \(H(B(-s))-H(B(s))\) forces \(B=J(s^2)\), the sum factor having leading coefficient two. Then \(H(J)\) reduces to \(D_b\), whose derivative vanishes. Thus \(J'\equiv0\), contradicting its two consecutive nonzero leading coefficients \(1,\red{-(b-q)}\). Only the quadratic right factor \(s^2\) in the first tree remains.

Suppose now there is a common left factor of degree \(g=\gcd(n,m)>1\). If \(g<m\) both right factors have degree two, an impossibility. Hence \(g=m,\ n=2m\), and inverting an affine factor gives
\[
 \sigma Z_{p,q}(s)=\tau Q(\alpha s^2+\beta).
\]
The linear coefficient in the substitution vanishes by comparison in degree \(2m-1\). For \(m=2\) the critical value of the left side in \(s^2\) is \(\pm i\), impossible. For \(m>2\), \(|\alpha|=1\). The centered second coefficient on the left in \(s^2\) is real and equals \(C_Q/\alpha^2\ne0\), so \(\alpha\in\{\pm1,\pm i\}\). Comparison gives
\[
 m\beta=-(p-q)\alpha-A_1(Q).
\]
Since every \(Z\) vanishes at zero, \(Q(\beta)=0\) and \(\beta\in\ZZ[i]\). If \(Q\) belongs to the first tree then \(m\mid2(m-q)\), impossible. Otherwise \(\alpha^m=\pm i\) as \(q\) is odd, so \(m\) is odd, \(\alpha=\pm i\), and \(\beta\in2i\ZZ\). But at \(s=2ij\) the first three retained and new values in the second tree are
\[
 2ij,\quad 2i(j+1),\quad -4j(j+1)-2 .
\]
For \(j\ne0,-1\) the last has largest modulus and all have modulus at least two. Each new maximum \(M\) produces a value of modulus at least \(2M-M\). For \(j=0,-1\) retaining the zero negates a value of modulus two until discarding the zero gives modulus four. Thus no new value is zero.
\end{proof}

\begin{lemma}[Compositum]\label{g-comp}
For polynomials \(T_j\) of pairwise coprime degrees \(n_j\ge2\), take \(T_j(u_j)=F\) over \(k(F)\) with \(F\) transcendental. The joint field has degree \(D=\prod n_j\) over \(k(F)\). Its smooth projective curve \(B\) has a single point \(O_B\) over infinity, with pole orders \(D\) for \(F\) and \(D/n_j\) for \(u_j\). The affine fiber product is integral.
\end{lemma}
\begin{proof}
Each individual degree is \(n_j\) by the pole divisor of \(T_j\) on the line. The joint degree is a multiple of each and at most their product, hence is \(D\). The generic tensor product consequently maps isomorphically to the compositum. The affine tensor product over \(k[F]\) is free, by division in each variable, so it injects into that generic field. At any point above infinity the ramification index is divisible by every \(n_j\), by transitivity. The sum of these indices is \(D\). This gives uniqueness, total ramification and the stated pole orders.
\end{proof}

Write $\omega(d)$ for the number of distinct prime divisors of $d$.
\begin{theorem}[Sharp multiplicity]\label{g-sharp}
Distinct strict classes have pairwise coprime outer degrees dividing \(d\). For every \(d\ge1\), the maxima of \(N\) and of the number of primitive strict classes, over all pointed curves and functions of pole order \(d\), are both \(\omega(d)\).
\end{theorem}
\begin{proof}
Apply Proposition~\ref{c-prop:tree}, Lemma~\ref{g-left} to the signed polynomials, and Lemma~\ref{g-outer}. Each outer degree is divisible by a prime of \(d\) dividing none of the others. For \(d>1\) write \(d=\prod n_j\) with \(n_j\) the full powers of its distinct prime factors. In Lemma~\ref{g-comp} use \(T_j=P_{n_j-1,1}\). On \(B\) the corresponding pairs have unordered heights \(\{d/n_j,d-d/n_j\}\), distinct because the smaller height determines \(n_j\). All are primitive by Proposition~\ref{c-prop:tree}. For \(d=1\) take the line with a coordinate function.
\end{proof}

\begin{lemma}\label{c-lem:block}
Let $M/k(F)$ be a finite function field extension with a unique point above infinity. For intermediate fields $K_1,K_2$ of degrees $d_1,d_2$ over $k(F)$,
\[
 [K_1K_2:k(F)]=\lcm(d_1,d_2),\qquad
 [K_1\cap K_2:k(F)]=\gcd(d_1,d_2).
\]
There is at most one intermediate field of each degree. If $K_1=k(u)$ and $F=T(u)$ for a polynomial $T$, then $K_1\cap K_2=k(D(u))$ for a polynomial $D$ with $T=S\circ D$.
\end{lemma}
\begin{proof}
In the Galois closure the inertia group over infinity is cyclic and acts transitively on the sheets, since the residue field is algebraically closed and there is just one point over infinity. Number the sheets cyclically. The partition associated with a subfield of degree $d_i$ is invariant under a full cycle, hence is congruence modulo $d_i$. The common refinement and the equivalence relation generated by the two partitions correspond to the compositum and intersection. This proves the degree formulas and uniqueness. The intermediate curve under the rational curve is rational by L\"uroth's theorem. Choose its coordinate with a simple pole at its point at infinity. Both maps between rational curves have a unique point over infinity, so are polynomials in these coordinates.
\end{proof}

\begin{proposition}\label{c-prop:coprime}
Distinct classes have pairwise coprime outer degrees. In particular $N_B(A,f)\le\omega(d)$, where $\omega$ counts distinct prime factors.
\end{proposition}
\begin{proof}
Suppose $F=T(u)=T'(u')$ with signed polynomials of degrees $n\ge n'$ and $g=\gcd(n,n')>1$. Apply Lemma~\ref{c-lem:block} in $K$. The intersection gives a common left factor of degree $g$ with right factors of degrees $n/g,n'/g$. If $g<n'$, both right factors have degree two by Yan's decomposition theorem, which contradicts the definition of $g$. Otherwise $u'\in k[u]$. Both normalized pairs are strict polynomial solutions with largest entry $T(u)$ in $k[u]$. By polynomial uniqueness \cite[Theorem~1]{Yan} they are equivalent. Division by $A$ preserves the equivalence.
\end{proof}

\begin{corollary}\label{c-cor:geom}
For $n\mid d$, $n>1$, let $\epsilon_n=0$ unless there is a rational intermediate field of degree $n$ over $k(F)$. On its smooth model choose a coordinate $z$ with pole at the image of $J$. Set $\epsilon_n=1$ if $F$ in this coordinate equals a signed polynomial evaluated at $u=\alpha z+\beta$, with $\alpha\ne0$, satisfying the condition of Proposition~\ref{c-prop:tree}. Otherwise put $\epsilon_n=0$. Then
\[
 N_B(A,f)=\sum_{\substack{n\mid d\\n>1}}\epsilon_n .
\]
In particular, if $g_B>0$ and the map $F:B\to\PP^1$ has no proper intermediate cover, there is no class.
\end{corollary}
\begin{proof}
A generator as in Proposition~\ref{c-prop:tree} is a coordinate of the intermediate line, with the specified pole. The converse follows by substitution. Proposition~\ref{c-prop:coprime} prevents overcounting. In the absence of proper intermediate fields the only candidate is $K$ itself, which is not rational when $g_B>0$.
\end{proof}

The test has a version using only linear systems and polynomial identities (see also Section~\ref{d-sec:fields}). Fix a uniformizer $z_0$ at $J$, write $\lambda$ for the leading coefficient of $F$, and take the Laurent root $(F/\lambda)^{1/n}$ with leading term $z_0^{-d/n}$. Match its terms up to and including the constant term by a function $B_n$ in $H^0(B,\OO_B((d/n)J))$. Such a function is unique if it exists. For a signed $T$ with leading coefficient $\ell$ and $T/\ell=X^n+cX^{n-1}+\cdots$, test
\[
 F=T(\alpha B_n-c/n),\qquad \alpha^n=\lambda/\ell .
\]
Indeed $(T(X)/\ell)^{1/n}=X+c/n+O(X^{-1})$ at infinity, so every valid parameter appears. The same procedure works for any given polynomial, including the polynomials $Q$ of~\eqref{c-eq:listintro}.

\begin{corollary}\label{c-cor:semi}
Let $S_J=\{h(w):0\ne w\in R\}$. Fix $A$ and $H>0$, allowing $f$ to vary. A class occurs for some $f$ of height $H$ exactly when
\[
 n\mid (a+H),\qquad n\ge2,\qquad (a+H)/n-a\in S_J
\]
for some $n$. For each such $n$ the locus of these $f$ with a class of outer degree $n$ has dimension $\dim H^0(B,\OO_B(((a+H)/n-a)J))$.
\end{corollary}
\begin{proof}
For $a>0$ write $u=Aw$ in Proposition~\ref{c-prop:tree}. This also works if $a=0$. Conversely choose $w$ of the indicated order and take $f=Z_{n-1,1}(Aw)/A$, using $Z_{n-1,1}(0)=0$. For each permitted polynomial the map from the open set of $w$ of exact order to $f$ has finite fibres, as a polynomial equation in $K$ has only finitely many roots. There are finitely many polynomials at each $n$.
\end{proof}

\clearpage
\part{Ramification, genus and the Picard group}

Here and below $\CV(T)$ denotes the set of finite critical values of a polynomial $T$.
\section{Local geometry of a fiber product}\label{g-fiber}
\begin{proposition}[Two covers]\label{g-fiberprop}
For signed or unsigned polynomials \(P,Q\) of coprime degrees \(n,m>1\), let \(B\) be the smooth projective model of \(P(X)=Q(Y)\). Its unique point at infinity has indices \(m,n,nm\) over \(X,Y,F=P(X)\), respectively. For each finite pair \(P(a)=Q(b)\) put \(e=e_P(a), f=e_Q(b), l=\gcd(e,f)\). The point has \(l\) branches with respective indices \(f/l,e/l,ef/l\) on every branch. The singular points of the affine equation are exactly the pairs with \(e,f>1\), and
\begin{equation}\label{g-genus}
 2g(B)=(n-1)(m-1)-
 \sum_{\substack{P(a)=Q(b)\\e,f>1}}\big((e-1)(f-1)+l-1\big).
\end{equation}
\end{proposition}
\begin{proof}
Infinity and integrality follow from Lemma~\ref{g-comp}. The Jacobian test gives the singularity assertion. Taking roots of units in the completed local rings gives \(u^e=v^f\). Factor into the \(l\) equations \(u^{e/l}=\zeta v^{f/l}\), \(\zeta^l=1\). For each, use \(u=\gamma t^{f/l},v=t^{e/l}\) with \(\gamma^{e/l}=\zeta\). The exponents are coprime, so the parameter lies in the fraction field by Bézout and the finite normal ring \(k[[t]]\) gives the normalization. More explicitly the \(e/l\) powers of \(u\) with exponents below \(e/l\) have distinct valuations modulo \(e/l\), proving injectivity on this branch. The indices follow.

For the projection to \(X\), the finite contribution of the pair is \(f-l\). Starting with \(n(f-1)\) for each \(b\), use \(\sum_a e=n\) to subtract \(e(f-1)-(f-l)=(e-1)(f-1)+l-1\) per pair. Summing over \(b\) starts at \(n(m-1)\) by differentiation of \(Q\). Add \(m-1\) at infinity and apply Riemann--Hurwitz to the degree \(m\) projection. This gives \eqref{g-genus}, a special case of \cite[Corollary 1.6]{DZ}.
\end{proof}

\begin{corollary}\label{g-ineq}
For any subset of \(r\ge2\) strict classes the map \(C\to B\) of Lemma~\ref{g-comp} has degree \(b=d/D\), is totally ramified at \(O\), and satisfies
\begin{equation}\label{g-RH}
 2G-1\ \ge\ b(2g(B)-1).
\end{equation}
Already for two classes, \(g(B)\ge1\), so \(nm\mid d\) and \(d/(nm)\le2G-1\).
\end{corollary}
\begin{proof}
Use Theorem~\ref{g-sharp} and the field inclusion from the chosen parameters. The degree over \(k(F)\) is \(d\) by the unique pole. All points above \(O_B\) must be poles of \(F\), proving total ramification. Its contribution \(b-1\) gives \eqref{g-RH}. In genus zero the unique infinity gives a coordinate in which both parameters are polynomials. This contradicts polynomial unicity \cite{Yan}, since their outer degrees are different. There is also a direct proof below from Theorem~\ref{g-separate}.
\end{proof}

For \(r\ge3\) sort the degrees. The first \(j\) integers supply \(j\) distinct prime factors at most \(n_j\), hence \(n_j\ge\ell_j\). Applying the last corollary to the first two gives \(\prod_{j\ge3}\ell_j\le 2G-1\) and \(d\le(2G-1)^3\).

\section{Odd degrees and a dyadic invariant}\label{g-odd}
All tree coefficients, critical points and critical values here are algebraic over \(\QQ\). To test an equality, embed the field of the data into an algebraic closure of the completion \(K\) of the maximal unramified extension of \(\QQ_2\). Write \(\nu(2)=1\), with \(\nu(0)=+\infty\). The field \(K\) is complete discretely valued with algebraically closed residue field \(\kappa=\overline{\FF}_2\). Write \(K'=K(i)\), and let \(\tau\) be its nonidentity \(K\)-automorphism. We use bars for residue in \(\kappa\). A congruence modulo \(2^j\) means valuation at least \(j\), which is stronger than equality of residues for \(j=1\) in a ramified field. Write \(f_{[j]}(x)=[X^j]f(x+X)\). These coefficients are integral for integral polynomials at integral arguments. We use them also for rational functions with unit denominator on the residue disk, by formal expansion.

\begin{lemma}\label{g-loc}
The ring of integers of \(K'\) is \(\OO_K[i]\). If \(a\) belongs to this ring then \(\nu(a-\tau a)\ge1\), and there is \(a_0\in\OO_K\) with
\[
 \nu(a-a_0)\ge\nu(a-\tau a)-1/2 .
\]
In particular, if \(a\) lies at distance of valuation \(1/2\) from an element of \(K\), then \(\nu(a-\tau a)=1\). Every automorphism over \(K\) on the algebraic closure fixes residues.
\end{lemma}
\begin{proof}
The element \(i-1\) satisfies the Eisenstein equation \(X^2+2X+2=0\). In the basis \(1,i-1\) the valuations of the two nonzero summands differ modulo \(\ZZ\), giving the asserted integral basis. For \(a=u+iv\) take \(a_0=u+v\). Then \(a-\tau a=2iv\), and the distance assertion follows by the same two valuations. Completeness gives the unique extension of the valuation, and the residue field has no algebraic extension.
\end{proof}

\begin{lemma}[Residue disks in odd degree]\label{g-oddcrit}
Let \(T\) have odd degree \(n>1\). Its critical points are simple, integral, and occur two to each residue
\[
 t=z+z^{-1},\qquad z^n=1,\quad z\ne1,\qquad z\in\kappa ,
\]
where inverse roots give the same residue. In one disk the two points differ by valuation \(1\) and their values by valuation \(2\).
\end{lemma}
\begin{proof}
By Lemma~\ref{g-coef}, \(\red T=\red D_n\). In characteristic two this is \(sH(s)^2\) by parity. The substitution \(s=z+z^{-1}\) is unramified away from \(z=1\) on the multiplicative group, and \(z^n+z^{-n}=(z^n+1)^2/z^n\) has exact order two at each nonidentity \(n\)-th root. These account for all \((n-1)/2\) roots of \(H\), which are simple and nonzero. Thus \(\red T'=H^2\) and both \(\red T_{[2]}(t)=tH'(t)^2\) and \(\red T_{[3]}(t)=H'(t)^2\) are nonzero. The leading coefficient of \(T'\) is a unit. Factoring it over the algebraic closure and reducing gives two roots counted with multiplicity in each disk. Each is simple since \(T''=2T_{[2]}\) is nonzero there. If the difference is \(v\), Taylor expansion of \(T'\) at the first root, divided by \(v\), has constant \(2T_{[2]}\) of valuation one, linear coefficient \(3T_{[3]}\) a unit and higher integral terms. Hence \(\nu(v)=1\). Expansion of \(T\) begins with \(T_{[2]}v^2\), giving the second assertion.
\end{proof}

\begin{proposition}[Odd critical values]\label{g-oddval}
Let \(s_0\) be a critical point from Lemma~\ref{g-oddcrit} and let \(L,R_1\) denote the odd and even parents of degrees \(a,b\), respectively. Put \(y=z^b+z^{-b}\), with \(z\) as there. For \(c=\pm T(s_0)\) put
\[
 w=c/2,\qquad \alpha=(w-1)/2,\qquad W=(w^2-1)/4=\alpha^2+\alpha .
\]
Then \(s_0,w,\alpha,W\in\OO_{K'}\), \(w,W\) are units and
\begin{equation}\label{g-invariant}
 \red W=y^{-2},\qquad \nu(W-\tau W)\ge3,\qquad
 \nu(w-\tau w)\ge4 .
\end{equation}
In particular \(\red\alpha\notin\{0,1\}\). Every odd-degree tree polynomial has distinct critical values, avoiding \(0,\pm1,\pm2\). For coprime odd degrees the critical values are disjoint even up to sign.
\end{proposition}
\begin{proof}
Take \(c=T(s_0)\) first, evaluating all parent expressions at \(s_0\). Since \(a+b=n\) and \(\gcd(a,b)=1\), both parents reduce to \(y\ne0\), and \(\red L'=y/t\) by the Dickson derivative identity in characteristic two. The derivative \(R_1'\) is divisible by two as a polynomial. For the first tree use parity, and for the second use its integral coefficients after \(s=ix\) and reduction to an even polynomial modulo two in that variable, by Lemma~\ref{g-coef}. Differentiating the Markoff equation gives
\[
 w=\frac{LL'+R_1R_1'}{R_1 L'+L R_1'} ,
\]
a unit of residue one. Set \(A=L-wR_1\). Completion of the square and the differentiated equation give
\begin{equation}\label{g-oddid}
 A^2=(w^2-1)R_1^2-4w^2,\qquad
 A(L'-wR_1')=(w^2-1)R_1R_1'.
\end{equation}
Let \(j=\nu(w^2-1)>0\). The second identity gives \(\nu(A)\ge j+1\), since \(L'-wR_1'\) is a unit. If \(j\ne2\) the first would give \(2\nu(A)=\min(j,2)\), impossible, including \(j=+\infty\). Thus \(j=2,\ \nu(A)\ge3\). If \(\nu(w-1)<1\) then both \(w\pm1\) have the same valuation below one, again impossible. Hence \(\alpha\) is integral. In particular
\begin{equation}\label{g-Widentity}
 W(R_1^2-4)=1+A^2/4\equiv1\pmod{16},
\end{equation}
giving \(\red W=y^{-2}\).

For fixed \(n,b\), raising \(z\) to \(b\) permutes the \(n\)-th roots, and \(y\) determines \(z^b\) up to inversion as a root of \(X^2-yX+1\). Thus \(\red W\) distinguishes the disks. It also determines the nontrivial order of \(z\), which divides \(n\). This gives disjointness for coprime odd degrees. Lemma~\ref{g-oddcrit} separates values within a disk. The valuation of \(c\) is one and \(W\ne0\), giving the stated exclusions.

An automorphism over \(K'\) preserves the disk and \(\red\alpha\). The other point of the disk has a different \(\red\alpha\), because the values differ by valuation two and \(\alpha=(c-2)/4\). Thus \(s_0\) and the displayed quantities lie in \(K'\) by separability. To compare \(R_1^2\) with its conjugate, in the first tree write \(R_1=i^q f(s_0)\) with \(f\) even integral (here \(q\) is the parent's second index). In the second write \(R_1=i^b f(s_0/i)\) with \(f\in\ZZ[x]\) even modulo two. In both cases the argument changes by valuation at least one by Lemma~\ref{g-loc}, and the derivative of \(f\) is divisible by two. The value of \(f\) therefore changes by valuation at least two and its square by at least three. The squared phase is fixed. Now \eqref{g-Widentity} gives the bound for \(W-\tau W\). Since \(w=1+2\alpha\), \(w+\tau w=2(1+\alpha+\tau\alpha)\) has valuation one. Factoring \(4(W-\tau W)\) yields the bound for \(w-\tau w\). Replacing \(c\) by \(-c\) preserves the claims.
\end{proof}

\section{Even degree and the first tree}\label{g-evenZ}
We will exclude an odd critical value, with either sign, from \emph{every} even degree. In this and the next section suppose a tree polynomial \(T\) of degree \(m=2k_0\) has a critical value \(2w\) with the properties in Proposition~\ref{g-oddval}. Here \(k_0\) is an integer and \(k\) still denotes the field of constants. The case \(m=2\) follows from the critical values \(0,-1\), so take \(m>2\). The parent degrees \(a,b\) are odd, coprime, distinct, and sum to \(m\). The critical point is integral since the leading coefficient of \(T\) is a unit. Write it as \(x\) in the first tree and \(ix\) in the second. In either case \(t=\red x\) satisfies \(\red D_m(t)=0\). Write \(t=z+z^{-1}\), so \(z^m=1\), including \(z=1\) if \(t=0\).

For an odd-degree parent in either variable use the operator
\[
 \dif f=(xf'-f)/2,\qquad H_j=(xD'_j-D_j)/2
            =\tfrac{j-1}{2}D_j+jS_{j-1}\quad (j\text{ odd}).
\]
In the first tree write \(L(x),R_1(x)\) for the parents. In the second write \(L(ix)=i l(x)\), \(R_1(ix)=i r(x)\), with \(l,r\in\ZZ[x]\). Each such parent has only odd powers modulo two after stripping its phase. Hence \(\dif\) on these polynomials is integral.
\begin{lemma}[Parent calculations]\label{g-parent}
For the first tree the reductions of \(\dif L,\dif R_1\) are \(\red H_a,\red H_b\). For the second tree, with parent second indices \(q_L,q_R\), one has
\[
 \red{\dif l}=\red H_a+q_L\red D_a/x,\qquad
 \red{\dif r}=\red H_b+q_R\red D_b/x.
\]
For \(t\ne0\) put \(y=\red D_a(t)=\red D_b(t)\ne0\). The residues at \(x\) of \(\dif L-w\dif R_1\) and \(\dif l-w\dif r\) are respectively
\[
 k_0y,\qquad e=y(k_0+1/t).
\]
For \(E=\dif l-w\dif r\), one has \(\red E'(t)=(e+y/t)/t\).
\end{lemma}
\begin{proof}
On odd powers \(\dif\) multiplies the coefficient by the integer \((j-1)/2\) in degree \(j\). This gives the \(H\) terms via Lemma~\ref{g-coef}. On even powers in the second tree use \eqref{g-mod4} after substituting \(ix\) and dividing by \(i\). After division by two their reductions give exactly the displayed corrections. The determinant condition and \(m\) even imply \(q_L+q_R\) odd. At \(t\ne0\), \(z^a\ne1\) by \((a,m)=1\), and the formulas in \(z\) give \(\red S_{a-1}(t)+\red S_{b-1}(t)=y\). Thus the two \(H\) terms sum to \(k_0y\). The correction terms have only even powers and the \(H\) terms only odd powers, proving the derivative formula.
\end{proof}

\begin{proposition}\label{g-excludeZ}
An even-degree \(Z\) has no critical value \(2w\) as above.
\end{proposition}
\begin{proof}
At the critical point set \(X=(L-wR_1)/2\) and \(E=\dif L-w\dif R_1\). Using \eqref{g-oddid}, now with both parents odd, gives
\[
 X^2=W R_1^2-w^2,\qquad XE=w^2+2W R_1\dif R_1 .
\]
Indeed multiply the differentiated identity by \(x\) and use \(xf'=f+2\dif f\). Thus \(X\) is integral and \(X,E\) are units. At \(t=0\), both \(\dif\) terms vanish in residue, so \(t\ne0\). Lemma~\ref{g-parent} forces \(k_0\) odd.

Write \(Y=x^2,\ T(x)=i^q H(Y)\), \(H\in\ZZ[Y]\), with \(\red H=\red D_{k_0}\) by Lemma~\ref{g-coef}. Then \(Y\) is a multiple root of \(H-2wi^{-q}\). The nonzero residue \(t^2\) is a root of multiplicity exactly two of \(\red D_{k_0}\) by the argument in Lemma~\ref{g-oddcrit}. Any different conjugate of \(Y\) over \(K'\) would be another multiple root in the same disk, which is impossible. Hence \(Y\in K'\).

Now \(L/R_1=i^{q_L-q_R}A(Y)/B(Y)\), where \(A,B\in\ZZ[Y]\) take unit values and \(R_1=i^{q_R}xB(Y)\). The phase exponent is odd. Yet \(L/R_1\equiv w\equiv1\bmod 2\). If \(Y\) agreed with an element of \(K\) modulo two, a unit in \(K\) would agree with \(\pm i\) modulo two, impossible since \(\nu(i-1)=1/2\) and \(K\) is unramified. Lemma~\ref{g-loc} gives \(\nu(Y-\tau Y)=1\). Consequently \(R_1^2=\pm YB(Y)^2\) differs from its conjugate by valuation exactly one, since the squared factor changes by valuation at least two. But
\[
 W=(X/R_1)^2+w^2/R_1^2.
\]
Here \(X/R_1=(L/R_1-w)/2\) is integral in \(K'\). Its square and \(w^2\) change by valuation at least two, so the right side changes by valuation exactly one. This contradicts \eqref{g-invariant}.
\end{proof}

\section{Even degree and the second tree}\label{g-evenP}
Keep the hypotheses of Section~\ref{g-evenZ}, now with
\(\TT(X)=T(iX)\in\ZZ[X]\). In particular \(\TT(x)=2w,\ \TT'(x)=0\). Use the integer polynomials \(l,r\) from Lemma~\ref{g-parent}, and define polynomials in \(X\) with \(w,W\) held constant by
\[
 A=l-wr,\qquad h_0=A/2,\qquad E=\dif l-w\dif r,\qquad
 N_0=2W r\dif r-w^2 .
\]
In this section \(h_0\) is a polynomial, unrelated to the pole height. The Markoff identity gives
\begin{equation}\label{g-Aidentity}
 A^2-4Wr^2-4w^2=(\TT-2w)(lr+\TT+2w).
\end{equation}
Indeed \(l^2+r^2=\TT^2+\TT lr\). Evaluation and differentiation at \(x\) give
\begin{equation}\label{g-heq}
 h_0^2=w^2+Wr^2,\qquad h_0h_0'=Wrr',\qquad h_0E=N_0 .
\end{equation}
For the last identity use \(E=Xh_0'-h_0\). Thus \(h_0(x)\) is integral and \(h_0(x),E(x)\) are units. Integrality of the value does not assert integrality of all coefficients of \(h_0\).

\begin{lemma}[The zero disk]\label{g-zero}
The residue \(t=0\) is impossible.
\end{lemma}
\begin{proof}
In characteristic two we have the Laurent identity
\begin{equation}\label{g-fact}
 \red A(z+z^{-1})=(z^m+1)(z^{-a}+z^{-b}).
\end{equation}
At \(z=1\) the parameter \(z+z^{-1}\) has order two. Thus at zero the order of \(\red A\) is
\[
 N_1=\big(2^{v_2(m)}+2^{v_2(|a-b|)}\big)/2 .
\]
One of \(a+b,a-b\) is exactly divisible by two and the other by at least four. Hence \(N_1\ge3\) is odd. The coefficients of \(h_0=(l-r)/2-\alpha r\) below \(N_1\) are integral because \(l-r\) is an integer polynomial. Its coefficient at \(N_1\) has valuation \(-1\) and none has smaller valuation. Its linear coefficient is a unit, since \(r'(0)\) is odd and \(\red\alpha\notin\{0,1\}\). By \eqref{g-heq}, \(h_0'(x)\) has positive valuation because \(r(x)\) does. Thus \(x\ne0\). In \(h_0'(x)\) only the term from degree \(N_1\) can balance the unit constant term. More precisely all terms of intermediate positive degree have positive valuation, and those beyond degree \(N_1-1\) have strictly larger valuation than the degree \(N_1-1\) term. This proves \(\nu(x)=1/(N_1-1)\).

Multiplying the derivative expansion by \(x\) and using oddness of \(N_1\) now gives
\(\nu(h_0(x)-h_0(0))>\nu(x)\), since the two leading terms have the same residues after division by \(x\) as in the derivative. Therefore \(h_0(0)\) is a unit. As \(l(0),r(0)\) are even, \(h_0(0)\in1+2\OO_{K'}\), just as \(w\). Both \(h_0(x)\pm w\) have valuation greater than \(\nu(x)\), while \(\nu(r(x))=\nu(x)\) by its unit linear coefficient. This contradicts the first equality of \eqref{g-heq}.
\end{proof}

For the rest of this section \(t\ne0\). Set \(M=2^{v_2(m)}\). Choose the root of unity \(\zeta\in K\) lifting \(z\) with its odd order, and put \(t_0=\zeta+\zeta^{-1}\). Thus \(\zeta^m=1\). Use \(e,y\) as in Lemma~\ref{g-parent} and put \(\beta=y/t^M\). By \eqref{g-heq},
\begin{equation}\label{g-eres}
 e\ne0,\qquad \red{h_0(x)}=1/e,\qquad
 1/e^2=1+\red W y^2,\qquad e\ne1.
\end{equation}

\begin{lemma}[Distance from the lift]\label{g-distance}
The order of \(\red A\) at \(t\) is \(M\) with first coefficient \(\beta\), and \(\nu(x-t_0)=1/M\).
\end{lemma}
\begin{proof}
In \eqref{g-fact} vary \(z\) multiplicatively by \(1+u\). The change of \(z+z^{-1}\) has first coefficient \(t\), the first factor has initial term \(u^M\), and the second takes value \(y\). This proves the first assertion. We need the precise constant term
\begin{equation}\label{g-constant}
 \red{(l-r)(t_0)/2}=e.
\end{equation}
To see it, set \(B=D_a-D_b\). Then \(B(t_0)=0\), \(B'(t_0)\in2\OO_K\), and \(\red B_{[2]}(t)=k_0 y/t^2\) by the first assertion. In \(B(it_0)/(2i)\) the linear Taylor term has positive valuation, and so do all terms of order at least three. Since \((i-1)^2=-2i\), the quadratic term reduces to \(k_0 y\). By \eqref{g-mod4} the two seed corrections to \((l-r)(t_0)/2\) together give \(y/t\), proving \eqref{g-constant}.

Write \(\delta=x-t_0\). In the Taylor expansion of \(A\) at \(t_0\), all coefficients of orders \(<M\) are divisible by two, since \(l-r\) has coefficients in \(\ZZ\), \(t_0\in K\), and \(w=1+2\alpha\). Thus integrality of \(A(x)/2\) forces \(\nu(\delta)\ge1/M\). If strict, \eqref{g-constant} gives \(1/e=e+\red\alpha y\). Squaring and comparing with \eqref{g-eres}, using \(\red W=\red\alpha^2+\red\alpha\), gives \(e^2+1=\red\alpha y^2\), and hence \((1+e^2)(y-e)=0\). This forces \(y=e\). When \(k_0\) is odd, \(e=y(1+1/t)\ne y\). When \(k_0\) is even, \(y=e\) requires \(t=1\), so \(z\) has order three and \(y=1\) by \((a,m)=1\), contradicting \(e\ne1\).
\end{proof}

\begin{lemma}\label{g-Mbig}
One cannot have \(M\ge4\).
\end{lemma}
\begin{proof}
The polynomial \(Q=(w^2+Wr^2)E^2-N_0^2\) vanishes at \(x\) by \eqref{g-heq}. Its reduction is
\[
 \big((1+\sqrt{\red W}\,\red r)\red E+1\big)^2 .
\]
At \(t\) the derivative of the expression inside the square is
\[
 \frac{e+y/(te)}{t}=\frac{e+1}{t}\ne0 .
\]
Indeed \(\red r'=y/t\) there, \(1+\sqrt{\red W}\,y=1/e\), and Lemma~\ref{g-parent} gives \(\red E'(t)\) and \(e=y/t\) since \(k_0\) is even. Hence \(\red Q\) has order two. By \eqref{g-invariant} and Lemma~\ref{g-loc}, both \(w,W\) agree with elements of \(K\) modulo two. The constant and linear Taylor coefficients at \(t_0\) therefore have valuation at least one. At \(x\) the second-order term has valuation \(2/M<1\), strictly smaller than every other term by Lemma~\ref{g-distance}. This is impossible.
\end{proof}

\subsection{Degree twice an odd integer}
We are left with \(M=2\). Thus \(\beta=y/t^2,\ e=y(1+1/t)\ne y\), and \(\nu(x-t_0)=1/2\). On the residue disk set
\[
 \Phi=N_0/E,\qquad J=EA-2N_0,\qquad
 B_1=(e^{-1}+e+y/e^2)/t\in\kappa .
\]
The rational function \(\Phi\) is integral with unit value throughout the disk, and \(J\) is an integral polynomial. We next keep track of first and second Taylor coefficients separately.

\begin{lemma}[Taylor data]\label{g-data}
One has \(J(x)=0,\ \red{J_{[2]}(x)}=e\beta\), and
\begin{equation}\label{g-Jp}
 J'(x)=2E(x)\big(h_0'(x)-\Phi'(x)\big),\qquad
 \red{h_0'(x)-\Phi'(x)}=B_1.
\end{equation}
Define the rational function
\begin{equation}\label{g-Psi}
 \Psi=\frac{(Wrr'/\Phi)^2+\Phi A_{[2]}-W((r')^2+2rr_{[2]})}
                 {lr+4w}.
\end{equation}
Its denominator and the denominators inside the numerator are units on the disk. Then
\begin{align}
 \TT_{[2]}(x)&=4\Psi(x),&
 \red\Psi(t)&=\frac{e^2+1+y/e}{t^2y^2}=\frac{B_1e}{ty^2},\label{g-T2}\\
 \nu(\TT_{[3]}(x))&\ge2,&
 \red{\TT_{[4]}(x)}&=t^{-4}.\label{g-T34}
\end{align}
Moreover \(\red\Psi'(t)\ne0\).
\end{lemma}
\begin{proof}
Since \(J=2E(h_0-\Phi)\), the value and derivative identities follow from \eqref{g-heq}. The second coefficient follows from the order of \(\red A\) in Lemma~\ref{g-distance}. By Lemma~\ref{g-parent} and \eqref{g-eres},
\[
 \red{\Phi'}(t)=\frac{y}{te^2},\qquad
 \red{h_0'(x)}=\red W y^2 e/t=(e^{-1}+e)/t ,
\]
giving \eqref{g-Jp}. In \eqref{g-Aidentity} take the second coefficient at \(x\). The right side is \(\TT_{[2]}(x)(lr+4w)(x)\). On the left, \(A'^2+2AA_{[2]}=4(h_0'^2+h_0A_{[2]})\) at \(x\). Use \(h_0(x)=\Phi(x)\) and \(h_0'(x)=(Wrr'/\Phi)(x)\). This gives \eqref{g-Psi} and \eqref{g-T2}, the latter by substituting \(\red W y^2=e^{-2}+1,\ \red{A_{[2]}}(t)=y/t^2\). In order three, \(2AA_{[3]}+2A'A_{[2]}\) is divisible by four at \(x\), since \(A(x),A'(x)\) are both divisible by two. The other term on the left is divisible by four, as is the term involving \(\TT_{[2]}\) on the right. This gives the first bound in \eqref{g-T34}. For the second use \(\red\TT=\red D_m\) and \(z\mapsto z(1+u)\) as in Lemma~\ref{g-distance}. Now \(z^m+z^{-m}\) starts with \(u^4\) in the expansion, so its fourth coefficient in the original variable is \(t^{-4}\).

Finally the reduced denominator in \eqref{g-Psi} has derivative zero at \(t\), since \(\red l(t)=\red r(t)=y\) and both derivatives are \(y/t\). In the numerator only \(\red\Phi\,\red A_{[2]}\) contributes to the derivative. In characteristic two \((\red A_{[2]})'=\red A_{[3]}\) and \(\red A_{[3]}(t)=\beta/t\), since \(\red A\) has only odd powers and \(\binom{j}{2}\equiv\binom{j}{3}\bmod2\) for odd \(j\). Thus the numerator derivative is
\[
 \beta\left(\frac{y}{te^2}+\frac{1}{et}\right)\ne0 ,
\]
as \(e\ne y\).
\end{proof}

\begin{lemma}[The case \(B_1\ne0\)]\label{g-Bnon}
The hypotheses of this section lead to a contradiction when \(B_1\ne0\).
\end{lemma}
\begin{proof}
By Lemma~\ref{g-loc} and \eqref{g-invariant} choose \(w_0,W_0\in\OO_K\) approximating \(w,W\) to valuations at least \(7/2,5/2\). In \(J=EA-2N_0\) replace \(w,W\) by these constants to obtain \(J_0\in\OO_K[X]\). Every occurrence of \(W\) in \(J\) carries a factor four. Thus the coefficient errors have valuation at least \(7/2\). By Lemma~\ref{g-data},
\[
 \nu(J_0(x))\ge7/2,\qquad \nu(J_0'(x))=1.
\]
Hensel's lemma in a finite extension of \(K\) containing \(x\) gives a zero \(x_*\) of \(J_0\) with \(\nu(x_*-x)\ge5/2\). Now \(\nu(x_*-t_0)=1/2\), so \(x_*\notin K\). Choose an automorphism \(\sigma\) over \(K\) moving \(x_*\). The two zeros have the same residue. For \(v_*=\sigma x_*-x_*\), expansion of \(J_0\) at \(x_*\), divided by \(v_*\), has constant term of valuation one and linear coefficient a unit. Hence
\[
 \nu(v_*)=1,\qquad \red{v_*/2}
   =\red{J_0'(x_*)/2}/\red{(J_0)_{[2]}(x_*)}
   =B_1/\beta.
\]
The sign disappears in characteristic two. The same conclusions hold for \(v=\sigma x-x\), by the accuracy of the approximations.

On one hand \(\TT(\sigma x)-\TT(x)=2(\sigma w-w)\) has valuation at least five, since \(\sigma\) acts on \(K'\) as the identity or \(\tau\). On the other hand divide the Taylor expansion by \(16\) and reduce. The linear term vanishes, the cubic term has valuation at least five before division, and all orders above four disappear. By \eqref{g-T2}--\eqref{g-T34} the residue is
\[
 (B_1/\beta)^2\left(\frac{B_1 e}{ty^2}
                         +\frac{(B_1/\beta)^2}{t^4}\right).
\]
For this to vanish we need \(B_1=e/t\), since \(\beta=y/t^2\) and \(B_1\ne0\). The definition of \(B_1\) would then give \(e=y\), a contradiction.
\end{proof}

\begin{lemma}[The case \(B_1=0\)]\label{g-Bzero}
The hypotheses of this section also lead to a contradiction when \(B_1=0\).
\end{lemma}
\begin{proof}
The rational function \(Wrr'/\Phi-\Phi'\) is integral on the disk and has value \(h_0'(x)-\Phi'(x)\) at \(x\). Its residue is zero. At \(t_0\) it lies in \(K'\), so there it has valuation at least \(1/2\). Since \(\nu(x-t_0)=1/2\), the same lower bound holds at \(x\). Consequently \(\nu(J'(x))\ge3/2\) by \eqref{g-Jp}.

If \(x\in K'\), then \(\nu(\tau x-x)=1\) by Lemma~\ref{g-loc}. The coefficients of \(J\) differ from their conjugates by valuation at least four by \eqref{g-invariant}. As \(J(x)=0\), we would have \(\nu(J(\tau x))\ge4\). But the quadratic Taylor term has valuation two and every other nonzero term has larger valuation by Lemma~\ref{g-data}. Thus \(x\notin K'\). Take an automorphism \(\sigma\) over \(K'\) moving \(x\). Both \(x\) and \(\sigma x\) are roots of \(J\) in the same disk. If \(u=\nu(\sigma x-x)>0\), division of the Taylor expansion by \(\sigma x-x\) gives \(u\ge3/2\), since the coefficient of its linear term is a unit.

By \eqref{g-T2}, \(\red\Psi(t)=0\). At \(t_0\) all data in \(\Psi\) agree with elements of \(K\) modulo two, by the approximations of \(w,W\) and the unit denominators. Hence \(\nu(\Psi(t_0))\ge1\). Lemma~\ref{g-data} gives a unit linear term, so \(\nu(\Psi(x))=1/2\) and \(\nu(\TT_{[2]}(x))=5/2\). In the Taylor expansion of \(\TT(\sigma x)-\TT(x)\) the quadratic term has valuation \(5/2+2u\), strictly below both \(2+3u\) and \(4u\) since \(u\ge3/2\). It cannot cancel. Yet \(\sigma\) fixes \(\TT(x)=2w\).
\end{proof}

\begin{theorem}[Separation of finite critical values]\label{g-separate}
For either tree, an odd-degree polynomial and an even-degree polynomial have disjoint finite critical values up to sign, without any coprimality requirement. For two odd degrees the same holds when the degrees are coprime. In particular every signed coprime pair has smooth affine fiber product and genus \((n-1)(m-1)/2\) on its smooth projective model.
\end{theorem}
\begin{proof}
Proposition~\ref{g-oddval} handles two odd degrees and gives the hypotheses on \(w\) in all other cases. Quadratics are excluded there. Proposition~\ref{g-excludeZ} excludes the first even tree. Lemmas~\ref{g-zero}, \ref{g-distance}, \ref{g-Mbig}, \ref{g-data}, \ref{g-Bnon} and~\ref{g-Bzero} exhaust the second. Apply Proposition~\ref{g-fiberprop}.
\end{proof}

\section{Genus and the exact spectrum}\label{g-gen}
\begin{theorem}[Genus for any number of classes]\label{g-multi}
Take \(r\ge2\) signed tree polynomials of pairwise coprime degrees \(n_j\ge2\). The affine fiber product is smooth and integral. Its projective normalization \(B\) has genus \(g(\mathbf n)\) in \eqref{g-Lformula}. In any realization by strict pairs on \(C\),
\begin{equation}\label{g-stronggen}
 D\mid d,\qquad 2G-1\ge(d/D)L(\mathbf n).
\end{equation}
\end{theorem}
\begin{proof}
Use Lemma~\ref{g-comp}. At a finite point at most one factor ramifies by Theorem~\ref{g-separate}. The remaining coordinates can be eliminated in the completed local ring by the implicit function theorem, using the common value and all coordinate equations. The result is a power series ring in one parameter. For the degree \(D\) map to the common value line, each finite ramification contribution \(e-1\) from factor \(j\) occurs \(D/n_j\) times, with no change in index. The sum for this factor is \((D/n_j)(n_j-1)\). Adding \(D-1\) at the unique infinity gives
\[
 2g(B)-2=-2D+D-1+\sum_j (D/n_j)(n_j-1)=L(\mathbf n)-1 .
\]
Apply Corollary~\ref{g-ineq}.
\end{proof}

\begin{theorem}[Minimum genus]\label{g-min}
The least genus of a pointed curve supporting \(r\) or more strict classes equals
\begin{equation}\label{g-minform}
 G_r=\frac{1}{2}\left(1+(r-1)D_r-\sum_{j=1}^r D_r/\ell_j\right),
 \qquad D_r=\prod_{j=1}^r\ell_j,\quad r\ge2 .
\end{equation}
Equality forces \(d=D_r\), the ordered degrees \(\ell_1,\ldots,\ell_r\), and an isomorphism \(C\simeq B\) of pointed curves. These minima are attainable with all classes primitive.
\end{theorem}
\begin{proof}
Use Theorems~\ref{g-sharp} and~\ref{g-multi}. The ordered degrees satisfy \(n_j\ge\ell_j\). Moreover \(L\) increases strictly in each variable, since holding the other entries fixed gives slope
\((D/n_j)(r-1-\sum_{a\ne j}1/n_a)>0\).
The smallest \(L\) is at the first \(r\) primes and is positive, beginning at \(L(2,3)=1\). Thus \eqref{g-stronggen} implies the lower bound and equality conditions, using that a degree-one morphism of smooth projective curves is an isomorphism. Apply the construction of Theorem~\ref{g-sharp} at \(D_r\) for attainment.
\end{proof}

\subsection{A shorter proof of the minimum alone}\label{g-short}
The numerical equality in \eqref{g-minform} admits a proof independent of Sections~\ref{g-evenZ} and~\ref{g-evenP}. With only odd degrees, or with a single even degree two, Proposition~\ref{g-oddval} gives all required separation, so the proofs of Theorems~\ref{g-multi} and~\ref{g-min} apply unchanged. This includes the minimizing construction. For \(r=2\) the lower bound follows from Corollary~\ref{g-ineq}, using \cite{Yan}.

For \(r\ge3\) suppose the sole even degree is \(e_0\ge4\). Retain the \(r-1\) odd degrees and take their compositum. Its genus is known by the odd case. The degree from \(C\) to that curve is divisible by \(e_0\). Applying \eqref{g-RH} and monotonicity to these odd degrees yields
\begin{equation}\label{g-oddshort}
 2G-1\ge e_0\frac{D_r}{2}\left(r-2-\sum_{j=2}^r1/\ell_j\right).
\end{equation}
For \(r\ge4\) the right side with \(e_0=4\) exceeds \(2G_r-1\) by \(D_r(r-5/2-\sum_{j=2}^r1/\ell_j)>0\). The parenthesis is positive at four and increases. For \(r=3\) the lower bound is \(7e_0\ge28\). Since \(2G-1\) is odd it is at least \(29\), exactly what is required. This proof uses no bounded search.

\begin{theorem}[Fixed-genus criterion]\label{g-spectrum}
Define \(M(G)=\sup_{g(C)=G}N_{C,O}(F)\) with \(O,F\) variable as above. For \(r\ge2\),
\begin{equation}\label{g-criterion}
 M(G)\ge r\quad\Longleftrightarrow\quad
 \begin{cases}
 G\ge 2G_r,\quad\text{or}\\
 G=g(p_1,\ldots,p_r)\text{ for distinct primes }p_1,\ldots,p_r .
 \end{cases}
\end{equation}
The supremum is a finite maximum and is unchanged on requiring primitive classes.
\end{theorem}
\begin{proof}
First assume \(G<2G_r\) and choose \(r\) classes. By \eqref{g-stronggen}, if \(d/D\ge2\) then \(2G-1\ge2(2G_r-1)\), which forces \(G\ge2G_r\). Thus \(C\simeq B\). Suppose \(n_j=c p\) with \(p\) prime and \(c\ge2\). Replacing this entry by \(p\) gives a coprime tuple \(\mathbf n'\) with
\[
 L(\mathbf n)=cL(\mathbf n')+(c-1)D/n_j
            \ge 2(2G_r-1)+1,
\]
again impossible. All entries are prime. Conversely every such prime tuple works by Theorem~\ref{g-sharp} and Theorem~\ref{g-multi}.

Now fix a minimizing pointed curve \(B,O_B\) of genus \(G_r\). For any \(G\ge2G_r\), put \(s=G-2G_r+1\ge1\). Choose a reduced divisor \(E\) of \(2s\) points containing \(O_B\). The line bundle \(\OO_B(E)\) has a square root \(\mathcal L\), since after subtracting \(2sO_B\) one uses surjectivity of multiplication by two on \(\Jac(B)\) over \(k\). With the section of \(\mathcal L^2\) cutting out \(E\), the algebra \(\OO_B\oplus\mathcal L^{-1}\) defines a double cover locally given by \(v^2=f_E\). Simple branch points give smoothness and imply connectedness, since a square has even orders. Riemann--Hurwitz gives genus \(2G_r-1+s=G\). The only point over \(O_B\) is ramified. Pullback multiplies all pole orders by two, preserves inequivalence and preserves the unit ideal. This realizes at least \(r\) primitive classes.

Finally \(G_r\to\infty\) by \eqref{g-minform}, and at least one primitive class exists in every genus by taking \(F=P_{1,1}(u)\) for any nonconstant \(u\in R\), available by Riemann--Roch. Pointed curves exist in every genus, for instance by double covers of the line. This proves both maximum assertions.
\end{proof}

\begin{corollary}[Small genera]\label{g-small}
The first values of \(M(G)\) are as follows.
\[
\begin{array}{c|l}
 M(G)&G\\ \hline
 1&0\\
 2&1\text{--}14,\quad16\text{--}21,\quad23\text{--}29\\
 3&15,\quad22,\quad30\text{--}191\\
 4&192
\end{array}
\]
\end{corollary}
\begin{proof}
One has \(G_2=1,G_3=15,G_4=192,G_5=3157\). Below \(30\), three primes must begin with \(2,3\), since \(g(2,5,7)=41\). Then \(g(2,3,p)=(7p-5)/2\), permitting only \(p=5,7\). Apply Theorem~\ref{g-spectrum}. In general the prime test is finite by strict monotonicity, bounding each entry using the least possible remaining entries.
\end{proof}

\begin{example}[Height six]\label{g-six}
By Theorem~\ref{g-sharp} the first possible height with two classes is six. Then the degrees are \(2,3\) and \(C\simeq B\). After changing the global sign of \(F\) if needed, completing the square and rescaling, all curves are
\[
 Y^2=T(X)-c,\quad c\in\{0,\pm1\},\qquad
 T=i(X^3-X)\quad\text{or}\quad (X+i)(X^2+iX-2).
\]
The cubic discriminants are \(4+27c^2\) and \(28-32ic-27c^2\). After making the cubics monic and depressing them, the linear coefficients are \(-1,-5/3\), respectively. The discriminants are unchanged since the leading coefficients are fourth roots of unity. Thus \(j=-6912a^3/\operatorname{disc}\) for the depressed linear coefficient \(a\) gives exactly
\[
 1728,\quad 6912/31,\quad 8000/7,\quad
 32000/(1+32i),\quad 32000/(1-32i).
\]
Conversely each model has the two projections and hence the two classes. Over \(k\), equality of \(j\) gives an isomorphism of elliptic curves, and translation can match any chosen point to infinity. This classifies pointed curves admitting \emph{some} such function, without asserting that every function of height six works.
\end{example}

\subsection{An independent check of the genus spectrum}\label{g-independent}
Even the full criterion \eqref{g-criterion} can avoid Lemmas~\ref{g-distance}--\ref{g-Bzero}. For an even degree \(e_0\) which is a power of two, the equation \(z^{e_0}=1\) in \(\kappa\) forces \(z=1\). Thus Proposition~\ref{g-excludeZ} and Lemma~\ref{g-zero} already suffice, along with the quadratic case. With only odd degrees, or with one power of two and the remaining degrees odd, the proofs of Theorems~\ref{g-multi}--\ref{g-spectrum} therefore go through without the nonzero-disk arguments.

For \(r\ge3\) it remains to exclude an even degree \(e_0\ge6\) which is not a power of two when \(G<2G_r\). If \(r\ge4\), put \(S=\sum_{j=2}^r1/\ell_j\). The right side of \eqref{g-oddshort} is at least \(3D_r(r-2-S)\), exceeding \(2(2G_r-1)\) by \(D_r(r-3-S)>0\) or more. This forces \(G\ge2G_r\). For \(r=3\) and \(e_0\ge10\) the bound is at least \(70>58\). For \(e_0=6\) the two odd degrees are at least \(5,7\) by coprimality, giving \(2G-1\ge6(35-5-7)=138\). For \(r=2\) the only genus below \(2G_2\) requiring a construction is one, settled by Example~\ref{g-six}. This proves the claim. In particular both the minimum and the fixed-genus answer admit proofs independent of the most delicate part of the separation theorem.

\subsection{Simultaneously prescribing genus and pole order}\label{g-joint}
We record a stronger variant for which the full separation statement is useful. Its converse requires connected covers with a specified ramification profile.

\begin{lemma}[One totally ramified fiber]\label{g-monodromy}
Let \(B\) be a smooth projective connected curve of genus \(\gamma\) with \(P\in B(k)\), and \(b\ge2\). A connected degree \(b\) cover of \(B\) of genus \(G\) totally ramified at \(P\) exists if and only if
\[
 s=2G-1-b(2\gamma-1)\ge0,\qquad G\ge0 .
\]
It can be taken simply branched over exactly \(s\) further points, with a single index-two point over each.
\end{lemma}
\begin{proof}
Riemann--Hurwitz gives necessity. For sufficiency choose \(s\) distinct points away from \(P\). On a complex base, the punctured surface group has \(\gamma\) pairs of handle generators and \(s+1\) peripheral loops, with the product of the handle commutators and then the peripheral loops equal to one. By Riemann's existence theorem \cite[Theorem 2.1.1 and Corollary 2.1.2]{Harbater}, it suffices to specify a transitive permutation action with those cycle types. Assign \(c=(1\ 2\ \cdots\ b)\) at \(P\), ensuring transitivity.

If \(\gamma=0\), then \(s=b-1+2G\). Write \(c^{-1}\) as a product of \(b-1\) transpositions and append \(G\) identical pairs of transpositions. If \(\gamma\ge1\), assign the same transposition \((b-1\ \ b)\) at every other puncture. The peripheral product \(u\) is \(c\) for \(b\) odd and \(c(b-1\ \ b)\) for \(b\) even, since \(s\equiv b-1\bmod2\). It is an odd-length cycle with possible fixed letters, including the identity for \(b=2\). Choose a permutation \(v\) reversing this cycle, so \(vuv^{-1}=u^{-1}\), and \(a\) with \(2a\equiv-1\) modulo its odd order. Then \([u^a,v]=u^{2a}=u^{-1}\). Use this first handle pair and take all others trivial.

For general \(k\), define the curve and the selected points over the algebraic closure in \(k\) of a finitely generated extension of \(\QQ\), which embeds into \(\mathbb C\). For the complement of the points, invariance of the geometric fundamental group in characteristic zero \cite[Theorem 1.1]{Landesman} gives equivalence on finite étale covers after either algebraically closed field extension. Descend the complex cover of this open curve and extend scalars to \(k\). Passing to the smooth projective model preserves the ramification indices, since finite morphisms of smooth curves and the orders of their pulled-back local parameters are unchanged by algebraically closed field extension. Riemann--Hurwitz gives the required genus.
\end{proof}

\begin{theorem}[Joint prescription]\label{g-jointthm}
Fix \(r\ge2\), \(G\ge0\), \(d\ge1\). There is a pointed curve of genus \(G\) with \(h(F)=d\) and \(N\ge r\) if and only if \(\omega(d)\ge r\) and the following test passes. Let \(p_1<\cdots<p_r\) be the smallest \(r\) distinct prime divisors of \(d\), and \(P_r=\prod_jp_j\). Put
\[
 A=d\left(r-1-\sum_{j=1}^r\frac1{p_j}\right).
\]
For \(d=P_r\) require \(2G-1=A\). For \(d>P_r\) require \(2G-1\ge A\). Whenever possible the \(r\) classes may all be chosen primitive.
\end{theorem}
\begin{proof}
Theorem~\ref{g-sharp} gives the prime requirement. Sort any \(r\) outer degrees. The first \(j\) of them use at least \(j\) different primes dividing \(d\) and each of those primes is at most \(n_j\). Consequently \(n_j\ge p_j\). Theorem~\ref{g-multi} gives
\[
 2G-1\ge d\left(r-1-\sum_j1/n_j\right)\ge A .
\]
If \(d=P_r\), the degrees must be exactly the primes \(p_j\) and the compositum has full degree \(d\), forcing equality. Conversely use \(P_{p_j-1,1}\) to construct the pointed curve \(B\) of Theorem~\ref{g-multi}. For \(d=P_r\) it suffices. Otherwise take the cover of Lemma~\ref{g-monodromy} of degree \(d/P_r\) totally ramified above \(O_B\). Its numerical requirement is exactly \(2G-1\ge A\). Pulling up the pairs proves the assertion.
\end{proof}

For one class there is a simple separate answer. Degree one is impossible. If \(d\) is prime, \(n=d\) forces \(h(u)=1\), hence \(G=0\), and conversely use \(P_{d-1,1}\) on the line. If \(d\) is composite, write \(d=ab\) with \(a,b\ge2\). Apply Lemma~\ref{g-monodromy} over the line to get \(h(u)=b\) in any genus and take \(F=P_{a-1,1}(u)\).

\begin{example}
For \(d=30\), three classes force \(G=15\). For \(d=60\) the same prime divisors give \(A=58\), so three primitive classes are possible exactly for \(G\ge30\). For \(d=42\) the forced genus for three classes is \(22\).
\end{example}

\begin{corollary}[Pole semigroup on the compositum]\label{g-semigroup}
On the curve \(B\) of Theorem~\ref{g-multi}, the semigroup of pole orders at \(O_B\) is
\[
 \big\langle D/n_1,\ldots,D/n_r\big\rangle .
\]
In particular the semigroup of the marked point is prescribed in every minimum-genus realization.
\end{corollary}
\begin{proof}
By smoothness the affine tensor product is already the ring of functions off \(O_B\). A \(k[F]\)-basis consists of \(\prod u_j^{a_j}\) with \(0\le a_j<n_j\), by monic division and Lemma~\ref{g-comp}. Their pole orders \(\sum a_j D/n_j\) are distinct modulo \(D\), as one sees by reducing separately modulo each \(n_j\). Thus no two nonzero basis terms with polynomial coefficients in \(F\) can cancel their highest poles. Conversely all indicated sums occur as pole orders of monomials. Apply Theorem~\ref{g-min} for the last assertion.
\end{proof}

\section{The Pell cover and the unit index}\label{g-units}
Put \(\Delta=F^2-4,\ \xi^2=\Delta,\ \ee=(F+\xi)/2\). Use the conjugation \(w\mapsto w^\iota\) over \(k(C)\), and write \(\Nm(w)=ww^\iota\). Let \(D_F\) be the smooth projective curve of \(k(C)(\xi)\). Denote the order and its normalization on the affine base by
\[
 \AAo=R[\xi]=R[\ee],\qquad \BB=\text{integral closure of }R\text{ in }k(C)(\xi).
\]
Indeed \(\Delta\) is nonsquare. Otherwise \(\xi\in R\) by normality, so \(\ee,\ee^{-1}=(F-\xi)/2\) would be in \(R^\times\), making \(F\) constant.

\begin{proposition}[Local structure]\label{g-normal}
The two points above \(O\) are unramified. Label them \(O_+,O_-\) so that \(\ee\) has its pole at \(O_+\). Let \(b_0\) count points \(P\ne O\) with \(s_P=\ord_P\Delta\) odd. These are exactly the branch points, and
\[
 g(D_F)=2G-1+b_0/2,\qquad \dv(\ee)=d(O_--O_+).
\]
For \(\mathfrak a=\prod_{P\ne O}\mathfrak m_P^{\lfloor s_P/2\rfloor}\) one has
\[
 \BB=R\oplus\mathfrak a^{-1}\xi,\qquad
 \mathfrak c=\{b\in\BB:b\BB\subset\AAo\}=\mathfrak a\BB.
\]
\end{proposition}
\begin{proof}
At \(O\) take the two expansions \(\xi=\pm F(1-4/F^2)^{1/2}\). They give the pole of order \(d\) and, by norm one, the opposite zero. At a finite point with uniformizer \(z\) put \(l=\lfloor s_P/2\rfloor,\ \eta_P=\xi/z^l\). The square of \(\eta_P\) is a unit or a uniformizer times a unit. In the first case the local extension is étale, and in the second it is simply ramified. In each case adjoining \(\eta_P\) gives the local normalization, as is also seen after completion. Riemann--Hurwitz gives the genus. The local order consists of \(A+z^lB\eta_P\) for regular \(A,B\). Multiplying by \(\eta_P\) stays in the order exactly for \(z^l\mid A\). These descriptions glue to the two displayed ideals without requiring \(\mathfrak a\) to be principal.
\end{proof}

\begin{theorem}[Two unit groups]\label{g-index}
Let \(\rho\) be the order of \([O_--O_+]\) in \(\Jac(D_F)(k)\). Then \(\rho\mid d\), and for a suitable \(\eta\in\BB^\times\) of norm one,
\[
 \AAo^\times=k^\times\langle\ee\rangle,\;
 \BB^\times=k^\times\langle\eta\rangle,\;
 \ee=\pm\eta^\mu,\;
 \mu=d/\rho=\max\{j\ge1:F=\pm D_j(H),\ H\in R\}.
\]
In particular the fundamental unit in the order is unchanged by positive base genus. In the normalization it has index \(\mu\).
\end{theorem}
\begin{proof}
Use Proposition~\ref{g-normal}. A unit of \(\BB\) has divisor supported on \(O_\pm\) and thus a multiple of their difference. The possible pole indices at \(O_+\) are exactly \(\rho\ZZ\) by the definition of a principal divisor. The kernel consists of constants. Choose a generator \(\eta\) with index \(\rho\) and scale it to norm one, possible since the norm lies in \(R^\times=k^\times\). This proves the assertions about \(\BB\) and \(\ee=\pm\eta^\mu\).

For \(A+B\xi\in\AAo^\times\) with \(B\ne0\), the constant nonzero norm \(A^2-\Delta B^2\) gives \(h(A)=d+h(B)\). At one infinity the principal terms add, giving pole index of absolute value at least \(d\). At the other, the norm forces the opposite order. Thus the positive generator in the order is \(d\), attained by \(\ee\). Its norm-one units are exactly \(\pm\ee^j\).

Now \(H=\eta+\eta^{-1}\in\BB\cap k(C)=R\) gives \(F=\pm D_\mu(H)\). Conversely if \(F=\epsilon D_j(H)\), \(\epsilon=\pm1\), use
\[
 D_j(H)^2-4=(H^2-4)S_j(H)^2 .
\]
Then \(\lambda=(H+\xi/S_j(H))/2\) lies in the quadratic field, and \(\lambda,\lambda^{-1}\) are integral since they satisfy \(X^2-HX+1=0\). The identity \(\lambda^j-\lambda^{-j}=\xi\) gives \(\lambda^j=(D_j(H)+\xi)/2\), equal to \(\ee\) or \(-\ee^{-1}\). Hence \(j\mid\mu\).
\end{proof}

\begin{example}
For \(F=D_j(t)\) on the line the index is \(j\), since it is at least \(j\) and divides \(d=j\). For \(j>1\) the normalization adds units. Its primitive generator need not carry pairs in \(R^2\) to pairs in \(R^2\), since their norm representatives must lie in \(\AAo\).
\end{example}

\begin{theorem}[Sharp bound at prescribed unit index]\label{g-indexbound}
For every strict outer degree \(n\) one has \(\gcd(n,\mu)=1\). Consequently
\begin{equation}\label{g-budget}
 N\le\omega(d)-\omega(\mu).
\end{equation}
For every \(d\ge1\) and every divisor \(\mu\mid d\), equality is attained by primitive classes on a pointed curve with precisely this unit index.
\end{theorem}
\begin{proof}
Use Theorem~\ref{g-index} and Lemma~\ref{g-left} on \(F=\sigma T(u)=\pm D_\mu(H)\). If \(g=\gcd(n,\mu)>1\), the common left factor of degree \(g\) must be \(\pm D_g\) up to affine substitution on the right. In fact \(D_\mu=D_g\circ D_{\mu/g}\), and a right factor of a given degree is unique up to affine change. To verify the latter assertion, make it monic with zero constant term and normalize the full polynomial to be monic. The triangular comparisons in the proof of Lemma~\ref{g-outer} force every remaining coefficient. The same argument covers a linear right factor.

Thus \(\sigma T=\pm D_g\circ B\). If \(g=n\), the affine slope has absolute value one. The centered second coefficient of \(D_n\) is \(-n\), contradicting Lemma~\ref{g-coef}, which gives \(|C_T|<n\). Otherwise Lemma~\ref{g-outer} gives \(T=Z_{p,q},\ n=2g,\ B(s)=\alpha s^2+\beta\), where the linear term vanishes by comparison. Here \(\alpha\) is a root of unity, \(D_g(\beta)=0\), and \(g\beta/\alpha=-(p-q)\). Thus \(\beta/\alpha\) is a rational algebraic integer, forcing \(g\mid p-q\). Since \(\gcd(2g,p-q)\mid2\), we get \(g=2\). As polynomials in \(s^2\) the critical values would be \(\pm i\) and \(\pm2\), impossible. This proves coprimality, and Theorem~\ref{g-sharp} gives \eqref{g-budget}.

For attainment let \(D_0^*\) be the product of the full prime powers of \(d\) at primes not dividing the prescribed integer \(\mu\), with empty product one. Form the compositum of \(F=D_\mu(H)\) and \(F=P_{n-1,1}(u_n)\) for these prime powers \(n\). Its pointed curve \(B\) has pole order \(d_0=\mu D_0^*\) by Lemma~\ref{g-comp}, omitting degree one and using the line if there are no nontrivial factors. It has the indicated primitive classes. The index \(\mu_0\) on \(B\) is divisible by \(\mu\) by Theorem~\ref{g-index}. It divides \(d_0\) and is coprime to \(D_0^*\) by the result just proved. Hence \(\mu_0=\mu\).

If \(e=d/d_0>1\), choose \(P\in B\) with \(F(P)\notin\{2,-2,\infty\}\). Take a function \(f\) with a simple zero at \(P\) and sole pole of order \(a\) at \(O_B\), with \(a\) sufficiently large and coprime to \(e\). Such \(f\) exists by Riemann--Roch, since the maps prescribing the two coefficients at \(P\) and the leading polar coefficient at \(O_B\) are jointly surjective for \(a-3>2g(B)-2\). Adjoin an \(e\)-th root of \(f\). Its valuation at \(P\) forces degree \(e\) and total ramification there. The same holds at \(O_B\) by \((a,e)=1\). Pullback gives pole order \(d\) and retains the primitive classes. Any expression \(F=\pm D_j(H')\) on the new curve generates over \(k(B)\) a subextension unramified at \(P\), because \(D_j\) has no critical values outside \(\{\pm2\}\) by \(D'_j=jS_j\) and the identity in Theorem~\ref{g-index}. Equivalently all the roots lift separately in the completion at \(P\). Total ramification at \(P\) forces that subextension to be trivial. Then \(H'\in k(B)\) has no poles away from \(O_B\), since \(F\) has none. The index remains \(\mu\). This realizes \eqref{g-budget}.
\end{proof}

\subsection{Prescribing the unit index, the genus and the outer polynomials}\label{g-profile}
There is an exact finite test even when the index in Theorem~\ref{g-indexbound} and the genus are both prescribed. It requires a correction for possible ramification over the two finite branch values of a Dickson polynomial.

\begin{theorem}[Specified polynomials and index]\label{g-profilethm}
Fix \(r\ge1\) signed tree polynomials \(T_j\) of pairwise coprime degrees \(n_j\ge2\). Given integers \(\mu,d\ge1,\ G\ge0\), put \(D=\prod n_j\). We ask for a pointed curve of genus \(G\) and a function \(F\) of pole order \(d\) and unit index \(\mu\) admitting all the presentations \(F=T_j(u_j)\). It is necessary that
\[
 (\mu,D)=1,\qquad b=d/(\mu D)\in\ZZ_{\ge1}.
\]
Subject to these conditions put
\begin{align}
 L_* &=\mu D\left(r-\frac1\mu-\sum_j\frac1{n_j}\right)
       -(\mu-1)\Lambda,\label{g-adjusted}\\
 \Lambda&=\frac{D}{n_e}
 \sum_{T_e(a)\in\{2,-2\}}\left\lfloor\frac{e_{T_e}(a)}2\right\rfloor
 \quad\text{if }n_e\text{ is even},\qquad
 \Lambda=0\quad\text{if all degrees are odd}.\notag
\end{align}
For \(b=1\) existence is equivalent to \(2G-1=L_*\). For \(b>1\) it is equivalent to \(2G-1\ge bL_*\). For prescribed primitive classes all the signed polynomials must belong to the second tree, and this suffices with the same test.

In particular, to decide whether at least \(r\) classes exist for given \(G,d,\mu\) with the pointed curve variable, it suffices to try the finitely many such tuples of degrees dividing \(d\) and their tree polynomials. The term \(\Lambda\) can be computed by squarefree factorization.
\end{theorem}
\begin{proof}
By Theorems~\ref{g-sharp}, \ref{g-index} and~\ref{g-indexbound}, we must have \((D,\mu)=1\) and a presentation \(F=\sigma D_\mu(H)\), \(\sigma=\pm1\). Form the smooth projective model \(B\) of the joint field of the \(u_j\) and \(H\) over \(k(F)\). Lemma~\ref{g-comp} gives degree \(\mu D\), with the linear case \(\mu=1\) understood. The map \(C\to B\) has degree \(b\) and is totally ramified at infinity. Conversely the same compositum can always be constructed first, taking \(\sigma=1\).

We claim \(2g(B)-1=L_*\). The first term of \eqref{g-adjusted} is the count in Theorem~\ref{g-multi} before allowing common branch values. By Theorem~\ref{g-separate} the Markoff factors do not ramify together. By Proposition~\ref{g-oddval} only the even factor, if present, could ramify together with \(\sigma D_\mu\). In that case \(\mu\) is odd. From the defining Laurent identity, \(D_\mu\) has only simple ramification at finite points, all over \(2,-2\), with \((\mu-1)/2\) ramified points over each for odd \(\mu\). Indeed \(z\mapsto z+z^{-1}\) has index two at \(z=\pm1\) and is unramified elsewhere on the torus. The map \(z\mapsto z^\mu\) on the torus is étale. Thus \(D_\mu\) ramifies at the images of \(z^\mu=\pm1,\ z\ne\pm1\), paired by inversion, and is unramified at the two inputs \(\pm2\).

For a point of index \(h\) in the even factor and one of index two in the Dickson factor, Proposition~\ref{g-fiberprop} subtracts
\(h-1+\gcd(h,2)-1=2\lfloor h/2\rfloor\).
Each pairing occurs \(D/n_e\) times because the other factors are unramified there. This proves the claim including both possible signs. Riemann--Hurwitz now gives necessity as in Corollary~\ref{g-ineq}.

For sufficiency take \(B\) as above. For \(b=1\) use \(B\) itself. Otherwise apply Lemma~\ref{g-monodromy} with the indicated genus and choose the additional branch points away from every point above \(F=2,-2\). This produces the desired height and presentations. We check that the index cannot increase, even if there are no additional branch points.

For each \(c\in\{2,-2\}\), \(B\to\PP^1_H\) has a point of odd index above \(c\). Indeed \(D_\mu\) is unramified at \(c\), and every odd factor is unramified above \(D_\mu(c)\). For an even factor \(T_e\), the polynomial \(T_e-D_\mu(c)\) cannot be a square. In degree two use the critical values. In higher degree a square would exhibit a quadratic left factor, forcing \(n_e=4\) and the first tree by Lemma~\ref{g-outer}. But \(\pm i(s^4-2s^2)\) has finite critical values among \(0,\pm i\). Choosing an odd multiplicity root and using the local description in Proposition~\ref{g-fiberprop} proves the assertion.

Suppose the new index is \(\mu q\) with \(q>1\), as any increase must be by Theorem~\ref{g-index}. Then \((q,D)=1\) by Theorem~\ref{g-indexbound}. In the Pell field of the new curve the norm-one unit \(\lambda=(H+\xi/S_\mu(H))/2\) satisfies \(\lambda^\mu=\ee\). Thus \(\lambda=\pm\eta^q\) by the cyclic description in Theorem~\ref{g-index}, orienting \(\eta\) by its pole. It follows that \(H=\pm D_q(J)\) with \(J=\eta+\eta^{-1}\in R\).

The two extensions \(k(B),k(J)\) over \(k(H)\) have coprime degrees \(D,q\), so their tensor product is a field. In particular every local branch of the fiber product occurs in this single compositum. Take any finite ramification point of the signed \(D_q\), with index two and image \(c\in\{2,-2\}\). Above \(c\) take a point of odd index on \(B\) as just proved. Their local equation as in Proposition~\ref{g-fiberprop} gives index two over \(B\). This contradicts the choice of a cover unramified over all points with \(F=\pm2\), since \(k(B)(J)\subset k(C)\). Hence the index is exactly \(\mu\). Finally use Proposition~\ref{c-prop:tree} for primitivity and the distinct outer degrees for inequivalence.
\end{proof}

\begin{example}[A necessary genus correction]\label{g-correction}
The recurrence gives
\[
 P_{7,3}(iX)-2=-(X^2+X+1)^2(X^2+X+3)(X^4+3X^3+5X^2+6X+4).
\]
Euclidean division gives
\(\gcd(P_{7,3}(iX)-2,(P_{7,3}(iX))')=X^2+X+1\)
and the corresponding gcd for \(+2\) is one. Thus \(\Lambda=2\) for this single polynomial. For every \(j\ge1\) coprime to \(10\) the normalization of
\[
 P_{7,3}(iX)=D_j(Y)
\]
has genus \(7(j-1)/2\), index \(j\), and exactly one strict class, which is primitive. For the last claim, every additional outer degree would divide \(10j\) and be coprime to both \(10\) and \(j\). At \(j=3\) the genus drops from the disjoint-branch prediction of nine to seven. This involves a Dickson factor, outside the scope of Theorem~\ref{g-separate}.
\end{example}

\section{Picard relations and their diagonal order}\label{g-relations}
Write \(D_{\AAo}\) for the projective curve obtained by retaining the affine order and the two smooth points at infinity. More precisely, glue \(\Spec\AAo\) to the part of \(D_F\) off the finite support of the conductor along their common normal open subset. This is finite over \(C\). Its normalization is \(D_F\). Put \(J_{\AAo}=\Pic^0(D_{\AAo})(k)\), the degree-zero generalized Jacobian in the sense of the Picard group of this singular curve.

\begin{proposition}\label{g-picstructure}
In \(J_{\AAo}\) the order of \([O_--O_+]\) is exactly \(d\). There are identifications
\[
 \Pic(\AAo)=J_{\AAo}/\langle[O_--O_+]\rangle,\qquad
 \Pic(\BB)=\Jac(D_F)(k)/\langle[O_--O_+]\rangle .
\]
The conductor gives the exact sequence
\begin{equation}\label{g-conductor}
 1\longrightarrow\BB^\times/\AAo^\times
 \longrightarrow(\BB/\mathfrak c)^\times/(\AAo/\mathfrak c)^\times
 \longrightarrow\Pic(\AAo)\longrightarrow\Pic(\BB)\longrightarrow0 .
\end{equation}
\end{proposition}
\begin{proof}
For a multiple of the difference to be principal as a Cartier divisor on \(D_{\AAo}\), the rational function must be a unit in the order away from infinity. Theorem~\ref{g-index} gives exactly the stated order. An invertible sheaf on the affine open extends over the two missing smooth points by choosing lattices over the two discrete valuation rings. Any two extensions differ by a divisor on these points. Subtract a multiple of one point to make the degree zero. This gives both quotients. For \eqref{g-conductor} use the Cartesian square \(\AAo=\BB\times_{\BB/\mathfrak c}(\AAo/\mathfrak c)\). Both finite quotient rings are Artinian with trivial Picard group. The units--Picard sequence for this square \cite[I.3.10]{Weibel} gives the assertion. Explicitly, trivializations on the normalization and the finite closed subscheme differ on their overlap by a unit modulo the conductor. Changing trivializations divides by the two groups of units. Every line bundle upstairs admits such a gluing since its restriction to the finite overlap is free. When the order is normal the two initial groups are trivial.
\end{proof}

For each zero \(P\) of \(F\) put \(e_P=\ord_P F\) and write \(\mathfrak p_P^\pm\) for the primes of \(\AAo\) where \(\ee\equiv\pm i\). These are distinct smooth primes since \(\Delta(P)=-4\), with product \(\mathfrak m_P\AAo\). Let
\[
 \delta_P=[\mathfrak p_P^+]-[\mathfrak p_P^-]\quad\text{in }\Pic(\AAo).
\]
The individual product need not be principal. Its product over all \(P\) with weights \(e_P\) is principal.
\begin{corollary}[Bounded relations]\label{g-bounded}
For vectors \(\mathbf j=(j_P)\) with \(|j_P|\le e_P\) define
\[
 I_{\mathbf j}=\prod_{P\mid F}(\mathfrak p_P^+)^{e_P+j_P}
                       (\mathfrak p_P^-)^{e_P-j_P}.
\]
This ideal is principal exactly when \(\sum j_P\delta_P=0\). Exactly \(3+2N\) vectors satisfy this condition. Besides \(0,\pm\mathbf e\), they come in opposite pairs, one pair per strict class.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{c-th:pic} with $A=1$. For $A=1$ the bound in \eqref{c-eq:count} is exactly $|j_P|\le e_P$. The omitted vectors are $0$ and $\pm\mathbf e$.
\end{proof}
\begin{theorem}[Diagonal order]\label{g-diagonal}
Set \(g_0=\gcd_{P\mid F}e_P\). Then
\begin{equation}\label{g-diag}
 \ord_{\Pic(\AAo)}\left(\sum_{P\mid F}(e_P/g_0)\delta_P\right)
  =\begin{cases}
     g_0/2 & \text{if }F\in R^2,\\
     g_0 & \text{otherwise}.
    \end{cases}
\end{equation}
Here \(R^2=\{u^2:u\in R\}\). In the first case \(g_0\) is even.
\end{theorem}
\begin{proof}
By Corollary~\ref{g-bounded}, \(\mathbf e\) is a relation, so the order divides \(g_0\). Suppose \(h\mathbf e/g_0\) is a relation with \(0<h<g_0\). It corresponds to a strict class up to conjugation. Take a strict representative \(w=V-\ee U\), whose vector agrees up to sign, since multiplication by units does not change the ideal. At a split pair of completed local rings the two values of \(\ee\) differ by a unit. Inverting the matrix taking \(U,V\) to the two values of \(w\) proves
\[
 \ord_P(U,V,F)=\min(\ord_{\mathfrak p_P^+}w,\ord_{\mathfrak p_P^-}w,e_P)
             =e_P-|j_P|>0 .
\]
Away from \(F=0\) the triple ideal is the unit ideal locally. By Proposition~\ref{c-prop:tree}, it must be \((u)\) in a first-tree presentation \(F=\sigma Z_{p,q}(u)\). Every zero of \(F\) is then a zero of \(u\). The morphism \(u:C\to\PP^1\) is surjective and has unique pole \(O\), so the only possible root of \(Z_{p,q}\) is zero. This forces a monomial. Lemma~\ref{g-coef} excludes every \(p>q\) by its nonzero second coefficient. Thus \(p=q=1\) and \(F=\pm i u^2\). Moreover \(\ord_P(u)=e_P/2\) gives \(h=g_0/2\).

Conversely, for a square \(F\) choose \(F=i u^2\) by rescaling. The strict pair \((u,iu)\) gives \(w=u(i-\ee)\). Since \(F=(\ee-i)(\ee+i)/\ee\), the vector is \(\mathbf e/2\). This proves \eqref{g-diag}.
\end{proof}

\begin{example}[The missing divisor class]
If \(g_0\) is even, \(F\) is a square precisely when
\(\tfrac12\sum e_P P-(d/2)O\) is principal. Its class is two-torsion, and a constant factor has a square root in \(k\). On the elliptic curve \(Y^2=X^3-X\) with origin \(O\) at infinity, \(F=X\) has divisor \(2(0,0)-2O\). A square root would have a unique simple pole, impossible in genus one. Thus the order is two, whereas the polynomial-base expression \(g_0/\gcd(g_0,2)\) would give one. This is a failure of that extrapolation, fully consistent with \cite{Yan}.
\end{example}

\section{A fixed curve and the locus of failure of unicity}\label{g-fixed}
In this section exceptional means \(N_{C,O}(F)\ge2\). We count actual functions, without identifying \(F\) with \(-F\) or passing to automorphisms. We first bound the pole order. Put \(D_r=\prod_{j=1}^r\ell_j\) as in Theorem~\ref{g-min}.

\begin{proposition}[Sharp height bound]\label{g-heightcap}
If \(N\ge r\ge2\), then
\[
 d\le \frac{D_r}{2G_r-1}(2G-1).
\]
Equality occurs only for the first \(r\) prime degrees, with \(C\) covering their compositum and no ramification outside the marked point. Whenever \(2G_r-1\mid 2G-1\) and \(G\ge G_r\), equality is attainable with primitive classes. In particular for every \(G\ge1\) the greatest exceptional height is \(6(2G-1)\).
\end{proposition}
\begin{proof}
By Theorem~\ref{g-multi},
\(2G-1\ge d(r-1-\sum 1/n_j)\).
The factor increases strictly with each \(n_j\), and \(n_j\ge\ell_j\) in increasing order. Equality also requires equality in \eqref{g-RH}, precisely the ramification condition. Take the minimum construction and use the identity map or Lemma~\ref{g-monodromy} with \(b=(2G-1)/(2G_r-1)\), \(s=0\).
\end{proof}

For a smooth projective connected target \(B\) with marked point \(P\), write
\[
 \mathcal H_b(C;B,P)=
 \{(O,\phi):O\in C,\ \phi:C\to B,\ \deg\phi=b,\ \phi^*P=bO\}.
\]
We use the scheme structure given by the degree condition and by requiring the restriction to the length \(b\) infinitesimal neighborhood \(bO\) to factor through \(P\). Here \(b\ge1\).

\begin{lemma}[Families of maps]\label{g-maps}
For \(g(B)\ge1\), the above incidence scheme is proper and of finite type over the base of a smooth projective family of source curves of fixed genus. The same holds if the marked section is prescribed.
\end{lemma}
\begin{proof}
It suffices to work over noetherian bases of finite type over \(k\), which is all that will be used. Locally on the base, embed the source family and target projectively. Graphs form an open part of the relative Hilbert scheme \cite[Tag 0DPL]{Stacks}. With the product polarization their Hilbert polynomial is
\[
  (\deg L_C+b\deg L_B)t+1-G,
\]
where the \(L\)'s give the embeddings and the degrees are on fibers. Thus the degree \(b\) scheme of maps is separated of finite type by the projectivity of the fixed-polynomial Hilbert scheme \cite[Sections 2.1, 2.4]{Alper}. Include the moving point by fiber product with the source family. The condition at \(bO\) is closed. Indeed the canonical section cutting out \(P\) must pull back to zero on a finite flat scheme of rank \(b\), a vanishing condition on a vector bundle. On each fiber, degree \(b\) makes this equivalent to the specified pullback divisor.

For properness consider a discrete valuation ring mapping to the base. A generic marked point extends by properness of the source. A generic map to \(B\) gives a rational map from the smooth family over this ring, a regular surface. By \cite[Tag 0C5H]{Stacks} it extends after finitely many point blowups. The geometric exceptional fibers are connected unions of rational curves, hence map to points by Riemann--Hurwitz. The reduced graph closure in the original product therefore projects properly and quasi-finitely to the source surface. This finite birational map is an isomorphism by normality, giving the desired extension. The degree stays constant by constancy of the degree of a line bundle on the fibers, applied to the pullback of \(\OO_B(P)\). The jet condition is closed. The valuative criterion gives properness.
\end{proof}

\begin{theorem}[Finiteness on a fixed curve]\label{g-finitefixed}
For a fixed \(C\) of genus \(G\ge2\), the set of exceptional \((O,F)\) is finite, even with \(O\) variable. The cardinality is bounded in terms of \(G\) alone. In genus one the assertion holds with \(O\) fixed.
\end{theorem}
\begin{proof}
By Theorems~\ref{g-sharp}, \ref{g-multi} and Proposition~\ref{g-heightcap}, there are only finitely many choices of \(d\), two signed polynomials \(T,Q\) of degrees \(n<m\), and \(b=d/(nm)\). For each choice take the pointed curve \((B,P)\) of \(T(X)=Q(Y)\) with \(P\) at infinity. The pairs in question arise from \(\mathcal H_b(C;B,P)\) by pulling back \(T(X)\). We give the infinitesimal calculation, which will also control the dimension after forgetting the map.

Fix a \(k\)-point of the incidence scheme. Write \(u=\phi^*X,\ v=\phi^*Y\), of pole orders \(bm,bn\). A first order motion over \(k[\epsilon]/(\epsilon^2)\) with \(C\) fixed yields variations \(\dot u,\dot v\) regular off \(O\), with
\[
 h(\dot u)\le bm+\delta,\qquad h(\dot v)\le bn+\delta,
\]
where \(\delta=0\) for a fixed point and \(1\) for a moving point. In fact, if the section has equation \(z-\epsilon c=0\), a local parameter at \(P\) pulls back to a unit times \((z-\epsilon c)^b\) by the jet condition. Differentiate the resulting principal parts. If \(c\ne0\), the term of order \(bm+1\) in \(\dot u\) has nonzero coefficient \(bm c\) times the leading coefficient of \(u\).

Differentiating the equality of functions gives
\[
 w=\frac{\dot u}{Q'(v)}=\frac{\dot v}{T'(u)}\in R,\qquad
 h(w)\le\delta-b(nm-n-m).
\]
Indeed the denominators have no common zero off \(O\) by Theorem~\ref{g-separate}. As \(nm-n-m\ge1\), this forces \(w=0\) except possibly if \(\delta=b=1,\ (n,m)=(2,3)\). In that case \(C\simeq B\) has genus one. In all asserted cases both variations are zero, so the section is stationary and the map is stationary on a dense open, hence everywhere. For the last step a variation of the map is a section of the line bundle \(\phi^*T_B\).

Thus the indicated finite type fibers have zero tangent spaces and are finite. For uniformity when \(G\ge2\), apply Lemma~\ref{g-maps} to a finite type étale atlas of the moduli stack of smooth genus \(G\) curves with its universal family \cite[Theorem A and Proposition 4.7.7]{Alper}. The families are projective locally, using a power of the relative canonical bundle. For each choice the incidence scheme is proper and quasi-finite over this atlas, hence finite. Its fiber lengths are bounded on a finite affine cover by numbers of module generators. Sum over the finitely many choices, which depend only on \(G\).
\end{proof}

\begin{corollary}[The elliptic exception]\label{g-ellfixed}
On a pointed curve of genus one there are either no exceptional functions or exactly two, of the form \(F_0,-F_0\). The latter case occurs precisely for the five \(j\)-invariants of Example~\ref{g-six}.
\end{corollary}
\begin{proof}
Theorems~\ref{g-min} and~\ref{g-sharp} force \(d=6\) and exactly two classes. Work first up to the sign of \(F\). Write \(F=T(X)\) with \(T\) one of the two unsigned cubics of Example~\ref{g-six}, and \(Y^2=T(X)-c\). For each \(j\) the list determines \(T,c\) uniquely except for \(T=i(X^3-X),\ c=\pm1\). These two cases are exchanged by \(X\mapsto-X,\ Y\mapsto iY\) and negating \(F\).

For each model any two pointed identifications differ by a pointed automorphism. In short Weierstrass coordinates \(y^2=x^3+ax+b_0\), a pointed automorphism acts by \(x\mapsto\lambda^2x,\ y\mapsto\lambda^3y\). Indeed the spaces of pole orders at most two and three give triangular changes of coordinates, and comparison of the \(xy,y,x^2\) coefficients removes the additive terms. Here \(a\ne0\), so \(\lambda^4=1\), and \(b_0\ne0\) forces \(\lambda^6=1\) as well, fixing \(x\) and hence \(F\). The only remaining case is \(j=1728\), where \(T=i(X^3-X),\ c=0\), and \(X\mapsto-X\) merely negates \(F\). Conversely changing the sign of \(F\) and one member of a pair preserves the equation. Thus both signs and only those signs occur.
\end{proof}

\begin{theorem}[Dimension of the exceptional locus]\label{g-locus}
Let \(G\ge2,\ r\ge2\). In the moduli stack \(\mathcal M_{G,1}\) of smooth pointed curves let \(\mathcal E_{G,r}\) consist of those admitting a function with at least \(r\) strict classes. This is a closed locus. Its image in \(\mathcal M_G\) is closed of the same dimension. Both loci are empty in precisely the cases excluded by Theorem~\ref{g-spectrum}. In all nonempty cases their common dimension is
\[
 \begin{cases}
 0,&G<2G_r,\\
 2G+1-4G_r,&G\ge2G_r.
 \end{cases}
\]
The conclusions also hold if all \(r\) classes must be primitive. More precisely, when \(G,d\) pass Theorem~\ref{g-jointthm}, the locus with this specific height has dimension \(2G-1-A\) with \(A\) as in that theorem.

In particular the unpointed locus for \(r=2\) has codimension \(G\). On a nonempty Zariski open subset of \(\mathcal M_G\), unicity holds at \emph{every} point and for \emph{every} \(F\), hence also for every \(A\ne0,f\notin k\) in the original scaled equation.
\end{theorem}
\begin{proof}
Use Theorems~\ref{g-sharp} and~\ref{g-multi}. For fixed signed polynomials and degree \(b\) the locus consists exactly of curves admitting a map of Lemma~\ref{g-maps} to their joint curve \((B,P)\). In particular \(g(B)\ge1\). Such loci are closed on an atlas by properness. Proposition~\ref{g-heightcap} leaves only finitely many choices. Forgetting the marked point is proper since the universal smooth curve is proper over \(\mathcal M_G\), and the fibers on the locus are finite by Theorem~\ref{g-finitefixed}. The same argument applies for a specified height or for the second tree alone.

If \(b=1\), the pointed curve is specified and the dimension is zero. For \(b>1\) put
\[
 s=2G-1-b(2g(B)-1).
\]
If \(s<0\) the locus is empty. Otherwise we claim its dimension is exactly \(s\). Work over a finite type étale atlas of \(\mathcal M_G\), parametrizing the extra point and the map by Lemma~\ref{g-maps}. The atlas is quasi-finite over each geometric isomorphism class and automorphism groups are finite. The extra branch values away from \(P\) form a set of \(t\le s\) points by Riemann--Hurwitz. Record them in an arbitrary order in the configuration space of \(t\) distinct points of \(B-\{P\}\), of dimension \(t\). This defines a constructible incidence correspondence. Indeed the ramification locus is cut out by the relative differential, and requiring that each listed point and no other point outside \(P\) be a branch value uses images and complements of constructible sets \cite[Tag 054K]{Stacks}.

For fixed branch values only finitely many covers up to isomorphism occur. As in Lemma~\ref{g-monodromy}, this follows by restricting to the punctured target, whose geometric fundamental group is topologically finitely generated in characteristic zero, and counting permutation actions of degree \(b\). Completion is unique by normalization. Thus fibers over the configuration space are finite. Conversely over each curve in the atlas only finitely many such maps and points occur by the argument of Theorem~\ref{g-finitefixed}. Indeed finitely many choices for the first two coordinates leave finitely many solutions of the remaining polynomial equations in the function field. Each projection therefore preserves the dimension of the constructible correspondence, by stratifying into locally closed sets and applying the fiber dimension theorem. This gives the upper bound \(s\). Lemma~\ref{g-monodromy} realizes every configuration with \(t=s\), giving equality also when \(s=0\).

For fixed \(d\), Theorem~\ref{g-jointthm} gives \(b(2g(B)-1)\ge A\), with equality attained by the smallest admissible primes and the second tree. For \(b=1\) a nonempty stratum requires \(2G-1=2g(B)-1\), giving the same dimension formula. Varying \(d\), below \(2G_r\) only \(b=1\) occurs by Theorem~\ref{g-spectrum}. At and above \(2G_r\), the largest dimension is attained for \(b=2\) and \(g(B)=G_r\), giving \(2G-1-2(2G_r-1)\). Finally \(\dim\mathcal M_G=3G-3\) by \cite[Proposition 4.7.7]{Alper}, whereas \(r=2\) gives \(2G-3\). Apply the scaling of Section~\ref{c-sec:intro}.
\end{proof}

\begin{remark}
The dimension concerns the image in moduli, without asserting that every component has that dimension. For \(r=2\) the largest dimension is already obtained by double covers of elliptic curves from Example~\ref{g-six}, branched at the specified origin and \(2G-3\) other points. At the maximum height \(6(2G-1)\) there are only finitely many pointed isomorphism classes in each genus, since \(s=0\).
\end{remark}

\clearpage
\part{Nonconstant coefficients}

\section{A point difference on a polynomial fibre product}\label{sec:torsion}

Let $k$ be algebraically closed of characteristic zero. If $A$ is nonconstant, every zero of $A$ is a common zero of the parameters of any two presentations. Taking the norm of $A$ will therefore impose a torsion condition on the curve generated by these parameters. We first treat the required non-torsion assertion independently of the Markoff equation. We use the Dickson polynomials $D_j,S_j$ defined in Section~\ref{g-rigid}.

\begin{theorem}\label{th:infinite}
Let $n\ge3$ be odd, $m\ge2$ and $(n,m)=1$. Suppose that $P,Q\in\Z[X]$ are monic of degrees $n,m$, vanish at zero, and satisfy
\[
 P(X)\equiv XS_n(X),\qquad Q(X)\equiv XS_m(X-2)\pmod4 .
\]
Suppose also that $P(y)=Q(x)$ is smooth in the affine plane over $k$. On its smooth projective model $B$, let $I$ be the unique point at infinity and $P_0=(0,0)$. Then $\delta=[P_0-I]$ has infinite order in $\Jac(B)$.
\end{theorem}

\subsection{Lifting a relation modulo four}
By Lemma~\ref{g-comp}, $x,y$ have respective pole orders $n,m$ at $I$. Divide by the monic polynomial $Q(x)-P(y)$ in $x$. The normal monomials $x^i y^j$, $0\le i<m$, $j\ge0$, have distinct weights $ni+mj$. Smoothness of the affine curve implies that those of weight at most $d$ form a basis of $L(dI)$. In
\[
 S=\Z_2[x,y]/(P(y)-Q(x))
\]
the same normal forms commute with reduction. In reducing $x^m$ the leading term is $y^n$. A form of weight $d$ is called normalized if its leading coefficient is one.

Choose $x(t)\in\Z_{(2)}[t]$ with $x(0)=0$ and $x(t)\equiv D_n(t)\pmod2$. Since $x'(0),P'(0)$ are units, there is a unique $\eta(t)$ with zero constant term satisfying $P(\eta)=Q(x(t))$. Its coefficients lie in $\Z_{(2)}$. Write $\iota$ for substitution of $x(t),\eta(t)$ and use bars for reduction modulo two. The composition law for $D_j$ gives $\bar\eta=\bar D_m(t)$. Thus
\[
 \bar S\hookrightarrow\F_2[t],\qquad
 (x,y)\longmapsto (\bar D_n(t),\bar D_m(t))
\]
is injective by distinctness of the degrees of the images of the normal monomials. In particular
\begin{equation}\label{eq:jets2}
 \mathrm{wt}(J)<d,\quad \iota(J)\equiv0\pmod{(2^c,t^d)}
 \quad\Longrightarrow\quad J\in 2^c S.
\end{equation}
Indeed the case $c=1$ follows by degree, and division by two gives induction.

\begin{lemma}\label{lem:lift4}
Suppose $\delta$ is torsion and $H\in S$ is normalized of weight $d>0$ with $\iota(H)\equiv0\bmod(4,t^d)$. There is a normalized $H_*\equiv H\bmod 4S$ of weight $d$ with $\iota(H_*)\in t^d\Z_2[[t]]$. In particular $d\delta=0$.
\end{lemma}
\begin{proof}
For each weight $l$, the first $l$ Taylor coefficients on the monomials of weight below $l$ give a rational matrix of full column rank modulo two by \eqref{eq:jets2}. A normalized solution of the vanishing conditions, if it exists over any characteristic-zero field, is rational and $2$-integral by a unit minor. Its divisor is $l(P_0-I)$ by degree. Choose $r\ge1$ with $rd\delta=0$ and let $K$ be the resulting exact normalized form of weight $rd$.

Starting with $H_2=H$, suppose
\[
 \iota(H_c)=t^dV+2^cE,\qquad \bar V=1,\quad \deg E<d .
\]
The reduction of the leading series follows from the degree in $\F_2[t]$. Put $v=\ord_2 r$. Modulo $(2^{c+v+1},t^{rd})$ we have
\[
 \iota(H_c^r)\equiv r2^c t^{d(r-1)}V^{r-1} E .
\]
Indeed $\ord_2\binom rj\ge v-\ord_2j$ and $cj-\ord_2j\ge c+1$ for $j\ge2$. By \eqref{eq:jets2}, $J=(K-H_c^r)/2^{c+v}$ belongs to $S$ and has weight below $rd$. By degree, $\bar J=t^{d(r-1)}\bar E$ in the polynomial ring.

In fact $\bar E\in\bar S$. The finite map from the $t$-line is surjective, so $\bar H_c=t^d$ has its only zero at the origin. The quotient $\bar J/\bar H_c^{r-1}$ is regular elsewhere. At the origin the curve is smooth and $x$ pulls back to a uniformizer, so the quotient has nonnegative order there as well. Lift $\bar E$ to $E_0\in S$ of weight below $d$. Taking $H_{c+1}=H_c-2^c E_0$ improves the congruence. The coefficientwise limit gives $H_*$, and the unit-minor argument gives the relation over $k$.
\end{proof}

\subsection{An interpolation in characteristic two}
Let $k_0$ be odd and coprime to $n$. Choose $s>0$ such that $nk_0\mid L=2^s-1$. There exists $u(Z,Y)\in\F_2[Z,Y]$ with
\begin{equation}\label{eq:interpol}
 u(\bar D_n(t),\bar D_{k_0}(t))=t^L,\qquad \deg_Z u<k_0,
\end{equation}
of weight $L$ for weights $n,k_0$, using only monomials of odd total degree.

For $k_0=1$ take $Y^L$. Otherwise choose nonidentity roots $a\in\mu_n$, $b\in\mu_{k_0}$ over $\overline{\F}_2$, each up to inversion. The pairs
\[
 t_1=ab+(ab)^{-1},\qquad t_2=a/b+b/a
\]
give the same two Dickson values. All $2g_*$ parameters, where $g_*=(n-1)(k_0-1)/4$, are distinct and nonzero by coprimality. On odd polynomials of degree at most $L$ the $g_*$ equalities of values are independent, since $tV(t^2)$ interpolates arbitrary values there and $4g_*-1\le L$. The normal monomials of odd weight give independent odd polynomials satisfying these conditions. Their missing degrees are precisely the odd gaps of $\langle n,k_0\rangle$. The gap polynomial
\[
 \frac1{1-z}-\frac{1-z^{nk_0}}{(1-z^n)(1-z^{k_0})}
\]
has values $2g_*,0$ at $1,-1$, respectively, and degree below $nk_0$. Thus there are $g_*$ odd gaps. By dimension the conditions suffice. Each $t_i$ lies in $\F_{2^s}^{\times}$, so $t^L$ satisfies them. Uniqueness of the expansion gives descent to $\F_2$.

\subsection{Proof of Theorem~\ref{th:infinite} for even $m$}
Suppose $\delta$ is torsion. Write $m=e k_0$ with $e\ge2$ a power of two and $k_0$ odd. Put $N=eL$, take $x(t)=D_n(t)$, and abbreviate $X=\bar D_n(t)$, $Y=\bar D_m(t)$. Lift $u(x^e,y)$ to a normalized form $U$ of weight $N$. Then $\iota(U)=t^N+2W$ by \eqref{eq:interpol}. By Lemma~\ref{lem:lift4} the form $U^2+4J$ can be made to vanish to order $2N$, with $\mathrm{wt}(J)<2N$. Hence
\[
 j=\bar J(X,Y)\equiv\bar W^2+t^N\bar W\pmod{t^{2N}},
 \qquad j'\equiv t^N\bar W'\pmod{t^{2N-1}} .
\]
Write $\epsilon$ for the common reduction of $m/2,e/2,N/2$. Expanding the congruence for $Q$ gives $Q\equiv D_m+2S_{m-1}+2S_m\bmod4$ by parity. Since $S_m$ is odd and $S_{m-1}$ even, we get
\[
 \overline{Q'/2}(Z)=(\epsilon+1/Z)\bar D_m(Z)/Z,\qquad
 \overline{\eta'/2}=(\epsilon+1/X)Y/t .
\]
The latter follows by implicit differentiation, using $X'=X/t$ and $\bar P'(Y)=\bar D_n(Y)/Y$. Differentiating $\iota(U)$ before reducing and dividing by two gives, at $(X^e,Y)$,
\[
 t\bar W'=\epsilon(X^e u_Z+Yu_Y+t^N)+Yu_Y/X
          =(t^N+X^eu_Z)/X .
\]
Here $Zu_Z+Yu_Y=u$ by odd total degree. Since $X=t+O(t^3)$, comparison modulo $t^{2N-1}$ now gives the polynomial identity
\[
 j'=t^{2N-2}+t^{N-1}X^{e-1}u_Z(X^e,Y).
\]
Indeed the second term has degree at most $2N-1-n$. At a nonzero root $\rho$ of $X$, obtained from a nonidentity $n$th root of unity, $X'(\rho)=Y'(\rho)=0$. The chain rule gives $j'(\rho)=0$, whereas the right side equals $\rho^{2N-2}$.

\subsection{Proof for odd $m$}
Set $D_j^+(t)=i^{-j}D_j(it)$. For odd $j$, comparison of coefficients in degree $j-2r$ using $(-1)^r\equiv1-2r\bmod4$ gives
\[
 D_j^+\equiv D_j+tD'_j-jD_j\equiv tS_j\pmod4 .
\]
The shift by $2$ in $S_m$ has no effect modulo four since $S_m$ is even. The odd $D_j^+$ commute by parity. With $x(t)=D_n^+(t)$ it follows that $\eta\equiv D_m^+\bmod4$.

Take $k_0=m$ and lift $u$ to $U$ of weight $L$. Torsion would again give a form $U^2+4J$ vanishing to order $2L$, with $\mathrm{wt}(J)<2L$. Substitute $D_n^+,D_m^+$ in this expression before normal reduction of the square. Replacing $\eta$ changes the square by a multiple of eight. The resulting monic polynomial of degree $2L$ is therefore congruent to $t^{2L}$ modulo eight.

Lift $a,b$ to roots of unity in an unramified extension of $\Q_2$ and define $t_1,t_2$ by the same formulas with these lifts. At $t_1/i,t_2/i$ both substituted Dickson values agree, so $t_1^{2L}\equiv t_2^{2L}\bmod8$. For either unit $v=z+z^{-1}$, $z^L=1$, repeated squaring gives $v^{2^s}\equiv v+2\bmod4$ and hence
\[
 v^{2L}\equiv1+4(v^{-1}+v^{-2})\pmod8.
\]
Consequently $w=\bar t_1^{-1}+\bar t_2^{-1}$ satisfies $w^2+w=0$ and is nonzero. The equality $w=1$ gives $A_0^2+A_0B_0+B_0^2=0$, where $A_0=\bar a+\bar a^{-1}$ and $B_0=\bar b+\bar b^{-1}$. If the larger index is at least seven, it supplies at least three distinct roots of this quadratic with the other variable fixed.

The remaining degrees are $3,5$, which we take in this order. Since $\bar D_5-\bar D_3=t^5$, Lemma~\ref{lem:lift4} applied to $(y-x)^2$ gives $10\delta=0$. Using $x$ as parameter, write
\[
 y=cx+\alpha x^2+\beta x^3+\lambda x^4+\mu x^5+\nu x^6+O(x^7).
\]
From $y^3-y\equiv x^5-3x^3+x\bmod4$ we have $(c,\alpha,\beta,\lambda,\mu,\nu)\equiv(-1,0,2,0,1,0)\bmod4$. In the basis $1,x,x^2,x^3,y-cx,x(y-cx),(y-cx)^2$ of $L(10I)$ the last three columns in orders four through six form the matrix
\[
 \begin{pmatrix}
 \lambda&\beta&\alpha^2\\
 \mu&\lambda&2\alpha\beta\\
 \nu&\mu&\beta^2+2\alpha\lambda
 \end{pmatrix}.
\]
Its determinant is $-\mu\beta^3\equiv8$ modulo $16$. No nonzero section vanishes to order seven. This contradiction finishes the proof of Theorem~\ref{th:infinite}.\qed

\section{Two classes for a nonconstant coefficient}\label{sec:two}

Let $C$ have genus $G$, let $O$ be the marked point and write $R=k[C\setminus\{O\}]$. Suppose $a=h(A)>0$, $F=Af$, $d=h(F)$ and $f\notin k$. For this section allow both orders of the coprime positive indices in the first tree. Put
\[
 M_{p,q}=i^{-q} Z_{p,q},\qquad
 \mathcal H_n=\{M_{p,q}: p+q=n,\ (p,q)=1,\ q\text{ even}\}
 \quad(n\ge3\text{ odd}).
\]
The first example is $\mathcal H_3=\{X^3+X\}$. Exchanging seeds in a presentation permits either ordering, as in Proposition~\ref{c-prop:tree}.

\begin{lemma}\label{lem:pointorder}
Let two signed first-tree polynomials have coprime degrees at least two. On the smooth joint curve the difference between the origin and infinity has order two if one degree is two, and infinite order otherwise.
\end{lemma}
\begin{proof}
First, for either ordering and for the seeds,
\begin{equation}\label{eq:m4}
 M_{p,q}\equiv D_{p+q}+2q S_{p+q-1}\pmod4 .
\end{equation}
This holds for the seeds and the first quadratic. If the parent indices are $\mathbf v,\mathbf w$ of degrees $a_1>b_1$ with second indices $j,l$, the recursion is
$M_{\mathbf v+\mathbf w}=M_{\mathbf v}M_{\mathbf w}-(-1)^l M_{\mathbf v-\mathbf w}$.
After subtracting $D_{a_1+b_1}$ and dividing by two the correction modulo two is
\[
 jS_{a_1-1}D_{b_1}+lS_{b_1-1}D_{a_1}
 -(j-l)S_{a_1-b_1-1}+lD_{a_1-b_1}.
\]
Inserting $X=z+z^{-1}$ reduces this to $(j+l)S_{a_1+b_1-1}$, proving \eqref{eq:m4}. The same recursion gives integrality, parity and zero constant term.

Theorem~\ref{g-separate} gives smoothness in the affine plane. Choose the ordering with odd second index for each odd degree, changing the coordinate by a fourth root of unity. For an even degree the second index is already odd. Cancel the common factor $i$ and absorb the remaining sign in an odd parameter. For two odd degrees, \eqref{eq:m4} and $XS_j=D_j+2S_{j-1}$ give Theorem~\ref{th:infinite} directly.

For degrees $n$ odd and $2m$ even the equation becomes
\[
 P(y)=M_{p,q}(s)=Q(s^2).
\]
Since $S_{2m}(s)=sS_m(s^2-2)$, the polynomial $Q$ has the congruence required in Theorem~\ref{th:infinite}. The quotient $P(y)=Q(x)$ is smooth in the affine plane, since a singular point would lift to one upstairs. For $m\ge2$ push the point difference down by $x=s^2$ and apply that theorem. For $m=1$ we have $s^2=P(y)$. The roots of $P$ are simple since $0$ is the critical value of the quadratic and the critical values are disjoint. The divisor of $y$ is twice the point difference, which cannot itself be principal on a curve of genus $(n-1)/2\ge1$.
\end{proof}

\begin{theorem}\label{th:two}
For a nonconstant coefficient in characteristic zero, $N_C(A,f)\le2$. Equality holds precisely when, for some odd $n\ge3$, $T\in\mathcal H_n$ and $g,z\in R$,
\begin{equation}\label{eq:two}
 f=Ag^2,\qquad Af=T(A^2z).
\end{equation}
The two outer degrees are then $2,n$.
\end{theorem}
\begin{proof}
Two classes give distinct coprime outer degrees by Theorem~\ref{g-sharp}. Both come from the first tree, with parameters divisible by $A$. These parameters give a finite map $\phi$ to the joint curve $B$. All zeros of $A$ map to $P_0=(0,0)$ and $O$ maps to infinity $I$. Thus
\[
 \divi\bigl(\Nm_{k(C)/k(B)}A\bigr)
     =\phi_*\divi(A)=a(P_0-I).
\]
Lemma~\ref{lem:pointorder} forces one degree to be two and $a$ to be even. Since every pair would have to include the quadratic class, there are at most two classes.

The quadratic presentation gives $F=w^2$ with $A\mid w$. Choose the odd presentation with even second index and absorb its sign in the parameter. Thus $F=T(v)$ and $A\mid v$. At a zero of $A$, simplicity of the root $0$ of $T$ gives $\ord v=2\ord w\ge2\ord A$. Hence $v=A^2z$. Conversely \eqref{eq:two} gives the quadratic and odd presentations with parameters $Ag/\sqrt{i}$ and $A^2z$, up to the allowed signs. Proposition~\ref{c-prop:tree} supplies both pairs.
\end{proof}

\subsection{The pointed cover and its divisor}
Fix $T\in\mathcal H_n$. Write $B_T$ for the smooth model of $w^2=T(v)$, $P=(0,0)$ and $I$ for infinity. Its genus is $(n-1)/2$, and
\[
 \divi(v)=2(P-I),\qquad \divi(dv/w)=(n-3)I.
\]
Here and below a pointed cover is totally ramified over the marked point of the target.

\begin{proposition}\label{prop:equalitycover}
All cases of equality arise from a degree $b$ morphism $\phi:C\to B_T$ and an effective divisor $E$ satisfying
\begin{equation}\label{eq:pointcov}
 \phi^*I=bO,\qquad 0\le E\le\phi^*P,\qquad E\sim aO,\quad a>0.
\end{equation}
Take $\divi(A)=E-aO$ and $f=\phi^*(w^2)/A$. One has
\begin{equation}\label{eq:bounds2}
 2\mid a,\quad 2\le a<b,\quad d=2nb,\quad 2G-1\ge b(n-2).
\end{equation}
Moreover $D=\phi^*P-E$ satisfies
\[
 0\ne[D-(b-a)O]\in\Jac(C)[2],\qquad
 \divi(\phi^*v/A^2)=2D-2(b-a)O.
\]
\end{proposition}
\begin{proof}
Use $w=Ag$ and $v=A^2z$ in Theorem~\ref{th:two}. Since $w$ has a simple zero at $P$, the zeros of $A$ give the required subdivisor. Conversely \eqref{eq:pointcov} implies both divisibilities in the theorem. The pole order and genus bound follow from the order of $w$ at $I$ and Riemann--Hurwitz at $O$. The norm gives evenness of $a$. The displayed class is $\phi^*[P-I]$. If it vanished, $\phi^*v$ would be a square and $\phi$ would factor through the connected unramified double cover obtained by adjoining $\sqrt v$ to $k(B_T)$. Its two points over $I$ contradict total ramification. In particular $E\ne\phi^*P$.
\end{proof}

\section{Hyperelliptic models and sharp bounds}\label{sec:hyp2}
\begin{theorem}\label{th:hyp2}
Suppose there exists a function with pole divisor $2O$. All equality cases in Theorem~\ref{th:two} are normalizations of
\begin{equation}\label{eq:hyp2}
 w^2=T(W(t)),\qquad A=A_0(t),\qquad f=T(W(t))/A_0(t),
\end{equation}
where $W,A_0\in k[t]$, $a=2s$, $s=\deg A_0\ge1$, $b=\deg W>2s$ is odd and $A_0^2\mid W$. Conversely every such model works. For fixed $T,b,s$ the genera are exactly the integers
\[
 \frac{b(n-2)+1}{2}\le G\le\frac{nb-1}{2}-s.
\]
If $a=2$ or $b=a+1$, the function of pole order two always exists. In the latter case $W$ may be taken to be $tA_0^2$.
\end{theorem}
\begin{proof}
For $a=2$ take $t=A$, and for $b=a+1$ take $t=\phi^*v/A^2$. In general choose a function $t$ with pole divisor $2O$. A general fibre of $t$ pushes down to a divisor in $|2I|$, the pencil spanned by $1,v$. Thus $\phi^*v=W(t)$ is a polynomial of degree $b$. We have $k(C)=k(t,w)$, since otherwise a rational curve dominates $B_T$. A single point over infinity forces $nb$ odd. On the squarefree model $y^2=J(t)$ with $\deg J=2G+1$ every term involving $y$ in the normal form has odd pole order at least $2G+1$. As $a<b\le2G-1$, $A$ lies in $k[t]$. The divisibility $A_0^2\mid W$ follows by taking valuations over every finite point. Conversely odd degree gives a connected quadratic cover with unique infinity. Regularity of $w/A_0$ follows from its square, so Theorem~\ref{th:two} applies.

Let $r=\sum_\xi\lfloor\ord_\xi(T(W))/2\rfloor$ over finite roots. Removing squares gives $G=(nb-1)/2-r$. The divisibility gives $r\ge s$, and simplicity of the roots of $T$ gives $r\le b-1$ by the ramification of $W$. To attain any such $r$, use the path of transpositions $(j\ j+1)$, $1\le j<b$. Place $s$ disjoint odd-index edges over zero. Among the remaining edges take any $r-s$, placing the odd-index ones over one nonzero root of $T$ and the even-index ones over another. Give all other edges separate branch values outside the roots. Each group consists of disjoint transpositions. Their product in any order is a $b$-cycle, since every edge joins two components of the preceding forest and merges their cycles. Put the inverse cycle at infinity. Riemann existence and Riemann--Hurwitz give a rational source and a polynomial $W$. The passage from $\C$ to $k$ is as in Lemma~\ref{g-monodromy}. Choose $A_0$ with simple zeros at the $s$ double roots over zero. The loss is exactly $r$.
\end{proof}

\begin{corollary}\label{cor:aheight}
In genus $G$ the positive values of $h(A)$ for which two classes occur on some pointed curve are exactly $2,4,\ldots,2G-2$, with the list empty for $G<2$. At fixed positive even $a$, allowing the genus to vary, the minimum of $h(f)$ is $5a+6$.
\end{corollary}
\begin{proof}
Use \eqref{eq:bounds2}. For the genus assertion take $n=3$, $b=2G-1$ and the lower endpoint of Theorem~\ref{th:hyp2}. For the height assertion take $n=3$, $b=a+1$.
\end{proof}

\begin{proposition}\label{prop:star}
The unique pointed genus-two curve supporting two classes with a nonconstant coefficient is the smooth model $(C_*,O_*)$ of
\[
 Y^2=(t-3)(t+1)(t^3-3t^2-4),\qquad O_*=\infty .
\]
Its pointed automorphisms are the identity and the hyperelliptic involution.
\end{proposition}
\begin{proof}
The bounds force $b=3$, $a=2$, $n=3$. Scale the target coordinates to give $w^2=v^3-v$. The cubic $v=W(t)$ has a multiple zero. The square loss is two, so a triple zero is impossible, since it would consume both finite ramification contributions for a loss of one. Normalize the double and simple zeros to $0,3$. The second critical point is $2$ and maps to $1$ or $-1$. Up to $(v,w)\mapsto(-v,iw)$ we obtain
\[
 v=t^2(t-3)/4,\qquad w=t(t-2)Y/8,\qquad w^2=v^3-v.
\]
For $A=t$, $f=iw^2/t$ the two representatives
\[
 (w/t,iw/t),\qquad (v/t,iv^2/t)
\]
have pole orders $(7,7)$ and $(4,10)$, all below $h(f)=16$. These identities can also be checked by substitution.

A pointed automorphism acts affinely on $t$ by $L(2O_*)$. In the coordinate $T_0=t-1$ the quintic is $T_0^5-7T_0^3-6T_0^2+12T_0+24$. Its roots have mean zero, so only a scaling can preserve them. The cubic and quadratic coefficients force the square and cube of that scaling to be one.
\end{proof}

\section{The locus of curves with two classes}\label{sec:modtwo}
Let $\mathcal E_G$ denote the locus in $\mathcal M_{G,1}$ on which there exist $A,f$ with $h(A)>0$ and $N_C(A,f)=2$. Use $\mathcal E_G^0$ for its image in $\mathcal M_G$.

\begin{theorem}\label{th:top}
For $G\ge2$ both loci are closed and their common dimension is
\[
 0\quad(G=2),\qquad 1\quad(G=3),\qquad 2G-7\quad(G\ge4).
\]
For $G\ge5$ each has a unique component of largest dimension. It parametrizes double covers of $C_*$ branched at $O_*$ and $2G-7$ further points, with the point over $O_*$ marked in the pointed case. Each of these components is birational to
\[
 \operatorname{Km}(\Jac C_*)\times\PP^{2G-9},
\]
where $\operatorname{Km}$ denotes the Kummer surface. In particular neither component is unirational.
\end{theorem}

\begin{proof}
The bounds \eqref{eq:bounds2} give finitely many choices of $n,T,b,a$. For a fixed target of positive genus and a fixed degree $b>1$, the incidence in Lemma~\ref{g-maps} is finite over smooth source curves. Indeed on a fixed source the tangent vector of a map belongs to $H^0(C,\phi^*T_{B_T})$. This vanishes for target genus at least two. For genus one it consists of translations, which must vanish since $\phi(O)=I$ and $d\phi_O=0$. With $\phi$ fixed, the coefficient of $z^{b-1}$ in $(z-\varepsilon c)^b$ forces the infinitesimal motion of $O$ to vanish as well. Properness now gives finiteness. In two relative symmetric powers prescribe $E$ and its effective complement with sum $\phi^*P$. This is proper with finite fibres. The condition $h^0(E-aO)\ge1$ is closed and equivalent to $E\sim aO$. This proves closedness and preservation of dimensions on forgetting the data, including the marking. These arguments can be carried out on an étale atlas, since the automorphism groups of the sources are finite.

For later use, the models of Theorem~\ref{th:hyp2} with fixed $T,b,s,G$ have dimension $G-(b(n-2)+1)/2$. Indeed at least $r=(nb-1)/2-G$ units of the finite ramification of $W$ occur over the roots of $T$. This leaves at most $b-1-r$ free branch values. For a fixed branch set there are finitely many covers up to affine change of the source and finitely many choices of $\divi_0(A_0)$. The path construction realizes every configuration of $b-1-r$ free values. Conversely the pointed source permits finitely many maps and $L(2O)$ recovers the line up to affine change. These are algebraic dimension counts, as one may make $W$ monic and centered, label roots, and stratify by multiplicities.

\smallskip
\noindent\emph{The case $k(C)=\phi^*k(B_T)(A)$.}
Let $u$ be the dimension of an irreducible family in moduli with this property at its geometric generic point. Choose a field $K_0$ of transcendence degree $u$ over $k$ carrying the generic data, allowing algebraic extension. Scale a function $A_1$ with the given divisor so that its norm has leading coefficient one at $I$ in a fixed parameter. Put $K=\overline{K_0(\lambda)}$ for a new transcendental $\lambda$ and $A=\lambda A_1$. The monic minimal polynomial of $A$ over $K(B_T)$ has degree $b$, with coefficients in $L(aI)\otimes_k K$, since every conjugate is integral away from $I$ and has valuation $-a/b$ at $I$. Their scalar coordinates generate a field of transcendence degree $u+1$. Indeed the leading term of the norm recovers $\lambda^b$. After adjoining $\lambda$ the polynomial for $A_1$ recovers the pointed source by normalization, hence defines its moduli point over the algebraic closure of the coefficient field.

Extend $\partial\in\operatorname{Der}_k(K,K)$ to $K(C)$ by fixing $k(B_T)$. The $K$-linear map
\[
 \partial\longmapsto \frac{\partial A}{A}\,\phi^*(dv/w)
\]
is injective. If $\partial A=0$, differentiating the monic polynomial yields a relation of degree less than $b$, so all coefficients and their scalar coordinates are killed. Separability gives $\partial=0$.

At a point of local degree $j$ choose a rational function $q$ on the target defined over $k$ and unramified there, using coordinates on a smooth affine chart. Take a completed parameter $z$ such that $q=c+z^j$. The derivation differentiates coefficients and adds
$-(\partial c)/(jz^{j-1})\,d/dz$, as this rule fixes $q$ and extends uniquely by separability. At a unit of $A$ the possible pole of order $j-1$ is cancelled by the pulled-back differential. At every zero or pole of $A$ the target point is constant, so $\partial c=0$ and $\partial A/A$ is regular. At $O$ the differential has order $b(n-2)-1$. With $M=(b(n-2)-1)O$, Clifford's theorem therefore gives
\begin{equation}\label{eq:derbound}
 u+1\le h^0(K_C-M)\le 1+\frac{2G-1-b(n-2)}2 .
\end{equation}
In particular $u\le G-2$. For $G\ge4$ one has $u\le G-3$, since $b(n-2)<5$ forces $n=3$, $b=3$ or $4$ and $a=2$. Theorem~\ref{th:hyp2} then forces $b=3$ and $G\le3$.

\smallskip
\noindent\emph{Passage to an intermediate curve.}
Otherwise let $C'$ be the curve of the field generated by $k(B_T)$ and $A$, with $[k(C):k(C')]=l\ge2$, over the geometric generic field of constants. The marking descends, and valuations give \eqref{eq:pointcov} on $C'$. The genus $G'$ is at least two. Applying the preceding bound on $C'$ and counting branch points away from its marked point bounds the dimension by
\[
 G'-2+2G-1-l(2G'-1)
   =2G-7-(l-2)(2G'-1)-3(G'-2).
\]
For fixed source of the lower map and fixed branch values there are only finitely many upper covers. Genus two was treated in Proposition~\ref{prop:star}. In genus three $n=b=3$, $s=1$ realizes dimension one. For $G\ge4$ the bound $2G-7$ is attained by double covers of $C_*$ branched at $O_*$ and $r=2G-7$ further points. Such covers exist by divisibility of the Jacobian, with finitely many square roots for each branch divisor. Pullback preserves \eqref{eq:pointcov}. For $G\ge5$ only $l=2$, $G'=2$ can attain this dimension.

\smallskip
\noindent\emph{The largest component.}
For $G\ge5$ the double covers are parametrized over the fixed target by an open subset of the projective bundle of lines
\[
 L\in\Pic^{G-3}(C_*),\qquad
 [s]\in\PP H^0(C_*,L^{\otimes2}(-O_*)).
\]
The divisor of $s$ must be reduced and avoid $O_*$. The trace splitting gives the algebra $\OO_{C_*}\oplus L^{-1}$ with multiplication specified by the corresponding section of $L^2$. The vector bundle has rank $r-1$ by Riemann--Roch since $r\ge3$. This proves irreducibility.

For a general branch set its stabilizer in $\Aut(C_*)$ is trivial, and it meets the orbit of $O_*$ only at $O_*$. This follows by varying the other points and using finiteness of the group. The normalizer of the deck involution $\sigma$ in $\Aut(C)$ is then $\langle\sigma\rangle$. For another such involution $\tau\ne\sigma$, the product $\sigma\tau$ cannot have even order, since its middle power would centralize $\sigma$ and be an involution distinct from it. Indeed a cyclic group cannot contain two distinct involutions. In odd order a power of $\sigma\tau$ conjugates $\tau$ to $\sigma$. Thus on the abstract source every other presentation agrees up to a source automorphism and an automorphism of the quotient fixing $O_*$, by the orbit condition. This also identifies the marked ramification points. The generic fibres in either moduli problem are exactly the orbits of $\Aut(C_*,O_*)$.

By Proposition~\ref{prop:star} this group acts by inversion on $J=\Jac(C_*)$ after subtracting $(G-3)O_*$. Its action lifts linearly to the vector bundle, since the Poincaré bundle rigidified at $O_*$ is preserved by simultaneous pullback, with the rigidified isomorphism squaring to the identity. Off $J[2]$ the bundle descends by finite étale descent. Trivializing on a dense open proves the birational description in characteristic zero. A translation-invariant two-form on $J$ is invariant under inversion and extends on resolving the quotient singularities, as seen in coordinates $x^2,y/x$ from $dx\wedge dy=\tfrac12d(x^2)\wedge d(y/x)$ for anti-invariant parameters $x,y$. Unirationality would give a nonzero regular two-form on projective space by pullback and extension across codimension two, which is impossible.
\end{proof}

\begin{corollary}\label{cor:generic}
For $G\ge5$ the general curve of the largest component is nonhyperelliptic. Every equality presentation there has
\[
 n=3,\qquad b=6,\qquad h(A)=4,\qquad h(Af)=36,\qquad h(f)=32.
\]
\end{corollary}
\begin{proof}
The dimension bound applies to every incidence dominating the component. Each presentation descends with degree two to genus two, where the numerical data are forced. A hyperelliptic involution would be central, hence equal to the deck involution by the normalizer calculation, contradicting the genus of its quotient.
\end{proof}

\section{Counting the extremal pointed curves}\label{sec:extreme}

We count isomorphism classes of pointed sources, with the map, the coefficient and the representatives all forgotten. The issue is that a Hurwitz count initially counts maps. A differential determines the polynomial map up to sign at the lower genus endpoint.

\begin{lemma}\label{lem:uniqueext}
Fix odd $n,b\ge3$ and $2G-1=b(n-2)$. On a fixed pointed hyperelliptic curve with a function $t$ of pole divisor $2O$, any two models \eqref{eq:hyp2} with these degrees have the same $T\in\mathcal H_n$ and the same $W$ up to sign, once $t$ is fixed.
\end{lemma}
\begin{proof}
Both maps are unramified away from $O$ by equality in Riemann--Hurwitz. The pullbacks of $dv/w$ have divisor $(2G-2)O$, so their ratio is constant. Squaring and cancelling $dt^2$ gives
\begin{equation}\label{eq:rat}
 \frac{(W_1')^2}{T_1(W_1)}
        =c\,\frac{(W_2')^2}{T_2(W_2)},\qquad c\in k^\times .
\end{equation}
Let $\lambda$ be the ratio of leading coefficients of $W_2,W_1$. If $W_2/\lambda-W_1$ is nonzero, write $W_2/(\lambda W_1)=1+\alpha t^{-l}+O(t^{-l-1})$ with $\alpha\ne0$, $1\le l\le b$. Since the $T_j$ are centered, $T_j(W_j)/W_j^n=1+O(t^{-2b})$. After matching the leading terms in \eqref{eq:rat}, the coefficient of $t^{-l}$ in the quotient is
\[
 \bigl(2(1-l/b)-n\bigr)\alpha ,
\]
which cannot vanish. Thus $W_2=\lambda W_1$ and $T_2(\lambda X)=\lambda^nT_1(X)$.

Every odd-degree $M_{p,q}$ has linear coefficient $\pm1$. Indeed the product of the parents has order at least two at zero, and the discarded polynomial has smaller odd degree, so induction reaches a linear seed. Hence $\lambda^{n-1}=\pm1$. The coefficient of degree $n-2$ is $-(p-q)$ also in the reversed ordering, by the recursion of Lemma~\ref{lem:pointorder} or by exchanging seeds. Therefore $\lambda^2$ is a rational root of unity and the two differences $p-q$ agree up to sign. Since the second indices are both even and the first indices odd, reversal is impossible. The indices coincide, so $\lambda^2=1$.
\end{proof}

For odd $b=2m+1$ and $n=2h+1$ define, for $0\le j\le m$, $k_j=b-j$ and
\begin{align}
 U_j&=\frac{\binom{k_j}{j}}{b k_j}
 \left(\binom{(n-2)b+j}{k_j-1}
        +2\binom{(n-2)b+j}{k_j-2}\right),\label{eq:uj}\\
 V_{2l}&=\frac{h}{m-l}\binom{m-l}{l}
          \binom{hb-(m-l)-1}{m-l-1},\qquad V_{2l+1}=0 .\label{eq:vj}
\end{align}

\begin{theorem}\label{th:extcount}
Let $n,b\ge3$ be odd, $2G-1=b(n-2)$ and $1\le s\le m$. The number of pointed isomorphism classes in genus $G$ admitting \eqref{eq:hyp2} with these degrees and $h(A)=2s$, as $T$ varies over $\mathcal H_n$, is
\begin{equation}\label{eq:extcount}
 \frac{\varphi(n)}4 \sum_{j=s}^m (U_j+V_j),
\end{equation}
where $\varphi$ is Euler's totient. For $s=1$ the formula counts all sources with these numerical data, without a hyperellipticity assumption.
\end{theorem}
\begin{proof}
At this genus the square loss in Theorem~\ref{th:hyp2} is $b-1$. A point of multiplicity $e>1$ over a root contributes $\lfloor e/2\rfloor\le e-1$, with equality only for $e=2$. Thus every finite critical point is simple and maps to a root of $T$. Write $j$ for the number of double zeros of $W$. A coefficient of degree $s$ on the line exists exactly when $j\ge s$.

Fix $T$ and first count $W$ up to affine precomposition. As in the enumeration of minimal factorizations of a long cycle \cite{GJ}, choose fixed peripheral loops about the $n$ roots. Each finite permutation is a product of disjoint transpositions. The $b-1$ transpositions form a tree on the $b$ sheets by transitivity, with adjacent edges of distinct colours. Conversely the product is a full cycle by the forest argument, so every such tree gives a polynomial by Riemann existence. Simultaneous conjugacy amounts to forgetting vertex labels. A colour-preserving automorphism fixes the centre of the tree. In the case of a central edge it cannot exchange the two halves, since $b$ is odd. Fixing a vertex forces the entire tree to be fixed by the colouring.

Use $x$ for vertices and $y$ for edges of colour zero. The series $D$ for a branch entered by a specified nonzero colour and the series $R$ for a vertex-rooted tree satisfy
\[
 D=x(1+D)^{n-2}\bigl(1+yx(1+D)^{n-1}\bigr),\qquad R=D(1+D).
\]
Indeed a branch entered by colour zero has series $x(1+D)^{n-1}$. Replace $yx$ by an independent variable and apply Lagrange inversion in $x$. Extracting $[x^b y^j]R$ and dividing by the $b$ possible roots gives \eqref{eq:uj}.

By Lemma~\ref{lem:uniqueext} one must next quotient by $W\mapsto-W$. We count its fixed classes directly on polynomials, avoiding any assumption on how the chosen peripheral loops transform. If $W$ is equivalent to $-W$, center it to obtain $W(\alpha t)=-W(t)$ with $\alpha^b=-1$. For $\alpha$ of order $2d$, all exponents are $d\bmod 2d$, and $d\mid b$. If $d>1$ then the zero at the origin has multiplicity at least three. Hence the fixed classes are exactly the odd polynomials up to scaling of the source.

For an odd $W$ put $Q(t^2)=W(t)^2$. Over zero the degree $b$ polynomial $Q$ has one simple root, $m-2l$ double roots and $l$ quadruple roots, with $j=2l$. Its remaining finite ramification is simple over the $h$ distinct squares of the nonzero roots of $T$. Conversely place the unique simple root of such a $Q$ at zero. Taking the square root of $Q(t^2)$ gives an odd polynomial with the required ramification. The two signs are identified by $t\mapsto-t$, and source scalings lift under squaring.

For clarity we count the quotient polynomials. Contract the cycles of the permutation at zero to vertices, retaining their cyclically ordered letters. The remaining transpositions join these vertices in a tree by transitivity and the edge count. Root it at the unique singleton. A vertex with $2d$ letters entered by a specified edge has $2dh-1$ available pairs of letter and colour, since the incoming edge specifies the starting letter. Thus the series of a branch and of the rooted tree are
\[
 B=x(1+B)^{2h-1}+x^2y^2(1+B)^{4h-1},\qquad (1+B)^h .
\]
Here $x$ records half the number of letters away from the singleton and $y$ records double zeros of $W$. This also gives a direct inverse construction of the permutations. Lagrange inversion with $xy^2$ treated as an independent variable yields \eqref{eq:vj}. In particular the fixed count has no odd $j$ term.

There are $\varphi(n)/2$ possible indices since exactly one of a reversed pair has even second index. No two yield the same pointed source by Lemma~\ref{lem:uniqueext}. Conversely affine precomposition and sign preserve the pointed source, the latter by scaling $w$ by $i$. Averaging over the two signs proves \eqref{eq:extcount}. When $s=1$, $A$ itself has pole order two.
\end{proof}

\begin{corollary}\label{cor:maxf}
In genus $G\ge2$, among two-class equations with $h(A)>0$ the greatest possible $h(f)$ is $12G-8$. The number of pointed curves attaining it is
\[
 \frac12\left(\frac{3\,\mathrm{Cat}_{2G-1}}{2G+1}
                       +\mathrm{Cat}_{G-1}-2\right),
 \qquad \mathrm{Cat}_k=\frac{1}{k+1}\binom{2k}{k}.
\]
In particular the number is asymptotic to
$\displaystyle\frac{3\,4^{2G-1}}{2\sqrt{\pi}(2G-1)^{5/2}}$.
\end{corollary}
\begin{proof}
By \eqref{eq:bounds2}, $h(f)=2nb-a\le2n(2G-1)/(n-2)-2\le12G-8$. Equality forces $n=3$, $b=2G-1$ and $a=2$, and Theorem~\ref{th:hyp2} realizes it. In the proof of Theorem~\ref{th:extcount} set $y=1$. Then $D=x(1+D)^2$ and $R=x(1+D)^3$. Thus $[x^b]R/b=3\,\mathrm{Cat}_b/(b+2)$. Also $B=x(1+B)+x^2(1+B)^3$ has $1+B$ equal to the Catalan series by substitution and uniqueness. Exactly one class in each count has $j=0$, as follows from \eqref{eq:uj} and \eqref{eq:vj}. Stirling's formula gives the asymptotic.
\end{proof}

For $s=1$ the first values of \eqref{eq:extcount} are
\[
 \begin{array}{c|rrrrr}
 n\backslash b&3&5&7&9&11\\\hline
 3&1&9&73&669&6803\\
 5&4&196&9784&530562&30823340\\
 7&9&1101&143184&20155905&3012950766
 \end{array}
\]
These are counts of pointed curves. A point of this finite locus can also lie on a positive-dimensional family with different numerical data.

\section{An extremal family over the Gaussian rationals}\label{sec:cyclotomic}

We give an arithmetic refinement for a particular family of source curves. Its underlying elliptic covers occur in the work of Rubinstein-Salzedo \cite[Theorem~3]{RS}. The question here concerns all the coefficients for which both completions of a specified entry survive division.

Let $G\ge2$, $b=2G-1$, $K=\Q(i)$, and write $C_b^{\rm Ch}$ for the Chebyshev polynomial defined by $C_b^{\rm Ch}((u+u^{-1})/2)=(u^b+u^{-b})/2$. Set
\begin{equation}\label{eq:chebmodel}
 v=-\frac{1+C_b^{\rm Ch}(1+2z)}2,\qquad w^2=v^3-v,\qquad F=iw^2 .
\end{equation}
Write $C$ for the smooth projective model, with $O$ the point at infinity. For $d>1$ dividing $b$, define
\[
 R_d(z)=\prod_{\substack{\zeta\ \mathrm{of\ order}\ 2d\\
                         \mathrm{modulo\ inversion}}}
 \left(z-\frac{\zeta+\zeta^{-1}-2}{4}\right).
\]

\begin{theorem}\label{th:cyclo}
The curve in \eqref{eq:chebmodel} is geometrically integral of genus $G$ with one rational point above infinity. The entry $F$ has precisely two geometric normalized classes, both represented over $K$. Among nonconstant $A\in K[C\setminus\{O\}]$ with $f=F/A$ regular away from $O$, those giving two classes are exactly
\[
 A=c\prod_{d\in S}R_d(z),\qquad
 c\in K^\times,\qquad \varnothing\ne S\subseteq\{d>1:d\mid b\}.
\]
Both classes have $K$-rational representatives. Consequently the generating polynomial for these coefficients up to scaling, weighted by pole order, is
\[
 \prod_{\substack{d\mid b\\d>1}}\bigl(1+X^{\varphi(d)}\bigr)-1.
\]
On this family with the prescribed $F$, the extremal value $h(f)=12G-8$ occurs over $K$ exactly when $3\mid 2G-1$.
\end{theorem}
\begin{proof}
Under $1+2z=(u+u^{-1})/2$ the zero equation for $v$ is $u^b=-1$. The solution $u=-1$ gives a simple root $z=-1$ and the other inverse pairs give double roots. Indeed $2+u^b+u^{-b}=(u^b+1)^2/u^b$, and the map from $u$ to $z$ ramifies at $u=\pm1$. Similarly the fibre $v=-1$ has one simple root at zero and $(b-1)/2$ double roots. These fibres exhaust the finite ramification of $v$. In particular the fibre $v=1$ is simple. The square loss of $v^3-v$ is $b-1$, giving genus $(b+1)/2$ and one point over infinity. We have
\[
 h(z)=2,\quad h(v)=2b,\quad h(w)=3b,\quad h(F)=6b .
\]
The normalized pairs are $(w,iw)$ and $(v,iv^2)$. They have degrees two and three in the sense of Proposition~\ref{c-prop:tree}. A third class would contradict Theorem~\ref{g-multi}, since $h(F)=6(2G-1)$ and the expression $r-1-\sum 1/n_j$ for three coprime degrees is greater than $1/6$.

Both classes survive exactly when $A$ divides $w$ and $v$. In this case \eqref{eq:bounds2} with $n=3$ gives $h(A)<b$, so $A$ belongs to $K[z]$ by the pole orders in the squarefree hyperelliptic model. At zeros of $v$, $\ord v=2\ord w$. Thus the simultaneous divisibility is equivalent to $A^2\mid v$ in $K[z]$, by comparison on each finite fibre. The double roots of $v$ are precisely the roots of the $R_d$. Each $R_d$ is irreducible over $\Q$ of degree $\varphi(d)/2$, by the action of the cyclotomic Galois group modulo inversion. This degree is unchanged over $K$ since the real cyclotomic field meets $K$ in $\Q$. Each factor has pole order $\varphi(d)$. This proves the product formula. A factor of pole order two occurs exactly for $d=3$ among odd $d>1$, and then $R_3=z+1/4$.
\end{proof}

For example $b=15$ gives $(1+X^2)(1+X^4)(1+X^8)-1$, so all the even heights from two to fourteen occur exactly once up to scalar. For $b$ prime only the largest coefficient height $b-1$ occurs. The latter statement concerns this fixed entry over $K$.

\begin{remark}[Comparison with the elliptic covers of Rubinstein-Salzedo]
In \cite[Theorem~3]{RS} take the parameter $1/2$ and denote the source coordinate by $x$ and the elliptic coordinates by $U,Y$. Then
\[
 U=\frac{x^b}{J(x)^2},\qquad
 J(x)=\sum_{r=0}^{G-1}\binom b{2r}(x+1)^r,\qquad
 Y^2=U(U+1)(U+1/2).
\]
Over the algebraic closure put $z=1/x$, $v=-1-1/U$ and $w=\sqrt{-2}\,Y/U^2$. The binomial expansion of $(\sqrt{1+z}+\sqrt z)^b-(\sqrt{1+z}-\sqrt z)^b$ gives
\[
 z^bJ(1/z)^2=\bigl(C_b^{\rm Ch}(1+2z)-1\bigr)/2 .
\]
Thus these substitutions give \eqref{eq:chebmodel}. Since $w$ generates the quadratic extension of the $z$-line, the source models agree geometrically. When $b=3$ the change $t=-1-4z$ gives $v=t^2(t-3)/4$ from Proposition~\ref{prop:star}. The Markoff conditions select a specific fibre over a two-torsion point and the admissible subdivisors of its pullback.
\end{remark}

\section{Bounds and equations for the irreducible components}\label{sec:effective}

The construction of Theorem~\ref{th:top} leaves open the smaller components. Two finite procedures are useful here. The first discards impossible numerical data before writing equations. The second compares all the remaining images in a common space of embedded curves.

\begin{proposition}\label{prop:genbound}
Suppose \eqref{eq:pointcov} holds and $k(C)=\phi^*k(B_T)(A)$. Then
\[
 G\le\frac{b(n-1)}2+
 \frac{(a-1)(b-a-1)-(\gcd(a,b)-1)}2 .
\]
In particular any family in moduli with this generation property at its generic point has dimension at most $\lfloor G+\tfrac12-\sqrt{2G}\rfloor$.
\end{proposition}
\begin{proof}
The map $(\phi,A)$ is birational onto its image in $B_T\times\PP^1$. Its image has arithmetic genus $b(n-1)/2+(a-1)(b-1)$ by adjunction. At $(P,0)$ each branch has the order of $A$ at most the order of a parameter pulled back from $P$. Thus the multiplicity is the sum of the orders of $A$, namely $a$. Blowing up subtracts $\binom a2$ from the arithmetic genus.

There is one branch at $(I,\infty)$, with orders $a,b$. While these are unequal, a blowup replaces the larger order by the difference and subtracts the binomial coefficient of the smaller order taken two at a time. At equal orders $d_0=\gcd(a,b)$ blow up once more. The total decrease there is
\[
 \frac{(a-1)(b-1)+d_0-1}{2}.
\]
Indeed replacing $b$ by $b-a$ for $b>a$ reduces the expression by $\binom a2$, and the formula agrees at equal orders. Further singularities can only lower the normalization genus. This gives the first assertion. Put $s=b(n-2)\ge b$. Then $G\le s+(s-2)^2/8=(s+2)^2/8$. Substitute $s\ge\sqrt{8G}-2$ into \eqref{eq:derbound}.
\end{proof}

\begin{proposition}\label{prop:components}
For each $G\ge2$ there is a finite procedure over $\overline{\Q}$ to determine the irreducible components and their dimensions for both $\mathcal E_G$ and $\mathcal E_G^0$. The procedure also decides whether any specified finite collection of the extremal points in Theorem~\ref{th:extcount}, given by algebraic models, lies on a positive-dimensional component.
\end{proposition}
\begin{proof}
Use \eqref{eq:bounds2} to enumerate $n,T,b,a$. Every $T$ has integer coefficients and there are finitely many indices. Work in the Hilbert scheme of curves with polynomial $(6G-6)t+1-G$ in $\PP^{N-1}$, $N=5G-5$. Restrict to smooth connected nondegenerate curves with $\OO_C(1)\simeq\omega_C^{\otimes3}$. This last condition is the existence of a nonzero section of a line bundle of degree zero. Riemann--Roch gives $h^0(3K_C)=N$, so the embedding is complete. This is an effective locally closed locus. For the construction of equations for the Hilbert scheme see \cite{HS}. Smoothness is tested by the Jacobian criterion and proper projection. On the smooth locus connectedness is tested by $h^0(\OO_C)=1$. Cohomology dimensions are determined by ranks of differentials in finite complexes on affine charts of the base, using graded resolutions and cohomology on projective space.

Take the universal curve over this locus to include a point $O$. For $0\le j\le 2nb$ compute the spaces $V_j=L(jO)$ on strata of constant ranks. One explicit method uses the exact sequence from $\OO_C$ to $\OO_C(jO)$ and the connecting map from principal parts of lengths $j$ to $H^1(C,\OO_C)$. Refining the strata to trivialize the bundles permits ordinary matrix coordinates. Multiplication on the spaces is induced by multiplication of sections of the relative line bundles. On each chart impose
\[
 A\in V_a,\qquad z\in V_{2b-2a},\qquad u\in V_{nb-a},
 \qquad (Au)^2=T(A^2z)
\]
with exact pole order in each space. These are polynomial equations and nonvanishing conditions, and they express precisely \eqref{eq:pointcov} by Theorem~\ref{th:two}. Eliminate the three functions. For the unpointed problem eliminate the marking as well. Take the union over all charts, strata and numerical choices before taking relative closure in the smooth tricanonical locus. Elimination here means constructible projection, or equivalently taking closure of each projected locally closed piece by saturation and elimination and then intersecting with the given open charts. The two total images are already relatively closed by Theorem~\ref{th:top}. In particular this last operation compares strata with different pole semigroups.

Finally compute the geometric irreducible components, identifying the closures on overlaps. The tricanonical presentation over the moduli stack is a projective frame bundle with group $\operatorname{PGL}_N$. Indeed the relative tricanonical series is locally free and compatible with base change, and choosing projective coordinates gives precisely such a frame. The preimage of each irreducible component is irreducible since this smooth surjection is open with geometrically irreducible fibres. Thus these are exactly the components sought, with $N^2-1$ subtracted from their dimensions. Passing to coarse moduli does not change this calculation since the stabilizers are finite. Membership is now tested on any tricanonical frame. No bound on the practical cost of these eliminations is asserted.
\end{proof}

\clearpage
\part{Changes under pointed covers}

\section{New classes and the degree of a cover}
We return to the notation of Section~\ref{c-sec:intro}, with base $(B,J)$, $K=k(B)$ and a pointed cover $(C,O)\to(B,J)$ of degree $b$.
A class on $C$ is \emph{new} if it is not pulled back from $B$. Its \emph{outer degree} is
\begin{equation}\label{c-eq:n}
 n=\frac{bd}{\gcd(h_O(Ax),h_O(Ay))}.
\end{equation}
This number is unchanged by further pointed pullback. It is the degree of a polynomial $T$ in a presentation $F=T(u)$ obtained by Vieta descent. We use the two families $Z_{p,q},P_{p,q}$ defined in Section~\ref{c-sec:descent}, with either sign allowed.

\begin{theorem}\label{c-th:first}
Suppose $a>0$. Form the following finite list on $B$. For each signed polynomial $T=\pm Z_{p,q}$ of degree $2m$ write $T(X)=Q(X^2)$. Retain the functions
\begin{equation}\label{c-eq:listintro}
 v\in A^2R,\qquad Q(v)=F,\qquad m\mid d,\qquad d/m\text{ odd}.
\end{equation}
Then $N_C(A,f)-N_B(A,f)$ is one if $\pi$ factors through one of the covers $K(\sqrt v)/K$ and zero otherwise. In the former case the new class has outer degree $2m$.
\begin{enumerate}
\item If $d$ is even, at most one quadratic extension occurs in this list.
\item If $d$ is odd, the list is nonempty exactly when $A\mid f$. In that case $K(\sqrt F)$ occurs, and its branch locus contains the branch locus of every other member.
\end{enumerate}
\end{theorem}

In particular the field generated by a new solution over $K$ can have degree two even when its outer degree is arbitrarily large. In Example~\ref{c-ex:gap} the cover defined by $\sqrt F$ has arbitrarily large genus while another double cover giving a class is rational.

For constant $A$ there are also extensions of degree $n$ obtained from $T(X)-F$ when $(n,d)=1$. Section~\ref{c-sec:list} specifies the complete list in both cases. For fixed $b$, only entries of degree dividing $b$ over $B$ are needed. We distinguish the outer degree $n$ from the degree $e$ of an entry over $B$.

\begin{theorem}\label{c-th:second}
Choose finitely many entries from the list of Theorem~\ref{c-th:list}, with pairwise coprime outer degrees $n_1,\ldots,n_l$. Let $X$ be the smooth projective model of their compositum over $B$ and set $E=\prod_i e_i$. For the empty choice take $X=B$ and $E=1$. There is a pointed cover $C\to B$ of degree $b$ and genus $G$ carrying exactly the chosen new classes if and only if $E\mid b$ and, for $r=b/E$,
\begin{equation}\label{c-eq:genus}
 \begin{cases}
 G=g_X,&r=1,\\
 s=2G-1-r(2g_X-1)\ge0,&r>1 .
 \end{cases}
\end{equation}
Every possible set of new classes arises this way. For fixed data the locus of these covers over the fixed target has dimension $s$ for $r>1$, and zero for $r=1$.
\end{theorem}

Here an entry specifies a cover over $B$ and the class it carries, up to isomorphism over $B$. Its occurrence means that the cover factors through this entry. The theorem gives a finite procedure for the possible counts at prescribed $b,G$. The necessity of the genus inequality follows from Riemann--Hurwitz. For sufficiency one has to exclude additional classes. This requires a separate argument when there is no branch point available away from the marked point.

\section{Which extensions give new classes?}\label{c-sec:list}

We use smooth projective models of fields throughout. For any cover as in the introduction, pullback of classes is injective, since function fields embed and all heights are multiplied by the degree.

\begin{theorem}\label{c-th:list}
All new classes on pointed covers are obtained by factoring through an entry in the following list. Each entry itself carries exactly one new class.
\begin{enumerate}
\item For $a=0$, take a signed polynomial $T$ of degree $n\ge2$ with $(n,d)=1$. Use the field
\[
 K(u),\qquad T(u)=F,\qquad e=[K(u):K]=n .
\]
\item Take a signed $Z$ polynomial $T(X)=Q(X^2)$ of degree $n=2m$ with $m\mid d$ and $d/m$ odd. Use
\[
 K(u),\qquad u^2=v,\quad v\in A^2R,\quad Q(v)=F,\qquad e=2 .
\]
For $a=0$ take $m>1$ here, since $m=1$ already occurs in the first part when $d$ is odd.
\end{enumerate}
Identify isomorphic entries over $B$. A given class realizes just one entry up to this identification. For any fixed cover degree $b$ the list restricted by $e\mid b$ is finite.
\end{theorem}
\begin{proof}
Take an upstairs presentation $F=T(u)$, with the sign included. The extension generated over $K$ by the representative equals $K(u)$ by Proposition~\ref{c-prop:tree}. If $u\in K$, it is regular away from $J$, and the divisibility condition descends by comparing orders at points above each zero of $A$. Thus a class is new exactly when $e=[K(u):K]>1$.

Apply Lemma~\ref{c-lem:block} in $k(C)$ to $K$ and $k(u)$. With $g=\gcd(n,d)$ we get
\begin{equation}\label{c-eq:edegree}
 e=n/g,\qquad K\cap k(u)=k(D(u)),\qquad T=S\circ D,\quad \deg D=e .
\end{equation}
If $1<g<n$, Yan's decomposition theorem forces $T$ to be of type $Z$ and $D$ to be affine in $X^2$. Thus $e=2$, $m=g$, $d/m$ is odd and $v=u^2\in K$. The regularity and divisibility of $u/A$ imply $v\in A^2R$.

If $g=1$, the equation $T(X)-F$ has full degree $n$ over $K$ as a minimal equation. For $a=0$ this gives the first part. Suppose $a>0$. Then $T$ is of type $Z$. At a zero $P$ of $A$, every conjugate of $u$ has positive order at a fixed place over $P$ in the normal closure. Indeed each such order is obtained from a place on $K(u)$ where $u/A$ is regular. Reducing the monic minimal equation at $P$ now gives $T(X)/\ell=X^n$ over $k$, where $\ell$ is its leading coefficient. The coefficient $-(p-q)$ excludes $n>2$. Thus $n=2$ and we are in the second part.

Conversely, in the first part take any root. At a place over $J$ of ramification index $e'$ it has pole order $e'd/n$. Coprimality forces $n\mid e'$. This proves irreducibility, total ramification and uniqueness of the pole. In the second part $h(v)=d/m$ is odd, so adjoining its square root defines a pointed double cover, and $u/A$ is regular off the marked point. In both cases the presentation gives a class whose outer degree does not divide $d$, so it is new.

Since $e\mid n$, a second new class on this same entry would have extension degree greater than one dividing $e$ and outer degree coprime to $n$, contradicting~\eqref{c-eq:edegree}. The generated field is unchanged by the equivalences on pairs. On any fixed cover two embeddings of the same entry have the same image by Lemma~\ref{c-lem:block}, and the same class by Proposition~\ref{c-prop:coprime}. Finally $n\mid bd$ and each equation for $v$ has only finitely many roots.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c-th:first}]
Only the second part of Theorem~\ref{c-th:list} occurs. Two new classes would both have even outer degree, contradicting Proposition~\ref{c-prop:coprime}.

If $d$ is even, every possible $m$ is even. For $m>1$ the polynomial $Q$ is indecomposable, since a proper decomposition composed on the right with $X^2$ would give a right factor of degree greater than two for $T$. If $Q_1(v_1)=Q_2(v_2)=F$, Lemma~\ref{c-lem:block} gives a common left factor of degree $\gcd(m_1,m_2)>1$. Indecomposability forces $m_1=m_2$, and $v_1,v_2$ are affine transforms of one another. They vanish at a common zero of $A$, so they differ by a scalar. They define the same quadratic extension.

For odd $d$, any entry requires $A^2\mid F$ since $Q(0)=0$. Conversely $T=\ii X^2$ gives an entry when $A^2\mid F$. For every odd $m$, the root $0$ of $Q$ is simple. Indeed by \cite[Lemma~2]{Yan} the reduction of $Z_{p,q}$ modulo $1+\ii$ is the Dickson polynomial $D_{2m}$ defined by $D_0=2,D_1=X,D_{j+1}=XD_j-D_{j-1}$. Here $D_{2m}=D_m^2-2$ and the linear coefficient of $D_m$ is $(-1)^{(m-1)/2}m$, by the recurrence. The quadratic coefficient of $T$ therefore survives reduction. At every zero of $v$ one has $\ord_P F=\ord_P v$. Both extensions ramify at $J$, so the odd-order places of $v$ are among those of $F$.
\end{proof}

\begin{corollary}\label{c-cor:extra}
For $a>0$, every pointed cover of odd degree preserves the count. For $a=0$,
\[
 N_C-N_B\le \#\{p\text{ prime}:p\mid b,\ p\nmid d\}
                  +\1_{2\mid b,\ 2\mid d}.
\]
If $d$ is odd the bound for $a=0$ is attained for every $b$ when the genus may vary. If $d$ and $b$ are even, the exact maximum is the displayed bound when there is an entry of the second kind, and one less otherwise. When $d$ is even and $b$ odd, the displayed bound is attained.
\end{corollary}
\begin{proof}
Each entry of the first kind uses a different prime divisor of $b$ not dividing $d$. There can be at most one entry of the second kind. For odd $d$ its presence excludes every even degree of the first kind, so we may charge it to the prime $2$. Choose an entry of prime outer degree for each prime in the first count. If $d$ is even, an available entry of the second kind has outer degree supported on the primes of $d$, so it is compatible with all these choices. Theorem~\ref{c-th:second}, proved below, gives attainment.
\end{proof}

\begin{corollary}\label{c-cor:galois}
On a Galois pointed cover in characteristic zero at most one class is new, even for constant $A$. Its field over $K$ is quadratic.
\end{corollary}
\begin{proof}
The Galois group equals its inertia group at $O$, hence is cyclic. It fixes every class by Proposition~\ref{c-prop:coprime}. Each class has four representatives, since $U=\pm V$ is excluded by evaluation at $F=\pm2$ with the corresponding sign. The Galois group acts by translations of the group generated by simultaneous negation and interchange, which has exponent two. Its image has order at most two. A new class therefore has $e=2$, and its outer degree is even.
\end{proof}

\section{Prescribing the new classes and the genus}\label{c-sec:genus}

\subsection{The compositum and its ramification}
Let $Y_i\to B$ be the entries chosen in Theorem~\ref{c-th:second}. Since $e_i\mid n_i$, their degrees are pairwise coprime. The degree of the compositum is at most $\prod_i e_i$ and is divisible by every $e_i$. The same divisibilities hold for the ramification index of each place over $J$, so there is precisely one such place and $X\to B$ is pointed. The tensor product of the fields is a field, hence $X$ is independent of the choices of embeddings up to $B$-isomorphism.

Each prescribed class remains distinct, since its outer degree is unchanged. An unprescribed new class on $X$ would have outer degree coprime to all the $n_i$ and a nontrivial field degree dividing both its outer degree and $E$. This is impossible. Conversely, on any cover carrying these classes the fields they generate give a factorization through $X$. This proves the assertion about minimal degree. It also proves minimality of $g_X$ by Riemann--Hurwitz.

Here are explicit formulas for that genus. For a pointed cover $Y\to B$ of degree $e$ put
\begin{equation}\label{c-eq:rho}
 \rho(Y/B)=2g_Y-1-e(2g_B-1)=
 \sum_{P\ne J}\ \sum_{y\mapsto P}(e_y-1),
\end{equation}
where $e_y$ denotes the ramification index. For an entry of the first kind and $P\ne J$ write $m_P=\ord_P(F-F(P))$. For $T(c)=F(P)$ let $l_c$ be the multiplicity of $c$ in this fibre of $T$. Its contribution above $P$ is
\begin{equation}\label{c-eq:local}
 l_c-\gcd(l_c,m_P).
\end{equation}
Indeed the local equation is equivalent in completed parameters to $z^{l_c}=w^{m_P}$, since units admit the requisite roots. Its normalization has $\gcd(l_c,m_P)$ branches of index $l_c/\gcd(l_c,m_P)$. For a quadratic entry the contribution is one at each finite odd-order zero of $v$ and zero elsewhere.

For a tuple $(y_i)_i$ over $P$ in the several entries write $a_i=e_{y_i}$ and $L=\lcm_i a_i$. The tuple contributes
\begin{equation}\label{c-eq:tuple}
 \left(\prod_i a_i\right)(1-1/L)
\end{equation}
to the ramification sum. In fact the local monodromy acts by simultaneous translation on the product of the cyclic sets of orders $a_i$. It has $\prod_i a_i/L$ cycles of length $L$. Equations~\eqref{c-eq:rho}--\eqref{c-eq:tuple} compute $g_X$ using only the indicated fibres on the bottom curve.

\subsection{Avoiding additional classes}
We need the following strengthening of the existence of a cover with given genus. An intermediate curve of a primitive cover is either its source or its target.

\begin{lemma}\label{c-lem:avoid}
Fix a pointed curve $(X,I)$, functions $A,f$ on it as in Section~\ref{c-sec:intro}, and integers $r>1$, $G\ge0$. Suppose
\[
 s=2G-1-r(2g_X-1)\ge0.
\]
There exists a primitive pointed cover $C\to X$ of degree $r$ and genus $G$ on which the count does not increase. If $s>0$, one may prescribe $s$ distinct simple branch values away from $I$ outside a fixed finite subset of $X$.
\end{lemma}

\begin{proof}
Use Theorem~\ref{c-th:list} with bottom curve $X$. A primitive cover giving an extra class must itself be one of the finitely many entries of degree $r$ over $X$. When $s>0$, avoid the branch values of all these entries away from $I$.

We first work over $\C$. We use the permutation description of covers from the Riemann existence theorem \cite[Section~2.1]{Harbater}. Assign permutations to $g_X$ pairs of handle generators and to the peripheral loops so that the product of the commutators followed by the peripheral permutations is one. We use $[a,b]=aba^{-1}b^{-1}$. At $I$ we require an $r$-cycle. This ensures connectedness. The remaining inertia permutations for $s>0$ will be transpositions.

If $g_X=0$, then $s=r-1+2G$. Use the $r-1$ successive adjacent transpositions, whose product is an $r$-cycle, and append $G$ equal pairs. Use the inverse product at $I$. The monodromy group is $S_r$. If $g_X>0$, let $R_0=(1\,2\,\ldots\,r)$ and $\tau=(1\,2)$. Take $R_0$ at $I$ and $s$ copies of $\tau$ at the other points. The product $R_0\tau^s$ is an odd-length cycle, allowing the identity when $r=2$. Indeed $s\equiv r-1\bmod 2$. For an odd-length cycle $c$ choose $a$ conjugating $c$ to $c^2$. Then $[a,c]=c$. Use this construction for $c=(R_0\tau^s)^{-1}$ on the first handle and make all other handles trivial. The group contains $R_0,\tau$, so again it is $S_r$. This proves the assertion for $s>0$, including the genus by~\eqref{c-eq:rho}.

Suppose now $s=0$. Necessarily $g_X\ge1$ and $r=2h-1$ is odd, with $h\ge2$. Write $D=h_I(F)$. There are no entries of degree $r$ unless $A$ is constant and $(r,D)=1$. In that case every entry has outer degree $r$. There are at most $3\varphi(r)/2$ of them, with $\varphi$ Euler's totient. Indeed there are $\varphi(r)/2$ choices of $(p,q)$ with $p+q=r$, $p>q$ and $(p,q)=1$. The two signs give isomorphic covers for the odd $Z$ polynomial and at most two covers for each $P$ polynomial.

We construct many primitive covers branched only over $I$. On the first handle fix
\[
 \alpha=(1\,2\,\ldots\,h),\qquad \alpha'=(h\,\,h+1\,\,\ldots\,\,2h-1)
\]
and choose $\beta$ with $\beta\alpha\beta^{-1}=\alpha'$. Take the pair $(\alpha,\beta)$, all other handle permutations trivial, and the inverse of $\alpha(\alpha')^{-1}$ at $I$. This product is an $r$-cycle because the two supports meet in just one letter. The action is primitive. A nontrivial block containing $h$ contains a second letter fixed by one of $\alpha,\alpha'$. That permutation stabilizes the block and forces it to contain at least $h$ letters, more than half the set.

The $h(h-1)!=h!$ choices of $\beta$ give nonisomorphic covers. A simultaneous conjugation must centralize both $\alpha$ and $\alpha'$, hence fix their common letter and then all letters. If $h\ge4$ we have $h!>3(r-1)/2$. If $h=3$ there are six such covers, and a seventh is obtained on $\Z/5\Z$ with first generator translation by one and second generator multiplication by two. Their commutator is a full cycle and the action of prime degree is primitive. It is distinct by the cycle type of the first generator.

It remains to treat $r=3$. For $g_X\ge2$ allow the second handle to be $(\gamma,1)$ with $\gamma\in S_3$. The common centralizer argument gives more than three covers. For $g_X=1$ the two covers already constructed suffice. Indeed, up to affine change of source the only possible cubic polynomials are $Z_{2,1}$ and $\pm P_{2,1}$. Their respective pairs of finite critical values are
\begin{equation}\label{c-eq:crit}
 \left\{\pm\frac{2\ii}{3\sqrt3}\right\},\qquad
 \left\{-\frac{16\ii}{27}\pm\frac{10\sqrt5}{27}\right\},\qquad
 \left\{\frac{16\ii}{27}\pm\frac{10\sqrt5}{27}\right\}.
\end{equation}
For the computation use $Z_{2,1}=\ii(X^3-X)$ and
$P_{2,1}=X^3+2\ii X^2-3X-2\ii$. The three sets are disjoint. By~\eqref{c-eq:local}, for an entry unramified off $I$, every multiplicity in both corresponding fibres of $F$ must be even. Each such fibre costs at least $D/2$ in the ramification sum of $F$ away from infinity. That sum is $D+1$ by~\eqref{c-eq:rho}. Two distinct entries would cost at least $2D>D+1$ since $D\ge2$ on an elliptic curve. Thus at most one entry has to be avoided.

Finally one may work over the algebraic closure of a finitely generated field of definition for the pointed data and chosen branch values, and embed it into $\C$. Invariance of the geometric fundamental group of the punctured curve under extension of algebraically closed fields in characteristic zero \cite[Theorem~1.1]{Landesman} transports the finite covers, their isomorphisms and block systems. Compactification preserves the ramification indices. The finite list used for exclusion is unchanged under such base extension, as roots in the base function field can also be found by the finite Laurent tests of Section~\ref{c-sec:descent}. This proves the lemma over $k$.
\end{proof}

\subsection{Exact realization and dimension}
\begin{proof}[Proof of Theorem~\ref{c-th:second}]
The compositum argument gives $E\mid b$ and a residual pointed cover $C\to X$ of degree $r$. For $r=1$ the curve is $X$. For $r>1$, formula~\eqref{c-eq:rho} gives the necessary inequality. Lemma~\ref{c-lem:avoid} applied to the pulled-back equation on $X$ gives sufficiency with exactly the desired classes. Conversely every set of new classes has the asserted form by Theorem~\ref{c-th:list} and Proposition~\ref{c-prop:coprime}.

For dimension, keep the target fixed and take covers up to isomorphism over it. Equivalently one can compute the dimension of the closure of the set of branch divisors with multiplicities given by ramification. For fixed branch values and degree there are finitely many covers, by the permutation description. On $X$ the residual branch divisor away from its marked point has degree $s$ and therefore varies in at most $s$ dimensions. For $s>0$ Lemma~\ref{c-lem:avoid} realizes an open set of distinct branch values. Under composition the branch divisor off $J$ becomes the pushforward of this divisor plus $r$ times the fixed branch divisor of $X\to B$ off $J$. The induced map on symmetric powers is finite. Thus the dimension remains $s$, including the zero-dimensional case. For $r=1$ the unique compositum gives the assertion.
\end{proof}

\begin{corollary}\label{c-cor:codim}
When nonempty, the locus for the chosen set has codimension
\[
 \frac bE\,\rho(X/B)
\]
in the sense of the difference from the dimension of the full family of pointed covers of degree $b$ and genus $G$ over $B$. For $a>0$ every nonempty locus with a new class has codimension at least $b/2$. If $b>2$ and all branch values off $J$ are simple, no such cover gains a class for $a>0$.
\end{corollary}
\begin{proof}
The empty choice realizes the full dimension $2G-1-b(2g_B-1)$ if $b>1$, and subtraction gives the formula. The identity cover is immediate. For $a>0$ a new class forces $E=2$ and $\rho(X/B)$ is odd and positive, since the quadratic cover ramifies at $J$. At any additional branch value the composed branch divisor has multiplicity at least $b/2$, which proves the last assertion.
\end{proof}

\section{Recovering odd Weierstrass gaps from changes in the count}\label{c-sec:gaps}

We now fix the cover $\pi:C\to B$ and a nonconstant $A$ on $B$. The function $f$ varies on $B$. There is at most one quadratic intermediate curve over $B$ by Lemma~\ref{c-lem:block} applied over $k(F)$, or directly by the full cycle above $J$. If there is none, the count never increases. Otherwise write
\[
 C\longrightarrow (Y,I)\xrightarrow{\ \psi\ }(B,J),\qquad
 \psi^*J=2I,\qquad \tau\text{ the involution of }Y/B .
\]
Let $S_I$ be the Weierstrass semigroup at $I$ on $Y$. For $L\in\Z$ write
\[
 q_I(L)=\#\{j\in S_I:1\le j\le L,\ j\text{ odd}\}.
\]

\begin{theorem}\label{c-th:gap}
Fix $d>a$ and write $d=2^j D$ with $D$ odd. There exists an $f$ of height $d-a$ on $B$ such that $N_C(A,f)>N_B(A,f)$ if and only if
\begin{equation}\label{c-eq:odd}
 D-2a\in S_I .
\end{equation}
When nonempty, the locus of such $f$ has dimension $q_I(D-2a)$. More precisely, a new class of outer degree $2m$ occurs for some such $f$ exactly when
\begin{equation}\label{c-eq:precise}
 m\mid d,\qquad l=d/m-2a\text{ is an odd member of }S_I .
\end{equation}
Its locus then has dimension $q_I(l)$.
\end{theorem}
\begin{proof}
For a class of degree $2m$, Theorem~\ref{c-th:first} gives $u^2=v$ on $Y$, with $w=u/A$ regular off $I$, $\tau w=-w$ and $h_I(w)=d/m-2a$. In a parameter $z$ at $I$ with $\tau z=-z$, every nonzero anti-invariant function has odd order. Such a parameter is obtained by taking half the difference of a local parameter and its conjugate, since inertia acts by $-1$ on the cotangent line. Conversely every odd non-gap $l$ is the pole order of an anti-invariant function, by the same projection. Take such a $w$, choose any signed first-family polynomial $T(X)=Q(X^2)$ of degree $2m$, and put
\[
 v=A^2w^2,\qquad f=Q(v)/A .
\]
These descend to $B$. Since $Q(0)=0$, $f$ is regular off $J$, and $h_J(F)=m(2a+l)=d$. This gives the required class.

The anti-invariant subspace of $H^0(Y,\OO_Y(lI))$ has dimension $q_I(l)$, by its filtration by pole order. The open subset of exact order $l$ maps to $f$ with finite fibres by the polynomial identity for $w$. There are finitely many choices at each degree. This proves the refined assertion.

If~\eqref{c-eq:precise} holds, $t=m/2^j$ is odd and
\[
 D-2a=tl+2a(t-1).
\]
The right side is in $S_I$, as witnessed by $w^t A^{t-1}$. Conversely~\eqref{c-eq:odd} gives~\eqref{c-eq:precise} with $m=2^j$. This choice maximizes $l$, so also gives the dimension of the union.
\end{proof}

\begin{corollary}\label{c-cor:recover}
For every odd $l>0$, the existence of an increase at $H=a+l$ is equivalent to $l\in S_I$. The least height admitting an increase is $a+\nu_I$, where $\nu_I$ is the least odd non-gap. The set of heights admitting an increase, together with $S_J$ and $a$, determines $S_I$.
\end{corollary}
\begin{proof}
Take $d=2a+l$. For arbitrary $d$ the condition $d\ge D\ge2a+\nu_I$ gives the claimed minimum. The even part of $S_I$ is $2S_J$, since averaging a function of even pole order with its conjugate preserves its leading term.
\end{proof}

\subsection{The line bundle of the double cover}
Write $\psi_*\OO_Y=\OO_B\oplus M^{-1}$, with $M^{-1}$ the anti-invariant summand. Multiplication gives $M^2\simeq\OO_B(\mathcal B)$ for the reduced branch divisor $\mathcal B$, as is seen locally from a square root of a parameter at each branch point. Put $\delta=\deg M=g_Y-2g_B+1$. For $t\ge1$,
\begin{equation}\label{c-eq:bundle}
 q_I(2t-1)=h^0(B,M^{-1}(tJ)).
\end{equation}
Indeed allowing a pole of order $2t$ at $I$ twists both summands by $tJ$, and an anti-invariant function cannot have exact order $2t$. In particular
\[
 2\delta-1\le\nu_I\le 2(\delta+g_B)-1,\qquad
 \nu_I=2\delta-1\ \Longleftrightarrow\ M\simeq\OO_B(\delta J).
\]
These follow from the degree of $M^{-1}(tJ)$, the criterion for a degree-zero bundle to have a section, and Riemann--Roch. The number of missing positive odd integers is $g_Y-g_B$ by the gap theorem and the even part of $S_I$.

\begin{example}\label{c-ex:ell}
On $B:y^2=x^3-x$ with $J$ the origin at infinity, take $A=x$, $f=xy$. The covers
\[
 Y_1:\sqrt y,\qquad Y_2:\sqrt{xy}
\]
have the same branch divisor, the four points of $B[2]$, and both have genus three. They are distinct since $\divi(x)=2(T-J)$ for $T=(0,0)$ and $T-J$ is not principal. On the base $d=7$, so the only possible outer degree is seven, which would require a function of height one. On a cover a new class must come from $m=1$ in~\eqref{c-eq:listintro}, since $d/m\ge 2a+1=5$. Its required field is $K(\sqrt F)=K(\sqrt y)$. Hence
\[
 N_B=0,\qquad N_{Y_1}=1,\qquad N_{Y_2}=0.
\]
The two square roots of the branch bundle are $\OO_B(2J)$ and $\OO_B(2J+T-J)$. Indeed the divisors of $y$ and $xy$ are $\mathcal B-4J$ and $\mathcal B-4J+2(T-J)$, respectively. Formula~\eqref{c-eq:bundle} gives $\nu_{I_1}=3$ and $\nu_{I_2}=5$.
\end{example}

\begin{corollary}\label{c-cor:hyp}
For a hyperelliptic double cover $Y\to\PP^1$ of genus $g\ge2$ marked at a ramification point over infinity, a new class is possible at degree $d$ precisely when the odd part of $d$ is at least $2a+2g+1$. If $d$ is odd, a new class of outer degree greater than two requires $d\ge3(2a+2g+1)$. If $d$ is even, it requires $d\ge2(2a+2g+1)$. Both thresholds are attained for each such cover and each nonconstant $A$ on the line.
\end{corollary}
\begin{proof}
Here the odd non-gaps start at $2g+1$ and continue in steps of two, by~\eqref{c-eq:bundle}. In~\eqref{c-eq:precise} take $m=3$ in the odd case and $m=2$ in the even case for the sharp examples.
\end{proof}

\subsection{When one class becomes two}
\begin{corollary}\label{cor:gain}
Let $a>0$ and $N_B(A,f)=1$. A pointed cover can give a second class if and only if $d$ is odd and $A\mid f$. In this case the covers that give it are precisely those factoring through
\[
 Y:\quad k(Y)=k(B)(\sqrt{Af}).
\]
If $t$ denotes the number of finite places of odd order of $Af$, then
\[
 g_Y=2g_B+(t-1)/2.
\]
For fixed degree $b$ and genus $G$ such a cover exists exactly when $b=2r$ and either $r=1$, $G=g_Y$, or $r>1$, $2G-1\ge r(2g_Y-1)$.
\end{corollary}
\begin{proof}
By Theorem~\ref{c-th:first} a new class has even outer degree, so Theorem~\ref{th:two} forces it to be quadratic, the original class being odd. The list for $m=1$ then gives $d$ odd and $A^2\mid F$. Conversely the same entry supplies the quadratic class whenever the stated conditions hold. The extension ramifies at the pole and the $t$ finite odd-order places, giving the formula by Riemann--Hurwitz. The last assertion follows from Lemma~\ref{g-monodromy} on $Y$.
\end{proof}
If $N_B=0$, Theorem~\ref{c-th:first} gives at most one class on every pointed cover. If $N_B=2$, Theorem~\ref{th:two} rules out any increase.

\section{Two classes over the polynomial line}\label{c-sec:equality}

Here $B=\PP^1_t$, $J=\infty$, and $A,f\in k[t]$ are nonconstant. We give a proof specific to this setting that avoids the general non-torsion theorem for polynomial fibre products. It also gives a sharp genus interval when the multiplicities of the zeros of $A$ are prescribed.

\begin{lemma}\label{c-lem:odd}
Let $T$ be a signed first-family polynomial of odd degree $n\ge3$. It has simple roots. In a fixed extension of the $2$-adic valuation to the algebraic numbers, all its finite critical values have positive valuation.
\end{lemma}
\begin{proof}
The leading coefficient of $T'$ is a dyadic unit. Its roots are integral and reduce to roots of $D_n'=D_n/X$ in characteristic two. The identity follows from odd parity and the linear coefficient of $D_n$ is odd. Thus the reduced critical values vanish.

For simplicity of the roots, at zero the linear coefficient of $T$ is a unit. At any other root $c$ the residue of $c$ is nonzero, since $T(X)/X$ has unit constant and leading coefficients. Let $L,M$ be the parents, so $T$ agrees with $LM-W$ up to sign. They reduce to Dickson polynomials of coprime degrees, one odd and the other even. They cannot both vanish at the residue of $c$, since the ideal of the triple before reduction is $(X)$ over $\Z[\ii][X]$. More explicitly the replacements are invertible over that ring. At $c$, $L^2+M^2=0$, so both parents are units. Modulo the maximal ideal the derivative of the odd parent at $c$ equals its value divided by $c$, and the other derivative is zero. Thus the factor among $L\pm\ii M$ vanishing at $c$ has nonzero derivative. The other factor does not vanish in characteristic zero. Since $L^2+M^2=(LM-W)W$, the root of $T$ is simple.
\end{proof}

\begin{lemma}\label{c-lem:ritt}
Let $T$ be as in Lemma~\ref{c-lem:odd} and write $\pm Z_{p,q}(X)=Q(X^2)$ with $m=\deg Q>1$ and $(m,n)=1$. There are no nonconstant $u,v\in k[t]$ with $T(u)=Q(v)$.
\end{lemma}
\begin{proof}
For $m=2$ the unique critical value of $Q$ is $\pm\ii$, a unit. By Lemma~\ref{c-lem:odd} its fibre under $T$ consists of $n$ distinct points. The equation $T(U)=Q(V)$ defines a double cover of the $U$-line ramified there and at infinity. Its genus is $(n-1)/2>0$, so it cannot be parametrized by polynomials.

Suppose $m>2$. The second theorem of Ritt, in the form of \cite[Theorem~2.17 and Corollary~2.18]{ZM}, implies either that one outer polynomial is linearly equivalent to a power or that both are Chebyshev polynomials up to separate affine changes of input and a \emph{common} affine change of output. Indeed the outer degrees are coprime, and a common right factor of the inner polynomials can first be removed. We may work over $\C$ by descent of the finitely many coefficients.

The centre of a polynomial of degree $e$ is the unique shift killing the term of degree $e-1$ in its expansion at that centre. For $T$ it is zero and the coefficient two below the leading term is nonzero, excluding a power. The monic normalization $Q_0$ of $Q$ lies in $\Z[X]$, has zero constant term and begins
\[
 Q_0(X)=X^m-2(m-q)X^{m-1}+\cdots,\qquad
 \beta=\frac{2(m-q)}m
\]
with centre $\beta$. Here $(q,2m)=1$.

If $m$ is even, both alternatives for $Q$ require symmetry about $\beta$. Then $Q_0(2\beta)=Q_0(0)=0$, so $2\beta$ is a rational algebraic integer. Hence $m\mid4$, leaving $m=4$. The two possibilities from the recursion are
\[
 X^4-6X^3+10X^2-4X,\qquad X^4-2X^3+2X^2 .
\]
Their values at $2\beta=3,1$ are $-3,1$, respectively.

For odd $m$ a translated power would have coefficient $\binom m2\beta^2$ in degree $m-2$, which is not integral since $m$ is odd and $(q,m)=1$. In the Chebyshev case the value at the centre is the same for the two odd degrees, by the common output transformation. For $T$ this value is zero. Thus $Q_0(\beta)=0$, impossible since $\beta$ is rational and nonintegral. This exhausts the alternatives.
\end{proof}

\begin{theorem}\label{c-th:line}
On every pointed cover of $\PP^1_t$ the count for these polynomial data is at most two. It is two precisely when
\begin{equation}\label{c-eq:line}
 F=T(w),\quad n=\deg T\ge3\text{ odd},\quad
 w\in A^2 k[t],\quad \ell=\deg w\text{ odd},\quad
 k(t,\sqrt F)\subseteq k(C),
\end{equation}
where $T$ is a signed first-family polynomial. The outer degrees are $n$ and two.
\end{theorem}
\begin{proof}
By polynomial uniqueness and Theorem~\ref{c-th:first} there can be at most one old and one new class. If both occur, the old class has odd degree $n$ and gives $F=T(w)$ with $A\mid w$. The new one gives $F=Q(v)$ as in~\eqref{c-eq:listintro}. As $(n,2m)=1$, Lemma~\ref{c-lem:ritt} forces $m=1$. Thus $d$ and $\ell$ are odd and the quadratic field is $k(t,\sqrt F)$. Since $A^2\mid F$ and $T$ has a simple root at zero, $A^2\mid w$. Conversely the first presentation gives an old class. The last inclusion gives the quadratic class since $A^2\mid F$.
\end{proof}

\subsection{A genus interval with prescribed multiplicities}

Fix a partition $a=a_1+\cdots+a_z$ with all $a_i>0$. The $z$ distinct zeros of $A$ may move, and their multiplicities are $a_i$. Fix also $T$ as in Theorem~\ref{c-th:line} and an odd integer $\ell\ge2a+1$.

\begin{theorem}\label{c-th:interval}
As $A$ and $w$ vary subject to these requirements and $A^2\mid w$, the genus of the smooth model $Y$ of $y^2=T(w(t))$ takes precisely all integer values in
\begin{equation}\label{c-eq:interval}
 \boxed{\quad
 \frac{1+\ell(n-2)}2+a-z\ \le\ g_Y\ \le\
 \frac{n\ell-2a-1}2 .
 \quad}
\end{equation}
Every such curve carries exactly two classes for $A$ and $f=T(w)/A$. In particular, for a given multiplicity partition the minimum genus over all such data is $2a+1-z$.
\end{theorem}

\begin{proof}
Let $D_T$ be the smooth projective model of $y^2=T(x)$, of genus $(n-1)/2$ by Lemma~\ref{c-lem:odd}. The map $Y\to D_T$ induced by $x=w(t)$ has degree $\ell$ and is totally ramified at infinity. This follows also from the coprimality of $2$ and $\ell$. For a finite point $t_0$ of index $e$ under $w$, its contribution to the ramification of $Y\to D_T$ is
\begin{equation}\label{c-eq:defect}
 \begin{cases}
 e-\gcd(e,2),&T(w(t_0))=0,\\
 2(e-1),&T(w(t_0))\ne0 .
 \end{cases}
\end{equation}
This is the local calculation of~\eqref{c-eq:local}. At the $i$th zero of $A$, $e\ge2a_i$ over zero, so the contribution is at least $2a_i-2$. Riemann--Hurwitz gives the lower endpoint. For the upper endpoint, the finite branch points of the double cover are zeros of the polynomial $T(w)/A^2$ of degree $n\ell-2a$. Including infinity gives the stated upper bound.

Put $u_0=\ell-2a\ge1$ and $L=z+u_0-1$. We realize each integer from the lower endpoint to that endpoint plus $L$, which is the upper endpoint. Choose a permutation $\sigma$ on $\ell$ letters with cycles of lengths
\[
 2a_1,\ldots,2a_z,\quad
 \underbrace{1,\ldots,1}_{u_0}.
\]
Place its $L+1$ cycles in a row and choose one distinguished letter in each. For each pair of consecutive cycles take the transposition of their distinguished letters. The product of $\sigma$ followed by these $L$ transpositions in \emph{any} order is a full cycle. Indeed each edge of the path joins two different connected components of the previously used edges, and its transposition merges their two cycles.

Fix $0\le j\le L$. Give $L-j$ of these edges alternating colours according to their positions in the full path. Transpositions of the same colour are disjoint. Use the products for the two colours as local monodromies over two distinct nonzero roots of $T$, omitting an empty product. Give each of the remaining $j$ transpositions its own finite branch value outside the root set of $T$. Use $\sigma$ over zero and the inverse full cycle at infinity. By Riemann existence these permutations define a connected cover. Its finite ramification is
\[
 \ell-(z+u_0)+L=\ell-1 .
\]
The source thus has genus zero and the unique pole makes the map a polynomial $w$ in a suitable coordinate. Choose $A$ with multiplicity $a_i$ at the points represented by the cycles of lengths $2a_i$. The other zeros of $w$ are simple.

In~\eqref{c-eq:defect} the contribution over zero is exactly $2(a-z)$. The coloured transpositions contribute zero and the $j$ other transpositions contribute $2j$. This gives the lower endpoint plus $j$. The field-extension argument of Lemma~\ref{c-lem:avoid} applies to this construction over any algebraically closed field of characteristic zero. Theorem~\ref{c-th:line} gives exactly two classes. Taking $n=3$, $\ell=2a+1$ gives the asserted minimum.
\end{proof}

\begin{corollary}\label{c-cor:partition}
Fix the data of Theorem~\ref{c-th:interval} and denote its two endpoints by $g_-,g_+$. For a pointed cover of the line of degree $2b$ carrying the two classes, the possible genera are $[g_-,g_+]\cap\Z$ for $b=1$. For $b>1$ they are exactly
\[
 2G-1\ge b(2g_--1),\qquad G\in\Z_{\ge0}.
\]
No odd-degree pointed cover of the line carries two classes for nonconstant polynomial $A$ and polynomial $f$.
\end{corollary}
\begin{proof}
Theorem~\ref{c-th:line} forces the double subcover. Apply Riemann--Hurwitz to the remaining map, and for sufficiency use Lemma~\ref{c-lem:avoid} over a double cover of minimum genus.
\end{proof}

\subsection{Fixing the positions of the zeros}\label{c-sub:positions}

The interval in Theorem~\ref{c-th:interval} can shrink for an individual coefficient. Keep $n,T,\ell$ and the multiplicity partition fixed. For $z\ge2$ order the $z$ zeros and normalize the first two to $0$ and $1$ by an affine transformation. Write $\mathcal U_z$ for the resulting configuration space of dimension $z-2$, and take $A$ monic. Put
\[
 u_0=\ell-2a,\qquad L=z+u_0-1=g_+-g_- .
\]
For $0\le j\le L$ let $\mathcal U_z(j)$ consist of configurations admitting a polynomial $w$ divisible by $A^2$ of degree $\ell$ for which $g_Y=g_+-j$.

\begin{theorem}\label{c-th:position}
For $z\ge2$ the sets $\mathcal U_z(j)$ are constructible and
\begin{equation}\label{c-eq:config}
 \dim\mathcal U_z(j)=\min\{z-2,L-j\}.
\end{equation}
For every fixed configuration, the space of its polynomials $w$ of genus $g_+-j$, if nonempty, has dimension at most $\max\{0,u_0+1-j\}$. In particular, there are only finitely many such polynomials for $j\ge u_0+1$. For a general configuration the exact genus interval is
\[
 [g_-+z-2,g_+]\cap\Z .
\]
\end{theorem}
\begin{proof}
Let $\mathcal Z$ be the set of roots of $T$ and let $e_x$ be the multiplicity of $x$ in its fibre under $w$. The count of odd multiplicities in $T(w)$ gives
\begin{equation}\label{c-eq:saving}
 j=\sum_{w(x)\in\mathcal Z}\lfloor e_x/2\rfloor-a .
\end{equation}
Here and below $x$ ranges over finite points. These data are constructible by factoring the finitely many polynomials $w-c$, $c\in\mathcal Z$, with prescribed multiplicities and then projecting. The total finite ramification in the fibres over $\mathcal Z$ is at least $2a-z+j$. Indeed at a marked zero of multiplicity $a_i$ in $A$ we have
\[
 e_x-1\ge (2a_i-1)+\lfloor e_x/2\rfloor-a_i,
\]
and at every other point $e_x-1\ge\lfloor e_x/2\rfloor$. Thus at most $L-j$ branch values remain free. Given these values the polynomial covers are finite in number up to affine changes of source, by the monodromy description. The branch divisor depends algebraically on $w$. Up to a scalar its equation is the resultant of $w(t)-X$ and $w^\prime(t)$ in $t$. Marking the zeros gives only finitely many choices and the two normalized zeros remove that affine freedom. This gives the upper bound in~\eqref{c-eq:config} even for the incidence space of configurations and polynomials together.

For the fibre bound fix $A$ and stratify by the exact multiplicities over $\mathcal Z$, labelling the points in those fibres. At a moving point of multiplicity $e$ over a fixed value, a first variation $\dot w$ is divisible by $(t-x)^{e-1}$, by differentiating the factorization. At a fixed marked zero it is divisible by $(t-x)^e$. Write $\dot w=A^2 S$ with $\deg S\le u_0$. The prescribed vanishings of $S$ have total order at least $j$ by~\eqref{c-eq:saving}, since at a fixed zero $e-2a_i\ge\lfloor e/2\rfloor-a_i$. The velocities of labelled points are determined by $\dot w$. At a root of multiplicity $e$ compare the coefficient of $(t-x)^{e-1}$ in the variation, using characteristic zero. Hence the dimension of every stratum is at most $\max\{0,u_0+1-j\}$.

For the lower bound use the path construction of Theorem~\ref{c-th:interval} with exactly $j$ coloured edges and $L-j$ other edges. The latter branch values may vary arbitrarily, subject only to being distinct and avoiding $\mathcal Z$. The construction gives genus $g_+-j$ and therefore an incidence space of dimension at least $L-j$ since its branch divisors already vary in that many dimensions. Subtracting the fibre bound gives
\[
 (L-j)-\max\{0,u_0+1-j\}=\min\{z-2,L-j\}.
\]
This proves equality. A dense constructible subset of the irreducible configuration space contains a dense open subset. Intersect the finitely many required open subsets and avoid the closures of the remaining lower-dimensional loci to obtain the last assertion.
\end{proof}

\begin{corollary}\label{c-cor:general}
Let $A$ have degree $a>0$. Allow $f$ and the pointed cover of the line to vary. For a general choice of the distinct roots of $A$ with prescribed multiplicities, the least genus carrying two classes is
\[
 \begin{cases}
 2a,&z=1,\\
 2a-1,&z\ge2 .
 \end{cases}
\]
For $z\ge2$ the absolute minimum $2a+1-z$ for the partition is attained at only finitely many configurations modulo affine transformations.
\end{corollary}
\begin{proof}
Any two-class cover factors through the double cover of Theorem~\ref{c-th:line}, and a further cover cannot lower its genus. For $z=1$ all root positions are equivalent. For $z\ge2$ minimize $g_-+z-2$ at $n=3$, $\ell=2a+1$. Only finitely many $n,\ell$ can have $g_-\le2a-1$, and there are finitely many $T$ for each $n$. Thus a single dense open subset suffices. The absolute minimum requires these same least degrees and $j=L$, so finiteness follows from~\eqref{c-eq:config}.
\end{proof}

For instance, a squarefree coefficient of degree four has absolute minimum genus five, whereas a general such coefficient has minimum genus seven. At $n=3$ and $\ell=9$ the configurations permitting genus five are finite up to affine equivalence. Those permitting genus six form a one-dimensional set in the two-dimensional configuration space.

\subsection{An explicit family of integral coefficients}\label{c-sub:padic}
A valuation gives a way to certify a lower bound for particular configurations without computing equations for their closures. In the following argument the absolute value is nonarchimedean, with residue characteristic $p>\ell$. One may extend a $p$-adic valuation on the coefficient field to any finitely generated field of definition for the data and then to its algebraic closure.

\begin{proposition}\label{c-prop:disks}
Suppose there is a strictly nested chain of $s\ge1$ closed disks, each of which contains two roots of $A$ at distance equal to its radius. Then every double cover in Theorem~\ref{c-th:interval} with this $A$ satisfies
\[
 g_Y\ge g_-+s-1 .
\]
\end{proposition}
\begin{proof}
Write $w(t)=b\prod_{\nu=1}^{\ell}(t-r_\nu)$, listing roots with multiplicity. For a disk $D$ of centre $c$ and radius $R$ in the chain put
\[
 M(D)=|b|\prod_\nu\max\{R,|r_\nu-c|\}.
\]
Use a coordinate $t=c+\rho x$ with $|\rho|=R$ and divide $w(c+\rho x)$ by a scalar of absolute value $M(D)$. The resulting integral polynomial has reduction a nonzero constant times the product of the reduced linear factors of the roots inside $D$. It has at least two distinct roots by hypothesis. Its derivative has a root outside this root set. Indeed if the reduced polynomial has degree $h$ and $q$ distinct roots, its derivative has degree $h-1$ and has exactly $h-q$ zeros counted with multiplicity at those roots, since $p>\ell$.

Such a derivative root lifts to a root of the derivative in the unit disk over the algebraically closed valued field. This follows by factoring the derivative, normalizing each linear factor to have maximum coefficient norm one and reducing the product. We obtain a critical point of $w$ in $D$ whose value has absolute value $M(D)$. These numbers strictly increase with the nested disks, since the factors are nondecreasing and a root in the smaller disk gives a strictly increasing factor.

All nonzero roots of $T$ have absolute value one for the chosen nonarchimedean absolute value. Indeed $T(X)/X$ has integral coefficients and both its constant and leading coefficients are units. For the linear term of $T$, the product of the parents has no linear term and the discarded entry has odd degree. Iterating gives a unit from one of the seeds. Hence the chain forces at least $s-1$ distinct finite critical values of $w$ outside the root set of $T$. The ramification estimate in the proof of Theorem~\ref{c-th:position} gives $s-1\le L-j=g_Y-g_-$.
\end{proof}

\begin{theorem}\label{c-th:explicit}
Let $z\ge2$, $p>4a$ a prime, and take the roots of $A$ to be
\[
 0,\quad p^j\quad(0\le j\le z-2),
\]
with any prescribed positive multiplicities summing to $a$. The least genus of a pointed cover of the line supporting two classes for this $A$ and some polynomial $f$ is $2a-1$.
\end{theorem}
\begin{proof}
If a smaller genus were possible, the double subcover in Theorem~\ref{c-th:line} would have $g_Y\le2a-2$. The lower bound in~\eqref{c-eq:interval} forces $\ell\le2a+2z-5< p$. Use the $z-1$ disks centred at zero of radii $|p|^j$, $0\le j\le z-2$. Proposition~\ref{c-prop:disks} gives $g_Y\ge g_-+z-2\ge2a-1$, a contradiction.

For the converse we give a construction valid for every real monic $A$ with two consecutive distinct real roots $b_1<b_2$. For $\beta\in[b_1,b_2]$ put $v_\beta(t)=(t-\beta)A(t)^2$. The maximum of $-v_\beta$ on $[b_1,\beta]$ and that of $v_\beta$ on $[\beta,b_2]$ vary continuously, as is seen by rescaling each interval to $[0,1]$. At the two endpoints their difference has opposite signs. At some interior $\beta$ both maxima equal $c>0$. They are attained at two distinct critical points. Take
\[
 w=(\ii/c)v_\beta,\qquad F=w^3+w .
\]
The two critical points map to $-\ii$ and $\ii$. In~\eqref{c-eq:saving} they give $j\ge2$, so $g_Y\le g_+-2=2a-1$. The required class of degree three uses $Z_{2,1}(\ii w)=w^3+w$. The construction over $\C$ gives existence over every algebraically closed field of characteristic zero for the stated integral $A$. The conditions on $\beta,c$ and the two distinct critical points are polynomial equations and nonvanishing conditions over $\overline{\Q}$. This proves attainment.
\end{proof}

For $A=t(t-1)(t-17)(t-17^2)$ the minimum is therefore seven. Now let $C_9$ be the Chebyshev polynomial defined by $C_9(\cos\theta)=\cos(9\theta)$. The identity
\[
 2C_9(t/2)+2=(t+2)(t-1)^2(t^3-3t-1)^2
\]
gives a squarefree quartic $A=(t-1)(t^3-3t-1)$ with minimum five. Indeed $w=-(C_9(t/2)+1)/2$ has four double zeros and four simple critical points over $-1$, a root of $Z_{2,1}$. Thus $g_+-g_Y=4$. Both coefficients have the same degree and multiplicity partition.

\subsection{Counting the polynomial maps at the lower endpoint}\label{c-sub:trees}

Fix $T$ and take $\ell=2a+1$. Let $m_j$ be the number of parts of the partition of $a$ equal to $j$, so $\sum_j m_j=z$ and $\sum_j jm_j=a$. Count polynomials $w$ attaining $g_-$ up to affine precomposition. The target and its branch values are fixed. We count neither choices of the constant factor in $A$ nor orderings of its zeros. The permutation enumeration is a special case of the theory of minimal factorizations of a long cycle by Goulden and Jackson \cite[Section~3]{GJ}. We give the direct tree count because here the multiplicity partition and the unique unramified point over zero determine a natural root.

\begin{theorem}\label{c-th:counttrees}
Put $h=n-1$. The number of these polynomial maps is
\begin{equation}\label{c-eq:trees}
 \frac{h(z-1)!}{\prod_j m_j!}\binom{h(2a+1)-z-1}{z-1}.
\end{equation}
For $T=Z_{2,1}$ and a squarefree coefficient of degree $a$ this is
\[
 \frac{2}{3a+2}\binom{3a+2}{a}.
\]
\end{theorem}
\begin{proof}
Equality in~\eqref{c-eq:defect} at the lower endpoint forces the zero fibre of $w$ to have exactly the cycles of lengths $2a_i$ and one fixed letter. In fact an extra unit of multiplicity at a marked zero increases its contribution by two. The remaining multiplicity is one. Every other finite ramification point has index two and lies over a nonzero root of $T$. There are $z$ such ramification points by Riemann--Hurwitz.

Fix a system of peripheral loops on the target. Let $\sigma$ be the permutation at zero and let the $h$ nonzero roots of $T$ index the other finite permutations, each a product of disjoint transpositions, possibly empty. Make a vertex for each cycle of $\sigma$, including the singleton. Each transposition gives an edge joining the cycles of its letters and is coloured by the corresponding root. This graph is connected by transitivity. Having $z+1$ vertices and $z$ edges, it is a tree. At a vertex the letters are cyclically ordered by $\sigma$, and no two edges of the same colour use the same letter. Conversely any such tree with these assignments gives a permutation tuple. Its product at the finite values is a full cycle by the merging argument of Theorem~\ref{c-th:interval}. Simultaneous conjugation identifies exactly the isomorphic trees with these data. Riemann existence identifies the tuples up to conjugation with the maps under consideration, since the unique pole fixes the point at infinity on the source.

Root the tree at its unique singleton. At any other vertex of length $2j$ the incoming edge specifies one letter. Starting there, the cyclic order identifies all the letters. Each can be used once for each colour, apart from the letter and colour already used by the incoming edge. Thus there are $2jh-1$ distinguishable possibilities for outgoing incidences, each empty or occupied by one subtree. For a specified incoming colour let $B$ denote the generating series of subtrees, with a variable $x_j$ for a vertex of length $2j$ and a variable $v$ for every non-root vertex. This series is independent of the particular incoming colour by permutation of colours. The equations are
\[
 B=v\sum_{j=1}^a x_j(1+B)^{2jh-1},\qquad
 \text{series at the root}=(1+B)^h .
\]
No division by an automorphism factor is needed since fixing the singleton fixes every letter recursively. Lagrange inversion gives the coefficient of $v^z\prod_jx_j^{m_j}$ as
\[
 \frac hz\binom{z}{m_1,\ldots,m_a}
 [u^{z-1}](1+u)^{h-1+2ah-z},
\]
which is~\eqref{c-eq:trees}. The squarefree cubic case follows by simplification.
\end{proof}

For $a=4$ and $T=Z_{2,1}$ there are $143$ maps as the four distinct roots of $A$ vary. This number counts $w$ up to affine precomposition. Passing to the affine configuration of the four zeros of $A$ can identify different maps.

\section{Examples, fields of definition and rigidity}\label{c-sec:examples}

\begin{example}\label{c-ex:gap}
Let $A=t^a$ with $a\ge1$, $l=2a+1$ and $v=t^l$. On the line put
\[
 F=\ii v(v-1)(v-3),\qquad f=F/A .
\]
On $t=s^2$ one has $F=Z_{5,1}(s^l)$ and $A\mid s^l$. This degree-six class is new since $d=3l$ is odd. Polynomial uniqueness on the $s$-line therefore implies $N_B=0$. The canonical choice $K(\sqrt F)$ gives another double cover with a class of outer degree two. Its branch points are zero, infinity and the $2l$ distinct roots of $(t^l-1)(t^l-3)$. Its genus is $l$. Thus the genera of the two double covers differ by $2a+1$.

More generally, for any $m\ge1$ use $F=Z_{2m-1,1}(s^l)$ on $t=s^2$. Parity makes $F$ a polynomial in $t$ divisible by $A$. Its degree is $ml$, which is not divisible by $2m$. This produces a new class of any prescribed even outer degree on a rational double cover.
\end{example}

\begin{theorem}\label{c-th:family}
Let $m=2a+1\ge3$, and let $k$ be algebraically closed of characteristic zero or of characteristic $p\nmid 2m$. On the smooth model of
\[
 C_m:\quad Y^2=t(t^{2m}+1)
\]
mark the unique point $O$ at infinity. For $\lambda,c\in k^\times$ set
\[
 A=t^a,\qquad f_{\lambda,c}=\lambda t^{m-a}(t^{2m}+c).
\]
Then $g(C_m)=m$, $h_O(A)=2a$, $h_O(f_{\lambda,c})=10a+6$ and
\begin{equation}\label{c-eq:family}
 \boxed{\quad N_{C_m}(A,f_{\lambda,c})
 =\1_{c=1}+\1_{\lambda^2c^3=1}.\quad}
\end{equation}
\end{theorem}
\begin{proof}
The branch polynomial is squarefree of degree $2m+1$, and $h_O(t)=2$, $h_O(Y)=2m+1$. The affine ring is $k[t]\oplus Yk[t]$ with summands of different pole parity. This gives the height and genus assertions.

The recursion and the ideal argument of Proposition~\ref{c-prop:tree} work in every characteristic different from two, since the leading coefficients in the recursion are units. Here the normalized height is $6m$. For any outer degree $n\ge3$, the parameter $u$ has height at most $2m$, hence lies in $k[t]$. Since $A$ is nonconstant, only the first family occurs. We have $n\mid3m$ by comparing polynomial degrees, so $n$ is odd. A first-family polynomial of odd degree has nonzero linear coefficient in every such characteristic. Indeed in the recursion the product has no linear term and the discarded polynomial has odd degree, reducing the assertion to the seeds. Since $A\mid u$, comparison at zero gives $\ord_{t=0} u=m$. Hence $3m/n\ge m$, so $n=3$.

Absorbing the sign and writing $u=\ii w$ gives $F=w^3+w$ with $w=\mu t^m$. Comparison gives $\mu=\lambda c$ and $\mu^3=\lambda$, equivalent to $\lambda^2c^3=1$. This contributes one class, since the signed presentations give equivalent parents.

For $n=2$ the criterion is that $F$ be a square on $C_m$ with $A^2\mid F$. The divisibility always holds. A polynomial of odd degree cannot be a square in $k(t)$. In a quadratic extension it becomes a square exactly when its ratio to the defining radicand is a square in $k(t)$. The ratio here is
\[
 \lambda t^{m-1}\frac{t^{2m}+c}{t^{2m}+1}.
\]
It has simple poles at the roots of the denominator for $c\ne1$, and is a square for $c=1$. The two signs in the quadratic presentation just interchange the parents up to joint sign. This proves~\eqref{c-eq:family} without a positive-characteristic uniqueness theorem.
\end{proof}

For $m=3$ in characteristic zero, the choices $(\lambda,c)=(1,2),(2,1),(1,1)$ give $0,1,2$, respectively. The last two have identical divisors of $A,f$ and identical ramification indices at every point for $F$. The map to the target line has been rescaled, changing the allowed cubic presentation.

\begin{corollary}\label{c-cor:arith}
Let the data of Theorem~\ref{c-th:family} be defined over a field $k_0$ of the indicated characteristic, and count classes admitting an ordered representative over $k_0$. If $\ii\notin k_0$ the count is zero. If $\ii\in k_0$ it is
\[
 \1_{\lambda^2c^3=1}
 +\1_{c=1}\,\1_{\lambda/\ii\,\in k_0^{\times2}} .
\]
In particular at $(\lambda,c)=(1,1)$ the two classes over $\overline{\Q}$ have representative fields $\Q(\ii)$ and $\Q(\ii,\sqrt2)$. For odd primes $p\nmid m$ the count over $\F_p$ at these parameters is
\[
 \begin{cases}
 2,&p\equiv1\pmod8,\\
 1,&p\equiv5\pmod8,\\
 0,&p\equiv3,7\pmod8 .
 \end{cases}
\]
\end{corollary}
\begin{proof}
Descent of an ordered pair recovers a seed with ratio squaring to $-1$ in the constant field. With $\ii$ present the cubic pair in normalized coordinates is $(\ii w,-\ii w^2)$ with $w=\lambda c t^m$. For the quadratic pair use $(u,\ii u)$ with $u=\beta t^{(m-1)/2}Y$ and $\beta^2=\lambda/\ii$. All equivalent pairs generate the same coefficient field. Now $(1-\ii)^2=-2\ii$, and an element of order four in $\F_p^\times$ is a square exactly for $p\equiv1\bmod8$.
\end{proof}

\clearpage
\part{Arithmetic and families of equations}

\section{Rational representatives and the least field of solubility}
Let $C$ be a smooth projective geometrically integral curve over a field $K$ of characteristic zero, and let $O\in C(K)$. For a field extension $L/K$ write
\[
 R_L=\Gamma(C_L\setminus\{O\},\OO_{C_L}),\qquad
 h(g)=-\ord_O(g),\qquad h(0)=-\infty.
\]
Fix $0\ne A\in R_K$ and $f\in R_K\setminus K$. A \emph{strict solution} over $L$ is an ordered pair $x,y\in R_L$ satisfying
\begin{equation}\label{d-eq:strict}
 x^2+y^2+f^2=Afxy,\qquad h(x),h(y)<h(f).
\end{equation}
For a single equation we also consider classes under interchange and simultaneous negation. A Galois-invariant class need not contain a rational pair. For instance, on the affine line with $A=f=t$ over $\Q$, comparison of coefficients gives $xy=1$ and $x^4=-1$. There is just one geometric class, and its representatives require the eighth roots of unity.

For the arithmetic of a single equation we must determine which of its geometric classes have representatives over a given field. A second question arises when several equations have a common unknown. Even if each equation admits a rational pair, the possible values of a particular coordinate may have no rational point in common.

Let $\Gamma$ be a nonempty finite undirected graph without loops or isolated vertices. Parallel edges are allowed. To each edge $e=vw$ attach data $A_e,f_e$ as above. We seek one function $x_v\in R_L$ at each vertex such that
\begin{equation}\label{d-eq:graph}
 x_v^2+x_w^2+f_e^2=A_e f_e x_vx_w,\qquad
 \max\{h(x_v),h(x_w)\}<h(f_e)
\end{equation}
on every edge. The vertices are labelled. We impose no equivalence relation on assignments to vertices. Disjoint edges give simultaneous solubility with separate unknowns.

Fix an algebraic closure $k=\bk$ and choose $\ii\in k$ with $\ii^2=-1$. Put $K_0=K(\ii)$. The field of a tuple of functions over $k$ is the field generated over $K$ by its coefficients in $K$-bases of the relevant Riemann--Roch spaces. A \emph{least field of solubility} is a field of a solution contained in the field of every geometric solution.

This minimum need not exist for an arbitrary finite étale scheme. For example, the disjoint union of the spectra of two distinct quadratic extensions has two incomparable fields of points. The Markoff equations impose a restriction on the residue fields that excludes this phenomenon.

\begin{theorem}\label{d-th:main}
Suppose that \eqref{d-eq:graph} has a solution over $k$. Let $c$ be the number of connected components of $\Gamma$, and let $\beta$ be the number of its bipartite components.
\begin{enumerate}
\item In a connected component every coordinate of a solution generates the field of the entire solution on that component. At most two fields occur there, namely $K_0$ and a single quadratic extension of $K_0$ of the form $\sqr b$, with $b\in K^\times$.
\item The system has a least field of solubility
\[
 E=K_0(\sqrt{b_1},\ldots,\sqrt{b_s}),\qquad b_j\in K^\times,\quad s\le c.
\]
For any extension $L/K$ the system is soluble over $L$ if and only if $E$ embeds into $L$ over $K$.
\item If $\ii\notin K$, one can take $s\le\beta$. The same bound holds over any $K$ if in each component all $A_e$ have the same pole order and leading coefficient at $O$.
\item If $\ii\notin K$, every extension of the displayed form with $s\le\beta$ occurs as the least field for suitable data on the given $(C,O)$ and $\Gamma$.
\end{enumerate}
\end{theorem}

The leading coefficient in part (3) is taken with respect to one local parameter at $O$ defined over $K$. Equality of leading coefficients of functions with the same pole order is independent of this choice. In particular, when $\ii\notin K$, a connected system containing an odd cycle is soluble over $K_0$ as soon as it is geometrically soluble. We prove Theorem~\ref{d-th:main} in Section~\ref{d-sec:graphs}.

There is a separate inverse problem with $A$ and the height of $f$ fixed. Write
\[
 a=h(A),\qquad H=h(f),\qquad F=Af,\qquad d=a+H,
 \qquad S(O)=\{h(u):0\ne u\in R_K\}.
\]
The Weierstrass semigroup $S(O)$ contains zero. It does not change under extension of the ground field, since the successive dimensions of the Riemann--Roch spaces do not change.

\begin{theorem}\label{d-th:inverse}
Fix $(C,O)$, $A$ and a positive integer $H$. As $f\in R_K$ of height $H$ varies, a geometrically soluble equation exists if and only if
\begin{equation}\label{d-eq:nongap}
 d/n-a\in S(O)\quad\text{for some divisor } n\ge2\text{ of }d.
\end{equation}
If \eqref{d-eq:nongap} holds but $n=2$ is inadmissible, every geometrically soluble equation has least field $K_0$. If $n=2$ is admissible, the possible least fields are exactly $\sqr b$ for $b\in K^\times$. Each is realized by an equation with just one geometric class.
\end{theorem}

For example, if $a=0$ and $O$ is an ordinary point of a curve of genus $g$, the first positive nongap is $g+1$. At height $2g+2$ every field in Theorem~\ref{d-th:inverse} already occurs. The proof in Section~\ref{d-sec:inverse} uses a bound on the number of exceptional members of the family $tf$, $t\in K^\times$.

\section{Infinitesimal rigidity and variation of the data}\label{d-sec:rigid}

In this section $K$ may have any characteristic different from two. Let $S$ be a nonempty finite set of distinct $K$-points of $C$, and set $h_P=-\ord_P$. Assume $A,f$ are regular off $S$, with $a_P=h_P(A)\ge0$ and $H_P=h_P(f)>0$ for every $P\in S$. Set
\[
 D=\sum_{P\in S} H_P P,\qquad S_{\rm red}=\sum_{P\in S}P,\qquad
 M=H^0(C,\OO_C(D-S_{\rm red})).
\]
We require $x,y\in M$, thus imposing strictness at every marked point. We write $M_L=M\otimes_K L$. Equating coefficients in \eqref{d-eq:strict} defines a closed subscheme $X$ of the affine space $M\oplus M$. For example, the difference of the two sides lies in the Riemann--Roch space of $\sum_P(a_P+3H_P)P$. This construction commutes with extension of the ground field.

\begin{theorem}\label{d-th:etale}
The scheme $X$ of ordered strict solutions is finite étale over $K$. Each projection $X\to M$ is a closed immersion. The same conclusions hold for a connected system with the same marked set and individual bounds on the edges, with projection to any one vertex.
\end{theorem}
\begin{proof}
Work over an algebraic closure. Put
\begin{equation}\label{d-eq:norm}
 U=Ax,\qquad V=Ay,\qquad F=Af,\qquad U^2+V^2+F^2=FUV.
\end{equation}
At $P\in S$ write $d_P=a_P+H_P$. The term $F^2$ strictly dominates $U^2,V^2$ in pole order. Hence
\begin{equation}\label{d-eq:split}
 h_P(U)+h_P(V)=d_P,\qquad 0<h_P(U),h_P(V)<d_P.
\end{equation}
In particular neither coordinate is zero.

For a tangent vector $(\dot x,\dot y)$ the functions $\dot U=A\dot x$ and $\dot V=A\dot y$ satisfy
\[
 B\dot U+D_1\dot V=0,\qquad B=2U-FV,\quad D_1=2V-FU.
\]
Both $B$ and $D_1$ are nonzero by \eqref{d-eq:split}. Thus
\[
 (\dot U,\dot V)=q(D_1,-B)
\]
for a rational function $q$ on $C$. We claim that $qU$ is regular everywhere and vanishes on $S$. At a point off $S$ where $4-F^2$ is a unit, the identity
\[
 (4-F^2)qU=2qB+FqD_1
\]
proves regularity. Where $F=2\epsilon$ in the residue field, $\epsilon=\pm1$, equation \eqref{d-eq:norm} gives $(U-\epsilon V)^2=-4$ there. Hence $B$ is a unit and $q$ itself is regular. Finally $h_P(D_1)=d_P+h_P(U)$ at every $P\in S$. If $q\ne0$, strictness of $\dot U$ gives
\[
 \ord_P(q)\ge h_P(U)+1.
\]
This proves the claim. Projectivity now gives $qU=0$, so $q=0$.

All geometric tangent spaces vanish. A finite type scheme over a field with this property is zero-dimensional and geometrically reduced, hence finite étale. For fixed $x$ the other root of the quadratic in $y$ is $Fx-y$. Its pole order at $P$ is $H_P+h_P(U)>H_P$. It cannot be strict. Thus projection to $x$ is injective on geometric points. A map from a finite étale scheme to affine space with this property is a closed immersion, as one sees after passing to an algebraic closure.

For a graph, impose equality of the copies of each vertex coordinate in the product of the edge schemes. These are closed conditions, and a closed subscheme of a finite étale scheme over a field is finite étale. Uniqueness of the other coordinate propagates along paths. This proves the assertion about projections.
\end{proof}

The argument also applies after splitting a finite separable divisor of marked points. In the one-point case it gives a scheme-theoretic reason for the absence of infinitesimal deformations without using Vieta descent.

\begin{proposition}\label{d-prop:variation}
Allow $A$ and $f$ to vary on the open subsets of their Riemann--Roch spaces on which the specified pole orders are exact. The relative scheme of strict solutions is unramified and quasi-finite over this parameter space. It is finite over the open set where, geometrically, there is no nonconstant function $\eta$ with
\begin{equation}\label{d-eq:unit}
 F=\eta+\eta^{-1}.
\end{equation}
In particular it is finite over the whole parameter space if no subset of $S$ has sum of the $d_P$ equal to $\tfrac12\sum_{P\in S}d_P$. This includes $|S|=1$.
\end{proposition}
\begin{proof}
The fibre criterion for unramifiedness and Theorem~\ref{d-th:etale} give the first assertion. Homogenize the equation in $\PP(M\oplus M\oplus K)$ using the last coordinate $z$. At $z=0$ one has $X_1^2+X_2^2=FX_1X_2$. Neither function is zero, and $\eta=X_1/X_2$ satisfies \eqref{d-eq:unit}. Its zeros and poles lie in $S$, with $\ord_P(\eta)=\pm d_P$. The degree of a principal divisor is zero, which gives the stated numerical condition. The set where \eqref{d-eq:unit} is possible is closed in the parameter space. Indeed there are finitely many possible divisors of $\eta$. For each principal one, choose $\eta_0$ with that divisor over an algebraic closure. The possible $F$ form the closed hyperbola $r\eta_0+s\eta_0^{-1}$, $rs=1$, in the plane spanned by the two independent functions. On the indicated open set the homogenization has no points at infinity. The morphism is therefore proper and quasi-finite, hence finite \cite[Tag 02LS]{Stacks}.
\end{proof}

\begin{example}\label{d-ex:twopoles}
With two marked points even the necessity of adjoining $\ii$ can fail. On $\PP^1_{\Q}$ mark $0,\infty$. Fix $s\in\Q^\times\setminus\{1,-1\}$, and put $c=s+s^{-1}$. Define $x,y$ by
\[
 x-sy=t,\qquad x-s^{-1}y=-c^2/t.
\]
Both functions have simple poles at the two marked points. Multiplication gives $x^2+y^2+c^2=cxy$. Replacing $c$ by $f=xy-c$ gives a strict rational pair for $A=1$, since $f$ has a double pole at each point. The field calculations below use the single marked point essentially.
\end{example}

\section{Descent and coprime degrees}\label{d-sec:trees}

We return to one rational point $O$. We retain the notation \eqref{d-eq:norm}, so that
\begin{equation}\label{d-eq:height}
 h(U)+h(V)=d,\qquad 0<h(U),h(V)<d,\qquad U,V\in A R_k.
\end{equation}
No solution has $U=\epsilon V$ for $\epsilon=\pm1$. Indeed $F$ assumes the value $2\epsilon$ at some point off $O$, where \eqref{d-eq:norm} would give $4=0$. Each class therefore consists of four ordered pairs.

In Proposition~\ref{c-prop:tree} write $R$ for the second parent and $r,s$ for the parent degrees. The heights are $r h(u),s h(u)$.

At the final tie in the descent there is a constant third entry $c$. For this $c$ we have $L^2-cLR+R^2=-c^2$. If $c\ne0,\pm2$, factoring the left side gives two units of $R_k$. Both are constant since a principal divisor supported at $O$ is zero. This contradicts positive height. The remaining cases give, up to permutations and changes of two signs,
\begin{equation}\label{d-eq:seed}
 (u,\ii u,0),\qquad (u,u+2\ii,2),\qquad u\in R_k\setminus k.
\end{equation}
In particular the coefficient field of every ordered solution contains $\ii$. In the first case this follows by taking a ratio, and in the second by taking a signed difference. Permutations, sign changes and replacements are all defined over the prime field.

With $T=LR-W$ continue with $(L,T,R)$ or $(T,R,L)$ as in Proposition~\ref{c-prop:tree}. Write $T=Z_{p,q}$ or $P_{p,q}$ according to the initial triple. The determinant of the two indices stays one. Successive subtraction in the Euclidean algorithm gives each coprime pair $p,q>0$ exactly once in each family. Degrees are the sums of the coordinates of the indices. In fact, after the initial step $\deg W=|\deg L-\deg R|$ at each subsequent step. If $r=\deg L$ and $s=\deg R$, the determinant identity gives
\begin{equation}\label{d-eq:parents}
 n=\deg T=p+q=r+s,\qquad \gcd(r,s)=1.
\end{equation}

Interchanging the initial entries amounts to $X\mapsto\ii X$ or $X\mapsto-X-2\ii$, respectively, followed by a double sign change. Reversing the descent and allowing these operations therefore gives
\begin{equation}\label{d-eq:present}
 F=\sigma T(u),\qquad (U,V)\sim(L(u),\sigma R(u)),\qquad
 \sigma\in\{1,-1\},\qquad p\ge q>0.
\end{equation}
Each replacement preserves the ideal generated by the three entries. Consequently \eqref{d-eq:present} gives a solution of \eqref{d-eq:strict} exactly when $u\in A R_k$ in the $Z$ family, and $A$ is constant in the $P$ family. Here $F$ is already divisible by $A$. We have the intrinsic formulas
\begin{equation}\label{d-eq:intrinsic}
 m=h(u)=\gcd(h(U),h(V)),\qquad n=d/m.
\end{equation}
We call $n$ the outer degree of the class. Equality $h(U)=h(V)$ is equivalent to $n=2$.
\begin{lemma}\label{d-lem:coprime}
In characteristic zero distinct geometric classes of \eqref{d-eq:strict} have coprime outer degrees. In particular there are at most $\omega(d)$ classes, where $\omega(d)$ is the number of distinct prime factors of $d$, and every class is Galois invariant.
\end{lemma}
\begin{proof}
Apply Theorem~\ref{g-sharp} to the normalized entries. The pole orders are invariant under Galois conjugacy.
\end{proof}
\section{Fields of representatives}\label{d-sec:fields}

From now on $K$ has characteristic zero unless a residue field is specified. For a class $\mathcal P$ write $E_{\mathcal P}$ for the coefficient field of any representative. All four representatives have the same field. The Klein four-group generated by the two equivalences acts freely and transitively on the class and commutes with Galois. Lemma~\ref{d-lem:coprime} therefore identifies the Galois action on the class with translations by a subgroup of this group. In particular $E_{\mathcal P}/K$ is Galois of exponent at most two.

Fix a $K$-rational uniformizer $z$ at $O$, write $\lc(g)$ for the coefficient of $z^{-h(g)}$, and put $\lambda=\lc(F)$. For a polynomial $T$ of degree $n$ put $\ell_T=\lc_X(T)$ and define $a_T,c_T$ by
\[
 \ell_T^{-1}T(X)=X^n+a_TX^{n-1}+\cdots,\qquad
 \ell_T^{-1}T(X-a_T/n)=X^n+c_TX^{n-2}+\cdots.
\]
We list the coefficients from \cite[Lemma 2]{Yan}.
\begin{equation}\label{d-eq:table}
 \begin{array}{c|ccc}
 T&\ell_T&a_T&c_T\\ \hline
 Z_{p,q}&\ii^q&0&-(p-q)\\
 P_{p,q}&1&2\ii q&-(p^2+q^2)/n
 \end{array}
\end{equation}
In particular $c_T\in\Q^\times$ for $n>2$. Also $\ii^{-q}Z_{p,q}$ has integer coefficients and parity $n$, as follows directly from the recurrence.

\subsection{Recovering the parameter over the ground field}
For $n\mid d$, $n\ge2$, put $m=d/n$. In $K((z))$ let $B^*$ be the unique $n$th root of $F/\lambda$ with leading term $z^{-m}$. Seek $B_n\in H^0(C,\OO_C(mO))$ with
\begin{equation}\label{d-eq:laurent}
 B_n-B^*\in zK[[z]].
\end{equation}
There is at most one such function, since the difference of two would be globally regular and vanish at $O$. Matching the terms of orders $-m,\ldots,0$ is a linear system over $K$. If it has a solution over $k$ it has one over $K$. Next seek a monic polynomial $G_n\in K[X]$ of degree $n$ such that
\begin{equation}\label{d-eq:gn}
 F/\lambda=G_n(B_n).
\end{equation}
This is again a linear system with at most one solution. The coefficient of $X^{n-1}$ is zero by \eqref{d-eq:laurent}. When both tests succeed let $\gamma_n=[X^{n-2}]G_n$.

\begin{lemma}\label{d-lem:recognition}
If \eqref{d-eq:present} holds and $\alpha=\lc(u)$, both linear systems have solutions and
\begin{equation}\label{d-eq:alpha}
 u=\alpha B_n-a_T/n,\qquad \lambda=\sigma\ell_T\alpha^n,\qquad
 \gamma_n=c_T/\alpha^2,\qquad E_{\mathcal P}=K_0(\alpha).
\end{equation}
Conversely, to recognize the class it suffices to check $F=\sigma T(\alpha B_n-a_T/n)$ and the divisibility condition following \eqref{d-eq:present}.
\end{lemma}
\begin{proof}
At infinity the monic $n$th root of $T(X)/\ell_T$ equals $X+a_T/n+O(X^{-1})$. Substitute $u$ and divide by $\alpha$. This proves the first two identities, and
\[
 G_n(X)=\frac{T(\alpha X-a_T/n)}{\ell_T\alpha^n}
\]
proves the third. The right side initially has coefficients in $k$, but uniqueness in the linear system puts it in $K[X]$. Descent recovers the chosen $u$ from the ordered pair by rational operations, permutations, signs and possibly a change of parameter involving $\ii$. As $\ii\in E_{\mathcal P}$, this gives $\alpha\in E_{\mathcal P}$. The reverse inclusion follows from the formulas for $u$ and the two parents of $T$. The converse follows by reversing the replacements.
\end{proof}

\begin{theorem}\label{d-th:class}
For every geometric class one has $K_0\subseteq E_{\mathcal P}$. More precisely,
\begin{enumerate}
 \item if $n$ is odd, or $T=P_{p,q}$ with $n>2$, then $E_{\mathcal P}=K_0$,
 \item if $T=Z_{p,q}$ with $n>2$ even, then $E_{\mathcal P}=K_0(\sqrt{c_T/\gamma_n})$,
 \item if $n=2$, then
 \[
 E_{\mathcal P}=
 \begin{cases}
 K_0(\sqrt{2\lambda})&\text{for }Z_{1,1},\\
 K_0(\sqrt{\lambda})&\text{for }P_{1,1}.
 \end{cases}
 \]
\end{enumerate}
If $\ii\notin K$ and $n>2$, the field is always $K_0$. For fixed $A,f$ at most one class has field strictly larger than $K_0$.
\end{theorem}
\begin{proof}
The lower bound follows from \eqref{d-eq:seed}. When $n>2$, Lemma~\ref{d-lem:recognition} gives $\alpha^2=c_T/\gamma_n\in K^\times$ and $\alpha^n\in K_0$. If $n$ is odd these determine $\alpha$ in $K_0$. Also $h(U)\ne h(V)$, so conjugation cannot interchange the two entries. The only remaining action is simultaneous negation. Thus $[E_{\mathcal P}:K]\le2$ for $n>2$, proving the additional assertion when $\ii\notin K$.

For the $P$ family with $n>2$, suppose an automorphism fixing $K_0$ acts by simultaneous negation. A change of two signs commutes with a Vieta involution and is transported by a permutation to another change of two signs. At the terminal triple the constant $2$ is fixed, so the two nonconstant entries must both change sign. This contradicts their difference $2\ii$.

For $n=2$ the two possible forms, including their parents, are
\begin{align}
 F&=\sigma\ii u^2, & (U,V)&\sim(u,\sigma\ii u),\label{d-eq:Z2}\\
 F&=\sigma(w^2-1), & (U,V)&\sim(w-\ii,\sigma(w+\ii)),\qquad w=u+\ii.\label{d-eq:P2}
\end{align}
In \eqref{d-eq:Z2}, the square class of $\lambda/(\sigma\ii)$ over $K_0$ is that of $2\lambda$, since $(1+\ii)^2=2\ii$ and $-1$ is a square. In \eqref{d-eq:P2} the leading coefficient of $w$ has square $\sigma\lambda$. This proves the formulas. Only even outer degrees can require an additional square root, and Lemma~\ref{d-lem:coprime} allows at most one.
\end{proof}

\begin{corollary}\label{d-cor:ram}
Suppose $K$ is a number field. At a finite place $v\nmid2$ of $K$, normalized by $v(K^\times)=\Z$, the extension $E_{\mathcal P}/K$ ramifies if and only if $n\nmid v(\lambda)$.
\end{corollary}
\begin{proof}
The extension $K_0/K$ is unramified at $v$. If $E_{\mathcal P}=K_0$, \eqref{d-eq:alpha} implies divisibility. Otherwise $n$ is even, $\alpha^2\in K_0^\times$, and for a place $w$ of $K_0$ above $v$ we have $w(\alpha^2)=2v(\lambda)/n$. A quadratic extension of a local field of odd residue characteristic obtained by adjoining a square root is ramified precisely when the radicand has odd valuation. This proves the equivalence.
\end{proof}

Changing $z$ multiplies $\lambda$ by a $d$th power, which does not affect this criterion. This extends the coefficient test of \cite[Section 6.1]{Yan} from the polynomial ring to the pointed curve. The tests above give a finite procedure once Riemann--Roch bases and arithmetic in $K$ and quadratic extensions are available. For $n>2$ one discards $\gamma_n=0$ and tests the two roots of $c_T/\gamma_n$ for each index. For degree two one uses \eqref{d-eq:Z2} and \eqref{d-eq:P2}. The full polynomial identity must be checked even when the leading coefficients match. For a graph, one then compares the finitely many coordinate functions at each vertex.

\section{Varying the prescribed function}\label{d-sec:inverse}

\subsection{Scalar multiples}
Fix $A,f$. For $t\in k^\times$ replace $f$ by $tf$, so $F$ is replaced by $tF$. We will use the fact that the Laurent tests only involve $F/\lambda$.

\begin{proposition}\label{d-prop:scalar}
The class of type $Z_{1,1}$ occurs either for every $t$ or for none. It occurs exactly when $F$ is the square of an element of $A R_k$. The number of $t\in k^\times$ for which some other class occurs is at most
\begin{equation}\label{d-eq:scalar}
 \begin{cases}
 d-1-\mathbf 1_{2\mid d},& a>0,\\
 2(d-1),& a=0.
 \end{cases}
\end{equation}
\end{proposition}
\begin{proof}
The first assertion follows from \eqref{d-eq:Z2}. For a fixed $T$ of degree $n>2$, the quantities $B_n,G_n,\gamma_n$ are unchanged whenever they exist. Thus $\alpha^2$ is fixed. The identity $t\lambda=\sigma\ell_T\alpha^n$ allows at most two values of $t$, even after both choices of $\sigma$ and $\alpha$. The same reasoning works for $P_{1,1}$ since $c_T=-1$.

For $n>2$ each family has $\varphi(n)/2$ indices with $p\ge q$ and $p+q=n$. When $a>0$ only the first family occurs. Summing over divisors of $d$ and using $\sum_{n\mid d}\varphi(n)=d$ gives the first bound. For $a=0$ double the contribution for $n>2$ and add two if $2\mid d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d-th:inverse}]
In \eqref{d-eq:present} one always has $u=Aw$ for some $w\in R_k$, also when $A$ is a nonzero constant. Thus $h(w)=d/n-a$ is a nongap. Conversely, if an even $n$ satisfies \eqref{d-eq:nongap}, then
\[
 \frac d2-a=\frac n2\left(\frac dn-a\right)+\left(\frac n2-1\right)a\in S(O).
\]
Here both $a$ and $d/n-a$ belong to the semigroup.

If $2$ is inadmissible and \eqref{d-eq:nongap} holds, take an admissible odd $n$ and choose $w\in R_K$ of height $d/n-a$. Put $u=Aw$ and $F=Z_{1,n-1}(u)$, using the unreflected index. This polynomial belongs to $\Z[X]$ since $n-1$ is even, and it vanishes at zero. Hence $f=F/A\in R_K$ has height $H$. The parents give a strict pair over $K_0$. All admissible outer degrees are odd in this case, and Theorem~\ref{d-th:class} applies to every class.

If $2$ is admissible, choose $w\in R_K$ with $h(w)=d/2-a$. For a prescribed $b\in K^\times$ put
\begin{equation}\label{d-eq:inverse}
 f=\frac b2 Aw^2.
\end{equation}
Then $F=(b/2)(Aw)^2$ and $\lambda=(b/2)\lc(Aw)^2$. The quadratic class has field $\sqr b$. Replacing $w$ by $tw$ with $t\in K^\times$ leaves the field unchanged. Since $K$ is infinite, Proposition~\ref{d-prop:scalar} allows us to avoid every other class. Theorem~\ref{d-th:class} and Lemma~\ref{d-lem:coprime} exclude all remaining possibilities for least fields.
\end{proof}

\subsection{The loci for fixed outer degree}
The coefficient tests also give information about how the geometric classes vary with $f$. Work over $k$ and keep $C,O,A,H$ fixed. Let $\cH_H$ be the open set of functions of exact height $H$ in $H^0(C,\OO_C(HO))$. Write $\ell(jO)=\dim H^0(C,\OO_C(jO))$.

\begin{proposition}\label{d-prop:loci}
For a fixed divisor $n\ge2$ of $d$, the reduced locus in $\cH_H$ admitting a class of outer degree $n$ is either empty or a disjoint union of smooth closed subvarieties. Every component is isomorphic to
\[
 \Gm\times\A^{\,\ell((d/n-a)O)-1}.
\]
At a point of a component given by $Af=\sigma T(u)$, its tangent space, multiplied by $A$, is
\begin{equation}\label{d-eq:tanspace}
 T'(u)\, A H^0(C,\OO_C((d/n-a)O)).
\end{equation}
The tangent direction of $t\mapsto tf$ belongs to this space after multiplication by $A$ precisely for the family $Z_{1,1}$.
\end{proposition}
\begin{proof}
Discard inadmissible indices and the $P$ family when $a>0$. The parameter domain $V$ consists of the $u\in A H^0(C,\OO_C((m-a)O))$ with nonzero leading coefficient in order $m=d/n$. It is the complement of a hyperplane. The map $u\mapsto\sigma T(u)/A$ into $\cH_H$ is finite. Indeed its graph in the product with the projective completion of the parameter vector space is given by homogenizing $Af=\sigma T(u)$. At infinity it would require $u^n=0$ for a nonzero function $u$. The equation forces height $m$ on the affine part, and its fibres are finite since $T(X)-\sigma Af$ has degree $n$ over $k(C)$. Properness and quasi-finiteness give finiteness.

To describe the identifications, observe that for two presentations of the same degree, \eqref{d-eq:alpha} makes the parameters affinely related, and substitution is injective. The affine comparison in \cite[Proposition 3 and its proof]{Yan} gives the following list. Different polynomials never have intersecting images. For $Z$ of odd degree the signs have identical image under $u\mapsto-u$ and one sign suffices. For $Z$ of even degree greater than two, the two signs give disjoint images and one identifies $u$ with $-u$ for each sign. For $P$ of degree greater than two both maps are injective with disjoint images. For $Z_{1,1}$ choose one sign and identify $u$ with $-u$. For $P_{1,1}$ keep both signs separately and identify $w$ with $-w$ in \eqref{d-eq:P2}.

Each required quotient is again a product of a punctured line and an affine space. In coordinates $(\alpha,v)$ given by the leading coefficient and the remaining coefficients of $u$ (or $w$), the quotient map is $(\alpha,v)\mapsto(\alpha^2,v/\alpha)$. It is étale. The induced finite map to $\cH_H$ is injective on geometric points and has injective differential, since multiplication by $T'(u)$ is injective. It is a closed immersion. Indeed each nonempty geometric fibre is a single reduced point, so the homomorphism to the finite image algebra is surjective by Nakayama's lemma. This also proves \eqref{d-eq:tanspace}.

The scalar direction requires $T(u)/T'(u)$ to be regular away from $O$. The nonconstant function $u$ takes every finite value there. Thus every zero of $T'$ must be a zero of $T$. A polynomial in characteristic zero with this property has only one distinct root, by counting multiplicities in its derivative. Its centered coefficient $c_T$ is zero. By \eqref{d-eq:table} this forces $Z_{1,1}$, for which $T(u)/T'(u)=u/2$ is an allowed variation.
\end{proof}

\section{Deformations with varying prescribed function}\label{d-sec:local}

The reduced loci of Section~\ref{d-sec:inverse} do not record all first-order deformations. We keep $C,O,A,H$ fixed and allow $f$ to vary together with the ordered pair. Write $\mathcal I$ for the incidence scheme cut out by \eqref{d-eq:strict} in the product of $\cH_H$ and two copies of $H^0(C,\OO_C((H-1)O))$. We work over an algebraically closed field $k$ of characteristic different from two. Theorem~\ref{d-th:etale} implies that the differential of the projection to $f$ is injective. It leaves open whether every tangent vector is tangent to a family of actual solutions.

Suppose $d=2m$ and $r=m-a\in S(O)$. For integers $j$ write $L_j=H^0(C,\OO_C(jO))$, with $L_j=0$ for $j<0$. Put
\[
 V_m=A L_r,\qquad V_{m-1}=A L_{r-1},\qquad
 V_m^\circ=\{s\in V_m:h(s)=m\}.
\]
Let $\mathcal N$ be the closed subscheme of $V_{m-1}$ defined by the coefficients of $w^2=0$ in $L_{2m-2}$. It is finite and supported at the origin. If the coefficients belong to a nonreduced ring, this equation need not force $w=0$.

\begin{theorem}\label{d-th:deformation}
The locus of ordered solutions of the form $(U,V,F)=(u,\ii u,\ii u^2)$ is open and closed in $\mathcal I$. Give it the scheme structure induced by this open immersion. It is isomorphic to $V_m^\circ\times\mathcal N$ by
\begin{equation}\label{d-eq:normalform}
 U=s(1+\ii w/4),\qquad V=\ii s(1-\ii w/4),\qquad F=\ii s^2-w.
\end{equation}
Its Zariski tangent space has dimension $\dim L_r+\dim L_{r-1}$. A first-order deformation lifts to second order if and only if its $w$-component is zero. The incidence scheme is smooth of dimension $\dim L_m$ along the ordered solutions of type $P_{1,1}$, which require $a=0$.
\end{theorem}
\begin{proof}
Use the functions
\[
 S_1=(U-\ii V)/2,\qquad D_1=(U+\ii V)/2,\qquad W=UV-F.
\]
The equation and the definition of $W$ become
\begin{equation}\label{d-eq:SD}
 4S_1D_1+W^2=\ii(S_1^2-D_1^2)W,\qquad F=\ii(S_1^2-D_1^2)-W.
\end{equation}
In \eqref{d-eq:normalform} one has $S_1=s$, $D_1=\ii sw/4$, $W=w$. The formulas satisfy \eqref{d-eq:SD} and the pole bounds, since $sw$ has order at most $2m-1$. All three entries are divisible by $A$. These conditions on $S_1,D_1,W$ define a closed subscheme of $\mathcal I$, with inverse given by $S_1,W$. Exact height for $s$ follows from that of $F$ on residue fields.

We show that this closed immersion induces isomorphisms on completed local rings at all closed points of its image. Let $B$ be a local Artin $k$-algebra with residue field $k$. Consider a lift of $(u,\ii u,\ii u^2)$ to $B$. Induct on the length of $B$, using a nonzero ideal $J$ killed by the maximal ideal, with $J^2=0$ in the induction step. For functions with coefficients in $J$ we measure pole order by taking the maximum over a $k$-basis of $J$. Multiplication by $u$ increases this order by exactly $m$ for every nonzero such function.

Modulo $J$ the asserted form holds. Lift its parameters to $s\in V_m\otimes B$, $w\in V_{m-1}\otimes B$ and write
\[
 S_1=s+\delta,\qquad D_1=\ii sw/4+\epsilon,\qquad W=w+\eta,
\]
with corrections in $J$. Here $h(\delta),h(\epsilon)\le2m-1$, $w$ reduces to zero in $k$, and $w^2$ has coefficients in $J$. Since $wJ=0$ and $w^2$ has coefficients in $J$, we have $w^3=0$. The first equation of \eqref{d-eq:SD} gives
\begin{equation}\label{d-eq:small}
 4u\epsilon+w^2=\ii u^2\eta .
\end{equation}
The left side has order at most $3m-1$. Hence $h(\eta)\le m-1$. The second equation becomes
\[
 F=\ii s^2-w+2\ii u\delta+\ii u^2 w^2/16-\eta .
\]
As $h(F)\le2m$, all terms other than $u^2w^2$ have order at most $3m-1$. Thus $h(w^2)\le m-1$. But \eqref{d-eq:small} makes $w^2$ a multiple of $u$ by a function regular away from $O$. A nonzero such multiple with coefficients in $J$ has order at least $m$. It follows that $w^2=0$.

We now have $h(\delta)\le m$ and $\epsilon=\ii u\eta/4$. Since $S_1,W$ are multiples of $A$, they lie in $V_m\otimes B,V_{m-1}\otimes B$, respectively. Moreover $W^2=0$ and $D_1=\ii S_1 W/4$. This completes the induction. The defining ideal of the closed immersion therefore vanishes locally along its image, by faithful flatness of completion. Its image is open and closed.

The tangent dimension follows because the equations of $\mathcal N$ are quadratic. Over $k[t]/(t^3)$ the square of $tw_1+t^2w_2$ is $t^2w_1^2$. The function ring is a domain, so any lift forces $w_1=0$. Conversely all variations of $s$ alone extend.

For the other type we may change signs and order so that $(U,V,F)=(u-\ii,u+\ii,u^2-1)$. Now put $S_2=(U+V)/2$, $D_2=(V-U)/2$ and $W=UV-F$. The equation is
\[
 4D_2^2+W^2=(W-2)(S_2^2-D_2^2).
\]
At $S_2=u$, $D_2=\ii$, $W=2$ its differential gives $8\ii\dot D_2=(u^2-3)\dot W$. Since $h(\dot D_2)<2m$ and $h(u^2-3)=2m$, both variations vanish. Then $\dot F=2u\dot S_2$ implies $h(\dot S_2)\le m$. Varying $u$ freely in the open subset of $L_m$ of exact height $m$ supplies a smooth subscheme of the full tangent dimension. The local ring is therefore regular, as asserted.
\end{proof}

\begin{corollary}\label{d-cor:countlift}
Let $\mathcal O$ be a complete discrete valuation ring with uniformizer $\pi$ and residue field $\F_Q$ of odd characteristic. Let the pointed curve extend to a smooth proper model with geometrically integral fibres and a section. Suppose $A$ extends as a section of $\OO(aO)$ with exact pole order $a$ on both fibres, and the section spaces used above commute with base change. Fix an ordered residue solution including its prescribed function, of type $Z_{1,1}$. The number of functions $f$ modulo $\pi^N$ admitting a lift of this ordered solution is
\begin{equation}\label{d-eq:countlift}
 Q^{(N-1)\dim L_r+\lfloor N/2\rfloor\dim L_{r-1}}\qquad(N\ge1),
\end{equation}
where dimensions refer to the special fibre. For $P_{1,1}$ the number is $Q^{(N-1)\dim L_m}$. In both cases every such function admits exactly one lift of the specified pair.
\end{corollary}
\begin{proof}
After changing signs we can use the displayed representatives. The residual $\ii$ lifts by Hensel's lemma. The induction in Theorem~\ref{d-th:deformation} applies verbatim to successive quotients of $\mathcal O$, since the kernel at each step is a residue-field vector space and the parameters in the spaces of sections lift freely. For $P_{1,1}$ compare with a lift of the parameter $u$ from the preceding quotient. The difference satisfies the linearized equations in the proof, hence is again a variation of $u$.

In \eqref{d-eq:normalform} the number of choices of $s$ lifting $u$ is $Q^{(N-1)\dim L_r}$. The condition $w^2=0$ modulo $\pi^N$ is equivalent to divisibility of $w$ by $\pi^{\lceil N/2\rceil}$. Indeed, after removing the largest power of $\pi$ dividing a nonzero section, its reduction has nonzero square on the integral special fibre. This gives the second factor in \eqref{d-eq:countlift}. For fixed $f$ two lifts agreeing at the preceding level differ by a tangent vector with $\dot f=0$, which vanishes by Theorem~\ref{d-th:etale}. Induction proves uniqueness.
\end{proof}

\subsection{The length in genus zero}
Write $B_{\mathcal N}=\bigoplus_{j\ge0} B_{\mathcal N,j}$ for the graded coordinate ring of $\mathcal N$, with the linear coordinates in degree one. The following description uses only the multiplication of sections on $C$. Write $\Delta_{ab}\subset C^j$ for the pairwise diagonals and $\pi_a$ for the projections.

\begin{proposition}\label{d-prop:fibonacci}
For $j\ge1$ there is a natural identification, using division by $A$,
\[
 (B_{\mathcal N,j})^\vee \simeq
 H^0\left(C^j,\OO_{C^j}\left(
   \sum_{a=1}^j\pi_a^*((r-1)O)-2\sum_{a<b}\Delta_{ab}
 \right)\right)^{\mathfrak S_j}.
\]
For $C=\PP^1$ the Hilbert series and the length are
\[
 \sum_{j\ge0}\dim B_{\mathcal N,j}\,t^j
   =\sum_{j=0}^{\lfloor(r+1)/2\rfloor}\binom{r-j+1}{j}t^j,\qquad
 \operatorname{length}(\mathcal N)=F_{r+2},
\]
where $F_0=0$, $F_1=1$ and $F_{n+2}=F_{n+1}+F_n$.
\end{proposition}
\begin{proof}
Divide $w$ by $A$ and let $V=L_{r-1}$. A linear functional on $\operatorname{Sym}^j(V^\vee)$ is a symmetric tensor in $V^{\otimes j}$, also in positive characteristic. By the formula for global sections of an external product, this is a symmetric section on $C^j$. Annihilating the degree-$j$ part of the ideal of the square means that multiplication of the first two tensor factors gives zero, since the quadratic relations are dual to multiplication of sections. This is precisely vanishing on the first diagonal. By symmetry it holds on every diagonal. The transposition of two factors acts by $-1$ on the conormal line of their diagonal, so vanishing there is automatically of order at least two. This proves the identification without dividing by $j!$.

On the projective line such a section is a symmetric polynomial of degree at most $r-1$ in each variable, divisible by $\prod_{a<b}(t_a-t_b)^2$. The quotient is symmetric of degree at most $r-2j+1$ in each variable. Counting its monomial symmetric functions gives the binomial coefficient, with no nonzero section for $2j>r+1$. Pascal's identity gives the stated Fibonacci number.
\end{proof}

For $k=\mathbb C$ and $C=\PP^1$ this finite-dimensional algebra also occurs in the work of B.~Feigin and E.~Feigin \cite[Proposition 1.1 in the preprint]{FF}. Their quotient for $m=1$, with variables of indices greater than $r-1$ set to zero, is defined by the coefficients of $(\sum_{a=0}^{r-1}\xi_a t^a)^2$. The calculation above identifies its occurrence in the Markoff incidence scheme and gives a formulation on arbitrary curves.

\subsection{The length in genus one}
The diagonal description gives a different sequence on an elliptic curve.

\begin{proposition}\label{d-prop:lucas}
Suppose that $C$ has genus one and $k$ has characteristic zero. Put $D=r-1\ge2$. Then
\[
 \dim B_{\mathcal N,j}=
 \begin{cases}
 \displaystyle\frac{D}{D-j}\binom{D-j}{j},&0\le j\le D/2,\\[4pt]
 0,&j>D/2 .
 \end{cases}
\]
In particular $\operatorname{length}(\mathcal N)$ is the Lucas number $L_D^{\rm Luc}$, with initial values $L_0^{\rm Luc}=2$, $L_1^{\rm Luc}=1$ and recurrence $L_{n+2}^{\rm Luc}=L_{n+1}^{\rm Luc}+L_n^{\rm Luc}$. The remaining possible values $r=0,2$ give lengths $1,2$, respectively.
\end{proposition}
\begin{proof}
Take $O$ as the origin and put $\mathcal L=\OO_C(O)$. For $j\ge1$ write $\Sigma:C^j\to C$ for addition and $\nu=D-2j$. The line bundle in Proposition~\ref{d-prop:fibonacci} is isomorphic to
\begin{equation}\label{d-eq:ellline}
 (\mathcal L^{\otimes \nu})^{\boxtimes j}\otimes\Sigma^*\mathcal L^{\otimes2}.
\end{equation}
Indeed, on a slice varying only one coordinate both line bundles have degree $\nu+2$ and the sum of the divisor points in the group law is $-2$ times the sum of the fixed coordinates. Hence their ratio is trivial on every such slice. Repeated application of the see-saw principle gives the isomorphism. It respects the symmetric group actions, since the two linearizations can differ only by a character and both act trivially at $(O,\ldots,O)$. Indeed the transposition sign on a diagonal disappears after squaring.

On $Y=\operatorname{Sym}^j C$ write $\alpha:Y\to C$ for addition and $X_O$ for the divisor of effective divisors containing $O$. Formula \eqref{d-eq:ellline} is the pullback of $\OO_Y(\nu X_O)\otimes\alpha^*\mathcal L^{\otimes2}$. Taking invariant sections therefore computes the sections on $Y$. The fibres of $\alpha$ are the complete linear systems of degree $j$, isomorphic to $\PP^{j-1}$, and $X_O$ restricts to the hyperplane class for $j\ge2$ \cite[Section 2.1]{Oprea}. Thus $\nu<0$ gives zero, since then $j\ge2$. For $\nu=0$ there are two sections.

Suppose $\nu>0$. The finite quotient $C^j\to Y$ and averaging in characteristic zero make the cohomology of $\OO_Y(\nu X_O)$ a direct summand of the cohomology of $(\mathcal L^{\otimes \nu})^{\boxtimes j}$. Higher cohomology vanishes by the Künneth formula and Riemann--Roch on $C$. The space of sections has dimension $\binom{\nu+j-1}{j}$ by symmetry. Adding the fibre $\alpha^{-1}(O)$ twice contributes $\binom{\nu+j-1}{j-1}$ each time by the restriction sequence. Indeed the normal bundle of a fibre is trivial and $\OO_{\PP^{j-1}}(\nu)$ has no higher cohomology. This also holds for $j=1$. The result is
\[
 \binom{\nu+j-1}{j}+2\binom{\nu+j-1}{j-1}
 =\frac{D}{D-j}\binom{D-j}{j}.
\]
The same formula gives two at $\nu=0$. Summing over $j$, including degree zero, gives $F_{D+1}+F_{D-1}$ by Pascal's identity. This is $L_D^{\rm Luc}$. For $r=0,2$ the space $L_{r-1}$ has dimension zero or one, giving the two stated lengths.
\end{proof}

\section{Equations with shared coordinates}\label{d-sec:graphs}

For a tuple $\mathbf x$ write $K_{\mathbf x}$ for its coefficient field. For a connected graph, let $\mathbf x=(x_v)_v$ be an assignment. Theorem~\ref{d-th:etale} gives
\begin{equation}\label{d-eq:propagate}
  K_{x_v}=K_{\mathbf x}=K_{(x_v,x_w)}\qquad(e=vw).
\end{equation}
Indeed, an automorphism fixing the coefficients of one coordinate fixes all its neighbours by uniqueness of the other root. Connectivity gives the equality.

\begin{lemma}\label{d-lem:twotypes}
For a geometrically soluble connected graph all assignments with $K_{\mathbf x}\ne K_0$ have the same field. There are at most four such assignments.
\end{lemma}
\begin{proof}
Fix one edge. Every such assignment restricts to the unique class on that edge whose field properly contains $K_0$, by \eqref{d-eq:propagate} and Theorem~\ref{d-th:class}. A class has four representatives, and each representative has at most one extension to the graph.
\end{proof}

\begin{proposition}\label{d-prop:cycle}
Suppose $\Gamma$ is connected and admits an assignment of field $E'\supsetneq K_0$. If either $\ii\notin K$ or the $A_e$ all have the same pole order and leading coefficient, then $\Gamma$ is bipartite.
\end{proposition}
\begin{proof}
Let $\tau$ be the nonidentity automorphism of $E'/K_0$. At each vertex $v$ put
\[
 c_v=(x_v+\tau x_v)/2,\qquad y_v=x_v-c_v.
\]
By \eqref{d-eq:propagate}, $y_v\ne0$. Every edge has even outer degree. On an edge of type $P_{1,1}$ formula \eqref{d-eq:P2} shows that $\tau w=-w$ for the parameter $w$ there, by \eqref{d-eq:alpha}. Both $c_v,c_w$ are nonzero and
\begin{equation}\label{d-eq:colors}
 y_v/c_v=-y_w/c_w.
\end{equation}
Indeed the coordinates before division by $A_e$ are $w-\ii$ and $\sigma(w+\ii)$, up to the two equivalences. On an edge of type $Z_{1,1}$ both coordinates change sign under $\tau$. On any remaining edge the heights are unequal, so $\tau$ must again act by simultaneous negation. Thus $c_v=c_w=0$ on all these edges. Connectivity excludes a mixture of the two cases. If \eqref{d-eq:colors} holds throughout, going around an odd cycle would negate a nonzero function.

Suppose now that all edges are of type $Z$. If $\ii\notin K$, Theorem~\ref{d-th:class} forces every edge to have outer degree two. The ratio of adjacent coordinates is then $\pm\ii$ by \eqref{d-eq:Z2}. A product of an odd number of these ratios cannot equal one.

It remains to treat the case of equal pole orders and leading coefficients of the $A_e$. For an incident edge $e$ put
\[
 d_v=h(A_e x_v),\qquad l_v=\lc(A_e x_v).
\]
These quantities are independent of the edge. On $e=vw$ we have $d_v=rm$, $d_w=sm$, where $r,s$ are the parent degrees in \eqref{d-eq:parents}, in the appropriate order. They are coprime with even sum, hence both odd. All $d_v$ have the same $2$-adic valuation. Set $D_*=\lcm_v d_v$ and $b_v=l_v^{D_*/d_v}$. Both exponents $D_*/d_v,D_*/d_w$ are odd. The two leading coefficients on an edge take the form
\[
 l_v=\pm\ii^{j}\alpha^r,\qquad l_w=\pm\ii^{j'}\alpha^s,
\]
where $j+j'=q$ is odd since $p,q$ are coprime with even sum. The powers of $\alpha$ cancel in $b_v/b_w$. The remaining ratio is $\pm\ii$, and once again there is no odd cycle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d-th:main}]
Equations \eqref{d-eq:propagate} and Lemma~\ref{d-lem:twotypes} give the first assertion. In each component choose a $K_0$-assignment if possible. Otherwise all assignments have the same field, quadratic over $K_0$. Combining the chosen assignments realizes the compositum of their fields, and every assignment has field containing that compositum. The solution scheme is finite étale. Its coordinate algebra is a product of the residue fields of its closed points \cite[Tag 04JI]{Stacks}. Hence a solution over an arbitrary $L/K$ exists precisely when one of these fields embeds into $L$. This is equivalent to the embedding of the least field. Proposition~\ref{d-prop:cycle} proves the bound by $\beta$.

For the converse choose up to $\beta$ bipartite components for the prescribed square roots. On such a component with radicand $b$ take $A_e=1$ and choose $w\in R_K$ of height $2^j$ for some sufficiently large $j$. Such a height exists by Riemann--Roch. Use the same $f_e=(b/2)w^2$ on each edge. With $\xi^2=b/(2\ii)$ put $\xi w$ on one part and $\ii\xi w$ on the other. This solves every equation. Since $d=2^{j+1}$, Lemma~\ref{d-lem:coprime} leaves only this class on each edge, and \eqref{d-eq:Z2} gives precisely the field $\sqr b$.

On any remaining component take a nonconstant $z\in R_K$ and distinct constants $t_v\in K$. Put $x_v=\ii(z+t_v)$. Choose an orientation on each edge and set
\[
 A_e=\frac{2}{t_v-t_w},\qquad f_e=A_e x_vx_w-\frac{2}{A_e}.
\]
The data belong to $K(C)$ since $x_vx_w\in R_K$. The identity $A_e(x_v-x_w)=2\ii$ gives a triple with third normalized entry $2$. Replacing that entry by $A_e^2x_vx_w-2$ gives the required solution. Its strictness follows from $h(f_e)=2h(z)$. These components all have least field $K_0$, completing the construction.
\end{proof}

\begin{remark}
The construction of prescribed fields on bipartite components works over every $K$. In particular a matching of size $r$ over $\Q$ realizes extensions of degree $2^{r+1}$ by taking distinct positive prime radicands.
\end{remark}

\subsection{Lifting a common assignment}\label{d-sec:graphlift}

The local parameters in Theorem~\ref{d-th:deformation} are subject to additional equalities when vertices are shared. The following formula makes their number explicit.

\begin{theorem}\label{d-th:jointlift}
Use the hypotheses of Corollary~\ref{d-cor:countlift}. Let $\Gamma$ be connected with $v_0$ vertices, take the same $A$ on every edge, and fix a residue assignment of type $Z_{1,1}$ on every edge. Let the common pole order of the normalized vertex coordinates be $m$ and put $r=m-a$. Allow all $f_e$ to vary, keeping their pole orders fixed. The number of tuples $(f_e)_e$ modulo $\pi^N$ admitting a lift of the given assignment is
\begin{equation}\label{d-eq:jointlift}
 Q^{(N-1)\dim L_r+\lfloor N/2\rfloor
     \left(\dim L_{r-1}+(v_0-2)\mathbf1_{a=0}\right)}.
\end{equation}
For each tuple the lift of the assignment is unique.
\end{theorem}
\begin{proof}
The ratio of adjacent residue coordinates is $\pm\ii$. Thus the graph is bipartite and all normalized heights agree. Orient the edges from the first part to the second. Changing the signs of vertex coordinates and multiplying $f_e$ by the product of the two endpoint signs gives a bijection of lifting problems. We may therefore arrange that all normalized coordinates reduce to $u$ on the first part and $\ii u$ on the second. Indeed along paths of even length the ratio is $\pm1$. Each normalized prescribed entry then reduces to $\ii u^2$.

Work over $B=\mathcal O/(\pi^N)$ and set $J=\pi^{\lceil N/2\rceil}B$, so $J^2=0$. Use section modules over $B$ in this proof. By Corollary~\ref{d-cor:countlift} each edge has parameters $s_e,w_e$ in \eqref{d-eq:normalform}, with $w_e\in J V_{m-1}$. If edges $e,e'$ meet, equality of their common coordinate gives
\begin{equation}\label{d-eq:link}
 s_{e'}=s_e\bigl(1\pm\ii(w_e-w_{e'})/4\bigr)
\end{equation}
where the sign depends on the part of the common vertex. In particular $s_e(w_e-w_{e'})$ has pole order at most $m$. The leading coefficient of $s_e$ in order $m$ is a unit. If $w_e-w_{e'}$ had any positive pole order, its highest nonzero Laurent coefficient would give a nonzero term above order $m$ in this product. The difference is therefore constant. For $a>0$ it must be zero, since it belongs to $A L_{r-1}$ and the leading coefficient of $A$ is a unit in order $a$. Hence all edges have the same two parameters, and the single-edge formula applies.

Suppose $a=0$, so $r=m\ge1$. Choose a reference edge with parameters $s,w$ and denote its normalized coordinates by $X,Y$ in the order of the two parts. By \eqref{d-eq:link} and connectivity, the coordinate at any vertex $v$ is $X(1+c_v)$ or $Y(1+c_v)$ according to its part, where $c_v\in J$ is a constant. The constants are unique because $J^2=0$ and the leading coefficient of $s$ is a unit. The two reference constants are zero. Conversely all other constants can be chosen independently. On the oriented edge $v v'$ take
\[
 s_e=s\bigl(1+(c_v+c_{v'})/2\bigr),\qquad
 w_e=w+2(c_v-c_{v'})/\ii .
\]
Constants belong to $V_{m-1}$ in this case. Substitution into \eqref{d-eq:normalform} gives the required coordinates and determines $f_e$. There are $|J|^{v_0-2}$ choices, with $|J|=Q^{\lfloor N/2\rfloor}$. Finally uniqueness on each edge for fixed $f_e$ gives uniqueness on the graph, so the count is also the number of distinct tuples of functions.
\end{proof}

\begin{example}
Over $\Z_5$ take the projective line and $A=1$. Consider a four-cycle with alternating residue coordinates $t$ and $2t$, with $f_e=2t^2$ modulo $5$ on every edge. For $N=3$ we have $m=r=1$. Formula \eqref{d-eq:jointlift} gives $5^{4+1+2}=78125$ tuples modulo $125$. With $A=t$, alternating coordinates $t,2t$, and $f_e=2t^3$ modulo $5$, we have $m=2$, $r=1$. The number drops to $5^{4+1}=3125$.
\end{example}

\section{Individual and simultaneous solubility}\label{d-sec:obstruction}

The passage from separate equations to a common coordinate can increase the least field, even if the two equations differ only by a constant rescaling.

\begin{proposition}\label{d-prop:rescale}
Let $c\in K^\times$ with $c^2\ne1$. For the data $(A,f)$ and $(cA,cf)$, a geometric strict solution with a common first coordinate exists if and only if $F=(Aw)^2$ for some $w\in R_k$. All such solutions use the class $Z_{1,1}$ on both edges, and the least field is $K_0(\sqrt{2\lambda})$.
\end{proposition}
\begin{proof}
Write $U=Ax$ for the common coordinate after normalization on the first edge. On the second edge it becomes $cU$, and the prescribed function becomes $c^2F$. The normalized heights are unchanged by scaling. By \eqref{d-eq:height} and \eqref{d-eq:intrinsic} the two outer degrees $n$ and the degrees of the respective parents giving $U$ and $cU$ agree.

Suppose $n>2$. The normalized function $F/\lambda$ is the same on both edges, so $B_n$ and $\gamma_n$ are common. Use $T,Q$ and $\alpha,\alpha'$ for their polynomials and parameter leading coefficients. By \eqref{d-eq:alpha},
\[
 (\alpha'/\alpha)^2=c_Q/c_T,\qquad
 c^2=\frac{\sigma'\ell_Q}{\sigma\ell_T}(\alpha'/\alpha)^n.
\]
If $r$ is the common parent degree, comparison of the leading terms of $cU$ and $U$ gives $c=\zeta(\alpha'/\alpha)^r$ for some fourth root of unity $\zeta$. Since $2r\ne n$, the ratio $\alpha'/\alpha$ is a root of unity. Its square is a positive rational number, hence one. The values of $c_T$ at fixed $n>2$ are distinct. Indeed the absolute values in the two rows of \eqref{d-eq:table} are respectively $n-2q$ and $n-2q+2q^2/n$. Each is strictly decreasing on $0<q\le n/2$, and the second is nonintegral since $\gcd(n,q)=1$ and $n>2$. Thus $T=Q$. The parent of degree $r$ is unique, so $\zeta=\pm1$. This contradicts $c^2\ne1$.

For $n=2$ the possible identities as polynomials in $U$ are
\[
 F=\pm\ii U^2\qquad\text{or}\qquad F=\epsilon(U^2\pm2\ii U-2),\qquad \epsilon=\pm1.
\]
Compare with the same list for $c^2F$ and $cU$. The constant terms exclude mixing the two types. For two identities of the second type the quadratic terms force the same $\epsilon$ and the constants force $c^2=1$. Only the first type remains. Conversely a solution of the first type works on both edges with the very same pair. Its field is given by Theorem~\ref{d-th:class}.
\end{proof}

\begin{theorem}\label{d-th:star}
Let $r\ge2$ and $b\in K^\times$. There exist a pointed curve over $K$ and $r$ equations with a common first coordinate such that each equation separately has least field $K_0$, whereas the system has least field $\sqr b$. The coefficients $A_j$ may all be taken constant.
\end{theorem}
\begin{proof}
Choose distinct odd primes $p_1,\ldots,p_r$ and $c_j\in K^\times$ with pairwise distinct squares. Put $T_j=Z_{1,p_j-1}\in\Z[X]$. With $z$ transcendental over $K$ take the function field defined by
\begin{equation}\label{d-eq:cover}
 T_j(u_j)=c_j^2(b/2)z^2\quad (1\le j\le r).
\end{equation}
To justify this definition, choose any roots in an algebraic closure of $K(z)$. The degree of the resulting compositum is at most $N=\prod_j p_j$. At a place over infinity of ramification index $e$, comparison of pole orders gives $p_j h(u_j)=2e$ at that place. Hence $N\mid e$, so the degree equals $N$, there is just one place above infinity, and it is rational. The same degree argument after extending the constants to $k$ proves geometric integrality. Equivalently, the algebra given by \eqref{d-eq:cover} over $K(z)$ has dimension $N$ and maps onto a field of dimension $N$, also after extending constants. Take its smooth projective model $C$ and the unique point $O$ over infinity. Every $u_j$ is regular away from $O$ by integrality over $K[z]$.

Set $A_j=c_j$ and $f_j=c_j(b/2)z^2$. Formula \eqref{d-eq:cover} supplies a class of odd outer degree on every edge. Its field is $K_0$. Any two edges satisfy the hypothesis of Proposition~\ref{d-prop:rescale}. The common quadratic pair
\[
 x=\xi z,\qquad y_j=\ii\xi z,\qquad \xi^2=b/(2\ii)
\]
works for the entire system and has field $\sqr b$. The proposition shows that every simultaneous field contains this one.
\end{proof}

\begin{example}\label{d-ex:star}
Take $K=\Q(\ii)$, $b=2$, $c_1=1$, $c_2=2$ and $p_1=3$, $p_2=5$. The equations defining the curve are
\[
 -u^3-u=z^2,\qquad v^5+3v^3+v=4z^2.
\]
The map $z$ has degree $15$, with one pole. The two data $(1,z^2)$ and $(2,2z^2)$ admit the respective $K$-pairs
\[
 (\ii u^2,\ii u),\qquad
 \left(-\frac{\ii}{2}(v^4+2v^2),\frac{\ii}{2}v\right).
\]
Their pole orders are $(20,10)$ and $(24,6)$, respectively. A common first coordinate requires $\sqrt2$. For example $x=(1-\ii)z/\sqrt2$ works with both second coordinates equal to $\ii x$.
\end{example}

\section{Counting classes over finite fields}\label{d-sec:finite}

In this section let $K=\F_Q$ with $Q$ odd. The unique decreasing move used in Section~\ref{d-sec:trees} survives in every such characteristic. Although different classes can now have the same outer degree, the counting problem with $f$ varying still has an exact answer.

\begin{lemma}\label{d-lem:identify}
Over an algebraically closed field of characteristic different from two, a pair consisting of a function $f$ and a strict class for $f$ determines the family and the index $p\ge q$ of \eqref{d-eq:present}. For $n>2$ the only identifications of presentations are given by the following table.
\[
 \begin{array}{c|l}
 Z& (u,\sigma)\sim(-u,(-1)^n\sigma)\\
 P& \text{no nontrivial identification}.
 \end{array}
\]
For $Z_{1,1}$ one may take $\sigma=1$ and identify $u$ with $-u$. For $P_{1,1}$ one keeps both signs and identifies $w$ with $-w$ in \eqref{d-eq:P2}.
\end{lemma}
\begin{proof}
Descend at the unique entry of greatest height until the tie. The third entry at the tie distinguishes the families. The unordered parent degrees are obtained from the two heights by division by their gcd. From an unordered pair of unequal coprime positive integers one recovers its predecessor by subtracting the smaller from the larger and reordering. In the forward direction, once the pair has unequal entries, its successor determines which entry was retained. At the first tie the choice of the retained initial entry is fixed by $p>q$ for $n>2$, since the first branch then retains the entry of index $(1,0)$. This recovers the ordered path.

For $n>2$ the two final parent heights are different. After aligning them, equality of classes amounts to changes of two signs on the triples before incorporation of $\sigma$. Transport these signs back along the path. For the first initial triple the signs on the nonconstant entries must agree, and replacing $u$ by $-u$ multiplies $T$ by $(-1)^n$. For the second initial triple the constant $2$ must be fixed. Negating both other entries would change their difference, which is impossible. Conversely the indicated identifications preserve the classes by parity. In degree two interchange is also available, and the assertions follow directly from \eqref{d-eq:Z2} and \eqref{d-eq:P2}.
\end{proof}

For each $f\in R_K$ let $N(f)$ count the geometric classes containing an ordered pair over $K$, and let $I(f)$ count the geometric classes invariant under the $Q$-power Frobenius acting on coefficients. In both counts $A$ is fixed. For $n\mid d$, $n>1$, set $j_n=d/n-a$ and
\[
 M_n=\#\{w\in R_K:h(w)=j_n\}=
 \begin{cases}
 (Q-1)Q^{\ell(j_nO)-1},&j_n\in S(O),\\
 0,&j_n\notin S(O).
 \end{cases}
\]
In particular a height-zero parameter $w$ contributes $Q-1$ choices.

\begin{theorem}\label{d-th:finite}
For every pointed curve over $\F_Q$ and every $A,H$ as above one has
\begin{equation}\label{d-eq:mass}
 \sum_{\substack{f\in R_K\\h(f)=H}} N(f)=
 \begin{cases}
 \displaystyle\frac{1+2\mathbf1_{a=0}}2
 \sum_{\substack{n\mid d\\n>1}}\varphi(n)M_n,& Q\equiv1\pmod4,\\[4pt]
 0,&Q\equiv3\pmod4 .
 \end{cases}
\end{equation}
For the analogous sum of $I(f)$ the following table gives the contribution of each index $(p,q)$ in units of $M_n$. The $P$ columns are included only if $a=0$.
\[
 \begin{array}{c|cc|cc}
  &\multicolumn{2}{c|}{Q\equiv1\pmod4}
  &\multicolumn{2}{c}{Q\equiv3\pmod4}\\
   n &Z&P&Z&P\\ \hline
   2&1&2&1&2\\
   n>2\text{ even}&2&2&0&2\\
   n\text{ odd}&1&2&1&0
 \end{array}
\]
There is one index in each family for $n=2$ and $\varphi(n)/2$ for $n>2$.
\end{theorem}
\begin{proof}
Let $\rho$ denote coefficient Frobenius. A rational pair forces $\ii\in K$ by descent. When $\ii\in K$, a class with a rational representative has a presentation over $K$ by the same descent. In the $Z$ family there are $M_n$ choices of $u$ since $u=Aw$ with $h(w)=j_n$. In the $P$ family $A$ is constant and there are again $M_n$ choices. Both signs are available. Lemma~\ref{d-lem:identify} gives $M_n$ and $2M_n$ classes per index, respectively, for $n>2$, and $M_2/2$ and $M_2$ for $n=2$. This proves \eqref{d-eq:mass}.

For the invariant count, a Frobenius-fixed presentation modulo the identifications automatically has $f\in R_K$. Each condition $\rho u=\eta u$ for a fixed nonzero scalar $\eta$ gives $M_n$ choices. Divide by a scalar $\delta$ with $\delta^{Q-1}=\eta$ to obtain a rational parameter. The same statement applies to $w=u+\ii$ in the quadratic $P$ family. When $\rho\ii=\ii$, for $n>2$ only even $Z$ allows the additional possibility $\rho u=-u$. In degree two both families allow either sign of the centered parameter.

When $\rho\ii=-\ii$, the action on presentations of degree $n>2$ is
\[
 Z:\ (u,\sigma)\longmapsto(\rho u,(-1)^q\sigma),\qquad
 P:\ (u,\sigma)\longmapsto(-\rho u,(-1)^n\sigma).
\]
For $Z$ this follows from the powers of $\ii$ in the parent leading coefficients and the integral monic normalizations. For $P$ one uses $\ii^{-n}P_{p,q}(\ii X)\in\Z[X]$, obtained by the recurrence, and likewise for each parent. For even $n$ we have $q$ odd, so $Z$ has no invariant class. For odd $n$ exactly one of $\rho u=u$ and $\rho u=-u$ is allowed for $Z$. The $P$ family requires even $n$ and $\rho u=-u$, with both signs of $\sigma$. Finally, in degree two \eqref{d-eq:Z2} with $\sigma=1$ requires $\rho u=\pm\ii u$, and \eqref{d-eq:P2} requires $\rho w=\pm w$. Dividing by the identifications gives the table.
\end{proof}

The sum in \eqref{d-eq:mass} counts a function once for each rationally represented class. This distinction is essential in small characteristic. It also allows the formula to depend on $C$ only through the Weierstrass semigroup at $O$.

\section{Reduction over number fields}\label{d-sec:reduction}

Let $K$ be a number field and let $R$ be its ring of integers with finitely many primes inverted, including those above $2$. Choose $R$ so that $C$ extends to a smooth projective curve with geometrically integral fibres, $O$ extends to a section, and all functions in \eqref{d-eq:graph} extend with the given exact pole orders on every fibre. Require also that the finitely many spaces of sections used for the coefficient equations and vertex identifications are locally free and commute with base change. These conditions hold after deleting finitely many primes by spreading out and cohomology and base change. We impose no condition on the number of solutions in a fibre.

Let $\cX=\Spec B$ be the resulting affine scheme of ordered assignments over $R$. Put $B_{\rm tor}=\ker(B\to B\otimes_R K)$. A geometric solution in a special fibre is called \emph{additional} if it is not the specialization of any geometric generic solution.

\begin{theorem}\label{d-th:integral}
The algebra $B$ is finite and unramified over $R$, and $B/B_{\rm tor}$ is finite étale. At a prime $\mathfrak p$ let $R'$ be the strict henselization of $R_{\mathfrak p}$, with uniformizer $\pi$. There is a decomposition
\begin{equation}\label{d-eq:henselian}
 B\otimes_R R'\simeq (R')^{N_0}\times
 \prod_{\nu=1}^{j_{\mathfrak p}} R'/(\pi^{e_\nu}),\qquad e_\nu\ge1,
\end{equation}
where $N_0$ is the number of geometric generic assignments. Thus the primes with additional solutions are exactly $\Supp_R B_{\rm tor}$, and
\[
 j_{\mathfrak p}=\dim_{\kappa(\mathfrak p)}
 (B_{\rm tor}\otimes_R\kappa(\mathfrak p)).
\]
An additional point belonging to the factor of exponent $e_\nu$ lifts over $R'/(\pi^m)$ precisely for $1\le m\le e_\nu$, and each such lift is unique.
\end{theorem}
\begin{proof}
For a single equation take the projective homogenization in Proposition~\ref{d-prop:variation} over $R$, locally trivializing the modules of sections. On every geometric fibre a point at infinity would give a nonconstant unit off the unique marked point. Hence the homogenization lies in the affine chart. It is proper with finite fibres and is therefore finite. For several edges the vertex identifications give a closed subscheme of the product. The geometric fibres are reduced by Theorem~\ref{d-th:etale}, so $\Omega_{B/R}=0$ by base change and Nakayama's lemma. This proves unramifiedness.

Over $R'$ the finite algebra splits into local factors, each of whose reduction modulo $\pi$ is the separably closed residue field. By Nakayama's lemma each factor is generated as a module by $1$. Thus it is a quotient of $R'$ by zero or a power of $\pi$, as also follows from \cite[Tag 04HJ]{Stacks}. Counting generic points gives \eqref{d-eq:henselian}. Removing the torsion leaves the free factors locally, so the quotient is finite étale. The remaining assertions follow by reduction and by testing when the quotient map to $R'/(\pi^m)$ factors through each local algebra.
\end{proof}

Theorem~\ref{d-th:integral} requires no further localization at discriminants of auxiliary polynomials. Given a finite module presentation of $B$, the elementary divisors at $\mathfrak p$ give the exponents in \eqref{d-eq:henselian} with their geometric multiplicities. One can obtain such a presentation directly from the coefficient equations. For each variable, search for a monic relation in the defining ideal, increasing the degree of the relation and the degrees of its multipliers. Each bounded search is linear algebra over $R$, and finiteness guarantees termination. Modulo the resulting monic relations the polynomial ring has a finite monomial basis. The products of these monomials with the original equations give a relation matrix in this basis.

\begin{corollary}\label{d-cor:density}
If the system is geometrically insoluble, only finitely many primes of $R$ admit a solution over their residue field. Otherwise let $E$ be the least field in Theorem~\ref{d-th:main}, and put
\[
 e=\dim_{\F_2}\langle[-1],[b_1],\ldots,[b_s]\rangle
       \quad\text{in }K^\times/K^{\times2}.
\]
Away from $\Supp_R B_{\rm tor}$ a residue-field solution exists exactly at primes splitting completely in $E$. The natural density is $2^{-e}$. In particular a connected system has density in $\{0,1/4,1/2,1\}$. Solubility over every completion of $K$ is equivalent to solubility over $K$.
\end{corollary}
\begin{proof}
Off the stated support the Frobenius action on a geometric special fibre is that on the generic finite étale scheme. All fields of assignments contain $E$ and some assignment has field $E$. As $E/K$ is Galois, Frobenius fixes an assignment exactly when its restriction to $E$ is trivial. Elementary Kummer theory gives $[E:K]=2^e$. The density assertion follows from the Chebotarev density theorem \cite{Cheb}. If the system has a point over each completion, $E$ embeds into each completion by Theorem~\ref{d-th:main}. Every unramified finite place therefore splits completely in $E$, forcing $E=K$. The converse follows by base extension.
\end{proof}

More precisely, in component $j$ let $a_j$ count assignments of field $K_0$ and $b'_j$ count the others. When $b'_j>0$ write $E'_j$ for their common field, and otherwise put $E'_j=K_0$. At a prime outside the exceptional support the number of residue-field assignments is zero if Frobenius moves $\ii$. For a Frobenius element $g$ fixing $\ii$ it is
\[
 \prod_j\left(a_j+b'_j\mathbf1_{g|_{E'_j}=1}\right).
\]
Thus the distribution of the number of assignments is obtained by taking $g$ uniformly in the Galois group of the compositum of $K_0$ and all $E'_j$. This includes dependencies among the square classes of different components.

\subsection{A fibre supported at the prime five}

We compute the integral scheme for a cubic whose exceptional classes were found by Yan \cite[Example E]{Yan}. That example uses normalized entries. We take $A=1$ so that the same entries are the original functions.

\begin{proposition}\label{d-prop:five}
Over $\Z[1/2]$ take the projective line, $O=\infty$ and $f=t^3-1$. The scheme of ordered strict pairs is
\[
 \coprod_{j=1}^4\Spec\bigl(\F_5[a]/(a^3-1)\bigr).
\]
In particular all twelve geometric points in characteristic five are additional and none lifts modulo $25$ over an unramified extension.
\end{proposition}
\begin{proof}
Descent forces degree three and an affine parameter. The polynomials are
\[
 Z_{2,1}(X)=\ii(X^3-X),\qquad
 P_{2,1}(X)=X^3+2\ii X^2-3X-2\ii.
\]
In characteristic different from two and three their monic centered linear coefficients are $-1$ and $-5/3$, respectively. The vanishing of this coefficient is invariant under affine substitution with invertible slope and multiplication by a nonzero scalar. For $t^3-1$ it vanishes, leaving only characteristic five. In characteristic three the first polynomial retains a nonzero linear term after affine substitution, and the second retains a nonzero quadratic term.

In characteristic five choose $\ii=2$. Then $P_{2,1}(X)=(X-2)^3-1$. Coefficient comparison gives exactly
\[
 U=at+2,\qquad V=(at)^2+3at,\qquad a^3=1,
\]
up to simultaneous negation and interchange. These pairs give three distinct classes and their four translates are disjoint. It remains to determine the exponents in \eqref{d-eq:henselian}.

Work in the strict henselization at $5$ modulo $25$. Suppose one of the displayed pairs lifts, writing $F=t^3-1$ and using $U,V$ for the lifts of degree at most two. The coefficient of $t^7$ in $FUV$ forces $U$ to be affine, since the leading coefficient of $V$ is a unit. Its slope is a unit as well. Put $W=UV-F$ and $B_1=UW-V$. The identities
\[
 FW=U^2+V^2,\qquad VB_1=U^2+W^2
\]
show that $W$ is affine with unit slope and $B_1$ is constant, by comparing degrees with the unit leading coefficients. Write $W=cU+b$. Modulo five one has $W=at+1$ and $B_1=2$, so $b$ and $c$ are units. The equation $U^2+W^2+B_1^2=B_1UW$, compared in powers of $U$, gives
\[
 1+c^2=B_1c,\qquad 2bc=B_1b,\qquad b^2+B_1^2=0.
\]
Consequently $c^2=1$, $B_1=2c$ and $b^2=-4$. Substituting back yields
\[
 F=cU^3+bU^2-3cU-b.
\]
As a polynomial in $U$ its monic centered linear coefficient is $-5/3$, nonzero modulo $25$. A unit affine substitution divides this coefficient by the square of the slope. It therefore cannot vanish for $F=t^3-1$. This contradiction proves that every exponent is one. The displayed parametrization identifies the reduced fibre over $\F_5$, proving the assertion over $\Z[1/2]$.
\end{proof}

\section{What changes in positive characteristic}\label{sec:positive}

We exhibit two differences from characteristic zero. In every odd characteristic a nonconstant coefficient already admits two classes over a polynomial ring. On varying the pointed curve every positive number of classes occurs, still with nonconstant coefficient.

\subsection{Distinguishing an outer polynomial}
Let $k$ be algebraically closed of odd characteristic $p$. Continue to write $M_{a,b}=i^{-b}Z_{a,b}$ for both orders of the indices. For odd degree the linear coefficient is $\pm1$, by the same induction as in Lemma~\ref{lem:uniqueext}. Consequently for a fixed odd-degree polynomial $T$ of this family, two parameters vanishing at the same point with $T(u)=T(v)$ coincide. The divided difference is a unit at that point.

\begin{lemma}\label{lem:edge}
If $n>1$ is odd, $n\equiv0$ or $1\bmod p$, $j$ is odd, $1\le j<n$ and $(n,j)=1$, then
\[
 M_{n-j,j}=M_{n-1,1}\quad\Longrightarrow\quad j=1.
\]
\end{lemma}
\begin{proof}
Suppose $j>1$. Comparing the coefficients of degree $n-2$ gives $j\equiv1\bmod p$, hence $j\ge7$. In formal series put
\[
 z=X^{-2},\qquad L(z)=\frac{1+\sqrt{1-4z}}2,\quad
 B(z)=(1-4z)^{-1/2},\quad \eta=z/L(z)^2 .
\]
For a polynomial of positive degree put $\lambda(T)=T L(T^{-2})$. For the first tree, including the two seeds, put
\[
 E_{m,b}=\lambda(Z_{m-b,b})/(i^b X^m).
\] For adjacent parents of degrees $c,d$ and second indices $b,b'$ one has
\[
 E_{c+d,b+b'}\equiv E_{c,b}E_{d,b'}\pmod {z^{c+d}}.
\]
Indeed for the two parent values $U,V$ put $s_1=U^{-2}$ and $s_2=V^{-2}$. The larger root of the Markoff quadratic is $W=UV L(s_1+s_2)$. The difference
\[
 L(s_1+s_2)L\bigl(s_1s_2/L(s_1+s_2)^2\bigr)-L(s_1)L(s_2)
\]
is divisible by $s_1s_2$, as seen by setting each variable equal to zero.

The edge recurrence gives $M_{m-1,1}=XS_m$. Its characteristic roots are $XL$ and $(XL)^{-1}$. Thus $XS_m/X^m=L^mB(1-\eta^m)$ and $h_m=E_{m,1}/(L^mB)$ satisfies
\[
 (h_m-1)(h_m+\eta^m)=-4z\eta^m .
\]
It follows that $h_1=1-4z^2+O(z^3)$, and for $m\ge2$,
$h_m=1-4z^{m+1}(1+2mz+O(z^2))$.

Put $s=\lceil n/j\rceil$ and $\Delta=sj-n$, so $0<\Delta<j$. In degree and second-index coordinates,
\[
 (n,j)=\Delta(s-1,1)+(j-\Delta)(s,1).
\]
The two vectors are neighbours of determinant of absolute value one. The first sum inside their interval has degree $2s-1$. Iterating the congruence, and using $n+1\ge2s-1$, gives
\[
 1=\frac{E_{n,j}}{E_{n,1}}\equiv
 B^{j-1}h_{s-1}^{\Delta}h_s^{j-\Delta}\pmod{z^{2s-1}}.
\]
The equality uses the sign difference of the two phases.

Let $t=p^{\ord_p(j-1)}$. The first nonconstant term of $B^{j-1}$ is in degree $t$, and its exponents are multiples of $t$. If $s>t$, that term survives. If $s<t$, the coefficient at $s$ is $-4\Delta$. When this vanishes, $s\equiv n\equiv0$ or $1\bmod p$, so $s\ge3$ and $s+1<t$. The coefficient at $s+1$ is then $-4$. If $s=t$ and $p\mid n$, the term of $B^{j-1}$ at $t$ survives since $\Delta\equiv0$. If $s=t$ and $n\equiv1$, then $\Delta\equiv-1$ and the coefficient at $s+1<2s-1$ is
$-4(2(s-1)\Delta+j-\Delta)=-16\ne0$. Each case contradicts the congruence.
\end{proof}

\begin{theorem}\label{th:positive}
Over every finite field $k$ of odd characteristic and for each $r\ge1$ there are a smooth projective geometrically integral pointed curve $(C,O)$ over $k$ and nonconstant $A,f$ with $h(Af)$ odd, having exactly $r$ geometric classes. Over a finite extension $K/k$ the number with representatives is $r$ if $i\in K$ and zero otherwise.
\end{theorem}
\begin{proof}
Choose distinct primes $n_1,\ldots,n_r\ge7$ congruent to $1\bmod p$. To find another, take $M$ divisible by $p$ and the previously excluded primes, including $2,3,5$. Each prime divisor of $1+M+\cdots+M^{p-1}$ is new and the order of $M$ modulo it is $p$. Put $T_n=M_{1,n-1}$, $D=\prod n_i$ and take the smooth joint model $B$ of $T_{n_i}(u_i)=F_0$ over the $F_0$-line. The degree and pole argument of Lemma~\ref{g-comp} gives geometric integrality and one rational point $I$ at infinity. At the origin $P$ all the derivatives are units. The functions $F_0,u_i$ have simple zeros there.

Since $\Jac(B)(k)$ is finite, there is a function $L\in k(B)$ with divisor $a(P-I)$ for some $a>0$. It can be taken over $k$ by base change of the degree-zero Riemann--Roch space. Choose a prime $b>\max(a,D,p)$ and normalize in $A^b=L$. This gives a geometrically integral cover $C$ of degree $b$, totally ramified at $P,I$ and unramified elsewhere. Denote the points above them by $P',O$. Then
\[
 g(C)=b g(B),\qquad \divi A=a(P'-O),\qquad
 F=F_0,\quad f=F_0/A,\quad h(F)=bD .
\]
Each $u_i$ has order $b$ at $P'$, so $A\mid u_i$ and we have $r$ classes.

Over $\bar k$ every presentation has odd degree $n$ and can be written $F=M_{n-j,j}(u)$ with $j$ even, $A\mid u$. The geometric deck group fixes $P'$ and $F$, hence fixes $u$ by the divided difference at $P'$. Thus $u\in\bar k(B)$ and $n\mid D$. If $n_i\mid n$, at $I$ take the $n_i$th root of $F$ with expansion $u_i+O(u_i^{-1})$. Expanding the same root in $u$ gives a polynomial part of degree $n/n_i$ since $p\nmid n_i$. The difference of the polynomial parts is regular everywhere and vanishes at $I$. Thus $u_i\in\bar k[u]$.

If two distinct primes $n_i,n_j$ divide $n$, then $\bar k(u_i,u_j)$ is rational by L\"uroth. The single pole gives a polynomial common composite of degree $n_i n_j$. By Ritt's second theorem in the form of \cite[Fact~3.3]{Gathen}, the smaller outer polynomial is equivalent under affine changes to a power or a Dickson polynomial. The degrees are coprime and prime to $p$. Exchanging seeds reduces this test to $XS_n$ with $n$ now the smaller prime. The centered monic coefficients in degrees $n-2,n-4$ are $-(n-2),(n-3)(n-4)/2$. A scaled Dickson polynomial would give $-nz,n(n-3)z^2/2$ for some $z$, including the power case $z=0$. Since $n\equiv1\bmod p$, this requires $z=-1$ and $3=-1$, impossible.

Thus $n=n_i$ and $u=c u_i$ since both vanish at $P$. The linear coefficients give $c=\pm1$, and monicity gives $c=1$. Exchanging the two seeds in both normalized polynomials reduces their equality to Lemma~\ref{lem:edge}. Hence $j=n_i-1$. All the listed parameters are rational over $k$ and the representatives exist over $k(i)$. Conversely the final Vieta tie requires $i$ in the coefficient field.
\end{proof}

\begin{proposition}\label{prop:positivepoly}
On the line over a finite field $k$ of odd characteristic $p$ take $n=p^e$, $e\ge1$, $K_1=(n-1)/2$, $c\in k^\times$ and
\[
 A=w,\qquad f=cw(c^2w^4+4)^{K_1}.
\]
The geometric count is $1+\1_{n\equiv1\bmod4}$. Over a finite extension containing $i$, the count is
$1+\1_{n\equiv1\bmod4}\1_{c/i\text{ is a square}}$.
Over an extension missing $i$ there are no representatives. In particular $n=p^2$ always gives two geometric classes.
\end{proposition}
\begin{proof}
By Frobenius, $S_n(X)=(X^2-4)^{K_1}$. Exchanging the seeds gives $M_{1,n-1}=X(X^2+4)^{K_1}$. This yields a presentation at $cw^2$. The quadratic one exists just when $F=i u^2$ with $w\mid u$. The quartic $c^2w^4+4$ has four distinct nonzero roots, which gives the stated square condition.

In any geometric presentation $F=T(u)$ the degree $m>1$ divides $2n$, $w\mid u$, and $\ord_0(T)\ord_0(u)=2$. For odd $m$, the root of $T$ at zero is simple. As $F(iw)=-F(w)$, uniqueness at the origin gives $u(iw)=-u(w)$. A nonzero root of $u$ would therefore supply four roots of multiplicity $K_1$, giving $\deg u\ge2+4K_1=2n$. Hence $m=n$, $u=bw^2$. With even second index and absorbed sign, comparison of linear and leading coefficients gives $b=c$. Exchanging seeds and applying Lemma~\ref{lem:edge} proves uniqueness in this degree.

For even $m$ we have $T(X)=J(X^2)$ with $J'(0)\ne0$ and $\ord_0 u=1$. Applying the divided difference to $F(-w)=F(w)$ gives $u(-w)^2=u(w)^2$, so $u$ is odd. Nonzero roots would occur in pairs of multiplicity $K_1/2$, giving $\deg u\ge1+K_1$. For $m>2$ this is impossible as $m\ge2p$. The only remaining possibility would be $u=bw$, $m=2n$. But the normalized coefficient of degree $2n-2$ is $-(2n-2j)\ne0$ since $p\nmid j$, whereas the corresponding term of $F$ is absent.
\end{proof}

\subsection{Characteristic two}
\begin{theorem}\label{th:char2}
Over a finite field $k$ of characteristic two let
\[
 m_A=\max\{m\ge1:F=D_m(U),\ U\in A R_{\bar k}\}.
\]
The admissible integers are exactly the divisors of $m_A$, with unique parameter for each, defined over $k$. Write $F=D_{m_A}(U_*)$. All classes over $\bar k$ have representatives over $k$, namely
\[
 (x,y)=\left(D_j(U_*)/A,\ D_{m_A-j}(U_*)/A\right),
 \qquad 1\le j\le\lfloor m_A/2\rfloor .
\]
\end{theorem}
\begin{proof}
On the normalization of $\epsilon^2+F\epsilon+1=0$ the two points at infinity are distinct by the two Newton slopes. The equation is separable, and irreducible by the one-pole unit argument. The pole order at the point $O_+$ where $\epsilon$ has a pole embeds the group of norm-one units of the affine normalization into $\Z$, since a constant of norm one is one. Let $\eta$ generate it with least positive order $\rho$. Write $\epsilon=\eta^\mu$ and $T=\eta+\eta^{-1}\in R_{\bar k}$. The choice of $O_+$ and uniqueness give Frobenius invariance.

For a solution $w=(y+\epsilon x)/f$ has norm one and trace $Ax$. It and its inverse are integral on the affine normalization, so $w=\eta^j$. Taking the traces of $w$ and $\epsilon^{-1}w$ gives
$Ax=D_{|j|}(T)$, $Ay=D_{|\mu-j|}(T)$. Conversely these traces satisfy the equation by multiplication. Strictness gives $0<j<\mu$, and interchange identifies $j$ and $\mu-j$.

At every point $Q$ above a zero of $A$, divisibility of the first trace by $A$ is equivalent to
$\ord_Q(\eta^j-1)\ge\lceil\ord_Q(A)/2\rceil$, since $\eta^j+\eta^{-j}=(\eta^j-1)^2/\eta^j$. These conditions define a subgroup $l\Z$ containing $\mu$. The other trace is automatically divisible for $j$ in this subgroup.

If $F=D_m(U)$, choose $\alpha+\alpha^{-1}=U$ with $\alpha^m=\epsilon$, replacing $\alpha$ by its inverse if needed. The two quadratic fields coincide by irreducibility. Hence $\alpha$ is a norm-one unit of the same normalization and $\alpha=\eta^{\mu/m}$. Conversely each $m\mid\mu$ with $l\mid\mu/m$ works by taking $U=D_{\mu/m}(T)$. This proves the assertions with $m_A=\mu/l$.
\end{proof}

\section{A height range uniform in odd characteristic}\label{sec:shortheight}

The unbounded counts of Theorem~\ref{th:positive} require some freedom in the pole orders. At small height ratios there is a uniform classification. Here $k$ is algebraically closed of characteristic different from two, $A,f$ are nonconstant, $a=h(A)$, $H=h(f)$ and $F=Af$. Put $E:w^2=v^3+v$, with origin $I$ at infinity.

\begin{theorem}\label{th:shortheight}
If $H\le9a$ there are at most two classes. Equality holds exactly in the following cases.
\begin{enumerate}
\item There are $v,w\in R$ with $F=v^3+v=w^2$ and $A^2\mid v$. Then $2\mid a$, $6\mid h(F)$ and $H\ge5a+6$.
\item One has $H=9a$ and, for $z=cA$, $c\in k^\times$, one of the following holds.
\[
 \begin{array}{c|c|c}
 \charac k &F&\text{outer degrees}\\ \hline
 3&z^2(z^4+1)^2&2,5\\
 5&z^2(z^4-1)^2&2,5\\
 5&\pm i z^6(z^2-4)^2&2,10
 \end{array}
\]
\end{enumerate}
\end{theorem}
\begin{proof}
We use the following one-pole observation. If $L$ has even degree, $u\in R$ is nonconstant and $L(u)$ is a square in $k(C)$, then $L$ is a square polynomial. Otherwise the smooth model of $Y^2=L(X)$ has two points above infinity. A nonconstant map from $C$ to that model with $X=u$ cannot cover both.

For two presentations $T(u)=S(v)=F$ let $B$ be the smooth model of $k(u,v)$, $J$ the point below $O$, $D=h_J(F)$ and $m=[k(C):k(B)]$. On $B$ put $Z=\min((u)_0,(v)_0)$ coefficientwise and $b=\deg Z$. We have
\[
 1\le b\le\min(\ord_0 T,\ord_0 S),\qquad a\le mb,\qquad D\le10b .
\]
Indeed $(A)_0$ is bounded by the pullback of $Z$. The sum of the orders of $u$ on the branches through $(0,0)$ is the intersection multiplicity of the image component with $X=0$, at most $\ord_0 S$ since the component equation divides $T(X)-S(Y)$. This multiplicity calculation also follows by comparing the local ring with its normalization. Multiplication by $X$ on their finite length quotient has kernel and cokernel of the same length. Interchange the parameters for the other bound. Both outer degrees divide $D$, and if one equals $D$ its parameter has a simple pole, making $B$ rational with this parameter as coordinate.

Since $A$ divides each parameter, the outer degrees are at most ten. For odd $n$ take $F=M_{n-j,j}(u)$ with even $j$. For $n>2$ even take $F=\pm iM_{n-j,j}(u)$ with $j<n/2$, identifying $u$ and $-u$. At $n=2$ take $F=iu^2$. These choices follow by exchanging seeds and changing signs in Proposition~\ref{c-prop:tree}. The coefficient vectors of the monic polynomials in descending powers of step two, ending with $X$ or $X^2$, follow from the recursion.
\[
\begin{array}{c|c|l}
 n&j&\text{coefficient vectors}\\\hline
 2&1&(1)\\
 3&2&(1,1)\\
 4&1&(1,-2)\\
 5&2,4&(1,-1,1),\ (1,3,1)\\
 6&1&(1,-4,3)\\
 7&2,4,6&(1,-3,2,1),\ (1,1,2,1),\ (1,5,6,1)\\
 8&1,3&(1,-6,10,-4),\ (1,-2,2,0)\\
 9&2,4,8&(1,-5,7,-2,1),\ (1,-1,3,-2,1),\ (1,7,15,10,1)\\
 10&1,3&(1,-8,21,-20,5),\ (1,-4,5,0,-3)
\end{array}
\]

\smallskip
\noindent\emph{At least one degree odd.}
Here $b=1$, so $D\le10$. A given odd polynomial determines its parameter by the divided difference at a common zero. For distinct indices of the same degree seven or nine, $D$ is the degree itself. The parameters are proportional since they vanish together, then equal by the linear coefficients. The second coefficients distinguish the indices except in degree nine for $j=2,8$ in characteristic three, when the coefficients at $X^5$ differ by eight.

For degree five, put $k_0=h_J(u)=h_J(v)\le2$ and cancel the leading term by writing $v=cu+z_0$ with $h_J(z_0)<k_0$. A constant $z_0$ is zero by the common zero. Outside characteristic five a nonconstant $z_0$ leaves an uncancelled term of pole order $4k_0+h_J(z_0)>3k_0$. Proportionality contradicts the linear and cubic coefficients. In characteristic five $c=1$ and $5(k_0-1)<3k_0$, so the distinct cubic coefficients are impossible.

Distinct degrees can only be $(2,3),(2,5),(3,6),(3,9),(5,10)$. In $(3,6)$ and $(5,10)$ the lower parameter is a quadratic in the higher parameter $X$, even by the odd divided difference applied at $X$ and $-X$. It is thus a multiple of $X^2$, producing no term two below the leading degree, contrary to the table. In $(3,9)$ the same argument gives an odd cubic $\alpha X^3+X$. If $b_j$ denotes the coefficient at $X^j$ in the degree-nine polynomial, one needs
\[
 \alpha=b_3-1,\qquad \alpha^3=1,\qquad 3\alpha^2=b_7,\qquad 3\alpha=b_5 .
\]
For the three indices the absolute differences in these last three equalities are
\[
 (28,32,16),\qquad (28,28,12),\qquad (728,236,12).
\]
Each triple has gcd four. In the remaining pairs the quadratic presentation gives a square, so the odd parameter is divisible by $A^2$ by the simple root at zero. In degree five its order is at most $2a$, hence it is $z^2$ with $z=cA$ and $H=9a$. The one-pole observation applied to $z^8+\beta z^4+1$, $\beta=-1,3$, forces $\beta^2=4$, giving the first two boundary rows.

\smallskip
\noindent\emph{Both degrees even.}
In the presence of a quadratic class the other polynomial must be a square. Degrees four and six have simple nonzero roots. In degree eight, removing $X^2$ or $X^4$ leaves a cubic in $X^2$ with nonzero constant term or a quadratic of discriminant $-4$. Neither gives a square. In degree ten the parameter is $z=cA$. After removing $X^2$ the monic quartic in $Y=X^2$ must be a square, since every nonzero root has even multiplicity and the degree is even. Its possible monic square roots are $Y^2-4Y+5/2$ and $Y^2-2Y+1/2$. The latter fails at the linear coefficient. The former requires $25=20$, giving exactly the last boundary row.

If one degree is four and the other is larger, $M_{3,1}(u)=(u^2-1)^2-1$ requires $1\pm M_{n-j,j}$ to be a square. Its square root is even by its nonzero constant term, excluding degrees six and ten. In degree eight the possible monic square roots after normalizing the leading coefficient are $Y^2-3Y+1/2$ and $Y^2-Y+1/2$, both failing at the linear coefficient.

For equal even degrees prime to the characteristic, leading-term cancellation as in degree five forces proportionality. In degree ten proportionality follows directly from divisibility by $A$ and the pole order. For any fixed index, two nonzero coefficients two degrees apart force the ratio to be $\pm1$, giving the same class. The degree-eight polynomials have different orders at zero. Scaling the second degree-ten polynomial to the first would require inverse square two by the $X^8$ term, then $21=5\cdot 2^2$.

For equal degree six in characteristic three, put $x=u^2$, $y=v^2$. Then $x^3-x^2=\pm(y^3-y^2)$. For the plus sign and $x\ne y$, put $z=x-y$. Then $z^2=x+y$ and $2u^2=z(z+1)$, impossible by the one-pole observation. For the minus sign $s=x+y\ne0$, and $z=(x-y)/s$ satisfies $z^2=2s-1$. Thus $z\in R$ and $1-z^2=(2uv/s)^2$, again impossible. In both cases constant $z$ forces constant parameters.

For $(6,8)$ we have $24\mid D$, so neither order at zero can be two. Only the degree-six polynomial in characteristic three and the second degree-eight polynomial remain. Thus $D\le40$, $D=24$ and $b\ge3$. The parameters have pole orders $4,3$, respectively, so $(v)_0\le(u)_0$. The function $Z_1=u/v$ has pole order one and $v$ is cubic in $Z_1$. Dividing by $v^4$ gives
\[
 Z_1^4(Z_1^2v^2-1)=\pm(v^4+v^2-1).
\]
The polynomial on the right is squarefree in characteristic three, so $v-v(0)$ would have order four at zero. Finally, for $(6,10)$ and $(8,10)$ the higher parameter $v$ is proportional to $A$. We have $D\le40$ and respectively $30\mid D$ or $40\mid D$. The table then forces the two orders at zero to be four and six. At each zero of $v$, $4\ord u=6\ord v$. In the first case the zeros of $v$ all have even orders summing to three. In the second case $h_J(u)\ge6$ contradicts $h_J(u)=5$.

Every pair therefore includes the unique quadratic class. Each listed possibility supplies both presentations by substitution. In the cubic case the map to $E$ pushes $\divi A$ down to $a((0,0)-I)$, giving even $a$. Also $6\mid h(F)$. If $v/A^2$ were constant, a nonzero constant multiple of $1+c^2 A^4$ would be a square for $c\ne0$, contrary to the one-pole observation. Thus $h(v/A^2)=h(F)/3-2a$ is a positive even integer. This proves the asserted bound.
\end{proof}

\begin{corollary}\label{cor:ratio}
Let $k$ have odd characteristic $p$. On a fixed pointed curve put
\[
 \lambda(C,O)=\inf_{A,f\in R\setminus k,\ N_C(A,f)\ge2} h(f)/h(A).
\]
Then $\lambda(C,O)=5$ precisely when there is a separable pointed map $\psi:C\to E$. The infimum five is never attained. Otherwise $9\le\lambda(C,O)\le 2p^2-1$, and $\lambda(C,O)=9$ for $p=3,5$. In genus at least two only finitely many markings of a fixed curve give five.
\end{corollary}
\begin{proof}
A ratio below nine gives $v,w$ in Theorem~\ref{th:shortheight}. Write $v=v_0^Q$ for the largest possible $p$-power $Q$. Then $w_0=w/(v_0^3+v_0)^{(Q-1)/2}$ gives the separable map $(v_0,w_0)$, since $v_0$ is not a $p$th power. Conversely for a separable pointed map of degree $m$ take $Q=p^e$, $e\ge1$, and
\[
 A=v_0^{(Q-1)/2},\qquad f=(v_0^3+v_0)^Q/A .
\]
Then $a=m(Q-1)$ and $H=5a+6m<9a$. The other upper bounds follow by substituting any nonconstant $A$ for the line coordinate in Proposition~\ref{prop:positivepoly} with $n=p^2$, or in the boundary rows of Theorem~\ref{th:shortheight}. The two distinct outer degrees persist. Finally Riemann--Hurwitz with the different gives $m\le2G-1$. Translate these bounded-degree maps so a fixed source point maps to $I$. The scheme of such maps is of finite type and its tangent space is $H^0(C,\OO_C(-O_*))=0$ at each map, where $O_*$ is that fixed point. There are finitely many translated maps. If $G\ge2$, the desired markings are among their ramification points.
\end{proof}

\begin{corollary}\label{cor:progressions}
On the same curve the set of differences $H-5a$ for two classes with $H<9a$ is a finite union of arithmetic progressions. For each separable pointed $\psi$ as above put $D=\psi^*(0,0)$ and $\xi=[D-mO]$. Its contribution is
\[
 \{6r:r\ge1,\ L\ge0,\ \deg L=r,\ \Supp L\subseteq\Supp D,\
                  [L-rO]=\xi\ \text{for some such }L\}.
\]
Every difference in this set occurs at arbitrarily large heights.
\end{corollary}
\begin{proof}
The class $\xi$ has order two. Otherwise $v_0$ would be a square and the one-pole observation would make $X^4+1$ a square. For the $p$-power $Q$ in the preceding proof take $L=QD-(A)_0$. Its degree is $r=mQ-a$ and $H-5a=6r$. Conversely for any such $L$, all sufficiently large $Q$ give $0\le QD-L\sim(mQ-r)O$ since $Q$ is odd. Choose this as the zero divisor of $A$ and use $F=(v_0^3+v_0)^Q$. The inequality $H<9a$ holds for large $Q$. Adding $2D$ to $L$ preserves its class condition, hence each nonempty residue class modulo $2m$ contains every term after its minimum. There are finitely many pointed maps by the same fixed-point tangent argument.
\end{proof}

\section{The genus distribution at minimum height}\label{sec:law}
Fix a finite field $k=\F_q$ of odd characteristic $p$. Let $\mathcal X_s$ consist of $k$-isomorphism classes of quadruples $(C,O,A,f)$ with $O$ rational, $a=2s\ge2$, two geometric classes and the least possible $H$ for this $a$. Isomorphisms preserve both functions. Write $\mathcal C_s$ for the set of pointed $k$-isomorphism classes obtained by forgetting the functions, and $\mathcal C_s^{(2)}$ for those admitting at least one such quadruple with two classes represented over $k$.

\begin{proposition}\label{prop:minmodel}
The minimum is $H=10s+6$. The elements of $\mathcal X_s$ correspond bijectively to $L\in k[t]$ of degree $s$ and a square class $[\kappa]\in k^\times/k^{\times2}$. The models, always taken with normalization, are
\[
 B_L=1+t^2 L^4,\quad G_L=tB_L,\qquad
 Y^2=\kappa G_L,\quad O=\infty,\quad A=L,\quad f=L G_L .
\]
Thus $\#\mathcal X_s=2(q-1)q^s$. If $q\equiv1\bmod4$ precisely one twist for each $L$ has two rational classes and the other has one. If $q\equiv3\bmod4$ neither twist has a rational pair. Both classes are represented over $\F_{q^2}$.
\end{proposition}
\begin{proof}
Since $5a+6<9a$, Theorem~\ref{th:shortheight} gives the lower bound. At equality the unique cubic parameter $v$ gives $t=v/A^2$ with pole divisor $2O$. Work first over $\bar k$. The degree-two map has involution $\sigma$. The morphism $\phi=(v,w)$ to $E$ satisfies $\phi+\phi\circ\sigma=I$, since this sum factors through a rational curve and takes the value $I$ at $O$. Thus $v$ is invariant and $w$ anti-invariant. Since $A^2=v/t$ is invariant, $A$ is invariant or anti-invariant. The latter is impossible, since then $w/A$ would lie in $\bar k(t)$ whereas its square $t(v^2+1)$ has odd degree. Hence $A=L(t)$ and $w/A$ generates the double cover. Uniqueness of $v$ follows from the divided difference at a zero of $A$, so $v,t,L$ descend to $k$.

The radicand over $k$ differs from $G_L$ by a constant times a rational square, by taking valuations at monic irreducibles. Since $t$ is intrinsic, the two twists are distinct as quadruples. Conversely $G_L$ has odd degree $4s+3$. Besides zero, each of the coprime odd-degree factors $tL^2\pm i$ supplies a root of odd multiplicity, giving positive genus. Substitution verifies both presentations over $\bar k$. For $i\in k$ the cubic descends, while the quadratic requires $\kappa i$ to be a square since $F=(AY)^2/\kappa$. Over $\F_{q^2}$ all elements of $k^\times$ and $i$ are squares.
\end{proof}

For a monic irreducible polynomial $\pi$ of degree $d_\pi$ put
\[
 Q_\pi=q^{d_\pi},\qquad
 \rho_\pi=\#\{x\in k[t]/(\pi):1+t^2 x^4=0\}.
\]
Set $\delta_q=\min(1/5,1/p)$ and $\epsilon_s=(s+1)^3 q^{-\delta_q s}$.

\begin{theorem}\label{th:law}
As $s\to\infty$ with $q$ fixed,
\[
 \#\mathcal C_s=q^s(1+O_q(\epsilon_s)),\qquad
 \#\mathcal C_s^{(2)}=
 \begin{cases}
 q^s(1+O_q(\epsilon_s))/2 & (q\equiv1\bmod4),\\
 0 &(q\equiv3\bmod4).
 \end{cases}
\]
Under uniform sampling from any of the nonempty sets $\mathcal X_s$, $\mathcal C_s$, $\mathcal C_s^{(2)}$, the law of $J_s=2s+1-g(C)$ converges in total variation to the law with probability generating function
\begin{equation}\label{eq:law}
 \mathbf E[z^J]=\prod_\pi
 \left(1+\rho_\pi\frac{z^{d_\pi}-1}{Q_\pi^2-z^{d_\pi}}\right),
 \qquad |z|\le1 .
\end{equation}
For every $0<\eta<\delta_q$ the error in total variation is $O_{q,\eta}(q^{-\eta s})$. In particular the limiting probability of maximum genus is $\prod_\pi(1-\rho_\pi/Q_\pi^2)$, strictly between zero and one.
\end{theorem}

\begin{proof}
Let $D_L$ be monic of largest degree with $D_L^2\mid B_L$. Removing squares gives $J_s=\deg D_L$. For the uniform measure on quadruples, $L$ is uniform of degree exactly $s$. At $\pi=t$ there are no roots, and elsewhere all roots are simple. For every monic $D$ with $2\deg D\le s$, lifting roots and the Chinese remainder theorem give
\begin{equation}\label{eq:crt}
 \Pr(D\mid D_L)=q^{-2\deg D}\prod_{\pi\mid D}\rho_\pi.
\end{equation}
Indeed polynomials of degree exactly $s$ are equidistributed modulo every monic modulus of degree at most $s$.

We bound the large square factors by a derivative argument as in the function field squarefree sieve \cite{Poonen}. If $\pi^2\mid B_L$, then $\pi\mid L+2tL'$. Temporarily sample coefficients through degree $s$ independently, then condition on a nonzero leading coefficient at cost at most $q/(q-1)$. Write
\[
 L=L_0+t^{(p-1)/2}U(t)^p ,
\]
where $L_0$ uses exponents $j$ with $p\nmid2j+1$. The $s/p+O(1)$ coefficients of $U$ are independent and uniform. The polynomial $L+2tL'=L_0+2tL_0'$ vanishes identically with probability $O_q(q^{-s/p})$. Otherwise it has at most one prime factor of degree greater than $s/2$. Given $L_0$, reduction modulo this prime is injective on the possible $U$ for large $s$. Frobenius is bijective on the residue field, so at most four choices work. This proves
\[
 \Pr(\exists\,\pi\mid D_L:\ d_\pi>s/2)\ll_q q^{-s/p}.
\]
If $\deg D_L\ge s/5$ and this event is excluded, there is a divisor of degree in $[s/5,s/2]$. Indeed take one prime in that interval if available, or multiply smaller factors until reaching $s/5$. Summing \eqref{eq:crt} gives
\begin{equation}\label{eq:tail}
 \Pr(J_s\ge s/5)\ll_q\epsilon_s ,
\end{equation}
since the sum of $4^{\omega(D)}$ over monic $D$ of degree $j$ is at most $\binom{j+3}3q^j$, by ordered factorizations into four monic factors.

For a quantitative comparison, form a random monic polynomial $D_\infty$ by assigning independent exponents $X_\pi$ with
$\Pr(X_\pi\ge r)=\rho_\pi Q_\pi^{-2r}$ for $r\ge1$. Only finitely many are positive almost surely. Its degree has generating function \eqref{eq:law}. For a monic polynomial $B$ the telescoping identity
\[
 z^{\deg B}=\sum_{D\mid B} c_D(z),\qquad
 c_D(z)=\prod_{\pi^r\parallel D}
     (z^{rd_\pi}-z^{(r-1)d_\pi})
\]
shows that the expected polynomials for $D_L$ and $D_\infty$ agree in their divisor sums through $\deg D\le s/2$. Bound the remaining terms in the sum of absolute coefficients. For $D_\infty$ their contribution is at most
$\sum_{j>s/2}\binom{j+7}7 q^{-j}$ by ordered factorizations into eight factors, since $\|c_D\|_1\le2^{\omega(D)}$ and $\prod_{\pi\mid D}\rho_\pi\le4^{\omega(D)}$. For $D_L$ the tail is zero unless $J_s>s/2$. For any $\alpha>0$ the sum of the coefficient norms over all divisors is bounded by
\[
 \prod_{\pi^r\parallel D_L}(1+2r)
       \ll_{q,\alpha}q^{\alpha\deg D_L}.
\]
Indeed $1+2r\le3^r$ suffices for all sufficiently large prime degrees and the finitely many small primes are handled by exponential growth in $r$. Since $\deg D_L\le2s+1$, \eqref{eq:tail} with $\alpha$ sufficiently small gives the claimed total variation bound. The constant term of \eqref{eq:law} is positive by convergence and is less than one by any prime divisor of $1+t^2$.

\smallskip
\noindent\emph{Forgetting the functions.}
The group of $(\alpha,c)\in(k^\times)^2$ with $\alpha^2 c^4=1$ has order $2(q-1)$ and acts by
\[
 (L(t),[\kappa])\longmapsto (cL(t/\alpha),[\kappa/\alpha]).
\]
This preserves the pointed source, and when $i\in k$ it also preserves the rational count since $\alpha=\pm c^{-2}$ is a square. We show that outside a proportion $O_q(\epsilon_s)$ every fibre is one free orbit.

A pointed isomorphism takes the second parameter to $u=\alpha t+\beta$ by the pencil $L(2O)$. Write $D=D_L(t)$, $B=D_M(u)$ for the two square factors of common degree $j$. Equality of the quadratic fields gives
\[
 G_M(u)D^2=\lambda G_L(t)B^2
\]
for a scalar $\lambda$, since the squarefree parts agree up to a scalar. Assume $j<s/5$ and $L$ has more than $3j+2$ simple geometric roots. Set
\[
 U=\lambda t^3 L^4 B^2,\quad V=u^3M(u)^4D^2,\quad
 W=uD^2-\lambda tB^2,\qquad U-V=W.
\]
If $W\ne0$ then $\deg W\le2j+1$. A simple root of $L$ away from $tBW=0$ gives a zero of order four of $U/W$, so its derivative is nonzero. Divide out the common gcd to get pairwise coprime $U_0,V_0,W_0$. The number $r$ of distinct roots of the product is at most $2s+4j+3$, while $\deg U_0\ge4s+2$. The polynomial $V_0'W_0-V_0W_0'$ is nonzero and can be written up to sign with any two of the three polynomials. A root of multiplicity $l$ in the product contributes at least $l-1$ to its degree. Hence $\deg U_0\le r-1$, a contradiction. Thus $W=0$, which forces $u=\alpha t$ by parity of orders. Cancelling in $U=V$ gives $M(u)=cL(t)$ with $\alpha^2 c^4=1$. The square classes then transform by the displayed action.

The exception $j\ge s/5$ is covered by \eqref{eq:tail}. If the number $r$ of simple roots is at most $3j+2$ with $j<s/5$, write $L=\gamma L_1L_2^2L_3^3$, where $L_i$ are monic and $\deg L_1=r$. This is possible by writing each multiplicity greater than one as $2b+3c$ with $c\in\{0,1\}$. For fixed degrees there are at most $(q-1)q^{(s+r)/2}$ choices, and there are at most $(s+1)^2$ degree choices. Finally a nonidentity stabilizer requires $\alpha\ne1$ and restricts the exponents of $L$ to a single residue class modulo its order. This gives $O_q(q^{\lfloor s/2\rfloor+1})$ polynomials. The exceptional parameters are invariant under the group. Dividing the remaining counts by $2(q-1)$ proves both asymptotics. The same argument for every subset of genera gives the asserted law for the pointed curves.
\end{proof}

\begin{corollary}\label{cor:rare}
For each sampling rule in Theorem~\ref{th:law}, all fixed moments of $J_s$ converge exponentially fast. In particular,
\[
 \lim_{s\to\infty}\mathbf E J_s
     =\sum_\pi\frac{d_\pi\rho_\pi}{Q_\pi^2-1}.
\]
The generating functions converge locally uniformly to \eqref{eq:law} for $|z|<q^{\delta_q/2}$. Although the limiting product is holomorphic for $|z|<q$, convergence fails at $z=\sqrt q$. More precisely, for $s_r=(p^r-1)/2$ one has
\[
 \liminf_{r\to\infty}\mathbf E\bigl[(\sqrt q)^{J_{s_r}}\bigr]
       \ \ge\ \mathbf E\bigl[(\sqrt q)^J\bigr]+1.
\]
For every real $z>\sqrt q$ the expectations along this subsequence tend to infinity.
\end{corollary}
\begin{proof}
The product converges normally for $|z|<q$. Indeed on $|z|\le R$ with $1<R<q$ the sum of the absolute deviations of the factors from one is bounded by a constant times $\sum_{d\ge1} (R/q)^d$, using at most $q^d$ primes of degree $d$. The product gives the generating function of $J$ throughout this disk by monotone convergence on the positive radius. Its derivative at one gives the stated mean.

Fix $0<2\theta<\eta<\delta_q$. Since the genus is positive, $J_s\le2s$. On $|z|\le q^\theta$ the difference of the two generating functions through degree $2s$ is $O_{q,\eta}(q^{(2\theta-\eta)s})$ by total variation. The remaining tail of the limiting series is exponentially small by comparison with its value at any real argument between $q^\theta$ and $q$. The assertion on moments follows by taking derivatives at one.

Now take $s=s_r$ and $L=ct^s$ for $c\in k^\times$. Write $c^4=b^{p^r}$ in $k$. Then
\[
 B_L=1+c^4t^{2p^r}=(1+bt^2)^{p^r}.
\]
Removing squares leaves a cubic radicand up to a scalar, so $g=1$ and $J_s=2s$. These parameters have probability $q^{-s}$ among quadruples. They give at least one pointed curve, also in $\mathcal C_s^{(2)}$ whenever this set is nonempty, by Proposition~\ref{prop:minmodel}. Thus the probability of $J_s=2s$ for either applicable sampling rule on curves is at least $(1-o(1))q^{-s}$. At $z=\sqrt q$ this single term contributes at least $1-o(1)$. For every fixed $M$ the terms of degree at most $M$ converge to the corresponding terms of the limiting series and are eventually disjoint from this term. Letting $M$ tend to infinity proves the lower bound. For $z>\sqrt q$ the single term suffices.
\end{proof}

\begin{example}
At $q=5$ and $s=2$ there are $200$ quadruples in genera $1,4,5$, distributed as $8,48,144$. They give $30$ pointed isomorphism classes, distributed as $2,6,22$, of which $15$ admit an equation with two rational classes. The program \texttt{distribution.py} compares the squarefree parts of $\kappa G_L$ under all affine substitutions in $t$, retaining the square class of the leading scalar.
\end{example}
\clearpage
\part{Reconstructing the curve from unicity}

\section{The inverse problem}\label{u-sec:intro}
Let $(X,P)$ be a smooth projective connected pointed curve over an
algebraically closed field $k$. Put
\[
 R_X=\Gamma(X\setminus\{P\},\OO_X),\qquad
 V_j(X)=H^0(X,\OO_X(jP)),\quad h_X=-\ord_P ,
\]
with $h_X(0)=-\infty$. We regard $V_j(X)$ as a space of functions.
For $F\in R_X\setminus k$, consider the equation
\begin{equation}\label{u-eq:markoff}
 u^2+v^2+F^2=Fuv,\qquad u,v\in R_X,\qquad
 \max\{h_X(u),h_X(v)\}<h_X(F).
\end{equation}
We call these solutions strict. Two pairs are equivalent under
interchange and simultaneous negation. Denote the number of classes by
$N_X(F)$, and define
\[
 \U_X=\{F\in R_X\setminus k:N_X(F)=1\},\qquad
 \Sol_X=\{F\in R_X\setminus k:N_X(F)>0\}.
\]
Write $\U_X(D)=\U_X\cap V_D(X)$ and similarly for $\Sol_X(D)$.
Multiplication of all three entries by a common nonzero constant
reduces the version with a nonzero constant coefficient on the right
to~\eqref{u-eq:markoff}.

The usual unicity problem asks what a prescribed largest entry
determines about the two other entries. Here we ask what the set of
largest entries having a unique class determines about the curve.
The data consist of an affine space and one distinguished subset.
The multiplication law, the pole filtration and the solutions
themselves are all forgotten.

A \emph{pointed cover} $\pi:(Y,Q)\to(X,P)$ is a finite nonconstant
morphism satisfying $\pi^*P=(\deg\pi)Q$. Its pullback preserves
strictness. A new class can occur upstairs. For example, the entry $x^3+x$ on the
line acquires a square presentation on its double cover obtained by
adjoining its square root. Thus we use solubility in the target
of the following theorem. By an affine injection we mean a
map $f\mapsto L(f)+b$ with $L$ injective and $k$-linear.

\begin{theorem}\label{u-th:main}
Assume $\charac k=0$ or $\charac k\ge5$. Let $g=g_X\ge1$ and
$D=4g+2$.
For any smooth projective connected pointed curve $(Y,Q)$, an affine
injection
\[
 A:V_D(X)\longrightarrow R_Y
\]
satisfies
\begin{equation}\label{u-eq:test}
 A(\U_X(D))\subseteq\Sol_Y
\end{equation}
if and only if there are a pointed cover $\pi:(Y,Q)\to(X,P)$ and
$\epsilon\in\{1,-1\}$ such that
\[
 A(f)=\epsilon\,\pi^*f\qquad(f\in V_D(X)).
\]
Both $\epsilon$ and $\pi$ are unique.
\end{theorem}

Thus a one-sided condition, imposed only where the class is unique,
already forces compatibility with multiplication after a single change
of sign. In particular the translation part vanishes. The largest pole
order in the image is $D\deg\pi$.

\begin{corollary}\label{u-cor:torelli}
For pointed curves of genus $g\ge1$ over an algebraically closed
field of characteristic zero or at least five,
an affine isomorphism of their spaces $V_{4g+2}$ sending the first
unicity set into the second solubility set is a signed pullback by a
pointed isomorphism. In particular
\[
 \Aut_{\rm aff}(V_{4g+2}(X),\U_X(4g+2))
 \simeq \{\pm1\}\times\Aut(X,P).
\]
The same assertion holds for the solubility set.
\end{corollary}
\begin{proof}
The image bound on pole orders gives $\deg\pi\le1$. For the group
isomorphism use the pullback by the inverse automorphism. Pointed
isomorphisms preserve the exact number of classes, as does changing
the sign of $F$ together with the sign of one parent.
\end{proof}

\begin{theorem}\label{u-th:sharp}
For each $g\ge1$ the pole bound $4g+2$ is best possible. At every
smaller bound there are nonisomorphic pointed curves of genus $g$
whose filtered vector spaces are linearly isomorphic by a map fixing
$1$ and preserving \emph{every} class count.
\end{theorem}

The obstruction comes from double covers of the line marked at a
ramification point. In the model $y^2=P_{2g+1}(x)$, the first function
outside $k[x]$ has pole order $2g+1$. Below twice that order, no
parameter occurring in the descent sees $y$. Even at the threshold the
square locus alone need not distinguish two such curves.

\subsection*{Why the borderline degree matters}
Write $m=2g+1$, so $D=2m$. The first step is to recover the products
\[
 V_m(X)\otimes V_m(X)\longrightarrow V_{2m}(X)
\]
from the unicity condition. The quadrics through the embedding by
$|mP|$ follow. In degree $2g+1$ they may cut out an entire ruled
surface. Serrano's theorem \cite{Serrano} describes the alternatives
for $g\ge4$. Our second step extracts cubes in a smaller space. A cubic
that does not vanish on the surface leaves too little degree for a
second nondegenerate curve. In the remaining hyperelliptic case,
a prime divisor of $m$ supplies the missing term of the equation.
This argument also gives explicit equations for reconstruction
in Section~\ref{u-sec:recovery}.

Two issues arise in positive characteristic. Distinct indices in
a polynomial family can agree modulo the characteristic. A trace
expansion in Lemma~\ref{u-lem:large} separates a suitable index in
every prime degree larger than the characteristic. In degree equal
to the characteristic we recover the power map by differentiating
a two-parameter family and evaluating at a critical point. There is
no separability hypothesis on $\pi$.

There are two other forms of the result. Over a finite field, a bound
polynomial in $g$ for the field size suffices to test
Corollary~\ref{u-cor:torelli} on functions defined over the finite field
(Theorem~\ref{u-th:finite}). If the embedding of the unicity locus
is forgotten, its reduced affine closure at pole bound $4g+4$ still
determines $(X,P)$ in every characteristic different from two
(Theorem~\ref{u-th:abstract}). In characteristic zero we can also
work with the abstract closure at $4g+2$ in several cases. These
include all marked curves in genera one and two, and double covers
of the line of genus at most twelve marked at a ramification point
(Theorem~\ref{u-th:abstractsharp}). The proof compares jets on
normalizations of components at a common vertex. The assertion for
marked ramification points in genera two through
twelve uses a finite rank calculation.

The proof needs generic unicity only in selected families. We prove it directly, including the coefficient calculation in positive characteristic. Neither polynomial unicity in general nor critical value separation is required for Theorem~\ref{u-th:main}. We use polynomial unicity in Section~\ref{u-sec:abstract} to compare components in composite degrees.
Reconstruction from a multiplication map is a classical theme.
The high-degree inputs are normal generation and the theorem on
quadratic equations for curves \cite{SD,Fujita}. For another setting
in which a multiplication law leads to a quadratic hull see
Randriambololona \cite{Rand}. Our input in~\eqref{u-eq:test} is a
condition on two subsets of spaces of functions. The passage from
that condition to a multiplication law, and the extra identities at
the borderline degree, are the subject of this part.

\section{Descent and unicity along translates}\label{u-sec:descent}

Assume for now that $\charac k\ne2$ and fix $\ii^2=-1$.
We include the descent to specify exactly which classes are used
in~\eqref{u-eq:test}.

\subsection{The two families}
With indeterminate $Z$ start at either of
\[
 (L,M,W)=(Z,\ii Z,0),\qquad (Z,Z+2\ii,2).
\]
Give $L,M$ indices $(1,0),(0,1)$. Form $T=LM-W$, indexed by the
sum of the two indices. Continue with $(L,T,M)$ or $(T,M,L)$,
retaining the assigned indices. Denote the polynomials of index
$(a,b)$ by $Z_{a,b}$ and $P_{a,b}$, respectively. They have degree
$a+b$. The indices run through the positive coprime pairs. The determinant of
the two current indices stays one, and repeated subtraction recovers
the path to any such pair. After the first step the degree of the
discarded entry is the difference of the other two degrees in absolute
value, which proves the degree assertion by induction.

We use the finite lists
\[
 \T_n=\{\pm Z_{a,b},\ \pm P_{a,b}:
             a\ge b>0,\ a+b=n,\ \gcd(a,b)=1\}.
\]
They have size at most $2\varphi(n)$ for $n>2$, with $\varphi$ the
Euler function. At $n=2$ there are four signed polynomials. In counting
their images we may use just three polynomials, and will keep the
bound four.

\begin{lemma}\label{u-lem:descent}
A strict pair with prescribed entry $F$ has a presentation
\begin{equation}\label{u-eq:tree}
 F=\sigma T(w),\quad (u,v)\sim (L(w),\sigma M(w)),\quad
 T=LM-W,\quad \sigma T\in\T_n ,
\end{equation}
where $w\in R_X\setminus k$, $n\ge2$, and $n h_X(w)=h_X(F)$.
Conversely every such presentation gives a strict pair.
\end{lemma}
\begin{proof}
When a triple satisfying the Markoff identity has a unique entry of
largest positive pole order, say $W$, its order is the sum of the
other two positive orders. This follows by comparing the product with
$W^2$. Replacing $W$ by $LM-W$ decreases the maximum since
$W(LM-W)=L^2+M^2$. The maximum stays positive. At a tie the third
entry is constant, say $c$, by the same pole comparison. If
$c\ne0,\pm2$, factoring $L^2-cLM+M^2=-c^2$ gives two independent
linear forms that are units. The only units of $R_X$ are constants,
which is impossible here. The remaining cases yield the two initial
triples up to permutation and changes of two signs.

Reversing the strictly decreasing steps first replaces the constant.
Afterwards each step keeps the current largest entry and one other.
These are the two choices in the recursion. Interchange of the initial
entries amounts to $Z\mapsto\ii Z$ or $Z\mapsto-Z-2\ii$, respectively,
and changes of two signs. This allows $a\ge b$. The degrees of the
two parents are positive and add to the new degree. This proves both
directions and the order formula.
\end{proof}

\subsection{Prime degrees}
For each odd prime $r$ define the polynomial
\[
 T_r(Z)=Z_{r-1,1}(\ii Z)\in\ZZ[Z].
\]
Integrality follows from the recurrence along the edge $b=1$,
since $Z_{a,1}/\ii$ has integer coefficients and parity $a+1$.
Changing the input coordinate in a presentation always entails the same
change in its parents. For degree two we use the three forms
\begin{equation}\label{u-eq:quad}
 T(Z)=a_e Z^2+e,\qquad e\in\{0,1,-1\},\quad a_e\in k^\times .
\end{equation}
They are presentations after a change of variable because
$Z_{1,1}=\ii Z^2$ and $P_{1,1}=(Z+\ii)^2-1$.

\begin{lemma}\label{u-lem:prime}
Let $r$ be prime and suppose that the characteristic is zero or
greater than $r$. Let $T$ be the indicated polynomial of degree $r$.
If $T(Z)=Q(\alpha Z+\beta)$ for $Q\in\T_r$ and $\alpha\ne0$, then
the two pairs of parents are equivalent as polynomial pairs.
\end{lemma}
\begin{proof}
At degree two the critical value distinguishes the three forms
in~\eqref{u-eq:quad}. For $F=\sigma\ii w^2$, changing the parameter
sign negates both parents, and changing $\sigma$ replaces $w$ by
$\pm\ii w$, interchanging the parents up to joint sign. For
$F=\sigma(w^2-1)$ the parents are $(w-\ii,\sigma(w+\ii))$.
Changing $w$ to $-w$ also preserves the class.

Take $r>2$. We give the coefficient details, extending the comparison
in \cite[Lemma~2 and Proposition~3]{Yan} to the characteristics needed
here. For $n=a+b$ the monic normalization of $Z_{a,b}$ has parity $n$,
leading terms
\[
 Z_{a,b}(Z)/\ii^b= Z^n-(a-b)Z^{n-2}+\cdots ,
\]
and, for odd $n$, linear coefficient $1$ or $-1$. Indeed leading
coefficients multiply, and the discarded polynomial has the same
parity as the new one. All first-family entries vanish at zero, so for
odd degree the linear term comes from the negative of the discarded
entry. The leading coefficients and the linear coefficients before
normalizing have powers of $\ii$ with equal exponent modulo two,
by addition and subtraction of the indices. For $b=1$ the recurrence
$Z_{a+1,1}=Z Z_{a,1}-Z_{a-1,1}$ gives the displayed second coefficient.
For $b\ge2$ in the sector $a>b$, both parents have degree at least
two, and the discarded term is at least four degrees below the
leading one. The second coefficients therefore add.

We record a third coefficient for the monic polynomial $P_{a,b}$.
If $P_{a,b}(Z)=Z^n+A_1 Z^{n-1}+\cdots$, let $B_j$ be the coefficient
of $z^j$ in the formal logarithm of $z^nP_{a,b}(1/z)$ through degree
three. Then
\[
 B_1=2\ii b,\qquad B_2=-(a-b),\qquad B_3=4\ii b/3 .
\]
For $P_{1,1}$ this follows by expansion. Along $b=1$ the ratio of the
discarded polynomial to $ZP_{a,1}$ is $z^2+O(z^4)$ at $Z=1/z$,
since the leading two normalized coefficients agree. Thus $B_2$
decreases by one and $B_1,B_3$ stay fixed. In the interior all three
coefficients add, by the same four-degree estimate. In particular,
after centering at $-A_1/n$ the coefficient of degree $n-3$ is
\begin{equation}\label{u-eq:third}
 B_3+\frac{2A_1 B_2}{n}+\frac{2A_1^3}{3n^2}
     =-\frac{8\ii ab(a-b)}{3n^2}.
\end{equation}
For $n=r$ it is nonzero. This excludes affine equivalence with
an odd first-family polynomial, whose centered coefficient there
vanishes.

It remains to compare two signed first-family polynomials in the
original $Z$ coordinate. Centering forces the translation to be zero.
Comparing linear terms makes the scale a fourth root of unity.
Comparing the coefficients two below the leading terms therefore
equates $r-2b$ and $\pm(r-2b')$ in $k$. These are positive odd
integers less than $r$ before the possible sign. Their difference
has absolute value less than $r$ and their sum is even and less
than $2r$. In characteristic greater than $r$ the only possibility
is $b=b'$ and the positive sign, just as in characteristic zero.
Thus the scale is $\pm1$. The parents have opposite parity, so
reversing the parameter sign and the output sign preserves their
class.
\end{proof}

\subsection{Prime degrees larger than the characteristic}

The comparison of the first few coefficients in Lemma~\ref{u-lem:prime}
no longer separates indices that agree modulo $p$. We use a trace
calculation to find the first coefficient that can distinguish them.
We give the details because the degree needed for a double cover can
be an arbitrarily large prime even in fixed characteristic.

\begin{lemma}\label{u-lem:large}
Let $r>p\ge5$ be primes, and let
\[
 b=\begin{cases}2&\text{if }r\equiv2\pmod p,\\
                 1&\text{otherwise}.\end{cases}
\]
For $T=Z_{r-b,b}$ the conclusion of Lemma~\ref{u-lem:prime} holds
in characteristic $p$.
\end{lemma}

\begin{proof}
Write $a+d=r$, $1\le d<r/2$. Introduce the two monic polynomials
\[
 F_d(X)=\ii^{-d}Z_{a,d}(X),\qquad
 G_d(X)=\ii^{-r}P_{a,d}(\ii X).
\]
We first describe their trace expressions. For determinant-one
matrices $A_0,B_0$ assign the words $A_0,B_0$ to the initial indices,
and concatenate the two current words in their given order at
each step. If their traces and the trace of $A_0B_0^{-1}$ are the
three initial entries, the trace of the new word is the new polynomial.
This follows inductively from
$\operatorname{tr}(U V)+\operatorname{tr}(U V^{-1})
=\operatorname{tr}(U)\operatorname{tr}(V)$ and invariance of trace
under inversion and cyclic permutation. On removing a factor $\ii$
from each occurrence of $B_0$ in the first family and from both
letters in the second family, the resulting matrices $A,B$ have data
\[
\begin{array}{c|cc|ccc}
 &\det A&\det B&\operatorname{tr}A&\operatorname{tr}B&
    \operatorname{tr}(AB)\\ \hline
 F&1&-1& X& X& X^2\\
 G&-1&-1& X& X+2& X(X+2)+2 .
\end{array}
\]
These data suffice. With $A$ diagonal the two diagonal entries of
$B$ are fixed, and we can take $B_{12}=1$ and solve for $B_{21}$
using its determinant.

Up to cyclic order the word has the form
$A^{k_1}B\cdots A^{k_d}B$, with each $k_i$ equal to
$K=\lfloor a/d\rfloor$ or $K+1$. Indeed the boundary words for
$(K,1),(K+1,1)$ are $A^KB,A^{K+1}B$, and all intervening words
are concatenations of these. The case $d=1$ is immediate.
Precisely $c=(K+1)d-a$ of the exponents equal $K$.

For $F$ put $X=z+z^{-1}$, $A=\operatorname{diag}(z,z^{-1})$,
$t=z^{-2}$ and $D_0=(1+t)/(1-t)$. The table gives
\[
 B_{11}=zD_0,\qquad B_{22}=-tzD_0,\qquad
 B_{12}B_{21}=-4t/(1-t)^2.
\]
For $d=1$ we have $F_1(X)=z^r D_0(1-t^r)$. For $d\ge2$ we obtain
\begin{equation}\label{u-eq:run}
 \frac{F_d(X)}{z^rD_0^d}
 =1-4t^{K+2}\frac{c+(d-c)t}{(1+t)^2}+O(t^{2K+3}).
\end{equation}
In the trace expansion take the first diagonal entry at every
$A^{k_i}$ as the reference term. Taking the second entry at a
single place contributes
$t^{k_i}B_{12}B_{21}/B_{11}^2=-4t^{k_i+2}/(1+t)^2$.
A proper consecutive block of $j$ second entries contributes a
factor of order at least $jK+2+(j-1)$, and disjoint blocks multiply.
Using the second entry everywhere gives order $r\ge 2K+3$ for
$d\ge2$, since $a,d$ are coprime. This proves~\eqref{u-eq:run}.

For $G$ put $X=z-z^{-1}$, $A=\operatorname{diag}(z,-z^{-1})$ and
$D_1=1+2/(z+z^{-1})$. Then
\[
 B_{11}=zD_1,\qquad B_{22}=-z^{-1}(2-D_1),\qquad
 B_{12}B_{21}=(D_1-1)^2 .
\]
The same expansion gives
$G_d(X)=z^rD_1^d(1+O(z^{-6}))$ since $K\ge1$ and $r\ge7$.
The corresponding precision also holds for $F_d$.

For a monic polynomial $H$ of degree $r$ write $L_j(H)$ for the
coefficient of $X^{-j}$ in $\log(H(X)/X^r)$, truncated after
$j=4$. Only denominators prime to $p$ occur. Put $w=d/r$ and
$G_d^0(X)=G_d(X-2w)$. Expansion gives
\begin{equation}\label{u-eq:logs}
\begin{aligned}
 (L_2,L_3,L_4)(F_d)&=(2d-r,0,4d-3r/2),\\
 L_2(G_d^0)/r&=2w^2-2w+1,\\
 L_3(G_d^0)/r&=8w(w-1)(2w-1)/3,\\
 L_4(G_d^0)/r&=12w^4-24w^3+4w^2+4w-3/2 .
\end{aligned}
\end{equation}
For example, for the second family expand
$\log(z/X)=X^{-2}-3X^{-4}/2+O(X^{-6})$ and
$D_1=1+2X^{-1}-4X^{-3}+O(X^{-5})$ before translating.
For the first use $\log(z/X)=-X^{-2}-3X^{-4}/2+O(X^{-6})$
and $\log D_0=2X^{-2}+4X^{-4}+O(X^{-6})$.

An affine coincidence after centering requires
\[
 H(\delta X)=\delta^r F_b(X),\qquad H=F_d\ \text{or}\ G_d^0,
 \qquad \delta^r\in\{1,-1,\ii,-\ii\}.
\]
Since $2b-r\ne0$, we have $\delta^2=L_2(H)/(2b-r)\in\FF_p^\times$.
As $r>p$, raising to $r$ is an automorphism of $\FF_p^\times$,
so $\delta^2=\pm1$. Thus the fourth logarithmic coefficients agree.
For $G_d^0$, the third coefficient forces $w=0,1$ or $1/2$. The
fourth then forces respectively $b=0,-r$ or $3r/16$ in $k$.
The first is impossible. In the second case the second coefficient
would give $-3=\pm1$, and in the third it would give $-5=\pm4$,
both impossible for $p\ge5$.

For $F_d$ the fourth coefficient gives $d\equiv b\pmod p$, and
the second gives $\delta^2=1$. Since $F_d$ is odd, we must have
$F_b=F_d$. Suppose $d\ne b$. Then $d\ge b+p$ and $r>2d$.
Put $N=K+2=\lfloor r/d\rfloor+1$. The corrections to $z^rD_0^b$
for the index $b$ start strictly after $t^{N+2}$, by the formula
for $b=1$ or by $\lfloor r/2\rfloor+1>N+2$ when $b=2$.
Consequently $D_0^{b-d}$ must agree with the right side of
\eqref{u-eq:run} through degree $\min(N+2,2K+2)$.

The first nonconstant term of $D_0^{b-d}$ has degree
$h=p^{v_p(b-d)}\ge5$ and all its exponents are multiples of $h$,
by Frobenius. On the right the first nonconstant term has degree
$N$ if $c\ne0$ in $k$, and $N+1$ otherwise, since $d\ne0$ in $k$.
If $h=N$, then $K\ge3$ and both next coefficients must vanish.
They give $d-3c=0$ and $5c-2d=0$, which force $c=0$.
If $h=N+1$, then $K\ge2$ and $c=0$, but the coefficient at
$N+2$ is $8d\ne0$. Both cases are impossible. Thus $d=b$,
and the only changes of parameter are the two signs. As in
Lemma~\ref{u-lem:prime} they give equivalent pairs.
\end{proof}

\subsection{Lifting a polynomial family}
For later use in Section~\ref{u-sec:recovery}
we give a lifting argument in small degrees. The projective extension
in its proof will also be used in arbitrary degrees.

\begin{lemma}\label{u-lem:lift}
Let $B$ be a pointed curve and let $H(t)\in R_B[t]$ have positive
degree in $t$. Suppose $H(c)$ is a nonconstant function on $B$
for every $c\in k$. Fix a polynomial $Q$ of degree $s\ge2$,
with $\charac k=0$ or $\charac k>s$. If
\[
 H(c)=Q(v_c),\qquad v_c\in R_B
\]
for infinitely many $c$, then $H(t)=Q(v(t))$ with $v(t)\in R_B[t]$.
In particular $s\mid\deg_t H$.
\end{lemma}
\begin{proof}
Let $d$ be the largest pole order of the coefficients of $H$, and
$W=V_{\lfloor d/s\rfloor}(B)$. The map $W\to V_d(B)$ taking $v$
to $Q(v)$ is finite. Its extension to projective completions is
\[
 [z:v]\longmapsto [z^s:z^s Q(v/z)] .
\]
There is no base point since the leading form at infinity is a
nonzero scalar times $v^s$. The pullback of the hyperplane bundle
is ample, so the extension is finite, and the inverse image of the
affine chart is the affine chart. At nonconstant $v$ the differential
is multiplication by $Q'(v)\ne0$, hence injective.

Pull the finite map back along $H:\A^1\to V_d(B)$. The pullback
is unramified everywhere by the nonconstancy hypothesis. It has a
reduced irreducible component dominating $\A^1$ by the infinite set
of parameters. This component is finite unramified and flat, the
last assertion following from torsion freeness over $k[t]$.
Its degree $b$ is at most $s$ since the equation in the function
field has at most $s$ roots over a geometric generic fibre.
On compactification the cover can ramify only over infinity, and
there it is tame since $b\le s$. Riemann--Hurwitz gives
$2g-2\le-2b+(b-1)$, hence $b=1$. This gives a section over the
whole affine line and proves the assertion.
\end{proof}

\begin{lemma}\label{u-lem:translate}
Let $D=2m$ with $m=2g_X+1$, $g_X\ge1$, in characteristic zero
or characteristic $p>m$. Let $r\le m$ be prime, $T$ as in
Lemma~\ref{u-lem:prime}, and $u\in V_{\lfloor D/r\rfloor}(X)$
nonconstant. Then $T(u+c)\in\U_X(D)$ for all but finitely many
$c\in k$.
\end{lemma}
\begin{proof}
A second class for infinitely many $c$ would give a fixed signed
polynomial $Q\in\T_s$ and presentations $Q(v_c)=T(u+c)$ on an
infinite set. Here $s\le m$ since a curve of positive genus has no
function of pole order one. The proof of Lemma~\ref{u-lem:lift} can be
applied to a component containing infinitely many of these
inequivalent presentations. It gives $v(t)$ polynomial and $s=r$.
Writing $Z=u+t$ gives
\[
 T(Z)=Q(\alpha Z+\beta).
\]
To see that $\alpha,\beta$ lie in $k$, compare the leading
and next coefficients, using $r\ne0$ in $k$. Lemma~\ref{u-lem:prime}
contradicts inequivalence on the component.
\end{proof}

\section{From unicity to multiplication}\label{u-sec:mult}

Let $m=2g+1$ and $D=2m$. Write
\[
 V=V_D(X),\quad W=V_m(X),\quad W_r=V_{\lfloor D/r\rfloor}(X).
\]
Thus $W_2=W$. We work in characteristic zero or $p\ge5$ throughout
this section, with no bound on the degrees occurring on $Y$.

\subsection{Comparing the highest homogeneous terms}
Let $M:V\to R_Y$ be injective and linear, and write $A=M+b$.
Suppose $T$ is a selected polynomial of prime degree $r$ with
$\dim W_r\ge2$. We first establish what can be deduced from a
containment of closed images
\begin{equation}\label{u-eq:contain}
 A(T(W_r))\ \subseteq\ Q(U),
 \qquad Q\in\T_s,\quad U\subset R_Y
\end{equation}
with $U$ a finite-dimensional vector space. In characteristic zero
put $s_0=s$. In positive characteristic write $s=p^j s_0$ with
$p\nmid s_0$.

\begin{lemma}\label{u-lem:infty}
Assume $r$ is nonzero in $k$. Under~\eqref{u-eq:contain} we have
$s_0\mid r$. If $s_0=r$, there is a linear injection
$J:W_r\to R_Y$ with
\[
 M(u^r)=J(u)^r\qquad(u\in W_r).
\]
In positive characteristic, whether or not $r$ is nonzero in $k$,
$M(u^r)$ is an $s$th power for every $u$.
\end{lemma}
\begin{proof}
Take projective closures in a finite-dimensional affine space
containing the two images. By the projective extension used in
Lemma~\ref{u-lem:lift}, the two reduced images at infinity give
\begin{equation}\label{u-eq:highest}
 \{[M(u^r)]:0\ne u\in W_r\}\subseteq
 \{[v^s]:0\ne v\in U\}.
\end{equation}
This proves the power assertion since $k$ is algebraically closed.
In positive characteristic the set $U^{p^j}$ of $p^j$th powers is a
vector space. Write $U_0=U^{p^j}$, or $U_0=U$ in characteristic
zero. The right side of~\eqref{u-eq:highest} is the image of
$\PP(U_0)$ by the $s_0$th power map. This is a closed embedding since it
separates points since a rational function whose power is constant
is constant, and it separates tangent vectors since $s_0\ne0$ in $k$.
Its hyperplane bundle is $\OO(s_0)$.

Consequently the map $[u]\mapsto[M(u^r)]$ factors through a morphism
$\PP(W_r)\to\PP(U_0)$ whose pullback of $\OO(1)$ is $\OO(d)$
with $ds_0=r$. If $s_0=r$, this morphism is induced by an injective
linear map $J$. The two tuples of homogeneous forms of degree $r$
giving the same projective map differ by a nonzero constant. Their
ratio is an invertible global function on projective space. Absorb
an $r$th root of this constant into $J$.
\end{proof}

\begin{lemma}\label{u-lem:wild}
Suppose $p\ge5$, $p\nmid r$, and either $r<p$ or
$M$ satisfies $M(wz)=M(w)M(z)$ for $w,z\in W$ and $M(1)=1$.
Then~\eqref{u-eq:contain} implies $p\nmid s$.
\end{lemma}
\begin{proof}
Suppose $p\mid s$. The derivative
$Q'$ is nonconstant. Indeed for an index $(a,c)$ with $a+c=s$,
the monic second-family coefficient of degree $s-1$ is
$2\ii c$, and the first-family coefficient of degree $s-2$ is
$-(a-c)$. Neither relevant coefficient vanishes modulo $p$
since $(a,c)=1$ and $p\mid s$. Differentiation leaves degree at
least $s-3>0$. These coefficients follow from the integral
recurrences above before any centering.

Let $q$ be the largest power of $p$ such that every $M(u^r)$ is in
$R_Y^q$. It is finite since some $M(u^r)$ is nonconstant, and
$q\ge p$ by~\eqref{u-eq:highest}. We claim that
$M(T(W_r))\subset R_Y^q$. For $r<p$ interpolate the coefficients
of $M((u+t)^r)$ in $t$, using the fact that all binomial coefficients
are nonzero. For $r>p$ the coefficient of $t^{r-1}$ still gives
$M(u)\in R_Y^q$. For $0\le j<r$ we have $M(u^j)=M(u)^j$ by the
product hypothesis. Indeed one first works up to $(r-1)/2$, where
the functions lie in $W$, and then splits the exponent into two
parts at most $(r-1)/2$. This proves the claim in both cases.

We show successively that $b$ and the
parameters $v$ in
\begin{equation}\label{u-eq:diff}
 M(T(u))+b=Q(v)
\end{equation}
are $q$th powers in $R_Y$.

Suppose at one step they are $p^i$th powers, $p^i<q$, starting
with $i=0$. Take $p^i$th roots and differentiate in the function
field $k(Y)$ over $k$. With $b_i=b^{1/p^i}$, $v_i=v^{1/p^i}$ and
$Q_i$ obtained by taking $p^i$th roots of the coefficients, this gives
\[
 db_i=Q_i'(v_i)\,dv_i .
\]
If $db_i\ne0$, choose a root $c$ of $Q_i'$. All zeros of $v_i-c$
away from the marked point belong to the finite zero set of $db_i$,
since $dv_i$ is regular there. Pole orders are uniformly bounded.
There are only finitely many possible divisors of $v_i-c$, and each
determines it up to a constant. Thus the parameters $v$ lie in a
finite union of affine lines, impossible since the left image in
\eqref{u-eq:contain} has dimension $\dim W_r\ge2$ by finiteness.
Hence $db_i=0$, and also $dv_i=0$ for nonconstant $v_i$.
The kernel of the differential on the function field of a smooth
curve over a perfect field is the subfield of $p$th powers. The roots
remain regular off the marked point. This proves the induction.

We may now replace $U$ by $U\cap R_Y^q$ in~\eqref{u-eq:contain}.
Equation~\eqref{u-eq:highest} puts every $M(u^r)$ in $R_Y^{pq}$,
contradicting the maximality of $q$.
\end{proof}

\subsection{Generic unicity}

For each prime $2\le r\le m$ select the three forms
\eqref{u-eq:quad} in degree two, $T_r$ in odd degree if the
characteristic is zero or $r\le p$, and the polynomial of
Lemma~\ref{u-lem:large} if $r>p>0$.

\begin{lemma}\label{u-lem:generic}
If $\dim W_r\ge2$ and $T$ is selected, a dense open subset of
$T(W_r)$ lies in $\U_X(D)$.
\end{lemma}
\begin{proof}
There are finitely many possible signed polynomials since the
outer degree is at most $m$. We can discard intersections with
images $Q(W_s)$ that do not contain $T(W_r)$, using closedness
as in Lemma~\ref{u-lem:lift}. We can also discard the constants.
Consider any remaining containment, with $A$ the identity.

Suppose first that $r$ is nonzero in $k$. Lemmas~\ref{u-lem:infty}
and~\ref{u-lem:wild} force $s=r$. In any equality $T(u)=Q(v)$
with nonconstant functions, the common order of $u,v$ is $h>0$.
Choose $\alpha\in k^\times$ by comparing leading Laurent coefficients
and choose $\beta\in k$ so that
$\deg(T(Z)-Q(\alpha Z+\beta))\le r-2$. If
$w=v-\alpha u-\beta\ne0$, its pole order is in $[0,h-1]$.
The difference $Q(v)-Q(\alpha u+\beta)$ has pole order
$(r-1)h+h_X(w)>(r-2)h$, by the nonzero leading derivative.
This is impossible. Thus $v=\alpha u+\beta$ and the parents are
equivalent by Lemma~\ref{u-lem:prime} or~\ref{u-lem:large}.

Suppose now that $r=p$. In~\eqref{u-eq:highest} the left side is
the linear space $\PP(W_p^p)$ of positive dimension. A projective
space embedded by a system of degree $s_0$ can contain a line only
if $s_0=1$, as is seen by restricting the inverse embedding to the
line and taking degrees. Thus $s=p^j$. A function of smallest
positive pole order in $R_X$ belongs to $W_p$ and cannot be a
$p$th power in $R_X$. Equation~\eqref{u-eq:highest} implies $j=1$.

The two closed images of degree $p$ are now equal by dimension.
Their derivatives at nonconstant parameters are injective, since
neither polynomial has zero derivative, as computed in
Lemma~\ref{u-lem:wild}. At a smooth general point $T_p(u)=Q(v)$,
comparison of tangent spaces gives
\[
 T_p'(u)W_p=Q'(v)W_p .
\]
The ratio of the two derivatives is in $k^\times$, since it and
its inverse belong to $R_X$ by $1\in W_p$. The derivative of a
second-family polynomial has degree $p-2$, whereas that of a
first-family polynomial has degree $p-3$. Both parameters have the
same pole order, so only the first family can occur. Apply the
preceding pole comparison to the proportional derivatives, of
degree $p-3$ prime to $p$. We get $v=\alpha u+\beta$. In
$T_p(Z)=Q(\alpha Z+\beta)$ the coefficient of $Z^{p-3}$ forces
$\beta=0$, since the $Z^{p-2}$ coefficient of $Q$ is nonzero and
both polynomials are odd. In the original first-family coordinates,
the linear coefficients again make the scale a fourth root of
unity. The positive odd integers $p-2d$ for $1\le d<p/2$ are
distinct even up to sign modulo $p$, since their pairwise sums
are even and strictly between zero and $2p$. The comparison in
Lemma~\ref{u-lem:prime} now gives equivalent parents. This works for
every presentation over the smooth open subset, as required.
\end{proof}

\subsection{Recovering multiplication}

\begin{proposition}\label{u-prop:mult}
Suppose $A$ is an affine injection satisfying~\eqref{u-eq:test}.
After multiplication by a sign, $A$ is a linear map $L$ with
$L(1)=1$ and
\begin{align}
 L(uv)&=L(u)L(v) &&(u,v\in W), \label{u-eq:products}\\
 L(u^r)&=L(u)^r &&(u\in W_r,\ r\le m\text{ prime}). \label{u-eq:powers}
\end{align}
\end{proposition}

\begin{proof}
Write $A=M+b$. The image of $A$ has bounded pole orders, say at
most $E$, by finite dimensionality. Thus the target presentations
belong to a finite union of closed images $Q(V_{\lfloor E/s\rfloor}(Y))$.
For each selected family with $\dim W_r\ge2$, Lemma~\ref{u-lem:generic}
and irreducibility give a containment~\eqref{u-eq:contain} in a single
such image.

For $r=2$ take $T(Z)=Z^2+e$ for $e=0,\pm1$.
Lemmas~\ref{u-lem:infty} and~\ref{u-lem:wild} give $s=2$ and
$M(u^2)=J(u)^2$. Thus for some $c_e=0,1$ or $-1$ the functions
\[
 J(u)^2+b+eM(1)-c_e
\]
are squares in a common finite-dimensional space of parameters
enlarged to include constants. If $b+eM(1)-c_e\ne0$, choose $u$
so that the two summands are independent and vary its scalar
multiple. The projective image of the square map would contain a
line, which is impossible by its hyperplane bundle $\OO(2)$.
Therefore $b+eM(1)=c_e$. These three distinct values permute
$0,1,-1$. Summing gives $b=0$ and then $M(1)=\pm1$.

Normalize the sign and write $L=M(1)^{-1}M$. Changing sign preserves
solubility. For every prime $r$ nonzero in $k$ with $\dim W_r\ge2$,
the same lemmas give $L(u^r)=J_r(u)^r$, with $J_r$ linear. Here we
first do this for $r=2$ and use the resulting product formula before
passing to $r>p$. Scale $J_r$ by a root of unity to fix $1$.
Comparison of the coefficient of $t$ at $1+tu$ gives $J_r(u)=L(u)$.
Polarization at $r=2$ proves~\eqref{u-eq:products}. Constants satisfy
all the identities.

It remains to prove~\eqref{u-eq:powers} when $r=p\le m$ and $u\in W_p$
is nonconstant. Apply~\eqref{u-eq:contain} with $A=L$ and $T=T_p$.
As before, the linear space at infinity forces $s=p^j$ with $j\ge1$,
but we cannot assume $j=1$ on the target. Put
\[
 u'=L(u),\qquad
 \Delta=\lc(T_p)\bigl(L(u^p)-(u')^p\bigr)\in R_Y .
\]
All lower powers are known by~\eqref{u-eq:products}, splitting their
exponents as in Lemma~\ref{u-lem:wild}. For independent indeterminates
$\lambda,t$ we therefore have a presentation
\begin{equation}\label{u-eq:critical}
 Q(v)=L(T_p(t+\lambda u))
     =T_p(t+\lambda u')+\lambda^p\Delta .
\end{equation}
We may take $v$ in the parameter space over a finite separable
extension of $k(\lambda,t)$. Indeed the finite map $v\mapsto Q(v)$
is unramified at each preimage of this nonconstant function, by
$Q'(v)\ne0$. The geometric generic fibre is nonempty by containment.
Extend $\partial_t$ to that field. Differentiating gives
\[
 Q'(v)\partial_t v=T_p'(t+\lambda u') .
\]
All terms are regular away from the marked point, since
differentiation acts only on coefficients. Choose a root $c\in k$
of the nonconstant polynomial $Q'$ and a geometric point $y$ over
$c$ under the nonconstant function $v$ on $Y$. It is away from
the pole. Thus $t+\lambda u'(y)=d$ for some root $d\in k$ of $T_p'$,
and
\[
 \lambda^p\Delta(y)=Q(c)-T_p(d).
\]
If $\Delta$ were nonconstant, finiteness of its map to the line
would make $y$ algebraic over $k(\lambda)$, contradicting
$t=d-\lambda u'(y)$. If $\Delta$ is constant, transcendence of
$\lambda$ forces $\Delta=0$. This proves the proposition.
\end{proof}

\section{The equations of the pointed curve}\label{u-sec:geometry}

We isolate the geometric assertion needed to use the identities
above. In the rest of this section the characteristic is zero or
at least five.

Embed $X$ by $|mP|$ in $\PP(W^\vee)=\PP^{g+1}$ and write $l_u$ for
the linear form associated to $u\in W$. In particular $l_1$ cuts out
$mP$. Normal generation in degree at least $2g+1$ \cite{SD,Fujita}
gives a surjection
\begin{equation}\label{u-eq:mu}
 \mu:\Sym^2 W\longrightarrow V,\qquad uv\longmapsto uv ,
\end{equation}
where the right hand product is multiplication of functions. For
$f\in V$ choose a quadratic form $q_f$ mapping to it. On the common
zero locus of $\ker\mu$ its restriction is independent of the choice.
We use the homogeneous equations
\begin{align}
 q&=0 &&(q\in\ker\mu),\label{u-eq:hull}\\
 l_u^r-l_1^{r-2}q_{u^r}&=0
       &&(u\in W_r,\ 3\le r\le m\text{ prime}).\label{u-eq:extra}
\end{align}
They vanish on $X$ by restriction to the chart $l_1\ne0$.

\begin{theorem}\label{u-th:geom}
The only integral nondegenerate projective curve satisfying
\eqref{u-eq:hull}--\eqref{u-eq:extra} is $X$. It suffices to use
$r=3$ and one prime divisor of $2g+1$. If $2$ is a gap at $P$,
the cubic equations suffice together with the quadrics.
\end{theorem}

\subsection{A point with a function of pole order two}
Suppose $x\in V_2(X)$ has pole order two. The smallest odd non-gap
at $P$ is $m=2g+1$, by the gap theorem since every even number is
a non-gap. Choose $y$ of pole order $m$. The quadratic extension
$k(X)/k(x)$ is separable. Subtracting half the trace from $y$ keeps
its pole order, since an invariant function has even pole order.
Thus we may write
\begin{equation}\label{u-eq:hyp}
 y^2=B(x),\qquad \deg B=m,\qquad
 W=\langle 1,x,\ldots,x^g,y\rangle .
\end{equation}
Here the invariant function $y^2$ has no finite poles. In fact $B$
is squarefree, since division of $y$ by $x-c$ at a repeated root
would give a smaller positive odd pole order. These assertions
include $g=1$.

On the chart $l_1=1$ of any nondegenerate curve $Z$ satisfying
the equations, denote $l_u/l_1$ by $\widehat u$ and $q_f/l_1^2$
by $\widehat f$. The definitions agree on $W$ since $1\cdot u=u$.
We have $\widehat{uv}=\widehat u\widehat v$ for $u,v\in W$ by
\eqref{u-eq:hull}. In particular
\[
 \widehat{x^j}=\widehat x^{\,j}\qquad(0\le j\le 2g)
\]
by successive multiplication up to $g$ and then by splitting each
exponent into two parts at most $g$. If $r\mid m$ is prime, then
$x^{m/r}\in W_r$ and $m/r\le g$. Equation~\eqref{u-eq:extra} gives
\[
 \widehat{x^m}=(\widehat{x^{m/r}})^r=\widehat x^{\,m}.
\]
Thus $\widehat y^2=B(\widehat x)$. All coordinates in~\eqref{u-eq:hyp}
now satisfy the affine equations of $X$, and $Z=X$.

\subsection{The quadratic hull in the other cases}
We use the following consequence of the geometry of curves of degree
$2g+1$.

\begin{lemma}\label{u-lem:scroll}
Suppose $g\ge2$ and that an integral nondegenerate curve $Z\ne X$
satisfies~\eqref{u-eq:hull}. Then $X$ and $Z$ lie on a common rational
normal surface scroll $S$ of degree $g$, possibly a cone. On its
standard ruled resolution the ruling on $X$ has degree $e=2$ or
$3$. In the latter case, if $B_0$ denotes a ruling divisor on $X$,
\begin{equation}\label{u-eq:subcan}
 K_X\sim mP-B_0.
\end{equation}
\end{lemma}
\begin{proof}
For $g\ge4$ Serrano's theorem \cite{Serrano} gives the assertion
about $S$. In the alternative to a scroll, the intersection consists
of $X$ with at most a line and finitely many points added. In genus
two there is one quadric in $\PP^3$, necessarily integral by
nondegeneracy of $X$, hence a smooth quadric or a quadric cone.

In genus three the space of quadrics in $\PP^4$ has dimension three
by~\eqref{u-eq:mu}. Two independent ones cut a complete intersection
of degree four since neither can be reducible. If the third contains
no surface component of this intersection, the three cut a curve of
degree eight, impossible since $X$ has degree seven and $Z$ has
degree at least four. A surface component contained in the third
quadric leaves residual components of total degree at most three.
Any component not contained in the third quadric meets it in degree
at most six, so $X$ lies on a common surface component. This component
is nondegenerate and has degree at least three. It cannot have degree
four, for then the complete intersection would be generically reduced with
this single component, hence reduced by unmixedness, leaving only
the two original quadrics. Thus it is an integral surface of degree
three, a rational normal scroll by the classification of varieties
of minimal degree \cite{EH}. The remaining surface has degree at most
one and cannot contain $Z$.

On the ruled resolution write $H$ for the hyperplane class and $R$
for a fibre. We have $H^2=g$, $H R=1$, $R^2=0$, and
$K=-2H+(g-2)R$. The strict transform of $X$ is isomorphic to $X$ since
it maps finitely and birationally to a smooth curve, also in the
cone case. Its class is $eH+(m-eg)R$. Adjunction gives
\[
 2g-2=-ge^2+(2m+g-2)e-2m,
 \qquad g(e-2)(e-3)=0 .
\]
When $e=3$, adjunction gives~\eqref{u-eq:subcan}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{u-th:geom} when $2$ is a gap]
This case has $g\ge2$. Suppose $Z\ne X$ is as in the lemma.
Every cubic in~\eqref{u-eq:extra} vanishes on $S$. Otherwise its
intersection with $S$ has degree $3g$ and contains both $X$ of
degree $2g+1$ and $Z$ of degree at least $g+1$, which is impossible.

Put $s=\lfloor 2m/3\rfloor\ge g+1$. On a general ruling line of
$S$ we have $l_u^3=l_1 q_{u^3}$ for every $u\in V_s(X)$.
The restriction of $l_1$ is a nonzero linear form, so $l_u$ is
proportional to it on that line. Thus $l_u/l_1$ is pulled back from
the base of the ruling. Restricting to $X$, every $u\in V_s(X)$
belongs to the same rational subfield of index $e$.

There is a nonconstant such $u$ by Riemann--Roch. Its unique pole
forces the ruling map on $X$ to be totally ramified at $P$ above
one point. In particular $B_0\sim eP$ and every positive non-gap at
most $s$ is divisible by $e$. For $e=2$ a coordinate on the base of the ruling would have
pullback of pole order two, contrary to the gap hypothesis. If $e=3$,
then $3$ is a non-gap and~\eqref{u-eq:subcan} gives
$K_X\sim(2g-2)P$. Hence $2g-1$ is a gap.

For $i=1,2$ let $w_i$ be the first non-gap congruent to $i$ modulo
three. Counting gaps gives $w_1+w_2=3g+3$. The largest gap is
$\max(w_1,w_2)-3=2g-1$, whence $\min(w_1,w_2)=g+1$. This is a
non-gap at most $s$ not divisible by three, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{u-th:main}]
Apply Proposition~\ref{u-prop:mult}. Evaluation of $L(W)$ on $Y$
gives a rational map to $\PP(W^\vee)$, defined away from $Q$ since
$L(1)=1$. Its image closure is a nondegenerate integral curve by
injectivity. The product and power identities say precisely that
this curve satisfies~\eqref{u-eq:hull}--\eqref{u-eq:extra}. Hence it is
$X$. The rational map extends to a finite morphism $\pi:Y\to X$.
It sends $Y\setminus\{Q\}$ into $X\setminus\{P\}$ since $l_1$ cuts
out $mP$. Surjectivity now gives $\pi^*P=(\deg\pi)Q$.
By construction $L=\pi^*$ on $W$, hence on $V$ by
\eqref{u-eq:products} and~\eqref{u-eq:mu}. The value at $1$ fixes the
sign and the embedding by $W$ fixes the map. Conversely, pullback
multiplies all pole orders by $\deg\pi$ and preserves the equation.
\end{proof}

\begin{corollary}\label{u-cor:closure}
Under the assumptions of Theorem~\ref{u-th:main}, it suffices to
require that $A$ carry $\U_X(D)$ into $\Sol_Y\cup k$.
In particular, either of the two embedded reduced closures
$\overline{\U_X(D)}$ and $\overline{\Sol_X(D)}$ determines
the pointed curve up to isomorphism in a fixed genus.
\end{corollary}
\begin{proof}
The proof of Proposition~\ref{u-prop:mult} uses only containment in
a finite union of closed polynomial images. These already contain
the constants. Moreover in a fixed bounded space the closure of
either set is contained in the union of the soluble set with the
constants, by finiteness of the lists and closedness of the images.
The result follows from the proof of Corollary~\ref{u-cor:torelli}.
\end{proof}

\subsection{A common function on several curves}

An application is that one can recognize a common quotient directly
from tests on several finite-dimensional spaces. The degree calculation uses tame inertia at the common pole as in Lemma~\ref{c-lem:block}. The additional point is that the maps need not be
given in advance.

\begin{corollary}\label{u-cor:common}
Work over an algebraically closed field as in Theorem~\ref{u-th:main}.
For $1\le i\le s$ let $(X_i,P_i)$ have genus $g_i\ge1$ and put
$D_i=4g_i+2$. Suppose we have affine injections
\[
 A_i:V_{D_i}(X_i)\longrightarrow R_Y,\qquad
 A_i(1)=1,\qquad A_i(\U_{X_i}(D_i))\subseteq\Sol_Y .
\]
Let $t$ be a nonconstant element in the intersection of their images.
Write $N=h_Y(t)$, and suppose $N$ is invertible in $k$. Set
\[
 d_i=\frac{\max_f h_Y(A_i(f))}{D_i},\qquad d=\gcd_i d_i .
\]
The subfield of $k(Y)$ generated by all the images has index $d$.
Its pointed smooth model $Z$ receives a pointed cover from $Y$ of
degree $d$ and maps by pointed covers to all $X_i$. In particular
if $d_i\mid d_j$, then the map to $X_j$ factors through $X_i$.
\end{corollary}
\begin{proof}
By Theorem~\ref{u-th:main} each $A_i$ is a pullback of degree $d_i$.
Its image generates the corresponding function field $K_i$ because
$|(2g_i+1)P_i|$ is very ample. Put $K=K_1\cdots K_s$ inside
$k(Y)$. All intermediate maps above infinity are totally ramified.
In the completion at the marked point the extension over
$k((1/t))$ is cyclic of degree $N$, since a unit has an $N$th root
by Hensel's lemma. The completed fields of the $K_i$ have degrees
$N/d_i$ over this base. Their compositum is the completion of $K$,
by density and finiteness, so has degree
$\operatorname{lcm}_i(N/d_i)=N/d$. The same is true globally by
total ramification. Applying this to a pair with $d_i\mid d_j$
gives $K_iK_j=K_i$, as claimed.
\end{proof}

\section{Reconstruction and the sharp pole bound}\label{u-sec:recovery}

We give an explicit reconstruction in the range where all relevant
degrees on the given curve are invertible.
In this section $m=2g+1$, $D=2m$, and the characteristic is zero
or greater than $m$. Let $\X_D$ be the reduced Zariski closure of
$\U_X(D)$ in $V_D(X)$. Its projective completion will always mean
the closure under $v\mapsto[1:v]$ in $\PP(k\oplus V_D(X))$.

\begin{proposition}\label{u-prop:components}
The variety $\X_D$ is a union of whole polynomial images
$T(W_n)$, $T\in\T_n$, with $\dim W_n\ge2$. For every prime
$r\le m$ for which $\dim W_r\ge2$, the indicated degree-$r$
family in Lemma~\ref{u-lem:prime} is an irreducible component.
For $r=2$ all three translates occur. The reduced intersection at
infinity of the closure of a component $T(W_n)$ is
\begin{equation}\label{u-eq:inf}
 \PP(W_n)\longrightarrow\PP(V),\qquad [u]\longmapsto [u^n],
\end{equation}
a closed embedding with hyperplane bundle $\OO_{\PP(W_n)}(n)$.
\end{proposition}
\begin{proof}
Every polynomial image is closed and irreducible by the finite map
in Lemma~\ref{u-lem:lift}. Suppose a polynomial $T$ contributes one
point to $\U_X(D)$. For each nonconstant $u\in W_n$ the translates
$T(u+t)$ have a unique class outside a finite set of parameters.
Indeed, otherwise the lifting proof gives
$T(Z)=Q(B(Z))$, initially with $B\in k(X)[Z]$, and inequivalent
polynomial pairs. For every $z\in k$, $B(z)$ is algebraic over $k$
and belongs to $k$. Interpolation gives $B\in k[Z]$. The two pairs
remain inequivalent on substituting \emph{any} nonconstant parameter,
contrary to the assumed point of unicity. Thus $T(W_n)$ lies in
$\X_D$. This proves the first assertion by finiteness of the lists.

The selected prime images lie in the closure by
Lemma~\ref{u-lem:translate}. If one lies in an image of degree $s$,
lifting its translates shows $s\mid r$, so $s=r$. Both images have
the same dimension, and hence coincide. This proves maximality.

The projective extension in Lemma~\ref{u-lem:lift} gives~\eqref{u-eq:inf}.
Two nonzero functions with proportional $n$th powers are proportional.
The differential is injective on projective tangent spaces since
$n u^{n-1}v\in k u^n$ implies $v\in ku$. This proves the closed
embedding and the formula for the hyperplane bundle.
\end{proof}

\subsection{Recovering the products without coordinates}
The three largest components of $\X_D$ are
\begin{equation}\label{u-eq:three}
 \Sigma,\quad\Sigma+1,\quad\Sigma-1,\qquad
 \Sigma=\{u^2:u\in W\}.
\end{equation}
In fact $m$ is a non-gap and $\lfloor 2m/3\rfloor<m$, so the
dimensions for all remaining degrees are strictly smaller. The
square cone is smooth off its vertex. This follows from the embedding
at infinity by taking a nonzero coordinate as a local trivialization
of the cone off zero. It is singular at the vertex because its tangent
space there is its linear span $V$, by polarization and
\eqref{u-eq:mu}, of dimension greater than $\dim W$. Consequently the
three singular points recover the origin as their barycentre and
recover the constant $1$ up to sign.

Once a sign is chosen,~\eqref{u-eq:inf} recovers the needed power maps.
The integer $n$ is the degree of the hyperplane bundle on the
abstract projective space in~\eqref{u-eq:inf}, measured using the
positive generator of its Picard group. The affine tangent space
at $1$ of the corresponding cone is $W_n$ as a vector subspace of
$V$, since the differential there is multiplication by $n$.
To remove any ambiguity of parametrization, suppose two such
power maps are given on this recovered space with the same
projective image. They differ projectively by an automorphism of
$\PP(W_n)$, hence by a linear change of input, and as homogeneous
maps by a constant scalar after this change. Their values at $1$
are $1$. The input automorphism fixes $[1]$, so choose its linear
lift fixing $1$. The scalar is now one. Both differentials at $1$
are $n$ times inclusion, so the lift is the identity.

It follows that the affine space with the embedded reduced closed
set $\X_D$ suffices for reconstruction. One takes the kernel of the
polarized square map and adds~\eqref{u-eq:extra} from the prime
components. By Theorem~\ref{u-th:geom} there is a unique integral
nondegenerate curve satisfying these equations. The hyperplane
$l_1=0$ recovers its marked point. If a required $W_r$ consists
only of constants, it gives no further equations. Reversing the
choice of $1$ is accounted for by overall negation.

\subsection{What is lost below the bound}
\begin{proof}[Proof of Theorem~\ref{u-th:sharp}]
Take squarefree polynomials $B$ of degree $m=2g+1$ and the smooth
models
\[
 X_B:\ y^2=B(x)
\]
with the unique point at infinity marked. Their branch configurations
can be chosen inequivalent under affine transformations. Such pointed
curves are nonisomorphic since the pencil $|2P|$ is intrinsic, and an
isomorphism must take its base coordinate to an affine transform.
There are inequivalent configurations already for $g=1$.

The affine ring is $k[x]\oplus y k[x]$ with pole orders
$2j$ and $m+2j$ on the monomials of the two summands. For
$h_X(F)<2m$ every parameter in Lemma~\ref{u-lem:descent} has pole
order at most $m-1$, so lies in $k[x]$. Both parents and $F$ must
then be polynomials in $x$. The identification of the displayed
monomial bases for different $B$ preserves all heights. It takes
each polynomial problem to the identical polynomial problem and
each remaining entry to an insoluble entry. In particular all
counts agree, proving sharpness. This argument works over every
algebraically closed field of characteristic different from two.
\end{proof}

\begin{proposition}\label{u-prop:missing}
At height $2m$ on these curves the three square components
\eqref{u-eq:three} alone still do not determine the marked curve.
If $m$ is prime, even adding all the presentations of degrees
strictly between $2$ and $m$ need not suffice.
\end{proposition}
\begin{proof}
In $V_{2m}(X_B)$ use the basis
\[
 1,x,\ldots,x^{2g},\quad y,xy,\ldots,x^gy,\quad y^2 .
\]
The last basis vector has order $2m$. Identifying these bases
preserves all products from $W\times W$ and the constant $1$.
If $3\le n<m$, a parameter belongs to $k[x]$ and has polynomial
degree at most $\lfloor m/n\rfloor$. For $n\nmid m$ the resulting
polynomial has degree at most $m-1=2g$ in $x$ and is therefore
unchanged by the identification. This proves the claim.
\end{proof}

\begin{example}
In genus one take $y^2=x^3+ax+b$ in characteristic different from
two and three, with nonzero discriminant. The square cone supplies
$1,x,y,x^2,xy,y^2$ as products. The cubic family supplies $x^3$.
In the chart $l_1=1$ their relation reads
$\widehat y^2-\widehat x^3=a\widehat x+b$.
In genus two at a Weierstrass point the missing power is $x^5$.
In genus four at such a point it is $x^9$, already supplied by the
cube of $x^3$.
\end{example}

\begin{example}\label{u-ex:ell}
Consider $E_a:y^2=x^3+ax+1$ for $a=0,2$, over an algebraically
closed field of characteristic zero or five. Both curves are smooth.
The basis identification of Proposition~\ref{u-prop:missing}
preserves every square presentation. Consider the same vector
$F=y^2+x-1$ on both curves. On $E_0$ it is $x^3+x=T_3(x)$,
whereas on $E_2$ it is $x^3+3x$. We claim that
\[
 N_{E_0}(F)=1,\qquad N_{E_2}(F)=0 .
\]
Only outer degrees two and three are possible. A square translate
of order six in $k[x]$ has to be a multiple of $y^2$ plus a
constant. Indeed the cross term in $(cy+dx+e)^2$ must vanish and
$c\ne0$. This excludes both functions. A cubic parameter is affine
in $x$. The centered constant term of $P_{2,1}$ is $-16\ii/27$,
excluding this family. After accounting for sign the remaining
possibility is $T_3(\alpha x)$ with $\alpha^3=1$ and
$\alpha=a+1$. This gives exactly the stated counts since $27\ne1$
in either characteristic.
\end{example}

\section{An abstract affine variety in odd characteristic}\label{u-sec:abstract}

We next discard the ambient affine space. The price in the following
argument is an increase of two in the pole bound. No lower bound
on the odd characteristic is needed.

\begin{theorem}\label{u-th:abstract}
Let $k$ be algebraically closed of characteristic different from two.
For $\ell\ge2g+2$, $g\ge1$, the reduced closure of $\U_X(2\ell)$
as an \emph{abstract affine variety} determines the isomorphism class
of $(X,P)$. The same holds with $\Sol_X(2\ell)$ in place of
$\U_X(2\ell)$. It suffices to keep the union of the irreducible
components of largest dimension.
\end{theorem}

\begin{proof}
Put $W'=V_\ell(X)$, $V'=V_{2\ell}(X)$ and
$S=\{u^2:u\in W'\}$. In any odd characteristic the three largest
components are $S,S+1,S-1$. Indeed every presentation of degree
at least three belongs to one of finitely many closed images of
dimension at most $\dim V_{\lfloor 2\ell/3\rfloor}(X)<\dim W'$.
Closedness uses only the projective extension in the proof of
Lemma~\ref{u-lem:lift}. The three quadratic images meet pairwise just
in the line $k1$. Indeed, if $u^2-v^2$ is a nonzero constant, both factors
are units. Within one quadratic presentation all choices give the
same class. Thus a dense open subset of each of the three components
has exactly one class, with no separability requirement on the
higher-degree polynomials.

Choose any one largest component $S'$ and take its reduced
intersection $B'$ with another. The unique singular point $o$ of
$S'$ is its vertex, and $B'$ is a line through it. Take the
intrinsic tangent cone of $S'$ at $o$ and the line given by $B'$.
They recover, up to a linear isomorphism, $S\subset V'$ with its
constant direction. Indeed $S$ spans $V'$ by normal generation
and polarization. Its coordinate ring is a standard graded quotient
by a homogeneous ideal with no linear forms, so the associated
graded ring at the vertex is precisely this graded ring.
The square map on projective space is an embedding in odd
characteristic as in~\eqref{u-eq:inf}. Hence the cone is smooth away
from $o$ and singular at $o$ by the dimension of its tangent space.

For clarity, let $Z=\PP(S)$ in the projectivized tangent space.
Abstractly $Z$ is a projective space. Let $H$ be the positive
generator of $\operatorname{Pic} Z$. The given embedding uses
$H^{\otimes 2}$, and restriction of linear forms gives
\[
 (V')^\vee\longrightarrow
 H^0(Z,H^{\otimes2})=\Sym^2 H^0(Z,H).
\]
Under $Z=\PP(W')$ this is dual to multiplication of sections.
Consequently the annihilator of its image gives the quadrics of
$X$ in $\PP((W')^\vee)$. They cut out $X$ scheme-theoretically by
the theorem of Saint-Donat and Fujita in degree at least $2g+2$
\cite{SD,Fujita}. The intersection line $B'$ supplies the point
$[1]$ of $Z$, whose corresponding hyperplane cuts out $\ell P$
on the recovered curve. Its support recovers $P$.
\end{proof}

The intersection line is useful in characteristic three, where the
barycentre of the vertices is unavailable. Theorem~\ref{u-th:sharp}
also gives a lower bound for reconstruction from the abstract
variety.

\subsection{The abstract closure at the sharp bound}

We return to characteristic zero and to $D=2m=4g+2$.
Write $\X_D(X)$ for the reduced closure of $\U_X(D)$. The following
result concerns isomorphisms of abstract varieties, which need not
extend to affine linear maps. Its last assertion uses a finite rank
calculation. We give both the matrices and an independent small case.

\begin{theorem}\label{u-th:abstractsharp}
Let $X$ and $Y$ have the same genus $g\ge1$ in characteristic zero.
Suppose $\X_D(X)\simeq\X_D(Y)$ as abstract varieties. Then
$(X,P)\simeq(Y,Q)$ in each of the following cases.
\begin{enumerate}
\item The quadrics of $|mP|$ contain no other integral
nondegenerate curve in their common zero locus.
\item The integer $2$ is a gap at $P$ and
$\dim V_{\lfloor 2m/3\rfloor}(X)=2$.
\item The integer $2$ is a non-gap at $P$ and $g\le 12$.
\end{enumerate}
In particular the abstract closure at the sharp bound suffices for
every pointed curve of genus one or two.
\end{theorem}

\begin{proof}
Let $\Phi$ be the isomorphism. The three largest components,
their vertices, and their common reduced line of intersection
are intrinsic, by~\eqref{u-eq:three}. An automorphism of the affine
line permuting $0,1,-1$ acts by a sign. After composing with overall
negation on the target we have $\Phi(c)=c$ on this line. In
particular $\Phi$ preserves the component with vertex zero.

The Zariski tangent space at zero of the whole union is $V$,
since this already holds for the square cone. Its differential
$L=d\Phi_0$ therefore identifies $V$ with $V_D(Y)$, fixes $1$,
and carries the square cone onto its counterpart by the intrinsic
tangent cone construction. As in Proposition~\ref{u-prop:mult},
$L$ identifies the two spaces $W$ by the tangent spaces of the
square cones at $1$, and satisfies~\eqref{u-eq:products}.
In the first case this proves the assertion by applying the common
quadrics to the two embedded curves. The marked point is recovered
by $l_1=0$.

In the second case put $M=3$ and choose $x$ with
$W_3=\langle1,x\rangle$. In the third put $M=m$ and use $x$ of
pole order two as in~\eqref{u-eq:hyp}. In both cases
\begin{equation}\label{u-eq:lower}
 L(x^j)=x'{}^j\quad(0\le j<M),\qquad x'=L(x).
\end{equation}
For $M=3$ this is the product identity, and in the third case it
follows by splitting exponents at $g$. We will prove the same
identity for $j=M$. This suffices by the proof of
Theorem~\ref{u-th:geom}, since in the second case it implies all
cubic identities by expansion. In the third case it gives the
entire equation~\eqref{u-eq:hyp}.

\smallskip\noindent
\emph{Normalizations of two-dimensional components.}
For every odd integer $n\ge3$ with $M/2<n\le M$, take the
polynomials
\begin{equation}\label{u-eq:tags}
 T=Z_{n-d,d}(Z)\quad\text{and}\quad P_{n-d,d}(\ii Z),
 \qquad 1\le d<n/2,\quad \gcd(n,d)=1.
\end{equation}
For all these indices $W_n=\langle1,x\rangle$. In the third case
this follows from $\lfloor m/n\rfloor=1$ and the smallest odd
non-gap being $m$.

We claim that $T(W_n)$ is a component and its normalization is
\[
 \A^2\longrightarrow T(W_n),\qquad (a,b)\longmapsto T(b+ax).
\]
For this assertion in composite degrees we use polynomial unicity
in characteristic zero \cite[Theorem~1]{Yan}.
Indeed, applying Lemma~\ref{u-lem:lift} to translates as in the proof
of Proposition~\ref{u-prop:components}, infinitely many coincidences
for a fixed nonconstant input up to translation yield a polynomial
identity $T(Z)=Q(B(Z))$ over $k$. The corresponding polynomial
parents must be equivalent by that theorem. In particular $\deg B=1$,
since otherwise both parent degrees of $T$ are divisible by $\deg B$.
This proves density of unicity and excludes containment in images
of different degree. Images of the same degree have equal dimension.
For the cubic case the assertion also follows from
Lemma~\ref{u-lem:generic} for the first family and the same comparison
for the second family, whose centered constant is nonzero.

A polynomial in~\eqref{u-eq:tags} has no nontrivial affine input
symmetry. Indeed after centering its coefficient two below the
leading one is nonzero. For the first family use $2d-n\ne0$,
and for the second the normalized coefficient is
$((n-d)^2+d^2)/n$ in the indicated coordinate, by
Lemma~\ref{u-lem:prime}. A symmetry must therefore have scale with
square and $n$th power one. The pole comparison in
Lemma~\ref{u-lem:generic} makes the finite map injective at
nonconstant parameters. In characteristic zero this gives a
finite birational map from a normal variety, proving the claim.

The corresponding component on $Y$ has the form $Q_0(W_s(Y))$
by Proposition~\ref{u-prop:components}. Here $W_s(Y)$ denotes the
parameter space for degree $s$ and has dimension two. To see that
the normalization on this side also uses an ordinary affine plane
of parameters, let $G$ be the group of affine symmetries of $Q_0$.
It acts by scalars after centering. Again by pole comparison,
the normalization is $\A^2/G$, since the induced finite map from
this normal quotient is generically one-to-one. If $|G|=e>1$ the
quotient is singular at the origin, as the $e+1$ monomials of
degree $e$ give independent cotangent vectors. Thus $G$ is trivial.
The reduced inverse images of the constant line on the two
normalizations are their parameter lines of constants. Comparing
degrees on these lines gives $s=n$.

The lifted isomorphism of planes preserves these lines. In coordinates
$(a,b)$ in which $a=0$ is the line, the first coordinate must be
$\gamma a$, $\gamma\ne0$, since it generates the ideal of the line.
The second has the form $\beta b+f(a)$, $\beta\in k^\times$, by
invertibility over the polynomial ring in $a$. Along the constant
line $Q_0(\beta b+f(0))=T(b)$. Rewriting the target parameter in
this coordinate gives a polynomial in $a$ added to $b$ inside
$T$. Its coefficient of $a$ is determined by $L$. Explicitly,
\begin{equation}\label{u-eq:lifted}
 \Phi\bigl(T(b+ax)\bigr)
   =T\left(b+ax'+\sum_{j\ge2}c_{j,T}a^j\right),
 \qquad c_{j,T}\in k.
\end{equation}
Indeed, compare the
coefficient of $a$ modulo $T(b)$, where $\Phi$ is evaluated at zero
to first order. The nonzero class of $T'(b)$ then identifies the
coefficient of $a$ inside the right-hand parameter with $L(x)$.

\smallskip\noindent
\emph{Comparing jets at the vertex.}
Extend the coordinate functions of $\Phi$ to polynomials on $V$.
The constant term is zero and the linear term is $L$, independently
of the extension. For $2\le j\le M$ let $\mathcal P_j$ consist of
the partitions of $j$ with at least two parts, adjoining the
one-part partition $(M)$ only at $j=M$. For a polynomial $T$ let
$T^{[i]}(b)$ be the coefficient of $a^i$ in $T(b+a)$, and put
\[
 E_T=\bigl(k[b]/(T(b))\bigr)\big/k\cdot T'(b)
\]
as a quotient of vector spaces. Consider the matrix with columns
\begin{equation}\label{u-eq:rank}
 \left(\ \prod_{i\in\lambda}T^{[i]}(b)\bmod kT'(b)\ \right)_T
 \in\bigoplus_T E_T,\qquad\lambda\in\mathcal P_j ,
\end{equation}
with parts repeated according to their multiplicities.

Suppose all these matrices have full column rank. Induct on $j$
in~\eqref{u-eq:lifted}, working modulo $T(b)$. If $c_{i,T}=0$ for
$2\le i<j$, the coefficient at $a^j$ gives
\begin{equation}\label{u-eq:matrixproof}
 \sum_{\lambda\in\mathcal P_j} U_\lambda
       \prod_{i\in\lambda}T^{[i]}(b)=c_{j,T}T'(b).
\end{equation}
Here the vectors $U_\lambda\in V_D(Y)$ for multipart partitions
are independent of $T$. They are the coefficients obtained by
substituting $\sum_{i=1}^j z_i x^i$ in the nonlinear terms of the
extension of $\Phi$, keeping only indices $i\le j$, and collecting
the monomial $\prod_{i\in\lambda}z_i$. The linear term cancels
by~\eqref{u-eq:lower} except at $j=M$, where
$U_{(M)}=L(x^M)-x'{}^M$. Projecting~\eqref{u-eq:matrixproof} to the
spaces $E_T$ kills the right side. Full column rank makes all
$U_\lambda$ zero. Since $T'(b)\ne0$ modulo $T(b)$, we also have
$c_{j,T}=0$. The last induction step gives precisely the required
power identity.

\smallskip\noindent
\emph{The rank calculation.}
For $M=3$ we give a direct verification. Affine substitutions in a
given $T$ preserve the rank, since they identify the row spaces and
scale each block by the same nonzero factor in a fixed degree $j$.
Use the two cubics $b^3+A b+B$ with
\[
 (A,B)=(1,0),\qquad (-5/3,-16\ii/27).
\]
For $j=2$, $(T')^2$ is not proportional to $T'$ modulo the first
cubic, as seen at $0$ and $\ii$. For $j=3$ a dependence would give
\[
 \alpha+\beta\,3bT'+\gamma(T')^3=c_T T'\pmod T
\]
for both cubics. The coefficient of $b$ after reduction is
$-6A\beta+27AB\gamma=0$. Hence $\beta=\gamma=0$ and then
$\alpha=0$. This proves the second case and the genus-one assertion.

For the remaining finite calculation reduce the coefficients modulo
$101$, taking $\ii=10$. All leading coefficients and degrees of
the polynomials are units there. A full column rank after reduction
proves full column rank in characteristic zero. The table records
the calculations for every $2\le j\le M$. In the last column
$\delta_j$ is the number of columns minus the computed rank.
\[
\begin{array}{r|r|r|r|r}
 M&\#\{T\}&\sum_T\dim E_T &\#\mathcal P_M&
             \max_{2\le j\le M}\delta_j\\ \hline
 3&2&4&3&0\\
 5&6&20&7&0\\
 7&10&52&15&0\\
 9&16&100&30&0\\
 11&22&184&56&0\\
 13&34&328&101&0\\
 15&36&404&176&0\\
 17&52&660&297&0\\
 19&64&936&490&0\\
 21&76&1176&792&0\\
 23&88&1560&1255&0\\
 25&108&2040&1958&0
\end{array}
\]
For reproducibility, the following steps specify the entire calculation.
Generate~\eqref{u-eq:tags} by the two recursions of Section~\ref{u-sec:descent}.
For each partition start with $R=1$. For every part $i$, including
repetitions, replace $R$ by the remainder modulo $T$ of
\[
 R\sum_{\ell=i}^n \binom{\ell}{i} [b^\ell]T(b)\, b^{\ell-i}.
\]
Subtract $[b^{n-1}]R$ times $T'/(n\lc(T))$. Use coefficients
$0$ through $n-2$ of the result as the block of the column for $T$.
Stack the blocks and perform Gaussian elimination over $\FF_{101}$.
The file \texttt{Markoff-Unicity-check.py} implements this calculation
with the option \texttt{--ranks}.

For $M=5$ a smaller verification uses just $Z_{2,1}(b)$,
$P_{2,1}(\ii b)$ and $Z_{4,1}(b)$, in that order. Take the rows
of each block in increasing order of exponent starting with the
constant term. Order partitions lexicographically in decreasing
order, with the parts of each partition decreasing weakly.
The following maximal minors suffice, with row numbering starting
at one.
\[
\begin{array}{c|l|r}
 j&\text{rows}&\det\bmod 101\\ \hline
 2&1&99\\
 3&1,2&82\\
 4&1,2,3,5&79\\
 5&1,2,3,4,5,6,7&78
\end{array}
\]
This completes the third case.
Finally, when $g=2$ and $2$ is a gap, Riemann--Roch gives
$\dim V_3(X)=2$. Hence the cases cover all points in genus two.
\end{proof}

\begin{remark}
The rank condition is sufficient. Its range is limited by the number of rows.
For $M=27$ the last matrix has $3010$ columns but only
$2364$ rows, so this particular test cannot apply.
\end{remark}

\section{Tests over the ground field}\label{u-sec:finite}

We now use functions defined over the ground field. The marked
points are rational, and the curves are smooth, projective and
geometrically connected. A geometric class means a class over an
algebraic closure. A rational class in this section means an
equivalence class of pairs defined over the ground field.

\begin{theorem}\label{u-th:finite}
Let $k_0$ be a field of characteristic zero or at least five. Put
$m=2g_X+1$ with $g_X\ge1$, $D=2m$, and let $E\ge1$. Define
\[
 C(d)=1+2d^2(2d+1).
\]
Suppose $k_0$ is infinite or $k_0=\FF_q$ with
\begin{equation}\label{u-eq:q}
 q>m\bigl(C(D)+C(E)\bigr).
\end{equation}
Let $A:V_D(X)\to V_E(Y)$ be an affine injection over $k_0$.
If $A$ takes each $k_0$-rational function with exactly one geometric
class to a function with a geometric class, then $A$ is a signed
pullback by a unique pointed cover defined over $k_0$.
When $\sqrt{-1}\in k_0$ the same conclusion holds using rational
classes in both tests.
\end{theorem}

For instance, when $E=D$ the conclusion gives a pointed isomorphism
and the field-size bound is quartic in $g_X$. We give a uniform
estimate for detecting presentations. Using jets at an unmarked
point of the curve avoids division by the outer degree.

\begin{lemma}\label{u-lem:jets}
Work over an algebraically closed field $k$. Let $B$ be a pointed
curve and $\mathbf a$ a tuple of affine coordinates. Let
$H(\mathbf a)\in V_d(B)[\mathbf a]$ be a nonconstant polynomial
map of total degree at most $r$ with generic pole order $d>0$.
Fix $Q\in k[Z]$ of degree $s\ge2$ with $Q'\ne0$ and $s\mid d$.
Outside the zero set of a nonzero polynomial in $\mathbf a$ of
degree at most $rs(2d+1)$, the number of distinct $v\in V_{d/s}(B)$
such that $Q(v)=H(\mathbf a)$ equals the number over a geometric
generic point.
\end{lemma}

\begin{proof}
Put $h=d/s$. Choose an unmarked point $b$ and a local parameter $z$
so that in the expansion $H=\sum H_j z^j$ the coefficient
$H_0=H(\mathbf a)(b)$ is nonconstant in $\mathbf a$. Such a point
exists by taking a nonzero coefficient of positive parameter degree.
Exclude $H_0=Q(c_0)$ for the roots $c_0$ of $Q'$, at cost at most
$r(s-1)$ in degree. In the free rank-$s$ algebra
\[
 \mathcal A=k[\mathbf a,c]/(Q(c)-H_0)
\]
put $q_1=Q'(c)$. Away from the excluded locus the geometric fibres
are products of $s$ copies of the residue field, and $q_1$ is a unit.

Give each parameter weight one and $c$ weight $r/s$. Reduction
using $Q(c)=H_0$ does not increase weight. With $v_0=c$ solve
\[
 Q(v_0+v_1z+\cdots+v_h z^h)\equiv H\pmod{z^{h+1}}
\]
in $\mathcal A[1/q_1]$. For $j\ge1$ we have
\begin{equation}\label{u-eq:jet}
 v_j=P_j/q_1^{2j-1},\qquad
 \operatorname{wt}(P_j)\le (2j-1)(s-1)r/s+r/s .
\end{equation}
Indeed the coefficient of $v_j$ is $q_1$. On clearing denominators
the term from $H_j$ is $q_1^{2j-2}H_j$. Each other term is, up to sign,
\[
 q_1^{i-2}Q^{[i]}(c)P_{j_1}\cdots P_{j_i},
 \qquad i\ge2,\quad j_\nu>0,\quad \sum j_\nu=j,
\]
where $Q^{[i]}(c)$ is the coefficient of $Z^i$ in $Q(c+Z)$.
Its weight is bounded as in~\eqref{u-eq:jet} by induction.

The jet map $V_h(B)\to k^{h+1}$ at $b$ is injective, since a
nonzero function with pole divisor bounded by $h$ times the marked
point cannot have a zero of order $h+1$. Apply a linear left inverse
to the computed jet. We obtain a candidate
$V=P/q_1^{2h-1}$ whose numerator satisfies the bound in
\eqref{u-eq:jet} for $j=h$. Every genuine solution with value $c$ at
$b$ must equal this candidate. Test the two equalities
\[
 V(b)=c,\qquad Q(V)=H .
\]
After clearing denominators by $q_1^{s(2h-1)}$ the scalar equations
in a basis of $V_d(B)$, together with the first test, have left
sides $R_i$ of weight at most
\[
 r\bigl((2h-1)(s-1)+1\bigr).
\]

Stack the matrices of multiplication by the $R_i$ on $\mathcal A$,
using the basis $1,c,\ldots,c^{s-1}$. The dimension of their common
kernel in a good geometric fibre counts exactly the roots $c$
passing all tests. In particular it counts distinct solutions.
Every entry has ordinary parameter degree at most
\[
 r\bigl((2h-1)(s-1)+1+(s-1)/s\bigr)\le 2rd.
\]
A nonzero minor of generic rank therefore has degree at most
$2rsd$ (take $1$ for rank zero). Off its zero set the rank is
constant. Including the first exclusions proves the lemma.
\end{proof}

\begin{corollary}\label{u-cor:count}
For $H$ as in Lemma~\ref{u-lem:jets} in characteristic zero or at
least five, there is a nonzero polynomial of degree at most $r C(d)$
off whose zero set the pole order is $d$ and the number of parameters
for each signed Markoff polynomial is its geometric generic number.
\end{corollary}
\begin{proof}
The leading pole coefficient costs at most $r$. It suffices to
consider degrees $s\mid d$, and $Q'\ne0$ even if the characteristic
divides $s$ by Lemma~\ref{u-lem:wild} and its coefficient calculation.
For $d\ge2$ we have
\[
 \sum_{\substack{s\mid d\\s\ge2}}s\,\#\T_s
 \le4+2\sum_{\substack{s\mid d\\s\ge2}}s\varphi(s)
 \le4+2d(d-1)\le2d^2 .
\]
Here the extra four allow for degree two. Multiply the exceptional
polynomials of Lemma~\ref{u-lem:jets}. For $d=1$ the list is empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{u-th:finite}]
Work over $k=\overline{k_0}$. It suffices to obtain the
containments~\eqref{u-eq:contain} of Proposition~\ref{u-prop:mult} for
the selected families. Use bases over $k_0$ in the Riemann--Roch
spaces. We may choose the selected polynomial $T$ over $k_0$.
In degree two take $Z^2+e$ for geometric classes. If rational
classes are used, take $\ii Z^2$ and $\pm(Z^2-1)$. In odd degree
with second index one take $Z_{r-1,1}(\ii Z)$, and with second
index two take $Z_{r-2,2}(Z)$. These have integral coefficients
by the parity calculation in Lemma~\ref{u-lem:prime}. Whenever
$\ii\in k_0$, all the indicated presentations have rational parents
at rational parameters for the rational test.

Fix such a $T$ with $\dim W_r\ge2$. Apply Corollary~\ref{u-cor:count}
to $T(u)$ and $A(T(u))$ in the coordinates of $u\in W_r$. Both
generic pole orders are positive, since each image has dimension
at least two, and they are bounded by $D$ and $E$ respectively.
For the source, outside the exceptional set the number of parameters
for each signed polynomial is constant. All parameters occurring
generically are the fixed affine changes of $u$ in the proof of
Lemma~\ref{u-lem:generic}. They persist as distinct parameters for
each given signed polynomial when $u$ is nonconstant, and all give
equivalent pairs. Thus geometric unicity holds everywhere off the
exceptional set. For the rational test the selected pair is rational,
so rational unicity holds there at rational $u$.

If the target image is contained in no single presentation image,
then generically every target count is zero, by closedness and
irreducibility. Off the two exceptional sets we therefore get a
counterexample to the test at any rational parameter. Their union
lies in the zero set of a nonzero polynomial of degree at most
$r(C(D)+C(E))$. Such a polynomial cannot vanish on the whole
$k_0$-grid under our hypothesis, even with coefficients in $k$.
This proves the desired containment. The cover constructed by
evaluation on $W$ is defined over $k_0$, since the evaluation map,
its image $X$, and the sign given by $A(1)$ are defined there.
\end{proof}

\begin{remark}
Over $\FF_q$, for every affine injection which is not a signed
pullback
there is a selected family of degree $r$ on which at least the fraction
\[
 1-\frac{r(C(D)+C(E))}{q}
\]
of all rational parameters violate the test, by the polynomial
zero bound on a finite grid. If $\sqrt{-1}\notin k_0$ the test
using rational pairs is vacuous, since a terminal triple in the
descent would yield a square root of $-1$ in the constants.
\end{remark}

\section{Recovering a nonconstant coefficient}\label{sec:inverseA}

We return to characteristic zero and to the original equation \eqref{c-eq:main}. The coefficient is now fixed and nonconstant. The cubic and quartic presentations have different roles, depending on the pole bound. We write $V_j=H^0(C,\OO_C(jO))$ as a space of functions and set
\[
 \mathcal U(A,H)=\{f\in V_H\setminus k:N_C(A,f)=1\}.
\]
Write $\mathcal S(A,H)$ for the same set with $N_C(A,f)>0$. Closures below are reduced Zariski closures inside the affine space $V_H$.

\begin{theorem}\label{th:inverseA}
Let $(C,O)$ and $(C',O')$ have genus $g\ge1$ over an algebraically closed field of characteristic zero. Let $A,A'$ have pole divisors $aO,aO'$ with $a>0$. If
\begin{equation}\label{eq:thresholdA}
 H\ge\max\{3a,\ a+4g+4\},
\end{equation}
then the following conditions are equivalent.
\begin{enumerate}
\item An affine isomorphism $V_H\to V'_H$ takes $\overline{\mathcal U(A,H)}$ onto $\overline{\mathcal U(A',H)}$.
\item There is a pointed isomorphism $\pi:(C',O')\to(C,O)$ with $A'\in k^\times\pi^* A$.
\end{enumerate}
The equivalence also holds for the actual unicity sets, the solubility sets and their closures. In the first condition the affine isomorphism need not be given the pole filtration, the constants or the line spanned by $A$.

For every $g\ge2$ and arbitrarily large $a$ the conclusion fails at $H=3a-1$, even for linear isomorphisms taking both the unicity set and the solubility set onto their counterparts.
\end{theorem}

\subsection{The component of largest dimension}
Put $m=\lfloor(H-a)/2\rfloor$, so $m\ge2g+2$ and $m\ge a$. By Proposition~\ref{c-prop:tree} the solubility closure is the finite union of images
\begin{equation}\label{eq:An}
 V_{d_n}\longrightarrow V_H,\qquad u\longmapsto T(Au)/A,\qquad
 d_n=\left\lfloor\frac{H+a}{n}\right\rfloor-a\ge0,
\end{equation}
for signed first-tree polynomials of degree $n\ge2$. Every nonzero parameter gives a nonconstant function, even when the parameter itself is constant. These maps are finite onto closed images. In fact, homogenizing to degree $n$ gives a morphism of projective spaces since $A^{n-1}u^n$ never vanishes as a function for $u\ne0$. The pullback of the hyperplane bundle is ample, so the morphism is finite. Its preimage of the affine chart is the affine source.

For a fixed pointed curve only finitely many $F$ admit two normalized classes by Theorem~\ref{g-finitefixed}. Thus deleting the functions with more than one class and deleting zero changes none of the positive-dimensional components. The unicity and solubility closures coincide. Their unique component of largest dimension is
\[
 \mathcal Q=\{A u^2:u\in V_m\},\qquad
 S=\langle\mathcal Q\rangle=A V_{2m}.
\]
Indeed $d_n<m$ for $n\ge3$, and $m$ is a nongap. The span equality is normal generation for a line bundle of degree at least $2g+1$ \cite{SD,Fujita}.

The projectivization of $\mathcal Q$ is a copy of $\PP(V_m)$. The square map is injective on lines and its differential at $[u]$ is injective, since $uv\in k u^2$ implies $v\in k u$. This is the point and tangent separation criterion for a closed immersion. Thus $\mathcal Q$ is smooth off its vertex. At zero its tangent space is $S$, of dimension greater than $\dim V_m$, so the vertex is its unique singular point.

Let $L$ be an affine isomorphism in condition (1). It must take the vertex to the vertex and is linear. On projectivizing it induces a projective linear isomorphism of the two parameter spaces, given by an invertible $B:V_m\to V'_m$. Consequently
\begin{equation}\label{eq:sqB}
 L(Auv)=c A'(Bu)(Bv)\qquad(u,v\in V_m)
\end{equation}
for some $c\in k^\times$. Indeed the two base-point-free systems of quadrics defining the same projective map differ by an invertible regular function on projective space, hence by a constant. Polarization gives \eqref{eq:sqB}.

It follows that $\Sym^2 B$ identifies the kernels of the two multiplication maps. These kernels consist of the quadrics containing the complete embeddings by $mO$ and $mO'$. Since $m\ge2g+2$, the quadrics cut out the curves \cite{SD,Fujita}. The dual projectivity gives an isomorphism $\pi:C'\to C$. To see that it is pointed, it suffices to recover inside $V_m$ a subspace whose base divisor as sections of $\OO_C(mO)$ is nonzero and supported at $O$. In particular $V_j\subset V_m$ works for every $0\le j<m$. The constant section has divisor $mO$ and all these sections vanish at $O$. Once the marking is known, $B$ is a scalar multiple of $\pi^*$ by the uniqueness up to scalar of the isomorphism of the two line bundles inducing the projectivity. Absorbing this scalar into $c$, we obtain
\begin{equation}\label{eq:mapS}
 L(Aw)=c A'\pi^*w\qquad(w\in V_{2m}).
\end{equation}

\subsection{Cubic presentations when $H\ge5a$}
The components contained in $S$ come from even degrees. Indeed even polynomials have zero constant term and are divisible by $X^2$. For odd degree the linear coefficient is $\pm1$ after choosing the order and absorbing signs. Taking $u=1$ gives a function nonzero at every zero of $A$, hence outside $S$. Among components outside $S$, the unique one of largest dimension is the image of
\[
 p:V_l\longrightarrow V_H,\qquad p(u)=u+A^2u^3,\qquad
 l=\lfloor(H-2a)/3\rfloor\ge a .
\]
To verify strict inequality of dimensions, if $d_5<a$, use $A\in V_l\setminus V_{d_5}$ whenever $d_5\ge0$. If $d_5\ge a$, then $H\ge9a$ and $l-d_5\ge a$. A power of $A$ has pole order in $(d_5,l]$. This also excludes all larger odd degrees.

The map $p$ is a closed immersion. Equality of two values implies
\[
 (u-v)(1+A^2(u^2+uv+v^2))=0,
\]
and the second factor is one at a zero of $A$. The differential is multiplication by $1+3A^2u^2$, which is never the zero function. The same proof holds over extensions. Finiteness and separation of points and tangents give the assertion. Its tangent space at zero is $V_l$. Consequently the square parameters for which $Au^2$ belongs to this tangent space form exactly $V_{\lfloor(l-a)/2\rfloor}$. Since $0\le\lfloor(l-a)/2\rfloor<m$, this recovers the marking and proves \eqref{eq:mapS}.

The map $\Phi=(p')^{-1}Lp$ is a polynomial isomorphism fixing zero, where $p'$ is the cubic map on $C'$. Its degree is one, since the leading part of $p'\Phi$ has degree $3\deg\Phi$ whereas $Lp$ has degree three. Evaluate at $u=t\cdot1$, $t\in k$. Comparing cubic coefficients and using $A\in V_{2m}$ gives
\[
 A'^2\Phi(1)^3=L(A^2)=c A'\pi^*A.
\]
As $A'$ and $\pi^*A$ have the same pole order, the nonzero function $\Phi(1)$ has no poles, so it is constant. This gives condition (2).

\subsection{Quartic presentations when $3a\le H<5a$}
Here $d_3<a$ and the only even degrees are two and four. A nonzero odd presentation cannot lie in $S$. Indeed reduction modulo $A$ gives a nonzero scalar times its parameter, whose pole order is strictly less than $a$. Thus the intersection of the solubility closure with $S$ consists of $\mathcal Q$ and the two quartic images
\[
 \begin{gathered}\psi_\sigma(Z_e),\qquad
 \psi_\sigma(w)=\sigma i A(A^2w^2-2w),\\
 Z_e=\{u^2:u\in V_e\},\quad e=\lfloor(H-3a)/4\rfloor ,
 \quad \sigma=\pm1 .\end{gathered}
\]
The maps $\psi_\sigma$ on $V_{2e}$ are closed immersions by the same finiteness and tangent argument as for $p$. Indeed the difference quotient after removing $\sigma i A$ is $A^2(w_1+w_2)-2$. Neither image is contained in $\mathcal Q$. Otherwise for a nonzero $u$ the function $(Au)^2-2$ would be a square in $k(C)$, hence in $R$ by normality. Factoring the difference of squares into two units would make $Au$ constant.

The two quartic images are distinct. If they coincided, the parameter on the second image corresponding to $\psi_+(t)$ would be a polynomial in $t$ of degree one by comparison of the quadratic terms. Its constant term is zero and its linear term would be $-t$, contradicting the quadratic coefficient. Their dimensions agree and are strictly smaller than $\dim\mathcal Q$. Hence they are precisely the other components of the intersection.

Their reduced tangent cones at zero are $A Z_e$. Indeed the tangent cone of $Z_e$ is itself, and the differential of each closed immersion is multiplication by $-2\sigma iA$. Taking the inverse image under $u\mapsto Au^2$ recovers $V_e\subset V_m$. Since $e<m$, the marking and \eqref{eq:mapS} follow. Suppose $L$ sends the positive quartic image onto the one of sign $\sigma$ on $C'$. On the line of parameters $w=t\cdot1$ write the corresponding parameter as $P(t)\in V'_{2e}[t]$. It has zero constant term and degree one, again by comparing degrees. Equation~\eqref{eq:mapS} gives
\[
 c\bigl((\pi^*A)^2 t^2-2t\bigr)
     =\sigma\bigl(A'^2 P(t)^2-2P(t)\bigr).
\]
Thus $P(t)=\sigma ct$ and $(\pi^*A)^2=\sigma c A'^2$, which gives (2).

Conversely if $A'=\gamma\pi^*A$, then $f\mapsto\gamma^{-1}\pi^* f$ preserves all counts by scaling the two unknowns in the same way. This proves all the equivalences.

\subsection{Failure one step below $3a$}\label{sub:failureA}
Choose a hyperelliptic curve of genus $g\ge2$ with two Weierstrass points $O,O'$ in distinct automorphism orbits. For instance a general branch set of $2g+2$ points has trivial projective stabilizer. To see this, take independent branch coordinates. Any permutation induced by a projectivity preserves all ordered cross-ratios, hence every four-element subset by dependence on its four coordinates. It must be the identity. Thus each nonidentity permutation imposes a proper closed condition.

Take $a=6r+3$ with $r$ sufficiently large, $H=3a-1$, $m=a-1$ and $l=2r$. By Riemann--Roch choose $A$ with its only pole of order $a$ at $O$ and a simple zero at $O'$. Indeed the two unwanted subspaces of $L(aO-O')$ are proper once $a\ge2g+2$. Since $2(O-O')$ is principal and $m,l$ are even, choose $D,E$ with
\[
 \divi D=m(O-O'),\qquad \divi E=l(O-O').
\]
Put $A'=D^2 E^{-3}A$. As $2m-3l=a+1$, it has pole divisor $aO'$ and a simple zero at $O$.

Only degrees two and three occur. The spaces $A V_{2m}$ and $V_l$ meet trivially since $l<a$, and similarly on the target. On their direct sum set
\[
 Aw\longmapsto A'D^2w,\qquad u\longmapsto Eu .
\]
This is an isomorphism onto the corresponding sum for $O'$. It takes $Au^2$ to $A'(Du)^2$ for $u\in V_m$, and $u+A^2u^3$ to $Eu+A'^2(Eu)^3$ for $u\in V_l$, since $a+3l\le2m$. Extend to a linear isomorphism $V_H\to V'_H$.

Both soluble sets are precisely these two images with zero removed. Every soluble entry in the range has exactly one class, by Corollary~\ref{cor:aheight}. The linear isomorphism therefore takes both distinguished sets onto their counterparts, although the two marked curves are not isomorphic. This proves Theorem~\ref{th:inverseA}. The example uses the freedom to move the constant line.\qed

\section{The ambiguity below the reconstruction bound}\label{sec:ambiguity}

The preceding example has an explanation in the Jacobian. It gives an exact criterion in the range where only square and cubic presentations can occur.

\begin{theorem}\label{th:ambiguity}
Keep the genus, coefficient and characteristic hypotheses of Theorem~\ref{th:inverseA}. Suppose
\[
 2a\le H<3a,\qquad m=\lfloor(H-a)/2\rfloor\ge2g+2,\qquad 2m\ge a.
\]
Set $l=\lfloor(H-2a)/3\rfloor$. Let $e,e'$ be the largest nongaps at most $l$ at $O,O'$ respectively, with zero allowed. There is an affine isomorphism identifying the two unicity sets if and only if $e=e'$ and there is a curve isomorphism $\pi:C'\to C$ such that, with $P=\pi^{-1}(O)$,
\begin{align}
 \gcd(m,e)[P-O']&=0\quad\text{in }\Jac(C'),\label{eq:torsioninverse}\\
 \divi(A')-\divi(\pi^* A)&=(2m-3e)(P-O').\label{eq:divinverse}
\end{align}
The same criterion applies to the two closures. In particular, if $\gcd(m,e)=1$, the marking and the coefficient up to scalar are determined. If $e>0$, the same conclusion holds without the coprimality condition when the affine isomorphism is required to preserve the constant line.
\end{theorem}
\begin{proof}
Only the square component and the cubic component occur and the latter does not lie in $S$. Every nonzero soluble entry has one class by Corollary~\ref{cor:aheight}. The argument with the largest component in Section~\ref{sec:inverseA} applies since $l<m$ and $m$ is a nongap. It gives $\pi$ and a section isomorphism
\[
 Bu=D\pi^*u,\qquad \divi D=m(P-O'),\qquad
 L(Aw)=cA'D^2\pi^*w\quad(w\in V_{2m}).
\]
Here $D$ expresses the identification of the two line bundles in their rational trivializations. The cubic comparison still gives a linear isomorphism $\Phi:V_l\to V_l'$ and
\[
 L(u)=\Phi(u),\qquad L(A^2u^3)=A'^2\Phi(u)^3.
\]
Put $E=\Phi(1)$. The bound $a+l\le2m$ holds, since $H-2a\ge0$ and $2m\ge a$. Polarizing the second identity at $1,1,u$ and evaluating it at $1$ gives
\[
 A'E^2\Phi(u)=c D^2\pi^*(Au),\qquad A'E^3=cD^2\pi^* A .
\]
Thus $\Phi(u)=E\pi^*u$. The minimum valuations in the two complete spaces give $\divi E=eP-e'O'$. Taking degrees gives $e=e'$, and the two divisor conditions follow. If constants are preserved, $E$ is constant. When $e>0$ this forces $P=O'$.

Conversely if $P=O'$ the claim follows by scaling. Otherwise choose $D,E$ with the indicated divisors by \eqref{eq:torsioninverse}. Equation~\eqref{eq:divinverse} gives $A'E^3=cD^2\pi^*A$ for some $c\ne0$. Taking orders at $P$ yields
\[
 2m-3e-a=\ord_P A'\ge0.
\]
Thus $A u^3\in V_{2m}$ for $u\in V_l$. On $A V_{2m}\oplus V_l$ take the direct sum of $Aw\mapsto c A'D^2\pi^* w$ and $u\mapsto E\pi^*u$. These summands are disjoint because $l<a$. This identifies the two pairs of components, as $c$ is a square, and extends to a linear isomorphism of the ambient spaces. Removing the vertex gives the assertion for unicity.
\end{proof}

\begin{remark}
For $H<2a$ with $m\ge2g+2$ only the square component occurs. Its equivalence criterion is just the existence of an isomorphism with $m[P-O']=0$, by \eqref{eq:sqB}. This also suffices when $H=2a$ and $a$ is odd. In this case $2m=a-1$ and the cubic is $t\mapsto t+A^2t^3$ on constants. The plane spanned by $1,A^2$ meets $A V_{2m}$ trivially, by divisibility and pole order. The correspondence on the two square components can therefore be extended by identifying $1,A^2$ with $1,A'^2$. Thus this boundary case imposes no condition on the zero divisor of the coefficient.
\end{remark}

\begin{example}\label{ex:move}
The counterexample can be made explicit with $g=2$, $a=9$, $H=26$. Take the smooth model of
\[
 y^2=x(x-1)(x-3)(x-7)(x-14),\quad O=\infty,\quad O'=(0,0).
\]
Its six branch values have trivial projective stabilizer. One verification orders them as $(\infty,0,1,3,7,14)$ and compares the cross-ratios of the first three with each of the remaining three under the $720$ permutations. Only the identity preserves the three values. The calculation is included in \texttt{models.py}. An automorphism of the curve preserves its hyperelliptic pencil, so it cannot exchange these markings. Here $m=8$, $l=e=2$ and one may use
\[
 A=y(1+x^2),\qquad D=x^{-4},\qquad E=x^{-1},\qquad
 A'=A/x^5 .
\]
In the coordinates $X=1/x$, $Y=y/x^3$ at the second marking, $A'=Y(1+X^2)$. The formulas of Section~\ref{sub:failureA} identify the two sets of unique entries by a linear isomorphism.
\end{example}

\section{Further questions}

For a nonconstant coefficient the use of quadrics in Section~\ref{sec:inverseA} requires $m\ge2g+2$. What is the least sufficient bound when $a$ is small? At $m=2g+1$, the equations of the cubic and quartic images could impose additional conditions on the quadratic hull. This is also the first degree in which to compare affine equivalence with isomorphism of the reduced closures as abstract varieties.

For the normalized equation, does the abstract reduced closure at $4g+2$ determine every pointed curve in characteristic zero? The finite rank test in Theorem~\ref{u-th:abstractsharp} has a number of columns growing with a partition function. It would be useful to replace it by an argument valid in all genera. The affine characterization in characteristic three also remains open. The three quadratic translates alone no longer force the translation to vanish.

Theorem~\ref{th:extcount} counts pointed sources at a fixed pair of odd degrees. If $b(n-2)$ admits two different factorizations, can the two extremal sets intersect? In that case the two rational quadratic differentials in \eqref{eq:rat} must still agree up to a scalar, but their polynomial arguments can have different degrees. This question is separate from counting all irreducible components of $\mathcal E_G$.

\subsection*{Computational verification}
The supplementary programs use exact integer, rational and finite-field arithmetic. They include a direct enumeration of permutation tuples for small degrees in \eqref{eq:extcount}, a check of the local determinant for degrees three and five, and the explicit models in Propositions~\ref{prop:star} and~\ref{d-prop:five} and Example~\ref{ex:move}. The finite linear algebra used in Section~\ref{u-sec:abstract} is specified there. The general counting and affine reconstruction proofs are independent of these numerical checks.

\section*{Disclosure of AI use}

While studying the classical Markoff unicity problem and its polynomial analogue, the author sought to extend these questions to algebraic curves. The author used OpenAI's ChatGPT to develop the results on pointed curves presented here. This assistance included formulating conjectures, deriving proofs, looking for counterexamples, writing and running verification programs, searching the literature, and drafting and revising the manuscript. The author is responsible for the mathematical content.

\end{document}